%% file: lichtenbaum/lichtenbaum.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype,enumitem,booktabs,array,longtable,xcolor,fancyhdr,needspace}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{tikz-cd}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,bookmarksdepth=2,linkcolor=paperlink,citecolor=paperlink,
 urlcolor=paperlink,pdfstartview=Fit,
 pdfsubject={2020 Mathematics Subject Classification. Primary 11R42, 19F27. Secondary 11R70.},
 pdfkeywords={Dedekind zeta functions, motivic cohomology, regulators, arithmetic groups, fixed-point formulas},
 pdftitle={The Lichtenbaum conjecture for number fields}}
\setlist{leftmargin=2.2em,itemsep=0.25em,topsep=0.35em}
\newcommand{\runningtitle}{The Lichtenbaum conjecture for number fields}
\renewcommand{\subsectionmark}[1]{}
\fancypagestyle{partpage}{\fancyhf{}\fancyhead[L]{\small\runningtitle}\fancyhead[R]{\small\thepage}}
\numberwithin{equation}{section}
\makeatletter
\def\toclevel@part{0}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.6em}{3.45em}}
\makeatother
\newcommand{\proofanchor}[1]{%
  \raisebox{1.2\baselineskip}[0pt][0pt]{\hypertarget{#1}{}}}
\newcommand{\proofstep}[2]{%
  \ifnum#1>1\par\smallskip\noindent\fi
  \textup{\textbf{Step~#1.}}\enspace\emph{#2.}}
\newtheorem{prop}{Proposition}[section]
\newtheorem{mainthm}[prop]{Theorem}
\newtheorem{theorem}[prop]{Theorem}
\newtheorem{lem}[prop]{Lemma}
\newtheorem{corollary}[prop]{Corollary}

\theoremstyle{definition}
\newtheorem{defn}[prop]{Definition}
\newtheorem{notation}[prop]{Notation}
\newtheorem{hyp}[prop]{Hypothesis}
\newtheorem{setup}[prop]{Setup}

\newtheorem{example}[prop]{Example}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\makeatletter
\newcommand{\statementspace}[1]{%
  \AddToHook{env/#1/before}{\if@nobreak\else\Needspace{4\baselineskip}\fi}}
\statementspace{theorem}\statementspace{mainthm}\statementspace{prop}\statementspace{lem}
\statementspace{corollary}\statementspace{claim}\statementspace{defn}\statementspace{notation}
\statementspace{hyp}\statementspace{setup}\statementspace{conj}\statementspace{example}\statementspace{rem}
\makeatother
\newcommand{\Z}{\mathbf Z}
\newcommand{\bigboxtimes}{\mathop{\boxtimes}\displaylimits}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbf P}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\tf}{\mathrm{tf}}
\newcommand{\un}{\mathrm{unr}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\fix}{\mathrm{fix}}
\newcommand{\ord}{\mathrm{Ch}}
\newcommand{\lf}{\mathrm{lf}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\RH}{\mathbf R\!\operatorname{Hom}}

\newcommand{\bs}{\mathrm{BS}}
\newcommand{\one}{\mathbf 1}
\newcommand{\invdet}{\det\nolimits^{-1}}
\DeclareMathOperator{\len}{len}
\newcommand{\wt}{\widetilde}

\newcommand{\eps}{\varepsilon}
\newcommand{\xto}[1]{\xrightarrow{#1}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\unit}{\doteq}
\newcommand{\expo}{\varrho}
\newcommand{\buildings}{\mathscr Q}
\newcommand{\locclass}{\mathfrak s}
\newcommand{\upperEuler}{e_{\mathrm{up}}}
\newcommand{\blkB}{{\mathsf{B}}}
\newcommand{\blkC}{{\mathsf{C}}}
\newcommand{\blkD}{{\mathsf{D}}}
\newcommand{\blkM}{{\mathsf{M}}}
\newcommand{\blkN}{{\mathsf{N}}}
\newcommand{\blkP}{{\mathsf{P}}}
\newcommand{\blkT}{{\mathsf{T}}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\sm}{\smallsetminus}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\cone}{Cone}
\DeclareMathOperator{\cor}{cor}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\infla}{inf}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Frob}{Frob}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Char}{char}
\DeclareMathOperator{\Kum}{Kum}
\title{The Lichtenbaum conjecture for number fields}
\author{}
\date{}
\begin{document}
\maketitle
\input{sections/front}
\clearpage
\markboth{\runningtitle}{}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\input{sections/intro}
\clearpage
\markboth{\runningtitle}{}
\part{Descent and determinants of local conditions}
\thispagestyle{partpage}

For a fixed weight and a fixed prime~$p$, Artin induction prescribes a common local completion above~$p$ across the totally imaginary fields that remain. Over each such field, Proposition~\ref{prop:scalar} reduces the valuation comparison to a single tuple of local conditions, and Section~\ref{sec:units} selects rows for which that valuation can be read from determinants on groups of units.
\input{sections/descent}
\input{sections/criterion}
\input{sections/residues}
\input{sections/selection}
\input{sections/planes}
\input{sections/units}
\clearpage
\markboth{\runningtitle}{}
\part{The Chern pairing}
\thispagestyle{partpage}

To establish the first congruence in~\eqref{eq:twotraces}, we keep the rows~$m_{js}$ of~\eqref{eq:Lpoly} variable for a rank~$m$ and the primes of Setup~\ref{hyp:global}. Theorem~\ref{thm:closed} evaluates the integer~$I_m$ of Definition~\ref{def:indices} in terms of the regulator quotients~$q_j(F)$. Theorem~\ref{thm:ordinary} shows that the Chern pairing is proportional to the section~$\mathcal L_S$ of~\eqref{eq:Lpoly} with proportionality factor~$\eta_S$, and specializing every row~$m_{js}$ to~$\alpha_{js}$ identifies~$p^{d_S}\eta_S$ with~$I_m$ up to a~$p$-adic unit modulo~$p^Q$. At an additional prime~$w$, we construct the pairing~$y_w$ of~\eqref{eq:pairsector}, which allows the cup products~$a_v^{\ord}$ of Notation~\ref{not:localchern} at the places above~$p$ to be replaced in Part~III.

From this part on, a product of affine buildings is written~$\buildings$, and graded transposition of degrees~$a,b$ carries the Koszul sign~$(-1)^{ab}$, with the evaluation convention~\eqref{eq:evalsign} and the internal-Hom convention~\eqref{eq:homsgn}.
\input{sections/cycles}
\input{sections/periods}
\input{sections/flags}
\input{sections/ordinary}
\input{sections/euler}
\clearpage
\markboth{\runningtitle}{}
\part{Local classes and comparison}
\thispagestyle{partpage}

Working over the auxiliary field with the two systems of rows in~\eqref{eq:auxbasis}, we transpose restriction from a compact group above~$p$ to an arithmetic group and obtain the local class~$\mathfrak j_{\mathcal K,m}$ of Definition~\ref{def:jstar}, which has finite coefficients. Two arithmetic evaluations via the equivariant fixed-point formula determine the image of this class in the reduction modulo~$p^b$ of the torsion-free quotient of integral cohomology. Theorem~\ref{thm:local} gives the comparison over one local field: it expresses the image~$\ord_{\mathcal K}\Pi^{\wedge}_m$ of the product of local Chern rows~\eqref{eq:Wm} in this quotient modulo~$p^{\expo_{\mathcal K}+b}$ (with~$\ord_{\mathcal K}$ and~$\expo_{\mathcal K}$ as in Notations~\ref{not:exterior} and~\ref{not:auxfactors}) as~$p^{\expo_{\mathcal K}}$ times a unit multiple of the image of~$\mathfrak j_{\mathcal K,m}$. Lemma~\ref{lem:simultaneous} and Corollary~\ref{cor:prelocal} then give the second congruence in~\eqref{eq:twotraces} as the first formula~\eqref{eq:twoeval} of Proposition~\ref{prop:globalcomp}. This comparison takes place in the torsion-free quotient, but Part~IV evaluates the coefficient reduction of~$\mathfrak j_{\mathcal K,m}$ itself.

In Parts~III and~IV, sans-serif letters denote the central elementary abelian subgroup~$\blkB$ and the block matrix groups~$\blkN,\blkD,\blkM,\blkP,\blkC$ of~\eqref{eq:unigroups}, the determinant-one diagonal torus~$\blkT_m$ of Section~\ref{sec:contraction}, and~$\locclass$ denotes the Euler class inverted in~\eqref{eq:locelt}.
\input{sections/adjoint}
\input{sections/localization}
\input{sections/contraction}
\input{sections/transverse}
\input{sections/transfer}
\input{sections/blocks}
\input{sections/center}
\input{sections/tests}
\input{sections/comparison}
\clearpage
\markboth{\runningtitle}{}
\part{Evaluation on units and the leading coefficient}
\thispagestyle{partpage}

The polynomial congruence~\eqref{eq:twopoly} reduces the determination of~$v_p(I_m)$ to the valuation of the substituted pairing of Definition~\ref{def:dagger} at a single tuple of marks. We compute this value by applying Theorem~\ref{thm:fixed} to the global pairing and Theorem~\ref{thm:sum} to the local factors in each fixed-locus contribution. We begin with the top-degree cohomological trace, which enters both the sum over fixed components (Theorem~\ref{thm:rotation}) and the descent in rank along a boundary face (Theorem~\ref{thm:first}).
\input{sections/top}
\input{sections/rotations}
\input{sections/factors}
\input{sections/odd}
\input{sections/first}
\input{sections/face}
\input{sections/assembly}
\input{sections/orientations}
\clearpage
\markboth{Use of AI tools}{}
\phantomsection
\section*{Use of AI tools}
\addcontentsline{toc}{section}{Use of AI tools}

\noindent AI systems produced this document: ChatGPT (6~Sol, 6.2~Sol, astra, 6.3~astra) and Claude (Opus~5.5, Fable~5.2) generated and examined the proofs; 6.3~astra primarily wrote the manuscript; and Claude (Opus~5.5, Fable~5.2) and Gemini (Neon~4, Carbon~4) carried out proofreading and editorial revision. The contributors, Hisato Matsukawa and Ryunosuke Nakano, made a few minor edits. Hisato Matsukawa was supported by JSPS KAKENHI Grant Number JP26KJ0476, and Ryunosuke Nakano was supported by JST SPRING, Grant Number JPMJSP2119.

\clearpage
\markboth{References}{}
\phantomsection
\addcontentsline{toc}{section}{References}

\input{references}
\end{document}

%% file: lichtenbaum/sections/front.tex
\begin{abstract}
We prove Lichtenbaum's formula for the leading Taylor coefficient of the Dedekind zeta function of any number field at all negative integers, including its~$2$-primary factor, with the Beilinson regulator valued in the dual of the conjugation-invariant Betti lattice. For each prime~$p$, Artin induction reduces the problem to totally imaginary fields whose completions above~$p$ are all isomorphic to a fixed finite Galois extension of~$\Q_p$ containing sufficiently high~$p$-power roots of unity. On an arithmetic quotient of~$\SL_m$ over such a field, we compare a Chern pairing, proportional to a product of determinants of local conditions on global cohomology, with a substituted pairing formed from local classes with finite coefficients over an auxiliary field. We evaluate the second pairing on unit groups by an equivariant fixed-point formula. A polynomial congruence relates the substituted pairing to this product. The factors in this congruence are the orders of the global degree-two cohomology groups, the product, over the weights, of the indices of the residue images in the kernels of localization above~$p$, and an integer. This integer is obtained by evaluating a cup product of integral cohomology classes derived from motivic Chern classes on the fundamental class of the arithmetic quotient. For one choice of local conditions, the substituted pairing and the product of determinants multiplied by these indices have the same valuation below the precision of the congruence. This determines the~$p$-adic valuation of this integer, and a comparison of consecutive ranks then determines the~$p$-adic valuation of the ratio of the absolute value of the leading coefficient to the regulator.
\end{abstract}

\begin{center}
\begin{minipage}{.90\textwidth}
\small
\emph{2020 Mathematics Subject Classification.} Primary 11R42, 19F27. Secondary 11R70.

\smallskip\noindent
\emph{Keywords.} Dedekind zeta functions, motivic cohomology, regulators, arithmetic groups, fixed-point formulas.
\end{minipage}
\end{center}

%% file: lichtenbaum/sections/intro.tex
\section{Introduction}\label{sec:intro}

We prove Lichtenbaum's formula at every negative integer for all number fields, including its~$2$-primary factor. Both lattices in the formula are specified explicitly, since choosing a single coordinate at a complex place changes the power of~$2$.

Let~$F$ be a number field with~$r_1$ real places and~$r_2$ pairs of complex embeddings, and let~$j\ge 2$ be an integer. At the negative integer~$1-j$ the functional equation gives
\begin{equation*}
 \zeta_F(s)=\zeta_F^*(1-j)(s+j-1)^{d_j}+O\big((s+j-1)^{d_j+1}\big)\,,
 \qquad d_j=r_2+\begin{cases} r_1 & j\ \text{odd}\,,\\ 0&j\ \text{even}\,.\end{cases}
\end{equation*}
Just as the unit group accounts for the order of vanishing in the class number formula at~$s=0$, a motivic cohomology group of rank~$d_j$ governs the order of vanishing and the size of the regulator determinant in weight~$j$. The problem is to identify the lattice measured by~$\zeta_F^*(1-j)$.

\subsection{The leading coefficient and the two lattices}

Let~$\Z(j)$ on~$X_F=\Spec\OO_F$ denote Bloch's cycle complex~$z^j(-,2j-\bullet)$, sheafified for the \'etale topology. Set
\begin{equation*}
 M^i_j(F)=\mathbb H^i((X_F)_{\et},\Z(j))\,,
 \qquad
 B_j^{\infty}(F)=\big(\Z[\Sigma_F](1-j)\big)^{c=1}\,,
\end{equation*}
where~$\Sigma_F$ is the set of complex embeddings~$F\into\C$,~$c$ acts on embeddings by $\sigma\mapsto\bar\sigma$, and a Betti twist by~$t$ uses the lattice~$(2\pi\sqrt{-1})^t\Z$ on which conjugation acts by~$(-1)^t$. In~$B_j^\infty(F)$ the Betti twist is~$t=1-j$. For an abelian group~$M$, we set~$M_{\tf}=M/M_{\tor}$, and~$M\{p\}$ and~$M^\wedge_p$ denote its~$p$-primary torsion subgroup and its~$p$-adic completion. Following~\cite[\S5.8.3, pp.~1503--1504]{FM}, we work throughout on the ordinary \'etale site of~$X_F$ in degrees one and two, where~$M^1_j(F)$ is finitely generated of rank~$d_j$ and~$M^2_j(F)$ is finite.

Let~$r_{\sigma,j}$ denote the Beilinson regulator on rational motivic cohomology at~$\sigma\in\Sigma_F$, taking values in~$\C/\R(j)=\R(j-1)$ via projection along~$\R(j)=(2\pi\sqrt{-1})^j\R$, with the Chern character normalization of Section~\ref{sec:periods}. Let~$B_j^\infty(F)^\vee=\Hom_\Z(B_j^\infty(F),\Z)$ be the dual lattice. We define
\begin{align}
 \mathrm{reg}_j\colon M^1_j(F)_{\tf}&\longrightarrow B_j^{\infty}(F)^\vee\otimes\R\,,
 &
 \mathrm{reg}_j(x)(\varphi)&=\sum_{\sigma\in\Sigma_F} r_{\sigma,j}(x)\varphi_\sigma\,,
 \label{eq:reg}\\
 R_j(F)&=|\det\mathrm{reg}_j|\,,&
 q_j(F)&=\frac{|\zeta_F^*(1-j)|}{R_j(F)}\,,\label{eq:q}
\end{align}
where~$\varphi_\sigma\in(2\pi\sqrt{-1})^{1-j}\Z$ is the~$\sigma$-coordinate of~$\varphi\in B_j^\infty(F)$. Each summand in~\eqref{eq:reg} is real. Determinants of rank zero and empty products are taken to be~$1$. By Borel's regulator theorem in the motivic formulation of~\cite[\S5.8.3]{FM},~$\mathrm{reg}_j\otimes\R$ is an isomorphism.

\begin{mainthm}[Lichtenbaum's formula]\label{conj:main}
For every number field~$F$ and integer~$j\ge2$,
\begin{equation}\label{eq:target}
 |\zeta_F^*(1-j)|=R_j(F)\,\frac{|M^2_j(F)|}{|M^1_j(F)_{\tor}|}\,.
\end{equation}
\end{mainthm}

The \hyperlink{pf:main}{proof of Theorem~\ref*{conj:main}}, completed in Section~\ref{sec:assembly}, determines the prime valuations of~$q_j(F)$ one prime at a time. Theorem~\ref{thm:descent} reduces the equality to totally imaginary fields with prescribed completions above~$p$, Theorems~\ref{thm:closed} and~\ref{thm:index} evaluate the~$p$-adic valuation of the product of~$q_2(F),\ldots,q_m(F)$ for a rank~$m\ge2$, and dividing consecutive ranks recovers a single weight, from which the proof descends back to~$F$.

Compared with taking a single unweighted coordinate per complex place, summing over all embeddings in~\eqref{eq:reg} introduces a factor of~$2$ for each conjugate pair of complex embeddings. The commutative diagram~\eqref{eq:placecoords} in the proof of Proposition~\ref{prop:betti} shows this factor in place coordinates, together with the integral basis of~$B_j^\infty(F)$ used there. Proposition~\ref{prop:betti} identifies the resulting covolume~$R_j(F)$ with that of~\cite[Conjecture 5.12]{FM}, and Section~\ref{sec:norms} separates this archimedean factor from the regulator comparison on algebraic~$K$-theory.

\subsection{The history of the formula}

Already for~$j=2$ the totally real and non-totally-real cases behave quite differently. When~$F$ is totally real,~$\zeta_F(-1)$ is nonzero, and by analogy with tame kernels over function fields, Birch and Tate conjectured~\cite{Tate} that
\begin{equation*}
 |\zeta_F(-1)|=\frac{|K_2(\OO_F)|}{|H^0(F,\Q/\Z(2))|}\,,
\end{equation*}
where~$\Q/\Z(2)$ is the direct sum of the torsion Tate twists over all primes. If~$r_2>0$, then~$\zeta_F(-1)$ vanishes, so any formula must simultaneously account for the leading Taylor coefficient and a regulator of rank~$r_2$.

In 1973, Lichtenbaum~\cite{Li73} extended this question to all negative integers, connected it to both \'etale cohomology and algebraic~$K$-theory, and defined a regulator via Hurewicz images on~$\SU$ and~$\SU/\mathrm{SO}$ up to possible powers of~$\pi$. Shortly thereafter, Quillen~\cite{Q73} proved the finite generation of~$K_*(\OO_F)$, and Borel computed the ranks~$d_j=\rank K_{2j-1}(\OO_F)$ from the stable real cohomology of arithmetic groups~\cite{Bo74} and showed that the leading coefficient agrees with his regulator up to a nonzero rational multiple~\cite{Bo77}. Passing to Beilinson's normalization makes the quotient of~$|\zeta_F^*(1-j)|$ by the~$K$-theoretic regulator rational~\cite[Theorem 2.1]{BDG}, and it remains to determine the~$p$-adic valuation of this quotient at every prime~$p$.

Cohomological methods enter for two complementary reasons: Soul\'e's~$p$-adic Chern classes~\cite{Soule} relate the finite~$K$-groups to Galois cohomology, and Beilinson's regulators~\cite{Beil} act directly on rational motivic cohomology, which Lichtenbaum~\cite[\S8]{Li84} and Bloch~\cite{Bloch} formulated via weight-$j$ complexes and higher Chow groups. The Tamagawa number conjecture of Bloch and Kato~\cite{BK} was reformulated via determinant lines by Fontaine and Perrin-Riou~\cite{FPR}, Kato~\cite{Kato}, and Burns and Flach~\cite{BuFl}. Within this framework, Flach and Morin~\cite{FM} stated a formula for number rings including the~$2$-primary factor (compare Lichtenbaum's Weil-\'etale Euler characteristic conjecture up to sign and powers of~$2$ in~\cite{Li24}). Beshenov expressed the resulting formula in terms of shifted cycle complexes~\cite{Bes}, and our ordering of duality and conjugation invariants in~\eqref{eq:reg} follows~\cite{BesW}.

\subsection{Known integral results}

When~$d_j=0$ (so that~$F$ is totally real and~$j$ is even),~\eqref{eq:target} reduces to a formula for the absolute zeta value as a ratio of finite group orders. The odd-primary part of this formula follows from the Iwasawa main conjecture proved by Mazur and Wiles~\cite{MW} and Wiles~\cite{Wiles}. For~$p=2$, the ordinary cohomology at the real places is essential; see Kolster~\cite{Kol} for the comparison with Birch--Tate and Rognes and Weibel~\cite{RW} for the~$2$-primary~$K$-theoretic calculation. Building on the Brumer--Stark theorems of Dasgupta and Kakde~\cite{DK} and Dasgupta, Kakde, Silliman and Wang~\cite{DKSW}, Kurihara~\cite{Kur} proved a Fitting-ideal formula. We specialize this formula in Proposition~\ref{prop:critical}, including its quadratic twist for odd~$j$ and its augmentation factor. In the untwisted rank-zero case, Chen~\cite[Theorem 2.1]{Chen} also deduces the cohomological formula at all primes together with
\begin{equation*}
 |\zeta_F(1-j)|=2^{[F:\Q]}\frac{|K_{2j-2}(\OO_F)|}{|K_{2j-1}(\OO_F)|}
 \qquad(d_j=0)\,,
\end{equation*}
which illustrates how passing between motivic cohomology and~$K$-theory alters the~$2$-primary factor even when the regulator is trivial.

In positive regulator rank, unconditional proofs of~\eqref{eq:target} have previously been restricted to number fields abelian over~$\Q$. Kolster, Nguyen Quang Do and Fleckinger~\cite{KNF} treated odd primes, with a correction by an index of Euler factors supplied by Benois and Nguyen Quang Do~\cite[Appendix A.3]{BN} (see also~\cite[Remark 2.8]{BDG}). Huber and Kings~\cite{HK} and Burns and Greither~\cite{BuG} proved the Tamagawa number conjecture for Tate motives over abelian fields away from~$2$. Together with Flach's~$2$-primary cyclotomic main conjecture~\cite{Flach}, these results yielded the special-value formula of Flach and Morin~\cite[Proposition 5.35]{FM} and the~$K$-theoretic~$2$-primary comparison of Burns, de Jeu, Gangl, Rahm and Yasaki~\cite{BDG}.

For a general number field~$F$ not assumed abelian over~$\Q$, the rationality of~$q_j(F)$ is known. Proposition~\ref{prop:critical} eliminates the totally real terms in an Artin induction relation, leaving positive-rank terms over totally imaginary extensions. Rather than assuming the Tamagawa number conjecture on those extensions, we refine the induction so that all completions above~$p$ are isomorphic to a fixed finite Galois extension of~$\Q_p$ containing high~$p$-power roots of unity. We then evaluate the remaining positive-rank ratios on arithmetic quotients of~$\SL_m$ by comparing Chern pairings against local classes evaluated on units.

\subsection{The index to be computed}

Fix a prime~$p$. Following earlier uses of permutation-module relations in class-number and index formulas by Caputo~\cite{Caputo} and Bartel and de Smit~\cite{BdS}, we transport a real determinant together with a~$\Z_p$-lattice inside the same rational line, tracking real-place isogeny factors via Lemma~\ref{lem:isogeny} and imposing stabilizer conditions in the induction. Theorem~\ref{thm:descent} thereby reduces~\eqref{eq:target} at~$p$ to totally imaginary fields~$F$ whose completions above~$p$ are all isomorphic to a fixed finite Galois extension~$\mathcal K/\Q_p$ containing~$\mu_{p^n}$ for large~$n$. The presence of these roots of unity in every completion above~$p$ provides large finite cyclotomic groups acting on the local spaces.

Over such a field~$F$ with~$r=r_2(F)$, we pass from a single weight to~$\SL_m$ ($m\ge2$), whose symmetric space has real dimension~$r(m^2-1)=\sum_{j=2}^m r(2j-1)$. Because the arithmetic quotient is noncompact, we lift its relative fundamental class to integral homology with coefficients in chains of rational parabolic subgroups (Proposition~\ref{prop:absolute}). We pair the resulting class~$c_G(K)$ (Definition~\ref{def:indices}), for a level subgroup~$K$ of~$K_f=\prod_{v\nmid\infty}\SL_m(\OO_v)$ fixed in Section~\ref{sec:criterion}, with a cup product of integral cohomology classes derived from motivic Chern classes, lifted from dual~$\Z$-bases of~$\mathscr M_2,\ldots,\mathscr M_m$ (Section~\ref{sec:conventions}) and obtain an integer~$I_m$ well defined up to sign. Theorem~\ref{thm:closed} expresses~$|I_m|$ as~$\prod_{j=2}^m q_j(F)$ multiplied by the index~$[K_f:K]$, which is chosen so that~$v_p[K_f:K]=\sum_{j=2}^m v_p(|M^1_j(F)_{\tor}|)$. Establishing~\eqref{eq:target} at~$p$ through weight~$m$ then reduces to proving
\begin{equation}\label{eq:goalindex}
 v_p(I_m)= H_m\,,\qquad H_m=\sum_{j=2}^m v_p(|M^2_j(F)|)\,,
\end{equation}
from which division of the normalized products in consecutive ranks isolates a single weight.

\subsection{Varying the local conditions}

For~$U=\Spec\OO_F[1/p]$ and~$a\ge1$ (notation as in Section~\ref{sec:conventions}), the universal coefficient sequence identifies
\begin{equation*}
 \coker\bigl(H^1(U,\Z_p(j))/p^a
     \longrightarrow H^1(U,A_a(j))\bigr)
       \cong H^2(U,\Z_p(j))[p^a]\,,
\end{equation*}
whose~$\Z_p$-lengths for~$2\le j\le m$ sum to~$H_m$ once~$a$ is large (Lemma~\ref{lem:completion}). Allowing ramification at an auxiliary prime set~$S$ away from~$p$ and retaining classes that lift to sufficiently high~$p$-power coefficients, we pair each~$s\in S$ with a linear combination~$x_s\alpha_s+y_s M_s$ of the normalized valuation~$\alpha_s$ and a homomorphism~$M_s$ surjective on residue units, identified via the generator~$\zeta_s$ of~$\Z_p(1)$ fixed in Section~\ref{sec:criterion}. Combining one such row for each~$s\in S$ with~$r$ rows from localization above~$p$ forms a square matrix in each weight~$j$, and the product over~$2\le j\le m$ of the resulting determinants is denoted by~$D_S$ (Definition~\ref{def:respoly}).

As~$(x_s,y_s)$ varies,~$D_S$ is homogeneous of degree~$m-1$ at each~$s\in S$. We construct a Chern pairing by pairing the fundamental class with a product of classes obtained by slant evaluation of Chern classes and the classes~$\mathscr Y_s$ of Definition~\ref{def:localpoly}. By~\eqref{eq:kills},~$m!$ annihilates~$(x_sT_j+y_sF_j^M)\smile \mathscr Y_s(x_s,y_s)$, where~$T_j$ and~$F_j^M$ are the slant evaluations of the weight-$j$ Chern class followed by~$\alpha_s$ and~$M_s$. An element killed by~$m!$ need not vanish in the same coefficient ring; for example,~$2\cdot2=0$ in~$\Z/4$. We therefore compute the pairing at a precision~$Q_1\ge Q+v_p(m!)$ and then drop to precision~$Q$. A coefficient in~$A_{Q_1}$ killed by~$m!$ lies in~$p^{Q_1-v_p(m!)}A_{Q_1}$, so its image in~$A_Q$ vanishes (Lemma~\ref{lem:restrictrows}). This vanishing forces the pairing to be proportional, as a polynomial, to the determinant polynomial~$\mathcal L_S$ of the chosen rows (Proposition~\ref{prop:proportionality}), which is~$D_S$ for the rows~$\Pi\ell$ from localization above~$p$. Specialization to~$(x_s:y_s)=(1:0)$ then links the proportionality factor to~$I_m$ (Theorem~\ref{thm:ordinary}). This proportionality is an identity of polynomials rather than of their values over~$\F_p$, which matters once~$m\ge p+2$ (Remark~\ref{rem:formal}).

To construct the second pairing~$P=P^\dagger_S$ (Definition~\ref{def:dagger}), we replace the cup products~$a_v^{\ord}$ of local Chern classes at the places above~$p$ (Section~\ref{sec:euler}) by local classes with finite coefficients from an auxiliary global field having a unique place above~$p$ with completion~$\mathcal K$. Taking the quotient of the kernel~$W_j\subset H^2(U,\Z_p(j))$ of localization above~$p$ by the residue image~$D_{j,S}$ from~$S$ at the precision of~\eqref{eq:resmap} gives an index~$p^{\beta_S}=\prod_{j=2}^m|W_j/D_{j,S}|$ (Notation~\ref{def:resindices}). Setting~$\wt D=p^{\beta_S}D_S$ yields, for the precision~$b$ of~\eqref{eq:b} and with~$\unit$ as in Section~\ref{sec:conventions}, the polynomial congruence
\begin{equation*}
 p^{H_m}P\unit I_m\wt D\pmod {p^{H_m+b}}\,.
\end{equation*}
Whenever a single tuple of rows~$\star$ satisfies~$v_p(P(\star))=v_p(\wt D(\star))<b$, the left-hand side has valuation strictly below~$H_m+b$, forcing~\eqref{eq:goalindex}. For odd~$p$, and whenever the cyclotomic image at~$p=2$ is procyclic, one may take~$b=1$; in the remaining case, with~$b$ as in~\eqref{eq:b}, the choice of marks in Proposition~\ref{prop:mark} gives common valuation~$b-1$ by Corollary~\ref{cor:sharp} and Proposition~\ref{prop:rightvalue}, so the left-hand side has valuation~$H_m+b-1$.

\subsection{Organization of the proof}

The proof of Theorem~\ref{conj:main} rests on ten intermediate theorems, arranged across Parts~I--IV as shown in Figure~\ref{fig:guide}. The left branch establishes the polynomial congruence between the Chern pairing and the substituted pairing. The right branch evaluates the substituted pairing on units at the single tuple~$\star$ supplied by Proposition~\ref{prop:mark}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.01\linewidth,y=1cm,>=stealth,
 box/.style={draw=paperlink!68,rounded corners=1.8pt,inner sep=5pt,
              align=center,font=\small,text width=.268\linewidth},
 result/.style={box,fill=paperlink!5},
 flow/.style={->,draw=paperlink!80,semithick}]
\node[box] (c) at (16,0) {\textbf{Theorem~\ref{thm:ordinary}}\\Chern pairing};
\node[box] (de) at (67,0) [text width=.46\linewidth]
  {\textbf{Theorems~\ref{thm:fixed},~\ref{thm:sum}}\\Fixed components and sums of transfers};
\node[box] (f) at (50,-1.75) {\textbf{Theorem~\ref{thm:local}}\\Local comparison};
\node[box] (units) at (84,-1.75)
  {\textbf{Theorems~\ref{thm:rotation},~\ref{thm:odd},~\ref{thm:first}}\\Values on units};
\node[result] (pol) at (27,-3.45)
  {\textbf{Proposition~\ref{prop:globalcomp}}\\Polynomial congruence};
\node[result] (val) at (73,-3.45)
  {\textbf{Proposition~\ref{prop:rightvalue}}\\Valuation at one tuple};
\node[box] (b) at (16,-5.15) {\textbf{Theorem~\ref{thm:closed}}\\Archimedean evaluation of~$I_m$};
\node[result] (j) at (50,-5.15) {\textbf{Theorem~\ref{thm:index}}\\$p$-adic valuation of~$I_m$};
\node[box] (a) at (84,-5.15) {\textbf{Theorem~\ref{thm:descent}}\\Descent};
\node[result] (goal) at (50,-6.95) [text width=.52\linewidth]
  {\textbf{Theorem~\ref{conj:main}}\\Division in consecutive ranks and descent};
\draw[flow] (de.south) -- (f.north);
\draw[flow] (de.south) -- (units.north);
\draw[flow] (c.south) -- (pol.north west);
\draw[flow] (f.south) -- (pol.north east);
\draw[flow] (units.south) -- (val.north);
\draw[flow] (pol.south) -- (j.north west);
\draw[flow] (val.south) -- (j.north east);
\draw[flow] (b.south) -- (goal.north west);
\draw[flow] (j.south) -- (goal.north);
\draw[flow] (a.south) -- (goal.north east);
\end{tikzpicture}
\caption{Principal dependencies among the intermediate theorems. The choice of rows and the comparison with unit determinants in Section~\ref{sec:units} enter both branches.}
\label{fig:guide}
\end{figure}

\noindent\emph{Part I} (Sections~\ref{sec:descent}--\ref{sec:units}). After Theorem~\ref{thm:descent} reduces the problem to totally imaginary fields with completion~$\mathcal K$ above~$p$, Proposition~\ref{prop:scalar}(1) eliminates the Chern pairing between the two congruences of~\eqref{eq:twotraces}, and Proposition~\ref{prop:scalar}(2) reduces the determination of~$v_p(I_m)$ to a valuation at one tuple. Sections~\ref{sec:residues}--\ref{sec:units} construct the section~$\mathcal L_S$ of~\eqref{eq:Lpoly}, the polynomial~$D_S$ of~\eqref{eq:D}, and the global and auxiliary systems of rows.

\smallskip\noindent\emph{Part II} (Sections~\ref{sec:cycles}--\ref{sec:euler}). With the Borel--Serre boundary retained in the relative fundamental class, Theorem~\ref{thm:closed} identifies~$|I_m|/[K_f:K]$ with~$\prod_{j=2}^m q_j(F)$, and Theorem~\ref{thm:ordinary} establishes the proportionality of the Chern pairing to the section~$\mathcal L_S$ of~\eqref{eq:Lpoly}. Section~\ref{sec:euler} introduces a pairing~$y_w$ between rational flags and the building of~$\SL_m(F_w)$, which produces the Euler factor required in Part~III.

\smallskip\noindent\emph{Part III} (Sections~\ref{sec:adjoint}--\ref{sec:comparison}). Transposing arithmetic restriction yields the local class~$\mathfrak j_{\mathcal K,m}$ of Definition~\ref{def:jstar}, which has finite coefficients. The fixed-point sums of this class and its sums of transfers from unipotent stabilizers are computed in Theorems~\ref{thm:fixed} and~\ref{thm:sum}. Two evaluations on arithmetic groups (Section~\ref{sec:tests}) identify the image of this class in the reduction modulo~$p^b$ of the torsion-free quotient (Theorem~\ref{thm:local}), and substituting the class at all places above~$p$ gives Proposition~\ref{prop:globalcomp}.

\smallskip\noindent\emph{Part IV} (Sections~\ref{sec:top}--\ref{sec:assembly}). Cyclotomic rotations isolate fixed loci governed by unit groups: Theorem~\ref{thm:rotation} evaluates complete character blocks, Theorem~\ref{thm:odd} handles odd rank for~$p=2$ via a two-stage localization, and Theorem~\ref{thm:first} treats proper initial segments for odd~$p$ along a boundary face. From these results, Section~\ref{sec:assembly} deduces Theorem~\ref{thm:index} and Theorem~\ref{conj:main}.

\medskip
Three intermediate corollaries are of independent interest. Corollary~\ref{cor:ordinary} gives a lower bound on~$v_p(I_m)$ from the Chern pairing alone. Corollary~\ref{cor:auxindex} deduces the full index over the auxiliary field~$F'$ of Setup~\ref{hyp:auxiliary} directly from~\eqref{eq:testunit} and Theorem~\ref{thm:fixed}. Corollary~\ref{cor:toptrace} shows that for a sufficiently deep principal congruence subgroup~$V$ of~$\SL_m(\OO_{\mathcal K})$ and any~$\Z_p$-generator~$\Omega$ of the top degree of the exterior algebra~$\mathcal E_{\mathcal K}$ of~\eqref{eq:EK}, the normalized integral~$[\SL_m(\OO_{\mathcal K}):V]^{-1}\int_V\res_V \ord_{\mathcal K}\Omega$ of its image under the Chern map~$\ord_{\mathcal K}$ has $p$-adic valuation~$-v_p(m)$.

\subsection{Notation and conventions}\label{sec:conventions}

Fix a prime~$p$. We set~$k=\F_p$ and~$A_q=\Z_p/p^q\Z_p$ ($q\ge0$), and~$\len$ denotes~$\Z_p$-length. Since each~$A_q$ is self-injective, the functor~$\Hom_{A_q}(-,A_q)$ is exact and~$A_q$-linear functionals extend from submodules. For any field~$E$,~$G_E$ denotes its absolute Galois group,~$\mu(E)$ its group of roots of unity, and~$\mu_n(E)$ the~$n$-torsion subgroup. Galois Tate twists are formed with the~$p$-adic cyclotomic character~$\kappa$, and continuous Galois cohomology is understood in the non-Tate sense, including at archimedean places unless Tate cohomology is explicitly indicated. For a finite place~$s$,~$k_s$ denotes its residue field of cardinality~$Ns=|k_s|$,~$v_s$ denotes its normalized valuation, and arithmetic Frobenius acts on~$\overline k_s$ by~$x\mapsto x^{Ns}$.

We set~$\mathscr M_j=M^1_j(F)_{\tf}$, whose rank is~$d_j$. Throughout the paper, a row on a cohomology or unit module means a linear functional representing a matrix row in a determinant of local conditions or a Chern pairing; a Chern row in weight~$j$ has cohomological degree~$2j-1$. For~$x\in A_h$,~$v_p(x)=\min\{v_p(\wt x),h\}$ denotes the truncated valuation of any lift~$\wt x\in\Z_p$, normalized by~$v_p(p)=1$. In~$\Z_p$ or~$A_h$,~$x\unit y$ means equality up to a unit of the ambient ring, with a single unit common to all coefficients when comparing polynomials.

Complexes are shifted cohomologically by~$C[t]^i=C^{i+t}$, and chains of dimension~$a$ are placed in degree~$-a$. The determinant of a perfect complex takes the dual in odd degrees. Restriction and corestriction are written~$\res$ and~$\cor$, localization at a place~$v$ is written~$\loc_v$, and any switch from cohomology classes to scalar evaluations specifies the transferred fundamental class.

Appendix~\ref{sec:orders} summarizes the orientation and sign conventions in the fixed-point sums.

\subsubsection*{Index of notation}\phantomsection\label{sec:notation}

This index lists symbols used across multiple sections; temporary or local reuses of standard letters are omitted.

\begingroup
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\LTpre}{4pt}
\setlength{\LTpost}{0pt}
\newcommand{\notegroup}[1]{\multicolumn{3}{@{}l}{\textbf{#1}}\\[1pt]}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}>{\raggedleft\arraybackslash}p{.16\linewidth}@{}}
\toprule
\notegroup{Fields, places and ranks}
$X_F,\Sigma_F$ & $\Spec\OO_F$ and the set of complex embeddings~$F\into\C$ & \S\ref{sec:intro}\\
$j_0,\mathcal F_{p,j_0},\mathcal K,n$ & Target weight, totally imaginary descent family, common $p$-adic completion, and cyclotomic exponent & Def.~\ref{def:Fpj}, Setup~\ref{hyp:dimension}\\
$J,l,d$ & Weights~$2,\ldots,m$, rank parameter~$m-1$, and real dimension~$r(m^2-1)$ with~$r=r_2(F)$ & Def.~\ref{def:indices}, Setup~\ref{hyp:dimension}\\
$m_{\max}$ & Largest rank considered in Setup~\ref{hyp:global} & Setup~\ref{hyp:global}\\
$r_v,a_v$ & $[F_v:\Q_p]/2$ and~$v_p|\mu(F_v)|$ at~$v\mid p$ & Setup~\ref{hyp:dimension}, Not.~\ref{not:localindices}\\
$K_f,K,u,w$ & Level~$\prod_{v\nmid\infty}\SL_m(\OO_v)$, its kernel of reduction modulo the auxiliary place~$u\nmid p$, and the auxiliary place~$w\nmid p$ of the Euler factor~$e_w$ & Setup~\ref{hyp:dimension}, \eqref{eq:ray}\\
$S$ & Finite set of auxiliary places disjoint from~$p,u,w$ & Not.~\ref{def:resindices}, Setup~\ref{hyp:global}\\
$\Gamma_E,\epsilon$ & Cyclotomic image~$\kappa(G_E)$ of a field~$E$, and indicator of an independent sign in~$\Gamma_F$ & Not.~\ref{not:cycloimage}, Def.~\ref{def:independent}\\
$L,e,a,\Delta,\mathfrak u$ & Cyclotomic extension split above~$p$ and~$S$, its degree over~$F$,~$v_p|\mu(L)\{p\}|$,~$\Gal(L/F)$, and the place of~$L$ above~$u$ & Not.~\ref{not:cyclotomic}, Def.~\ref{def:congunits}\\
$r',\zeta$ & Half of~$[\mathcal K:\Q_p]$, and a primitive~$p^{a'}$-th root of unity in~$\mathcal K$ & Not.~\ref{not:kummer}\\[3pt]
\notegroup{Global invariants and basic groups}
$\zeta_F^*(1-j),d_j$ & Leading coefficient of~$\zeta_F$ at~$1-j$ and the order of vanishing there & \S\ref{sec:intro}\\
$M^i_j(F),B_j^\infty(F),\mathscr M_j$ & \'Etale motivic cohomology, conjugation-invariant Betti lattice, and~$M^1_j(F)_{\tf}$ & \S\ref{sec:intro}\\
$r_{\sigma,j},\mathrm{reg}_j,R_j,q_j$ & Beilinson regulator at~$\sigma\in\Sigma_F$, regulator pairing, covolume, and~$|\zeta_F^*(1-j)|/R_j$ & \eqref{eq:reg}--\eqref{eq:q}\\
$L_j,\mathcal T_j,B_j$ & Free quotient and torsion of~$H^1(U,\Z_p(j))$, and~$H^2(U,\Z_p(j))$, for~$U=\Spec\OO_F[1/p]$ & Not.~\ref{not:global}\\
$b_j,w_j$ & Lengths~$\len B_j$ and~$\len\mathcal T_j$ & Not.~\ref{not:lengths}\\
$x_j(F)$ & Ratio of the two sides of Lichtenbaum's formula~\eqref{eq:target} & \eqref{eq:etaF}\\
$H,M_\infty$ & The discrete group~$\SL_m(F)$, and the Borel--Serre partial compactification of the symmetric space & Not.~\ref{not:symmetric}\\
$\mathscr S_F,\buildings_T$ & Augmented rational parabolic chains, and the product of the affine buildings at~$s\in T$ & Not.~\ref{not:parabolics},~\ref{not:buildings}\\
$c_{T,K},c_G(K)$ & Homology class after the augmentation~$\mathscr W_K\to\Z$, and its specialization at~$T=\varnothing$ & Def.~\ref{def:indices}, Not.~\ref{not:augmented}\\
$I_m,H_m$ & Pairing of Chern classes with~$c_G(K)$, and its predicted $p$-adic valuation~$\sum_{j\in J}b_j$ & Def.~\ref{def:indices}\\
$\expo_v,\expo,e_w$ & Local $H^2$-length sums, their global sum, and the Euler factor at~$w$ & Not.~\ref{not:localindices}\\
$W_j,D_{j,S}$ & Kernel in~$B_j$ of localization above~$p$, and image of the residue boundary at~$S$ & Not.~\ref{not:localindices}, Setup~\ref{hyp:residue}\\
$d_S,\beta_S,\beta_{j,S},\lambda_m$ & $\sum_{j\in J}\len D_{j,S}$,~$\sum_{j\in J}\beta_{j,S}$,~$\len(W_j/D_{j,S})$, and~$\sum_{j\in J}\len(B_j/W_j)$ & Not.~\ref{not:localindices},~\ref{def:resindices}\\
$H^S_{j,h},V^S_{j,q},H^W_{j,q}$ & Degree-one cohomology of~$U\sm S$ with~$A_h(j)$-coefficients modulo integral torsion, its image from precision~$p^{q+c_0}$, and classes lifting integrally above~$p$ & Not.~\ref{not:lifts}\\
$E_F,E_L$ & Congruence units of~$\OO_{F,S\cup\{w\}}$ and~$\OO_{L,S\cup\{w\}}$ & Def.~\ref{def:congunits}, Not.~\ref{not:values}\\
$Y,Y_\chi,\chi_j$ & Completed congruence units of~$L$, a character eigenspace, and the character of~$\Delta$ congruent to~$\kappa^{1-j}$ modulo~$p^b$ & Def.~\ref{def:congunits}, \S\ref{sec:units}\\[3pt]
\notegroup{Pairings and determinants}
$\alpha_s,f_s,M_s,z_s$ & Normalized valuation at~$s\in S$, residue logarithm, mark~$f_s+z_s\alpha_s$, and its coefficient & Def.~\ref{def:logarithm}, Prop.~\ref{prop:selection}\\
$\alpha_{js},f_{js},M_{js},m_{js}$ & Descents of~$\alpha_s,f_s,M_s$ to~$H^S_{j,q}$ and their restrictions, and the row~$x_s\alpha_{js}+y_s M_{js}$ & Not.~\ref{not:rows}\\
$X_S,x_s,y_s$ & $\prod_{s\in S}\PP^1_{A_q}$ with homogeneous coordinates~$(x_s:y_s)$ & Not.~\ref{not:rows}\\
$\mathcal L_S$ & Product over~$j\in J$ of the determinants with rows~$\rho_j$ and~$(m_{js})_{s\in S}$ & \eqref{eq:Lpoly}\\
$D_S,r_S$ & Polynomial~$\prod_{j\in J}D^V_{j,S}=\mathcal L_S(\Pi\ell;x,y)$, and~$r+|S|$ & Def.~\ref{def:respoly}\\
$\star,\nu_S$ & Chosen tuple of marks, and~$v_p(p^{\beta_S}D_S(\star))$ & Def.~\ref{def:marks}\\
$c_j^{\mathrm M}$ & Motivic Chern class, with target~$M^1_j(F)_{\tf}$ on spheres & Not.~\ref{not:regulators},~\ref{not:slant}\\
$h_j$ & Slant product with~$c_j^{\mathrm M}(\rho)$ in degree~$2j-1$, with values in~$M^1_j(F)$ & \eqref{eq:slant}\\
$c_j^{\et},T_j,F_j^M$ & \'Etale Chern class with~$A_q(j)$-coefficients, and its slant evaluations followed by~$\alpha$ and~$M$ & \S\ref{sec:periods}, Not.~\ref{not:chrows}\\
$\Theta_j(Z)$ & Pontryagin-dual integral rows on~$Z$ & Not.~\ref{not:dualrows}\\
$\mathscr Y_s(X,Y),Y_{M,s},\mathbf v_0$ & Local polynomial class at~$s$, its value at~$(0,1)$, and the sum of all type-zero vertices & Def.~\ref{def:localpoly}\\
$P_{T,Q_1}$ & Pairing at precision~$Q_1$ before descent & Def.~\ref{def:fieldtrace}\\
$P_S^{\ord},\eta_S$ & Chern pairing, and the scalar with~$P_S^{\ord}=\eta_S\mathcal L_S$ & Not.~\ref{def:ordinary}, \eqref{eq:ord}\\
$y_w,z_w,\mathcal M_{S,h}$ & Pairing~\eqref{eq:pairsector} at~$w$, resulting homology class, and multilinear pairing at precision~$h$ & \eqref{eq:pairsector}--\eqref{eq:fixedtrace}\\
$\mathcal E_{\mathcal K},\Omega,\ord_{\mathcal K},\Pi^{\wedge}_m$ & Exterior algebra of local rows, a top generator, Chern map modulo torsion, and wedge product of the~$\Pi_{\mathcal K,j}$ & Not.~\ref{not:exterior}\\
$P^\dagger_S,P_{m,S}$ & Substituted pairing using~$\mathfrak j_{v,m}\bmod p^b$, and its value at~$\star$ & \eqref{eq:Pdagger}\\
$B^{\fix}_{\chi,S},B_\chi,B_\pm$ & Unit determinant on~$Y_\chi$, its value at~$\star$, and~$B_{\chi_\pm}$ for~$\chi_\pm(\sigma)=\pm1$ on a generator~$\sigma$ of~$\Delta$ ($\epsilon=1$) & Def.~\ref{def:Bfix}, Not.~\ref{not:values}\\[3pt]
\notegroup{Auxiliary fields, local classes and block groups}
$F',\mathfrak p,w',u'$ & Auxiliary field, its unique prime above~$p$, and auxiliary places of~$F'$ & Setup~\ref{hyp:auxiliary}\\
$E'(T),\OO',E^\sharp,\OO_0$ & $(\OO_{F',T}^\times/\mu(F'))\otimes\Z_p$,~$\OO_{F',S_*}$,~$E'(S_*\cup\{\mathfrak p\})$, and~$\OO_{F',S'\cup\{w'\}}$ & Not.~\ref{not:integers},~\ref{def:auxsets},~\ref{not:second}\\
$S',B_*,w_*,C_*,S_*,S_0$ & Auxiliary prime sets, auxiliary prime,~$B_*\sqcup\{w_*\}$,~$S'\sqcup C_*$, and~$S_*\sm\{w_*\}$ & Lem.~\ref{lem:auxprimes}, Not.~\ref{def:auxsets}, Section~\ref{sec:markedcut}\\
$M_{*,s},M_*$ & Residue logarithms of height~$Q''$ at~$s\in S_*$, and the tuple of mark rows on~$S_*$ & Lem.~\ref{lem:auxprimes}, Not.~\ref{not:auximages}\\
$U',\ell'_j$ & $\Spec\OO'[1/p]$, and localization at~$\mathfrak p$ of its degree-one cohomology modulo inflated torsion & Not.~\ref{not:auxcoh}\\
$K_{*,j},K_{0,j},L_{*,j},L_{0,j}$ & Kernels of~$M_*$ and of~$(\alpha_{C_*},M_{*,S'})$, and their images under~$\ell'_j$ & Not.~\ref{not:auximages}\\
$\lambda,\Pi_{\mathcal K,j},\Pi^*_{\mathcal K}$ & Normalized logarithmic norm, and quotient rows on~$H^1(\mathcal K,\Z_p(j))_{\tf}$ and on~$(\OO_{\mathcal K}^\times)^\wedge_p/\mu(\mathcal K)\{p\}$ & \eqref{eq:normalized},~\eqref{eq:J}\\
$\Pi_{v,j},\Pi^*_v,\Pi_j,\Pi^*$ & Transports of~$\Pi_{\mathcal K,j},\Pi^*_{\mathcal K}$ along~$F_v\cong\mathcal K$ ($v\mid p$), and their direct sums & Setup~\ref{hyp:global}\\
$G^1_v,a_v^{\ord},a_p$ & $\SL_m(\OO_v)$ at~$v\mid p$, cup product of integral Chern classes lifting~$\Pi_{v,j}$, and~$\boxtimes_{v\mid p}a_v^{\ord}$ & Not.~\ref{not:localchern}\\
$\mu,d',G_\mu,G^1$ & $\mu_{p^{a'}}(\mathcal K)$,~$r'(m^2-1)$, and local groups over~$\OO_{\mathcal K}$ & Setup~\ref{hyp:localgroups}\\
$\Lambda,\rho_{\mathfrak p},P_*,P_*^1$ & Auxiliary arithmetic group, its homomorphism~$g\mapsto g_{\mathfrak p}$ to~$G_\mu$, a Sylow $p$-subgroup of~$\GL_m(k_{u'})$, and~$P_*\cap\SL_m(k_{u'})$ & Not.~\ref{not:auxgroup}\\
$d_0,D,\Sigma_I$ & Arithmetic duality dimension, dimension of a $p$-adic group~$G_\circ$, and summation over a finite~$\Lambda$-set~$I$ & Not.~\ref{not:dualdimension},~\ref{not:summation}, Hyp.~\ref{hyp:small}\\
$J_\omega,j_{*,m},\mathfrak j_{\mathcal K,m}$ & Transpose of restriction along~$\omega$, resulting class on~$G_\mu$ for~$\omega=\rho_{\mathfrak p}$, and its restriction to~$G^1$ & \eqref{eq:Jf}--\eqref{eq:jstar}\\
$\mathfrak j_{v,m}$ & Transport of~$\mathfrak j_{\mathcal K,m}$ along~$F_v\cong\mathcal K$ ($v\mid p$) & Def.~\ref{def:dagger}\\
$\Tr_V,\int_V$ & Top trace on a small open subgroup~$V$, and the trace on the congruence subgroup~$V\subset G^1$ of Section~\ref{sec:coverdegrees} & \eqref{eq:localpd}, Not.~\ref{not:tracesubgroup}\\
$\Gamma_*,\Gamma_0,T_*,R_0$ & Auxiliary arithmetic subgroups over~$F'$, and evaluation functionals using~$w_*$ and~$w'$ & Def.~\ref{def:evaluations}\\
$\Phi,\blkB,\locclass$ & Finite quotient~$\Lambda/\Gamma$, central elementary abelian $p$-subgroup, and inverted Euler class & Setup~\ref{hyp:loc}\\
$\mathbf N,\blkN,\blkD,\blkM,\blkP,\blkC$ & Strict upper block unipotent group, its~$\OO_{\mathcal K}$-points, block scalars, determinant-one block Levi,~$\blkD\times\blkM$, and~$\blkN\rtimes\blkP$ & Setup~\ref{hyp:blocks}\\
$\iota,\mathbf n,\nu,c,h$ & Block multiplication map~$\blkP\to G_\mu$, block sizes~$(n_1,\ldots,n_\nu)$, number of blocks,~$r'(\sum_i n_i^2-1)$, and~$2r'\sum_{i<j}n_in_j$ & Setup~\ref{hyp:blocks}\\
$\blkC_U,G_t,\Delta_t$ & $\blkN\rtimes U$ for a principal-level subgroup~$U$ of~$\blkM$, open subgroups~$\blkN^-_t\blkC_U$, and their extensions by~$\Phi$ & Not.~\ref{not:level}\\
$Z_{\blkB_0},W_{\blkB_0}$ & Cosets parametrizing~$\blkB_0$-stable $\mathfrak p$-lattices with standard graded pieces, and sum of transfers over these lattices & Setup~\ref{hyp:blocks}, Not.~\ref{not:transfersum}\\
$\int_\blkN,E_\blkN,\upperEuler$ & Fiber integration~$H^q(\blkC,A)\to H^{q-h}(\blkP,A)$, the class with~$W_\blkB=E_\blkN\smile\int_\blkN$, and the real Euler class on~$\blkD$ & \eqref{eq:integrate}, Prop.~\ref{prop:contraction}, Not.~\ref{not:upper}\\
$\mathcal P,\mathrm{ins},V_{\mathcal P},v_{\mathbf n}$ & Tuple of projective block modules, insertion of the empty flag, degree-zero factor of the component of top~$\blkD$-degree, and the class of~\eqref{eq:integral} & Not.~\ref{not:projectives},~\ref{not:fixedflags}\\
$\theta,\theta^{\boxtimes}_m,\blkT_m$ & Top wedge of~$\Pi_{\mathcal K}^*$, its~$(m-1)$-fold external product, and the determinant-one diagonal torus & Not.~\ref{not:torus}\\
$D,s$ & Group~$(C_p)^h$ or~$(C_{2^{n-1}})^h$ acting by roots of unity, and the dimension~$m-eh$ of the trivial summand & Setup~\ref{hyp:rotations}\\
$\OO,\Gamma$ & $\OO_{F,S\cup\{w\}}$ and~$\SL_m(\OO)^u$ & Not.~\ref{not:values}\\
$P^\flat,\mathscr G$ & Rank-$s$ projective~$\OO$-module of the base data, and the automorphism group of the base data & \eqref{eq:Pi}, Not.~\ref{not:face}\\
$z',\wt z,z_0$ & Input class before insertion of the empty flags, its lift to the fixed subcomplex, and the degree-zero factor of its component of top~$D$-degree & Not.~\ref{not:fixedposet}, \eqref{eq:relativeupper}\\[3pt]
\notegroup{Coefficient precisions}
$b$ & Fixed-point pairing precision~$1+2\epsilon l$ & \eqref{eq:b}\\
$c_0$ & Exponent such that~$p^{c_0}$ annihilates~$B_j$ and~$H^2(F_v,\Z_p(j))$ ($v\mid p$) for all weights used & Setup~\ref{hyp:residue}\\
$a',\phi,\phi'$ & Auxiliary cyclotomic exponent~$n$,~$v_p(\Phi_m(Nw))$, and~$v_p(\Phi_m(Nw'))$ & Not.~\ref{not:kummer},~\ref{not:auxfactors}, Setup~\ref{hyp:global}\\
$\varsigma_0,\varsigma_1$ & Exponents killing integral torsion in degrees~$d'$ and~$d'+1$ of~$H^*_{\mathrm{cts}}(G,\Z_p)$ for a profinite group~$G$ & Not.~\ref{not:free}\\
$c_u,c_V$ & Valuations~$v_p|P_*^1|$ and~$v_p[G^1:V]$ & Not.~\ref{not:tracesubgroup}\\
$\expo_{\mathcal K},Q_0$ & The sum~$\sum_{i=1}^l(a'+v_p(i))$, and the precision~$\expo_{\mathcal K}+b$ of the torsion-free comparison & Not.~\ref{not:auxfactors}, Thm.~\ref{thm:local}\\
$Q',Q''$ & Auxiliary cohomology precision and height of the auxiliary residue logarithms & Not.~\ref{not:precision}, Setup~\ref{hyp:auxiliary}\\
$Q,Q_1,Q_2$ & Precision of the Chern pairing, initial global precision, and height of global logarithms & Not.~\ref{not:precision}, Setup~\ref{hyp:global},~\eqref{eq:height}\\
$a+1$ & Precision retained against $p^a$-torsion boundary cycles & Thm.~\ref{thm:first}\\
\bottomrule
\end{longtable}
\endgroup

\noindent Section~\ref{sec:precisions} summarizes the dependency order among the precisions.

%% file: lichtenbaum/sections/descent.tex
\section{Reduction to totally imaginary fields}\label{sec:descent}

The fixed-point evaluations on arithmetic quotients in Parts~III and~IV require high~$p$-power roots of unity in every completion above~$p$. Requiring those roots of unity globally in the base field itself would exclude characters needed for descent; instead, we impose the local condition through an integral relation among permutation characters whose two correction terms have regulator rank zero.

Fix a prime~$p$ throughout this section. We begin by comparing the integral motivic groups and archimedean covolume of Section~\ref{sec:intro} with their~$p$-adic counterparts, after which Lemma~\ref{lem:isogeny} allows us to work with rational linear combinations of permutation characters.

\subsection{Completion of the motivic lattice}

\begin{notation}[Global cohomology groups]\label{not:global}
Set~$U=\Spec\OO_F[1/p]$ and define
\begin{equation}\label{eq:C}
 C_j=\tau_{[1,2]}\RG(U,\Z_p(j))\,,\qquad
 L_j=H^1(C_j)_{\tf}\,,\qquad
 \mathcal T_j=H^1(C_j)_{\tor}\,,\qquad B_j=H^2(C_j)\,.
\end{equation}
The superscript in~$B_j^\infty$ distinguishes the Betti lattice from the finite~$p$-group~$B_j$.
\end{notation}
Recall from~\cite[\S5.8.3]{FM} that for~$i\ge3$ and~$j\ge2$ the groups~$M_j^i(F)$ equal~$(\Z/2\Z)^{r_1}$ when~$i\equiv j\pmod 2$ and vanish otherwise, so at the finite coefficient level the third cohomology group can contribute at real places.

\begin{lem}\label{lem:completion}
For~$i=1,2$ there are natural isomorphisms
\begin{equation*}
 M_j^i(F)\otimes\Z_p\cong H^i(U,\Z_p(j))\,,\qquad
 \mathcal T_j\cong H^0(F,\Q_p/\Z_p(j))\,.
\end{equation*}
Restriction to the generic point identifies~$M^1_j(F)$ with the motivic cohomology group $H^1_{\mathrm M}(F,\Z(j))$. Removing a finite set~$T$ of closed points of~$U$ leaves $H^1(U,\Z_p(j))$ unchanged and increases $\len H^2(U,\Z_p(j))$ by $\sum_{s\in T}v_p((Ns)^{j-1}-1)$.
\end{lem}
\begin{proof}
We temporarily denote the hypercohomology of the Zariski cycle complex by~$Z^i(Y,j)$, and we let~$T$ be a finite set of closed points of~$X_F$. By~\cite[Corollary 3.3]{Geisser}, the term supported at~$v$ in the Zariski localization triangle is~$\RG(k_v,\Z(j-1))[-2]$. Before the shift, the cohomology of~$\RG(k_v,\Z(j-1))$ is concentrated in degree one, where it is cyclic of order~$(Nv)^{j-1}-1$ by Quillen's finite-field computation~\cite{Q72} (see also~\cite[(16)]{Bes}); this uses the Zariski--\'etale comparison through degree~$j$ in weight~$j-1$ together with the vanishing of the Zariski cycle complex of a field above its weight. Consequently, restriction on~$Z^1$ is an isomorphism, and we obtain an exact sequence
\begin{multline*}
 0\longrightarrow Z^2(X_F,j)\longrightarrow Z^2(X_F\sm T,j)
       \longrightarrow \bigoplus_{v\in T}\Z/\big((Nv)^{j-1}-1\big)\Z\\
 \longrightarrow Z^3(X_F,j)\longrightarrow Z^3(X_F\sm T,j)
       \longrightarrow 0\,.
\end{multline*}
Passing to the filtered colimit over open subschemes in degree one identifies $Z^1(X_F,j)$ with $H^1_{\mathrm M}(F,\Z(j))$, and when~$T$ consists of the places above~$p$ this direct sum has order prime to~$p$.

By the norm residue theorem~\cite{Voev,WeibelNR}, the hypothesis of~\cite[Theorem 1.2(2)]{Geisser} holds on~$X_F$ and its open subschemes, giving an integral Zariski--\'etale comparison through degree~$j+1$. Removing the places above~$p$ therefore preserves~$M_j^1(F)\otimes\Z_p$ and~$M_j^2(F)\otimes\Z_p$. The group~$\mathbb H^3(U_{\et},\Z(j))$ is finite as a quotient of~$M_j^3(F)$~\cite[\S5.8.3]{FM} (including at~$j=2$, where~$M_2^3(F)=0$). Over~$U$, where~$p$ is invertible,~\cite[Theorem 1.2(4)]{Geisser} identifies~$\Z(j)/p^n$ on~$U_{\et}$ with~$\mu_{p^n}^{\otimes j}$, normalized in weight one by the Kummer boundary as in Section~\ref{sec:periods}. In the universal coefficient sequence
\begin{equation*}
 0\longrightarrow \mathbb H^i(U_{\et},\Z(j))/p^n
 \longrightarrow H^i(U,A_n(j))
 \longrightarrow \mathbb H^{i+1}(U_{\et},\Z(j))[p^n]\longrightarrow0\,,
\end{equation*}
the inverse-system transition from~$n+1$ to~$n$ is reduction on the left and multiplication by~$p$ on the right, as seen from the chain map~$(p,1)$ between the two-term resolutions of~$\Z/p^{n+1}\Z$ and~$\Z/p^n\Z$ in degrees~$-1$ and~$0$. Because~$\mathbb H^{i+1}(U_{\et},\Z(j))$ has finite~$p$-primary torsion for~$i=1,2$, the right-hand inverse limit vanishes. The finite groups~$H^i(U,A_n(j))$ satisfy the Mittag--Leffler condition, and the left-hand limit completes the finitely generated group~$\mathbb H^i(U_{\et},\Z(j))$; hence~$M_j^i(F)\otimes\Z_p\cong H^i(U,\Z_p(j))$. Since~$H^0(F,\Q_p(j))=0$, the exact sequence attached to~$0\to\Z_p(j)\to\Q_p(j)\to\Q_p/\Z_p(j)\to0$ identifies~$\mathcal T_j$ with~$H^0(F,\Q_p/\Z_p(j))$.

Finally, for~$T\subset U$, the Frobenius resolution gives~$H^0(k_s,\Z_p(j-1))=0$ and~$H^1(k_s,\Z_p(j-1))\cong\Z_p/\big((Ns)^{j-1}-1\big)\Z_p$ at each~$s\in T$. Since~$H^3(U,\Z_p(j))$ and~$H^3(U\sm T,\Z_p(j))$ are both computed at the real places by~\cite[I, Theorem 4.10(c), and II, Proposition 2.9]{Milne} and inverse limits, restriction on~$H^3$ is an isomorphism; hence the boundary map from~$\bigoplus_{s\in T}H^1(k_s,\Z_p(j-1))$ to~$H^3(U,\Z_p(j))$ vanishes, and this direct sum forms the cokernel on~$H^2$.
\end{proof}

\begin{notation}[The lengths~$w_j$ and~$b_j$]\label{not:lengths}
Set~$w_j=\len\mathcal T_j$ and~$b_j=\len B_j$.
\end{notation}
Before taking determinants, we record how reduction and inclusion of finite coefficient modules act on universal coefficient sequences.

\begin{lem}\label{lem:coeffchange}
Let~$\Lambda_0$ be~$\Z$ or~$\Z_p$, let~$C$ be a complex of~$\Lambda_0$-modules, and set~$H^i=H^i(C)$. For integers~$n\ge h\ge1$, consider the universal coefficient sequence
\begin{equation*}
 0\longrightarrow H^i/p^h\longrightarrow H^i\big(C\otimes_{\Lambda_0}^{\mathbf L}(\Lambda_0/p^h\Lambda_0)\big)
 \longrightarrow H^{i+1}[p^h]\longrightarrow0\,.
\end{equation*}
\begin{enumerate}[label=(\arabic*)]
\item The reduction~$\Lambda_0/p^n\Lambda_0\to\Lambda_0/p^h\Lambda_0$ induces the natural reduction~$H^i/p^n\to H^i/p^h$ on the left and multiplication by~$p^{n-h}$ on~$H^{i+1}[p^n]\to H^{i+1}[p^h]$ on the right.
\item The inclusion~$\Lambda_0/p^h\Lambda_0\to\Lambda_0/p^n\Lambda_0$,~$x\mapsto p^{n-h}\wt x$, induces multiplication by~$p^{n-h}$ on~$H^i/p^h\to H^i/p^n$ on the left and the natural inclusion~$H^{i+1}[p^h]\into H^{i+1}[p^n]$ on the right.
\end{enumerate}
\end{lem}
\begin{proof}
Represent~$\Lambda_0/p^h\Lambda_0$ and~$\Lambda_0/p^n\Lambda_0$ in the derived category by the free resolutions~$[\Lambda_0\xto{p^h}\Lambda_0]$ and~$[\Lambda_0\xto{p^n}\Lambda_0]$ in degrees~$-1$ and~$0$. Reduction from~$p^n$ to~$p^h$ is given in degrees~$(-1,0)$ by~$(p^{n-h},1)$, and the inclusion~$x\mapsto p^{n-h}\wt x$ from~$p^h$ to~$p^n$ is given by~$(1,p^{n-h})$. Tensoring~$C$ with these chain maps and comparing the resulting long exact cohomology sequences in degrees~$i$ and~$i+1$, where the degree-zero component acts on the cokernels~$H^i/p^h$ and~$H^i/p^n$ and the degree~$-1$ component acts on the kernels~$H^{i+1}[p^h]$ and~$H^{i+1}[p^n]$, yields~(1) and~(2).
\end{proof}

\begin{lem}\label{lem:truncated}
For~$C_j$ as in~\eqref{eq:C}, one has
\begin{equation}\label{eq:inversedet}
 \invdet_{\Z_p} C_j=p^{b_j-w_j}\det_{\Z_p} L_j
 \quad\text{inside }\det_{\Q_p}(L_j\otimes_{\Z_p}\Q_p)\,.
\end{equation}
\end{lem}
\begin{proof}
A cyclic module~$\Z_p/p^a\Z_p$ placed in degree two is resolved by~$p^a:\Z_p\to\Z_p$ in degrees one and two, so its inverse determinant under the rational trivialization induced by the differential is~$p^a\Z_p$. Shifting the module to degree one inverts this factor. Multiplicativity of determinants across the truncation triangle for~$C_j$ and the torsion sequence in degree one therefore gives~\eqref{eq:inversedet}, with the free quotient~$L_j$ contributing~$\det_{\Z_p} L_j$.
\end{proof}

Truncating above degree two in~\eqref{eq:C} removes the finite-level contribution of~$H^3(U,\Z_p(j))[p^n]$: whereas~$H^2(C_j\otimes_{\Z_p}^{\mathbf L} A_n)=B_j/p^n$, for the untruncated complex~$\RG(U,\Z_p(j))$ reduced modulo~$p^n$ we have the exact sequence
\begin{equation*}
 0\longrightarrow B_j/p^n\longrightarrow H^2(U,A_n(j))
       \longrightarrow H^3(U,\Z_p(j))[p^n]\longrightarrow0\,,
\end{equation*}
where for~$p=2$ the two-periodic resolution at each real place gives local third cohomology~$\ker(1+c)/(c-1)\Z_2(j)$, which vanishes for even~$j$ and equals~$\F_2$ for odd~$j$. For odd~$j$, this local group persists. The inverse limit of the terms~$H^3(U,\Z_p(j))[p^n]$ of the displayed sequence vanishes by the same argument as in the proof of Lemma~\ref{lem:completion}.

\subsection{The pairing at infinity}\label{sec:betti}

Because conjugate complex embeddings contribute equally to~\eqref{eq:reg}, we verify how the resulting factor of~$2^{r_2}$ enters the dual Betti lattice and matches the Weil-\'etale formulation before comparing determinants under field extensions.

\begin{prop}\label{prop:betti}
For the negative integer~$1-j$, formula~\eqref{eq:target} in Theorem~\ref{conj:main} coincides with formula~(3) of~\cite{Bes}, and with~\cite[Conjecture 5.12]{FM} for the trace pairing of~\cite[Lemma 2.3(b)]{FM}. If~$R_j^{(1)}(F)$ denotes the covolume formed from a single unweighted evaluation at each complex place together with the same motivic lattice and real evaluations, then
\begin{equation}\label{eq:two}
 R_j(F)=2^{r_2}R_j^{(1)}(F)\,.
\end{equation}
\end{prop}
\begin{proof}
Under dimension indexing of cycles,~$\Z^c(1-j)=\Z(j)[2]$ on~$X_F$, so the integral hypercohomology groups in degrees~$-1$ and~$0$ are~$M^1_j(F)$ and~$M^2_j(F)$, and compactly supported conjugation-invariant Betti cohomology in degree zero on the finite set~$X_F(\C)=\Sigma_F$ is~$B^\infty_j(F)$. Proposition~6.7 of~\cite{Bes} pairs this Betti lattice with the integral dual of~$M^1_j(F)_{\tf}$.

Over a complex point, the weight-$j$ Deligne group projects along~$\R(j)$ onto~$\R(j-1)$, and Poincar\'e duality with degree zero in weight~$1-j$ on the finite discrete space~$\Sigma_F$ multiplies coordinates pointwise and sums over all embeddings \emph{before} taking real conjugation invariants, as in~\cite[Lemma 2.2, (2.5)--(2.6), Remark 2.3 and Definition 2.4]{BesW} and~\cite[(22)--(24) and (19)]{FM}. Restricting the Betti variable of this pairing to~$B_j^\infty(F)$ and identifying the paired classes with Beilinson regulator values via~\cite[Definition 6.1 and Remarks 6.2--6.3]{Bes} shows that the real map out of~$B_j^\infty(F)$ is the transpose of~\eqref{eq:reg}.

At a real place the invariant lattice vanishes for even~$j$ and has rank one for odd~$j$. At a complex pair, we set~$\eta=(-1)^{j-1}$ and~$P=\Z[\{\sigma,\bar\sigma\}](1-j)$. In Tate bases, we have~$P=\Z^2$, and complex conjugation acts by~$(x,y)\mapsto(\eta y,\eta x)$. The invariant lattice has basis~$e=(1,\eta)^{\top}$. The first coordinate represents a generator of~$(P^\vee)_c$ restricting to~$e^\vee$, but the invariant covector~$(x,\eta x)$ restricts to~$2x e^\vee$.

For each contributing place~$v$, we fix an embedding~$\sigma_v$ above~$v$ and let~$e_v$ be the basis vector~$e$ above at a complex place and the Tate generator at a real place. The vectors~$e_v$ form a~$\Z$-basis of~$B_j^\infty(F)$, and their dual basis~$(e_v^\vee)$ is a~$\Z$-basis of~$B_j^\infty(F)^\vee$. We set~$x_v=(2\pi\sqrt{-1})^{1-j}r_{\sigma_v,j}$, which is real valued. Since~$r_{\bar\sigma,j}=\eta r_{\sigma,j}$, we have~$\mathrm{reg}_j(\cdot)(e_v)=2x_v$ at a complex place and~$\mathrm{reg}_j(\cdot)(e_v)=x_v$ at a contributing real place. In other words, the diagram
\begin{equation}\label{eq:placecoords}
\begin{tikzcd}[column sep=6em,row sep=2.2em]
 M^1_j(F)_{\tf}\arrow[r,"\mathrm{reg}_j"]\arrow[d,"(x_v)_v"']&
 B_j^\infty(F)^\vee\otimes\R\arrow[d,"\varphi\mapsto(\varphi(e_v))_v","\wr"']\\
 \prod_v\R\arrow[r,"(x_v)_v\mapsto(t_v)_v"']&\prod_v\R
\end{tikzcd}
\qquad
t_v=\begin{cases}2x_v& v\text{ complex}\,,\\ x_v& v\text{ real}\,,\end{cases}
\end{equation}
commutes, and the right vertical map sends the integral basis~$(e_v^\vee)$ to the standard basis of~$\prod_v\Z$. Writing~$y=\sum_v y_ve_v$ with~$y_v\in\Z$, the trace pairing is~$\sum_v t_vy_v$. In the duality~(19) of~\cite{FM}, the place coordinate paired with~$y_v$ is~$t_v$, so~$t_v=2x_v$ at a complex place. Taking determinants in an integral basis of~$M^1_j(F)_{\tf}$ and in the basis~$(e_v^\vee)$ proves~\eqref{eq:two} and identifies the covolume of~\cite[Definition 6.5]{Bes} with~$R_j(F)$.

To verify agreement with~\cite[Conjecture 5.12]{FM} directly on the fundamental line, note that for~$1-j<0$ the de Rham term vanishes and the correction factor equals~$1$~\cite[Definition 5.1 and Proposition 5.8]{FM}. The compactly supported Weil-\'etale cohomology groups of~\cite[\S5.8.3, pp.~1504--1505]{FM} vanish outside degrees~$1,2,3$, where they have free parts~$B^\infty_j(F)$,~$(M^1_j(F)_{\tf})^\vee$,~$0$ and torsion orders~$1$,~$|M^2_j(F)|$,~$|M^1_j(F)_{\tor}|$. In~\cite[(52)--(53), Proposition 5.2 and (87)]{FM}, the real differential identifies two copies of the compactly supported real group, the first via the Deligne boundary and the second via duality with~$M^1_j(F)$. Applying in turn the Deligne boundary identification, the real differential, and the duality identification gives a map~$B^\infty_j(F)\otimes\R\to(M^1_j(F)_{\tf})^\vee\otimes\R$, and~\cite[Remark 2.6 and (19)]{FM} identifies this map up to sign with the transpose of~$\mathrm{reg}_j$. The free part thus contributes~$R_j(F)^{-1}$ to the trivialized determinant. Resolving a cyclic summand of order~$a$ in degree~$i$ by multiplication by~$a$ in degrees~$i-1,i$ gives the factor~$a^{(-1)^{i+1}}$. The resulting lattice is~$\big(|M^1_j(F)_{\tor}|/(|M^2_j(F)|R_j(F))\big)\Z$, giving~\eqref{eq:target}.
\end{proof}

Summing over all embeddings in~\eqref{eq:reg} also makes pullback under field extensions adjoint to summation over fibers, including above a real place that splits into complex embeddings, because both complex evaluations above the real place enter before the functional is restricted to~$B_j^\infty(F)$.

\subsection{Comparing regulator normalizations}\label{sec:norms}

\begin{notation}[Regulators on algebraic K-groups]\label{not:regulators}
Set~$\mathscr K_j=K_{2j-1}(\OO_F)_{\tf}$, let~$R^{\mathscr K}_j$ denote the covolume of the Beilinson regulator on~$\mathscr K_j$ formed from one unweighted coordinate per contributing archimedean place, let~$c_j^{\mathrm M}$ denote the motivic Chern class on spheres with target~$M^1_j(F)_{\tf}$, and let~$\ch_j^{\mathrm M}$ denote the motivic Chern character in weight~$j$.
\end{notation}
Evaluating determinants in integral bases on both sides and applying Newton's identity~\eqref{eq:newton} on the reduced cohomology of a sphere gives
\begin{equation*}
 C=\left|\det\big(\ch_j^{\mathrm M}\colon\mathscr K_j\otimes\Q
                 \longrightarrow M^1_j(F)\otimes\Q\big)\right|
   =\frac{|\det c_j^{\mathrm M}|}{((j-1)!)^{d_j}}\,,
\end{equation*}
and compatibility of the Beilinson regulator with the rational Chern character yields
\begin{equation}\label{eq:compareR}
 R^{\mathscr K}_j=C R_j^{(1)}(F)\,,\qquad
 q_j(F)=2^{-r_2}C\,\frac{|\zeta_F^*(1-j)|}{R^{\mathscr K}_j}\,.
\end{equation}
Rationality of~$q_j(F)$ thus follows from rationality for~$K$-theory.

\begin{rem}
Three distinct archimedean factors appear in the literature. The factor~$2^{r_2}$ in~\eqref{eq:two} arises from summing the pairing with~$B_j^\infty(F)$ over both embeddings in each complex pair. Comparing Borel's and Beilinson's regulators on the same~$K$-group introduces~$2^{d_j}$~\cite[Theorem 10.9]{BG},~\cite[Remark 2.5(i)]{BDG}. Lichtenbaum's original spherical Hurewicz normalization carries a different power of~$\pi$ in positive rank~\cite[Proposition 3.1]{Chen}. Write~$y=\sum_v y_ve_v$ and use the coordinates~$x_v$ of~\eqref{eq:placecoords}. When the duality~(19) of~\cite{FM} is written as a pairing indexed by places,~\eqref{eq:reg} becomes
\begin{equation*}
 \sum_{v\text{ real}} x_v y_v+2\sum_{v\text{ complex}} x_v y_v
\end{equation*}
(with real terms zero for even~$j$). Hence, writing the pairing as~$\sum_v t_v y_v$ as in~\cite[\S3.2]{Chen} requires~$t_v=2x_v$ at complex places, and the choice~$t_v=x_v$ yields~$R_j^{(1)}(F)$. Example~\ref{ex:gauss} illustrates this factor of~$2$ in weight three.
\end{rem}

\begin{example}[Restriction from~$\Q$ to~$\Q(i)$]\label{ex:gauss}
Take~$j=3$,~$p=2$, and~$E=\Q$ or~$\Q(i)$, so that~$L_3(E)$ has rank one. Because~$v_2(u^3-1)=v_2(u-1)$ for~$u\in\Z_2^\times$, Lemma~\ref{lem:completion} gives~$|\mathcal T_3(\Q)|=2$ and~$|\mathcal T_3(\Q(i))|=4$. Since both rings of integers are principal, Kummer theory on~$U_E=\Spec\OO_E[1/2]$ yields~$\F_2$-bases
\begin{equation*}
 H^1(U_E,\F_2(3))=
 \begin{cases}
 \langle -1,2\rangle & E=\Q\,,\\
 \langle i,1+i\rangle & E=\Q(i)\,,
 \end{cases}
\end{equation*}
so the reduction of~$H^1(U_E,\Z_2(3))$ already has dimension two, forcing~$B_3(E)[2]=0$ and hence~$B_3(E)=0$. The torsion reduces to the first basis vector because the connecting cocycle~$(\kappa^3-1)/2^a$ of a generator of order~$2^a$ is congruent modulo~$2$ to~$(\kappa-1)/2^a$.

From~$2=-i(1+i)^2$ we see that restriction~$L_3(\Q)\to L_3(\Q(i))$ vanishes modulo~$2$ and has index~$2$ by corestriction. Functoriality therefore gives~$v_2\big(R_3^{(1)}(\Q(i))/R_3^{(1)}(\Q)\big)=-1$, but~$v_2\big(R_3(\Q(i))/R_3(\Q)\big)=0$ by~\eqref{eq:two}. Meanwhile, for the quadratic character~$\chi_{\Q(i)}$ of~$\Q(i)/\Q$, the ratio of leading zeta values is~$|L(-2,\chi_{\Q(i)})|=1/2$, matching the inverse torsion ratio~$|\mathcal T_3(\Q)|/|\mathcal T_3(\Q(i))|=1/2$ at~$p=2$.
\end{example}

\subsection{Invariance under isogeny}

\begin{notation}[Determinant lines]\label{not:representations}
Let~$\wt E/\Q$ be a finite totally imaginary Galois extension with Galois group~$G=\Gal(\wt E/\Q)$, let~$\Sigma$ be a finite set of places containing~$\infty$,~$p$, and all primes ramified in~$\wt E/\Q$, and for any subfield~$E\subset\wt E$, let~$G_{E,\Sigma}$ be the Galois group of the maximal extension of~$E$ unramified outside~$\Sigma$. For a finite-dimensional~$\Q$-representation~$W$ of~$G$, set
\begin{equation*}
 V(W)=(M^1_j(\wt E)_{\Q}\otimes W)^G\,,\quad
 B(W)=(W^\vee(1-j))^{c=1}\,,\quad
 \mathscr D(W)=\det V(W)\otimes\det B(W)\,,
\end{equation*}
where subscripts~$\Q$ denote scalar extension. Fixing a complex embedding of~$\wt E$ with complex conjugation~$c$ and pairing the regulator there against~$B(W)$ defines a real determinant functional~$\mathrm{ev}_W$ on~$\mathscr D(W)$. For a subfield~$E\subset\wt E$, we denote the permutation representation (or character) of~$E$ by~$[E]=\Q[\Hom(E,\C)]$ and extend this notation additively to finite products of fields.
\end{notation}
Restriction and transfer identify~$V([E])$ with~$M^1_j(E)_{\Q}$ and~$\mathrm{ev}_{[E]}$ with~$\det\mathrm{reg}_j$ from~\eqref{eq:reg}, so nondegeneracy for~$[\wt E]$ implies nondegeneracy for every~$W$.

\begin{notation}[The lattice~$\mathscr L_{p,\Sigma}(P)$]\label{not:lattice}
Given a~$G$-stable~$\Z_p$-lattice~$P\subset W_{\Q_p}$, we set~$T=P(j)$ and~$Q_\infty(T)=T/T^{c=1}$, and we define
\begin{equation}\label{eq:measure}
 \mathscr L_{p,\Sigma}(P)
 =\invdet_{\Z_p}\tau_{\le2}\RG(G_{\Q,\Sigma},T)
       \otimes\det_{\Z_p}(Q_\infty(T)^\vee)
 \ \subset\ \mathscr D(W)_{\Q_p}\,.
\end{equation}
\end{notation}
By the standard comparison between open number rings and~$G_{E,\Sigma}$ for~$p$-primary locally constant sheaves and its inverse limit~\cite[II, Proposition 2.9]{Milne}, averaging over~$G$ and Lemma~\ref{lem:completion} identify~$H^1(G_{\Q,\Sigma},T)\otimes_{\Z_p}\Q_p$ with~$\big(H^1(G_{\wt E,\Sigma},\Q_p(j))\otimes_{\Q_p}W_{\Q_p}\big)^G=V(W)_{\Q_p}$. Moreover,~$H^0(G_{\Q,\Sigma},T)=0$ because the rational invariants already vanish over~$\wt E$, and~$H^2(G_{\Q,\Sigma},T)$ is finite because averaging over~$G$ and Lemma~\ref{lem:completion} over~$\wt E$ give
\begin{equation*}
 H^2(G_{\Q,\Sigma},T\otimes_{\Z_p}\Q_p)
   \cong \big(H^2(G_{\wt E,\Sigma},\Q_p(j))\otimes_{\Q_p}W_{\Q_p}\big)^G=0\,.
\end{equation*}
On the second factor, tensoring with a generator of~$\Z_p(1)$, on which~$c$ acts by~$-1$, identifies~$Q_\infty(T)^\vee=(T^\vee)^{c=-1}$ with the lattice~$(P^\vee(1-j))^{c=1}\subset B(W)_{\Q_p}$.

\begin{lem}\label{lem:isogeny}
A rational isomorphism of~$G$-representations transports~\eqref{eq:measure} to the same~$\Z_p$-lattice independently of the chosen~$G$-stable lattices, with the second determinant acting by the inverse dual.
\end{lem}
\begin{proof}
Since any two lattices contain their intersection with finite index, it suffices to consider an inclusion~$f:T\into T'$ with finite cokernel~$A$. Let~$C(f)$ denote the cone of~$f$ on the~$\tau_{\le2}$-truncations. Then~$H^i(C(f))\cong H^i(G_{\Q,\Sigma},A)$ for~$i=0,1$, and in degree two we have the exact sequence
\begin{equation*}
 0\longrightarrow H^2(C(f))\longrightarrow H^2(G_{\Q,\Sigma},A)
 \longrightarrow \ker H^3(f)\longrightarrow0\,,
\end{equation*}
where~$H^3(f)\colon H^3(G_{\Q,\Sigma},T)\to H^3(G_{\Q,\Sigma},T')$ is induced by~$f$. By the global Euler characteristic formula~\cite[I, Theorem 5.1]{Milne},~$\chi(C(f))=\sum_i(-1)^i\len H^i(C(f))=\len A^{c=1}-\len A-\len\ker H^3(f)$. On the other hand, real restriction in degree three and two-periodicity yield the exact sequence~$0\to T^{c=1}\to(T')^{c=1}\to A^{c=1}\to\ker H^3(f)\to0$, and since~$T\cap(T')^{c=1}=T^{c=1}$,~$Q_\infty(f)$ is injective and the snake lemma applied to~$0\to T^{c=1}\to T\to Q_\infty(T)\to0$ gives
\begin{equation*}
 \len\coker Q_\infty(f)
  =\len A-\len\coker(f^{c=1})
  =\len A-\len A^{c=1}+\len\ker H^3(f)
  =-\chi(C(f))\,.
\end{equation*}
Because an index-$p^a$ inclusion in degree zero has cone Euler characteristic~$a$ and acts on~$\invdet_{\Z_p}$ with valuation~$-a$ (with degree shifts reversing both signs simultaneously),~$f$ acts on the first factor of~\eqref{eq:measure} with valuation~$-\chi(C(f))$ and on the second factor via the inverse dual with valuation~$-\len\coker Q_\infty(f)=\chi(C(f))$, so the two valuations cancel.
\end{proof}

\begin{notation}[The ratio~$\eta_{p,\Sigma}$]\label{not:ratio}
Set~$\mathcal U_p=\{q\in\Q_{>0}:v_p(q)=0\}$. Given~$0\ne x\in\mathscr D(W)$, define~$a(x)\in\Z$ by~$\mathscr L_{p,\Sigma}(P)=p^{a(x)}\Z_p x$ and set
\begin{equation}\label{eq:eta}
 \eta_{p,\Sigma}(W)=
 \left[\frac{|L^*_\Sigma(1-j,W)|}{p^{a(x)}|\mathrm{ev}_W(x)|}\right]
 \ \in\ \R_{>0}/\mathcal U_p\,,
\end{equation}
where~$L^*_\Sigma(1-j,W)$ denotes the leading Taylor coefficient of the Artin~$L$-function with Euler factors at finite places in~$\Sigma$ omitted.
\end{notation}
Rescaling~$x$ over~$\Q^\times$ alters the ratio by an element of~$\mathcal U_p$, and Lemma~\ref{lem:isogeny} together with Artin formalism makes~$\eta_{p,\Sigma}$ isomorphism-invariant and multiplicative on direct sums. For~$P=\Z_p[\Hom(E,\C)]$ with a subfield~$E\subset\wt E$, Shapiro's lemma identifies the first factor of~\eqref{eq:measure} with~$\invdet_{\Z_p}\tau_{\le2}\RG(G_{E,\Sigma},\Z_p(j))$ via evaluation at the chosen embedding of~$E$ and the second factor with~$\det_{\Z_p}(B_j^\infty(E)\otimes\Z_p)$ via the dual permutation basis, so Lemmas~\ref{lem:completion} and~\ref{lem:truncated} give
\begin{equation}\label{eq:etaF}
 \eta_{p,\Sigma}([E])=[x_j(E)]\,,
 \qquad x_j(E)=q_j(E)\,\frac{|M^1_j(E)_{\tor}|}{|M^2_j(E)|}\,,
\end{equation}
independently of enlarging~$\Sigma$ because omitted Euler factors above~$p$ are~$p$-adic units and those outside~$p$ match the local~$\len H^2$ increments of Lemma~\ref{lem:completion}.

\subsection{The rank-zero terms}\label{sec:critical}

Let~$\theta=\chi_{\Q(i)}^j$, where~$\chi_{\Q(i)}$ is the quadratic character of~$\Q(i)/\Q$, so that~$\theta(c)=(-1)^j$; enlarge~$\wt E$ to contain the fixed field of~$\ker\theta$ and enlarge~$\Sigma$ accordingly.

\begin{prop}\label{prop:critical}
For any totally real subfield~$H\subset\wt E$, set~$\chi=\theta|_{G_H}$ and~$T_H=\Z_p(j)\otimes\chi$. Then
\begin{equation}\label{eq:critical}
 v_p\big(|L_\Sigma(1-j,\chi)|\big)
 =\len H^2(G_{H,\Sigma},T_H)-\len H^1(G_{H,\Sigma},T_H)\,,
\end{equation}
and consequently~$\eta_{p,\Sigma}(\theta[H])=1$.
\end{prop}
\begin{proof}
Since~$\chi$ takes values in~$\{\pm1\}$,~$L_\Sigma(1-j,\chi)$ is rational by the Klingen--Siegel theorem~\cite{Siegel},~\cite[\S5.2]{DS} and nonzero by the functional equation. Both~$H^1(G_{H,\Sigma},T_H)$ and~$H^2(G_{H,\Sigma},T_H)$ are finite by Lemma~\ref{lem:completion}: for even~$j$ the motivic rank over~$H$ vanishes; for odd~$j$, restriction from~$H$ to the CM quadratic extension cut out by~$\chi$ is rationally an isomorphism on untwisted~$H^1(-,\Q_p(j))$ by transfer and equality of ranks, forcing the~$\chi$-eigenspace to vanish rationally. Because real conjugations act trivially on~$T_H$, two-periodicity at the real places gives~$H^3(G_{H,\Sigma},T_H)=0$, so, with~$D=T_H\otimes_{\Z_p}(\Q_p/\Z_p)$, the universal coefficient sequence yields
\begin{equation}\label{eq:coeffcrit}
 H^n(G_{H,\Sigma},D)=H^{n+1}(G_{H,\Sigma},T_H)\quad(n=0,1)\,,
 \qquad H^2(G_{H,\Sigma},D)=0\,.
\end{equation}

Decompose~$\kappa=\omega\langle\kappa\rangle$, where~$\omega$ is the Teichm\"uller character for odd~$p$ and the character modulo~$4$ for~$p=2$. The character~$\psi=\chi\omega^j$ is totally even of order prime to~$p$, and when~$p=2$ we have~$\omega|_{G_H}=\chi_{\Q(i)}|_{G_H}$ and hence~$\psi=\omega^{2j}|_{G_H}=1$ for every~$j$. Let~$H'/H$ be the fixed field of~$\ker\psi$ and~$H_\infty/H$ the cyclotomic~$\Z_p$-extension, and set~$J=\Gal(H'H_\infty/H)=\Delta\times\Gamma$ with~$\Delta=\Gal(H'/H)$ and~$\Gamma=\Gal(H_\infty/H)$. Choose a topological generator~$\gamma\in\Gamma$, set~$u=\langle\kappa\rangle(\gamma)$ and~$\pi_j=\gamma-u^j\in\Lambda=\Z_p[[\Gamma]]$, and let~$X$ denote the maximal abelian pro-$p$ quotient of~$\ker(G_{H,\Sigma}\to J)$ (allowing ramification at the real places), with~$\psi$-quotient~$X_\psi$.

We follow the section and theorem numbering of the preprint version of~\cite{Kur} and apply~\cite[\S4.1 and Theorem 4.1]{Kur} to the pair of totally real fields~$(H',H)$ and the set~$S_H$ of all places of~$H$ above~$\Sigma$, including all archimedean,~$p$-adic, and ramified places. The perfect complex~$\mathcal C=\RG_c(\OO_{H'H_\infty,S_H},\Z_p(1))$ over~$\mathcal R=\Z_p[\Delta][[\Gamma]]$ has cohomology concentrated in degree two, equal to~$X$, and degree three, equal to~$\Z_p$ with trivial action, and its inverse determinant is generated by the Deligne--Ribet pseudomeasure. Projecting to the~$\psi$-component via the idempotent~$|\Delta|^{-1}\sum_{\delta\in\Delta}\psi(\delta)^{-1}\delta$ is exact. Hence~$X_\psi$ is a finitely generated torsion~$\Lambda$-module whose inverse determinant at each height-one prime of~$\Lambda$ compares~$\len H^2$ against~$\len H^3$ (where the projected~$H^3$ vanishes for~$\psi\ne1$ and equals~$\Lambda/(\gamma-1)$ for~$\psi=1$). Let~$g_\psi$ be the~$\psi$-projected pseudomeasure, and let~$\delta_{\psi,1}$ be the Kronecker delta, equal to~$1$ if~$\psi=1$ and to~$0$ otherwise. The second remark after~\cite[Theorem 4.1]{Kur} (p.~27 there) and interpolation over~$H'H_\infty(\mu_{2p})$ (through which~$\kappa^j\chi=\langle\kappa\rangle^j\psi$ factors to take values~$\psi$ on~$\Delta$ and~$u^j\ne1$ on~$\gamma$; see~\cite[\S4.1, before (11)]{Kur}) give
\begin{equation}\label{eq:kur}
 \Char_\Lambda X_\psi=(\gamma-1)^{\delta_{\psi,1}}g_\psi\Lambda\,,
 \qquad g_\psi(u^j)=L_\Sigma(1-j,\chi)\,.
\end{equation}
For~$p=2$ we have~$H'=H$. Over~$K_\infty=H_\infty(\mu_4)$, the quotient of the~$2$-primary Selmer group~$\operatorname{Sel}_{S_H}(K_\infty)_2$ of~\cite{Kur} by~$1+c$, with~$c$ complex conjugation, maps after twist by~$1$ injectively to~$X$ with cokernel of order two~\cite[Lemma 4.2(1)]{Kur}. The cokernel is supported at~$(2,\gamma-1)$, so the map is an isomorphism at every height-one prime of~$\Lambda$. In the passage from~\cite[Theorem 1.2]{DKSW} to~\cite[Theorem 2.12]{Kur}, all archimedean places belong to the first set in the pair~$(\Sigma_1,\Sigma_2)$ of~\cite{DKSW}. Thus the denominator~$2^t$ equals~$1$ since~$t=|S_{H,\infty}\cap\Sigma_2|=0$ for the set~$S_{H,\infty}$ of archimedean places in~$S_H$~\cite[\S2.6 and Remark 5.2(2)]{Kur}.

Because~$J$ has~$p$-cohomological dimension~$1$ and~$H^1(J,D)=0$ (as~$D^\Delta$ is either~$0$ or divisible with~$u^j-1\ne0$), the Hochschild--Serre spectral sequence and~\eqref{eq:coeffcrit} yield
\begin{equation*}
 H^1(G_{H,\Sigma},D)=\Hom_{\mathrm{cts}}(X,D)^J\,,
 \qquad H^1\big(J,\Hom_{\mathrm{cts}}(X,D)\big)=0\,.
\end{equation*}
Choosing a Tate basis identifies the Pontryagin dual of~$\Hom_{\mathrm{cts}}(X,D)^\Delta$ with~$X_\psi$, on which the transpose of~$\gamma-1$ under~$(\gamma f)(x)=u^j f(\gamma^{-1}x)$ is~$u^j\gamma^{-1}-1=-\gamma^{-1}\pi_j$; hence~$X_\psi[\pi_j]=0$ and~$\len H^2(G_{H,\Sigma},T_H)=\len(X_\psi/\pi_jX_\psi)$. Moreover,~$H^1(G_{H,\Sigma},T_H)=H^0(G_{H,\Sigma},D)=(D^\Delta)^\Gamma$ has length~$\delta_{\psi,1}v_p(u^j-1)$, matching the augmentation factor~$(\gamma-1)^{\delta_{\psi,1}}$ at~$\gamma=u^j$. Since~$\len(M/\pi_jM)-\len M[\pi_j]$ is additive on finitely generated torsion~$\Lambda$-modules~$M$ with finite~$M/\pi_jM$, vanishes on finite modules, and equals~$v_p(a(u^j))$ on each height-one cyclic quotient~$\Lambda/(a)$, we obtain from~\eqref{eq:kur} and~$X_\psi[\pi_j]=0$ that
\[
 \len(X_\psi/\pi_jX_\psi)
 =v_p\big(f_\psi(u^j)\big)
 =\delta_{\psi,1}v_p(u^j-1)+v_p\big(g_\psi(u^j)\big)\,,
 \qquad f_\psi=(\gamma-1)^{\delta_{\psi,1}}g_\psi\in\Lambda\,.
\]
Subtracting the length of~$H^1$ gives~\eqref{eq:critical}. Finally,~$V(\theta[H])=B(\theta[H])=0$, so Shapiro's lemma gives~$\eta_{p,\Sigma}(\theta[H])=1$.
\end{proof}

\subsection{An Artin relation with one completion}\label{sec:onecompletion}

Even when the base field~$F$ has distinct completions above~$p$, an Artin relation reduces the problem to fields sharing a single prescribed completion.
\begin{notation}[Cyclotomic image]\label{not:cycloimage}
For any field~$E$ of characteristic different from~$p$, we set~$\Gamma_E=\kappa(G_E)$, and we let~$I_{\mathcal K}$ denote the inertia subgroup of a local field~$\mathcal K$.
\end{notation}

\begin{defn}[The class~$\mathcal F_{p,j}$]\label{def:Fpj}
Given~$p$ and~$j\ge2$, let~$\mathcal F_{p,j}$ denote the class of totally imaginary number fields~$E$ for which there exist a finite Galois extension~$\mathcal K/\Q_p$ and an integer~$n$ satisfying
\begin{align}
 E_v&\cong\mathcal K\quad(v\mid p)\,,&
 n&\ge\max\{11,2j\}\,,\label{eq:working}\\
 \kappa(I_{\mathcal K})&=\kappa(G_{\mathcal K})=1+p^n\Z_p\,,&
 \Gamma_E/(1+p^n\Z_p)&\ \text{cyclic}\,.\label{eq:inertia}
\end{align}
\end{defn}

Since~$\mu_{p^n}\subset\mathcal K$, the local degree~$[\mathcal K:\Q_p]$ is even and at least~$4$. Moreover, every open subgroup~$\Gamma_E\subset\Z_p^\times$ is procyclic for odd~$p$. For~$p=2$, the group~$\Gamma_E$ either avoids~$-1$ or contains~$-1$. In the first case,~$\Gamma_E$ embeds procyclically into~$1+4\Z_2$. In the second case, any cyclic subgroup of~$(\Z/2^n\Z)^\times$ containing~$-1$ has order~$2$, since any power of a generator equal to~$-1$ must have odd exponent modulo~$4$ and is itself a generator. Hence~\eqref{eq:inertia} implies that either~$\Gamma_E$ is procyclic or~$p=2$ and
\begin{equation}\label{eq:cycdichotomy}
 \Gamma_E=\{\pm1\}\times(1+2^n\Z_2)\,.
\end{equation}

\begin{lem}\label{lem:induction}
For every number field~$F$ there exist totally real fields~$H_+,H_-$ and an integer~$a_0\ge1$ such that the virtual character
\begin{equation}\label{eq:f}
 f=a_0[F]-\theta[H_+]+\theta[H_-]
\end{equation}
is a~$\Q$-linear combination of permutation characters~$[E]$ with~$E\in\mathcal F_{p,j}$ sharing a single local field~$\mathcal K$ and a single exponent~$n$ in~\eqref{eq:working}--\eqref{eq:inertia}, where~$n$ may be chosen larger than any prescribed bound.
\end{lem}
\begin{proof}
Let~$B_0$ be the quadratic \'etale~$\Q$-algebra with character~$[B_0]=1+\theta$ (namely~$\Q\times\Q$ or~$\Q(i)$), set~$F_p=F\otimes\Q_p$ and~$B_{0,p}=B_0\otimes\Q_p$, and choose a finite Galois extension~$\mathcal K_0/\Q_p$ containing every factor of~$F_p$ and~$B_{0,p}$. Because~$\kappa(I_{\mathcal K_0})$ is open in~$\Z_p^\times$, we may pick~$n$ above any given bound with~$1+p^n\Z_p\subset\kappa(I_{\mathcal K_0})$ and set
\begin{equation*}
 \mathcal K=\mathcal K_0(\mu_{p^n})\,,\qquad
 a_0=[\mathcal K:\Q_p]\,,\qquad t=[F:\Q]-(-1)^j r_1(F)\,,
\end{equation*}
so that intersecting inertia with~$\kappa^{-1}(1+p^n\Z_p)$ gives the first equality of~\eqref{eq:inertia} and~$v_p(|\mu(\mathcal K)|)=n$.

We next construct totally real fields~$H_+,H_-$ realizing the~$p$-adic completions
\begin{align*}
 H_+\otimes\Q_p&\cong(F_p\otimes_{\Q_p}B_{0,p})^{\times a_0}\times\mathcal K\,,\\
 H_-\otimes\Q_p&\cong F_p^{\times a_0}\times\mathcal K^{\times(t+1)}\,.
\end{align*}
Picking a primitive element in each factor of the target~$\Q_p$-algebra and translating repeated copies by elements of~$\Q_p$ avoiding conjugate root differences produces a separable monic product polynomial over~$\Q_p$. We choose small disjoint balls of equal radius about the roots of this polynomial in~$\mathcal K$. By Hensel's lemma, any sufficiently close monic polynomial over~$\Q_p$ of the same degree has a root in each ball, hence exactly one by the degree count. The matching of roots is~$\Gal(\mathcal K/\Q_p)$-equivariant, so the two polynomials define isomorphic \'etale algebras. By weak approximation on the nonleading coefficients, we impose this condition at~$p$, distinct real roots at infinity and an Eisenstein congruence at one auxiliary prime, obtaining the required totally real fields~$H_+,H_-$. Let~$M$ be the Galois closure over~$\Q$ of the compositum of~$F,H_+,H_-$, the factors of~$B_0$, and~$\Q(\mu_{p^n})$; every completion of~$M$ above~$p$ then equals~$\mathcal K$. We fix decomposition subgroups~$D_p,D_\infty\subset\Gal(M/\Q)$. We denote the character of~$\Q[X]$ by~$[X]$, and for any~$\mathcal K$-split~$\Q_p$-algebra~$T$, we set~$[T]=[\Hom_{\Q_p}(T,\mathcal K)]$ (so~$[F_p]=[F]|_{D_p}$). Then we have~$a_0([F:\Q]-t)=a_0(-1)^j r_1(F)$, which cancels~$a_0[F](c)$ after twisting by~$\theta(c)$. On~$D_p$, the untwisted difference~$a_0[F_p]([B_{0,p}]-1)-t[\mathcal K]=a_0[F_p]\theta|_{D_p}-t[\mathcal K]$ twists by~$\theta$ (since~$\theta^2=1$ and~$\theta[\mathcal K]=[\mathcal K]$) to give
\begin{equation}\label{eq:restr-f}
 f(c)=0\,,\qquad f|_{D_p}=t[\mathcal K]\,.
\end{equation}

To ensure that~$f$ vanishes on every element having a nonidentity power inside a conjugate of~$D_p$ or~$D_\infty$, note that for~$v\in\{p,\infty\}$ the distinguished place of~$M^{D_v}$ has local degree~$1$. By weak approximation over~$M^{D_p}$ and~$M^{D_\infty}$, choose a degree-$a_0$ extension of~$M^{D_p}$ having completion~$\mathcal K$ at the distinguished place and splitting completely at all other places above~$p$, together with a quadratic extension of~$M^{D_\infty}$ complex at the distinguished real place and split at all other real places and everywhere above~$p$. Adjoining all~$\Q$-conjugates of both extensions to~$M$ produces a totally imaginary Galois extension~$\wt E/\Q$ with group~$G=\Gal(\wt E/\Q)$ whose decomposition groups~$D'_v$ map isomorphically onto~$D_v$. If~$g\in G$ satisfies~$1\ne g^s\in D'_v$, then among the embeddings of~$M^{D_v}$ fixed by~$g^s$ only the unique distinguished embedding carries a nontrivial (regular) action of~$g^s$ on its fiber in the auxiliary extension. Since~$g$ commutes with~$g^s$,~$g$ must fix that distinguished embedding as well, so~$1\ne g|_M\in D_v$, and~\eqref{eq:restr-f} forces~$f(g)=0$. The same holds for all conjugates of~$D'_v$.

Finally, because~$\theta=[B_0]-1$,~$f(g)$ depends only on the conjugacy class of~$\langle g\rangle\subset G$. Proceeding in decreasing order of~$|C|$ over conjugacy classes of cyclic subgroups~$C\subset G$, we cancel the value on a generator of~$C$ (equal to~$[N_G(C):C]$ on~$[G/C]$) by subtracting a rational multiple of~$[G/C]$. Since~$f$ vanishes on every element having a nonidentity power in a conjugate of~$D'_p$ or~$D'_\infty$, cyclic subgroups meeting any conjugate of~$D'_p$ or~$D'_\infty$ nontrivially already have value~$0$ and never enter the sum. Clearing denominators yields an integer~$d_f>0$ and integers~$n_C$ such that
\begin{equation}\label{eq:artin}
 d_f f=\sum_C n_C[G/C]\,,\qquad
 C\cap gD'_v g^{-1}=1\quad(g\in G,\ v\in\{p,\infty\})\,.
\end{equation}
For each contributing~$C$, the fixed field~$E=\wt E^C$ is totally imaginary with completions~$\mathcal K$ above~$p$, and since~$\Gamma_{\wt E}=1+p^n\Z_p$, the quotient~$\Gamma_E/(1+p^n\Z_p)$ is cyclic as an image of~$C$, so~$E\in\mathcal F_{p,j}$.
\end{proof}

\begin{theorem}[Descent]\label{thm:descent}
Fix~$j\ge2$. Suppose that for each prime~$p$ and each totally imaginary field~$E\in\mathcal F_{p,j}$ satisfying~\eqref{eq:working}--\eqref{eq:inertia}, the ratio~$x_j(E)$ of~\eqref{eq:etaF} is a positive rational number of~$p$-adic valuation zero. Then~\eqref{eq:target} holds in weight~$j$ for every number field.
\end{theorem}
\begin{proof}
For each prime~$p$, apply Lemma~\ref{lem:induction} and rearrange~\eqref{eq:artin} so that only nonnegative coefficients appear on each side; since equal rational characters come from isomorphic~$\Q[G]$-modules,~\eqref{eq:etaF} and Proposition~\ref{prop:critical} give~$x_j(F)^{m_p}\in\mathcal U_p$ for~$m_p=a_0d_f>0$. We fix one prime~$p_0$ to account for possible torsion in~$\R_{>0}/\mathcal U_{p_0}$. The positive rational number~$y=x_j(F)^{m_{p_0}}\in\Q_{>0}$ then satisfies~$y^{m_p}\in\mathcal U_p$ and hence~$v_p(y)=0$ for every prime~$p$. Consequently,~$y=1$, and since~$x_j(F)>0$ we obtain~$x_j(F)=1$.
\end{proof}

%% file: lichtenbaum/sections/criterion.tex
\section{Comparing two indices at finite precision}\label{sec:criterion}

\begin{setup}[Ranks and level]\label{hyp:dimension}
Fix a target weight~$j_0\ge2$, take~$F\in\mathcal F_{p,j_0}$ satisfying~\eqref{eq:working}--\eqref{eq:inertia}, and fix an isomorphism~$F_v\cong\mathcal K$ at every~$v\mid p$. We work primarily in ranks~$m=j_0$ and~$m=j_0-1$ (whenever~$j_0-1\ge2$), occasionally passing to auxiliary higher ranks in the procyclic case. We set~$r_v=[F_v:\Q_p]/2$ and~$r=r_2(F)=\sum_{v\mid p} r_v$. The symmetric space of~$\SL_m$ over~$F$ has real dimension
\begin{equation}\label{eq:dimension}
 d=r(m^2-1)=r\sum_{j=2}^m(2j-1)\,,
\end{equation}
which matches the total degree of~$r$ cohomology rows in each weight~$2,\ldots,m$ on a single fundamental class: knowing the normalized products~$|I_m|/[K_f:K]$ in two consecutive ranks recovers the single-weight quotient~$q_{j_0}(F)$ by division.

Let~$\OO_v$ be the valuation ring of~$F_v$, set~$K_f=\prod_{v\nmid\infty}\SL_m(\OO_v)$, and let~$K\subset K_f$ be the kernel of reduction modulo one auxiliary finite place~$u\nmid p$ chosen so that the associated congruence subgroups of~$\SL_m(F)$ are torsion-free; the groups~$K_f,K$ and the place~$u$ may depend on~$m$.
\end{setup}

\begin{defn}[The two indices]\label{def:indices}
Let~$J=\{2,\ldots,m\}$,~$l=m-1$, and~$G=\SL_m$.
\begin{enumerate}[label=(\arabic*)]
\item Let~$H_m=\sum_{j\in J}b_j$ be the total~$\Z_p$-length of the finite groups~$B_j$ of~\eqref{eq:C}.
\item At~$T=\varnothing$, we apply the augmentation~$\mathscr W_K\to\Z$ (for the level cosets~$\mathscr W_K$ of Notation~\ref{not:buildings}) to the lift~$\mathfrak c_{\varnothing,K}$ of Proposition~\ref{prop:absolute} and then the inverse of the comparison isomorphism of Proposition~\ref{prop:allpoints}. The resulting class in~$H_d(\SL_m(F),\Z)$ is denoted by~$c_G(K)$.
\item We compose dual~$\Z$-bases of~$\mathscr M_j$ ($j\in J$; see Section~\ref{sec:conventions}) with the homomorphism~$h_j$ of~\eqref{eq:slant}, and we lift the resulting integral functionals to integral cohomology classes via the universal coefficient sequence. The ordered cup product of these classes evaluated on~$c_G(K)$ is an integer, which is denoted by~$I_m$. By Lemma~\ref{lem:tensor},~$I_m$ is well defined up to sign.
\end{enumerate}
For~$m=1$, we set~$H_m=0$ and~$I_m=1$.
\end{defn}

From now on, the level place~$u$ is chosen as in the paragraph before Lemma~\ref{lem:levelorder}. For this~$u$, the archimedean volume computation of Theorem~\ref{thm:closed} and the formula for~$v_p[K_f:K]$ in Lemma~\ref{lem:levelorder} give
\begin{equation}\label{eq:closed}
 |I_m|=[K_f:K]\prod_{j\in J} q_j(F)\,,\qquad
 v_p[K_f:K]=\sum_{j\in J}w_j\,.
\end{equation}
\begin{notation}[Valuations of the ratios]\label{not:valuations}
Since~$q_j(F)\in\Q_{>0}$ by~\eqref{eq:compareR}, setting~$\Delta_1=0$ gives
\begin{equation}\label{eq:Delta}
 \delta_j(F)=v_p(x_j(F))=v_p(q_j(F))+w_j-b_j\,,
 \qquad \Delta_m(F)=\sum_{j=2}^m\delta_j(F)=v_p(I_m)-H_m\,.
\end{equation}
\end{notation}

\subsection{The cyclotomic image}

Let~$\Gamma_F=\kappa(G_F)\subset\Z_p^\times$. Applying~\eqref{eq:cycdichotomy} to~$E=F$ and~$j=j_0$ shows that either~$\Gamma_F$ is procyclic or~$p=2$ and
\begin{equation}\label{eq:sign}
 \Gamma_F=\{\pm1\}\times(1+2^n\Z_2)\,,\qquad n\ge2\,.
\end{equation}
\begin{defn}[Independent sign and the exponent~$b$]\label{def:independent}
Set~$\epsilon=0$ when~$\Gamma_F$ is procyclic and~$\epsilon=1$ when~$\Gamma_F$ has the form~\eqref{eq:sign} for some~$n\ge2$; we refer to the latter as the case of an independent sign. For a fixed rank~$m$, set
\begin{equation}\label{eq:b}
 b=1+2\epsilon l\,.
\end{equation}
\end{defn}
When~$F\in\mathcal F_{p,j_0}$ has an independent sign, the exponent~$n$ in~\eqref{eq:sign} coincides with the local inertia exponent of~\eqref{eq:inertia}, since~$\kappa(I_{\mathcal K})=1+2^n\Z_2\subset\Gamma_F$ and~$\Gamma_F/(1+2^n\Z_2)$ has order~$2$. By~\eqref{eq:working},~$n\ge\max(11,b+1)$ for both required ranks, and hence~$2r_v\ge|(\Z/p^n\Z)^\times|$ (so~$r\ge2$ in Proposition~\ref{prop:selection}). Moreover, when~$\epsilon=1$ we have~$\kappa(G_{F(i)})=\Gamma_F\cap(1+4\Z_2)=1+2^n\Z_2$ with~$n\ge3$, so~$\mu_{2^n}\subset F(i)$ globally and~$-1$ is a fourth power in the field~$L=F(i)$ of~\eqref{eq:L}.

Choose a finite place~$w\nmid p$ such that~$Nw$ generates~$\Gamma_F$ topologically when~$\epsilon=0$ and~$v_2(Nw+1)=n$ when~$\epsilon=1$. We also choose~$u\ne w$ in the ray class of~$w$ modulo a sufficiently high power of the primes above~$p$ and of the primes in the set~$S$ chosen in Setup~\ref{hyp:global}(5), with residue characteristic exceeding~$m[F:\Q]+1$ for the largest rank~$m$ used at this level, so that~$Nu$ inherits the same cyclotomic valuations. We let~$l_u$ denote the residue characteristic of~$u$.

\begin{lem}\label{lem:levelorder}
The congruence subgroup of~$\SL_m(\OO_F)$ trivial modulo~$u$ is torsion-free, the second equality in~\eqref{eq:closed} holds, and for every integer~$i>0$ one has
\begin{equation}\label{eq:rootlength}
 \len H^0(F,(\Q_p/\Z_p)(i))=v_p((Nu)^i-1)=v_p((Nw)^i-1)\,.
\end{equation}
\end{lem}
\begin{proof}
When~$\Gamma_F$ is procyclic,~$H^0(F,(\Q_p/\Z_p)(i))$ is the kernel of~$g^i-1$ for any topological generator~$g\in\Gamma_F$. Being a topological generator is an open condition on~$g$, detected on the finite torsion quotient together with the pro-$p$ factor modulo~$p$-th powers. Under~\eqref{eq:sign},~$-1$ cuts out a subgroup of length~$1$ when~$i$ is odd, and~$Nu\equiv Nw\equiv -1\pmod 4$ gives~$v_2((Nu)^i-1)=v_2((Nw)^i-1)=1$. When~$i$ is even, the sign acts trivially and both~$z=-Nu$ and~$z=-Nw$ generate~$1+2^n\Z_2$ (as~$v_2(z-1)=n\ge2$), so that~$v_2(z^i-1)=n+v_2(i)$. This proves~\eqref{eq:rootlength}. Because elementary matrices lift surjectively from~$\SL_m(k_u)$ and~$p\nmid Nu$, the order~$|\SL_m(k_u)|=(Nu)^{m(m-1)/2}\prod_{j=2}^m((Nu)^j-1)$ has~$p$-adic valuation~$\sum_{j=2}^m w_j$ by~\eqref{eq:rootlength} and Lemma~\ref{lem:completion}, establishing the second formula of~\eqref{eq:closed}. Finally, the kernel of reduction~$\SL_m(\OO_u)\to\SL_m(k_u)$ is pro-$l_u$ and contains the global principal congruence subgroup, so any nontrivial finite-order matrix in~$\SL_m(F)$ lying in this kernel would yield a semisimple element of order~$l_u$ with a primitive~$l_u$-th root of unity as eigenvalue, whose degree over~$F$ is at least~$(l_u-1)/[F:\Q]>m$.
\end{proof}

\subsection{The three contributions to the index}

\begin{notation}[Localization and Euler factors]\label{not:localindices}
For each~$v\mid p$ set~$a_v=v_p(|\mu(F_v)|)$, and define
\begin{align}
 W_j&=\ker\left(B_j\longrightarrow\bigoplus_{v\mid p}H^2(F_v,\Z_p(j))\right)\,,
 &\lambda_m&=\sum_{j\in J}\len(B_j/W_j)\,,\label{eq:W}\\
 \expo_v&=\sum_{i=1}^l(a_v+v_p(i))\,,
 &\expo&=\sum_{v\mid p} \expo_v\,,\qquad e_w=\prod_{i=1}^l(1-(Nw)^i)\,.\label{eq:A}
\end{align}
\end{notation}
By local duality,~$H^2(F_v,\Z_p(j))$ is Pontryagin dual to~$H^0(F_v,(\Q_p/\Z_p)(1-j))$ and therefore has length~$a_v+v_p(j-1)$ (since~$\kappa(G_{F_v})=1+p^{a_v}\Z_p$ with~$a_v\ge1$, and~$a_v\ge2$ when~$p=2$), so~$\expo_v=\sum_{j\in J}\len H^2(F_v,\Z_p(j))$. Passing to the inverse limit of the terminal terms of Poitou--Tate duality~\cite[I, Theorem 4.10]{Milne} over the totally imaginary field~$F$ (taking the direct union on~$H^0$ before applying~$(-)^\#=\Hom_{\Z_p}(-,\Q_p/\Z_p)$) gives the exact sequence
\begin{equation*}
 0\longrightarrow B_j/W_j\longrightarrow\bigoplus_{v\mid p}H^2(F_v,\Z_p(j))
 \longrightarrow H^0(F,(\Q_p/\Z_p)(1-j))^\#\longrightarrow0\,,
\end{equation*}
whose right-hand term has length~$v_p((Nw)^{j-1}-1)$ by~\eqref{eq:rootlength} with~$i=j-1$, since~$g^{1-j}-1=-g^{1-j}(g^{j-1}-1)$ for~$g\in\Gamma_F$; summing over~$j\in J$ yields
\begin{equation}\label{eq:eulerindex}
 v_p(e_w)=\expo-\lambda_m\,.
\end{equation}

\begin{setup}[Residue map and its kernel]\label{hyp:residue}
For any finite set~$S$ of closed points of~$U$, we set~$U_S=U\sm S$ and choose~$c_0\ge1$ such that~$p^{c_0}$ annihilates~$B_j$ and~$H^2(F_v,\Z_p(j))$ for every~$v\mid p$ and every weight~$j$ in use. For the following construction, assume that~$v_p(Ns-1)\ge c_0$ for every~$s\in S$. Fixing a generator~$\zeta_s$ of~$\Z_p(1)$ at a geometric point above each~$s\in S$ and writing~$Y_S=\Z_p^S$ in these bases, we define~$g_{j,S}$ as the composite
\begin{equation}\label{eq:resmap}
 Y_S\longrightarrow Y_S/p^{c_0}
  =\bigoplus_{s\in S}H^0(k_s,A_{c_0}(j-1))
 \xto{\partial} H^2(U,A_{c_0}(j))=B_j\,,
\end{equation}
where~$\partial$ is the localization boundary and the rightmost equality uses~$H^3(U,\Z_p(j))=0$ (since~$F$ is totally imaginary) together with~$p^{c_0}B_j=0$. Set~$D_{j,S}=\im g_{j,S}$ and~$\Lambda_{j,S}=\ker g_{j,S}$.
\end{setup}
Local restriction~$B_j\to H^2(F_v,A_{c_0}(j))$ ($v\mid p$) factors through~$H^2(U_S,A_{c_0}(j))$, and the restriction map to~$H^2(U_S,A_{c_0}(j))$ kills~$\im\partial$. Moreover,~$H^2(F_v,\Z_p(j))\into H^2(F_v,A_{c_0}(j))$ is injective since~$p^{c_0}H^2(F_v,\Z_p(j))=0$. Hence~$D_{j,S}\subset W_j$.

\begin{notation}[The lengths~$d_S$ and~$\beta_S$]\label{def:resindices}
Let~$S$ be a finite set of places disjoint from~$p,u,w$. With~$c_0$ as above, assume $v_p(Ns-1)\ge q+\max\{c_0,w_j\}$ for every~$s\in S$, every weight~$j\in J$, and each precision~$q$ used in~\eqref{eq:deep}. Let~$D_{j,S}\subset W_j$ denote the residue image constructed in~\eqref{eq:resmap}, and set
\begin{equation}\label{eq:indices}
 d_S=\sum_{j\in J}\len D_{j,S}\,,\qquad
 \beta_S=\sum_{j\in J}\beta_{j,S}\,,\qquad
 H_m=d_S+\beta_S+\lambda_m\,,
\end{equation}
with~$\beta_{j,S}=\len(W_j/D_{j,S})$; the identity for~$H_m$ holds by additivity of length along~$D_{j,S}\subset W_j\subset B_j$.
\end{notation}

The three summands of~$H_m$ arise at distinct steps:~$p^{d_S}$ appears when the local rows at~$S$ are specialized to valuations,~$p^{\beta_S}$ enters in the comparison of cohomology kernels with unit groups, and~$p^{\lambda_m}$ comes from relation~\eqref{eq:eulerindex}.

\begin{prop}\label{prop:scalar}
Let~$Q\ge H_m+b$, and use the indices of Definition~\ref{def:indices} and Notation~\ref{def:resindices} together with~$e_w$ as defined in~\eqref{eq:A}.
\begin{enumerate}[label=(\arabic*)]
\item Suppose that elements (or polynomials in common variables)~$D,O$ over~$A_Q$ and~$P$ over~$A_b$ satisfy
\begin{align}
 p^{d_S}O&\unit I_m D\pmod {p^Q}\,,&
 p^{\expo} P&\unit e_w O\pmod {p^{\expo+b}}\,.\label{eq:twotraces}
\end{align}
Then, over~$A_{H_m+b}$,
\begin{equation}\label{eq:key}
 p^{H_m}P\unit I_m\,p^{\beta_S}D\pmod {p^{H_m+b}}\,.
\end{equation}
\item Suppose that~$D,P$ satisfy~\eqref{eq:key} and that, for~$D,P$ themselves in the scalar case or for their evaluations~$D(\star),P(\star)$ at one tuple~$\star$ in the polynomial case,
\begin{equation}\label{eq:valuationtest}
 v_p(P)=v_p(p^{\beta_S}D)<b\,.
\end{equation}
Then~$v_p(I_m)=H_m$, and furthermore~$P\unit p^{\beta_S}D\pmod{p^b}$.
\end{enumerate}
\end{prop}
\begin{proof}
In~(1), for integers~$a\ge0$ and~$t\ge1$, multiplication by~$p^a$ identifies~$A_t$ additively with~$p^a A_{t+a}$. Because~$v_p(e_w)=\expo-\lambda_m$ by~\eqref{eq:eulerindex} and~$Q+v_p(e_w)\ge H_m+b+\expo-\lambda_m\ge\expo+b$, the product~$e_w O$ is well defined modulo~$p^{\expo+b}$, and canceling~$p^{\expo-\lambda_m}$ from the second congruence of~\eqref{eq:twotraces} yields~$p^{\lambda_m}P\unit O\pmod{p^{\lambda_m+b}}$. Multiplying by~$p^{d_S+\beta_S}$, using~$H_m=d_S+\beta_S+\lambda_m\le Q-b$, and substituting the first congruence of~\eqref{eq:twotraces} produces~\eqref{eq:key}.

In~(2), we evaluate~\eqref{eq:key} at~$\star$ in the polynomial case, with~$v_p(I_m)$ taken in~$\Z_p$. Then hypothesis~\eqref{eq:valuationtest} gives valuation~$H_m+v_p(P)<H_m+b$ on the left-hand side of~\eqref{eq:key} and~$\min\{v_p(I_m)+v_p(p^{\beta_S}D),H_m+b\}$ on the right-hand side, forcing~$v_p(I_m)+v_p(p^{\beta_S}D)=H_m+v_p(P)$ and hence~$v_p(I_m)=H_m$. Writing~$I_m=p^{H_m}u_m$ with~$u_m\in\Z_p^\times$ and dividing~\eqref{eq:key} via the additive isomorphism~$p^{H_m}:A_b\xto{\sim}p^{H_m}A_{H_m+b}$ then gives~$P\unit p^{\beta_S}D\pmod{p^b}$.
\end{proof}

In our application,~$D$ is a product of determinants of local conditions,~$O$ is the Chern pairing of Notation~\ref{def:ordinary}, and~$P$ is the substituted pairing formed by replacing the cup products of local Chern classes at the places~$v\mid p$ (Section~\ref{sec:euler}) with local classes. We retain~$D$ modulo~$p^Q$ in~\eqref{eq:key}, using the precision of Theorem~\ref{thm:ordinary}. In fact, in this application \eqref{eq:ord} gives~$v_p(I_m)\ge d_S$ since~$Q\ge H_m+b$. Thus~\eqref{eq:indices} shows that~$D$ modulo~$p^{\lambda_m+b}$ already determines~$I_m p^{\beta_S}D$ modulo~$p^{H_m+b}$. For~$P$, it suffices to verify~\eqref{eq:valuationtest} at a single tuple~$\star$.

\subsection{Two precision bounds}\label{sec:choiceorder}

\begin{notation}[Precisions]\label{not:precision}
Throughout the paper, the letters~$Q,Q_1,Q_2$ and~$Q',Q''$ denote~$p$-adic precisions and logarithm heights.
\end{notation}
The first congruence of~\eqref{eq:twotraces} requires high precision~$p^Q$, but the fixed-point evaluation of~$P$ requires only precision~$p^b$. We fix the local torsion bounds, the auxiliary Euler factor and the valuations of the degrees of the common cover in Section~\ref{sec:coverdegrees} to choose~$Q'$. These data and~$H_m$ enter the choice of~$Q$ and~$Q_1$ before the primes~$S$ are selected, as detailed in Section~\ref{sec:precisions}.

%% file: lichtenbaum/sections/residues.tex
\section{Residues and the determinant of a local condition}\label{sec:residues}

A global cohomology class may have residues divisible by~$p$ in local coordinates while remaining primitive inside the image of the global residue map. Taking residues at a higher precision before reducing inside that image lattice gives a free module~$V^S_{j,q}$ (Notation~\ref{not:lifts} and Proposition~\ref{prop:residue}) on which the determinants~\eqref{eq:Lpoly} are defined, even where the kernel of the local conditions fails to be free. This module allows us to characterize the determinant up to a constant scalar among polynomials annihilating the prescribed local rows.

\subsection{Two exact sequences}

In this section, let~$F$ be any totally imaginary number field and set~$r=r_2(F)$. For any finite set~$S$ of closed points of~$U$, we form~$U_S$,~$c_0$,~$\zeta_s$ and~$Y_S$ for~$F$ as in Section~\ref{sec:criterion}. Given a precision~$q\ge1$, assume
\begin{equation}\label{eq:deep}
 v_p(Ns-1)\ge q+\max\{c_0,w_j\}\qquad(s\in S)\,.
\end{equation}
Then~$S$ satisfies the hypothesis of~\eqref{eq:resmap}, and we form~$g_{j,S}$,~$D_{j,S}\subset W_j$ and~$\Lambda_{j,S}$ as there.

\begin{notation}[Cohomology at finite precision]\label{not:lifts}
Set
\begin{equation}\label{eq:V}
 H^S_{j,h}=H^1(U_S,A_h(j))/(\mathcal T_j/p^h)\,,\qquad
 V^S_{j,q}=\im(H^S_{j,q+c_0}\to H^S_{j,q})\,,
\end{equation}
where the quotient removes only reductions of integral torsion, and let~$H^W_{j,q}\subset H^S_{j,q}$ denote the subgroup of classes whose restrictions at every~$v\mid p$ lift to~$H^1(F_v,\Z_p(j))$.
\end{notation}

\begin{prop}\label{prop:residue}
Under~\eqref{eq:deep} there are natural exact sequences
\begin{align}
 0&\to L_j/p^q\to V^S_{j,q}\xto{\wt\alpha}
                      \Lambda_{j,S}/p^q\Lambda_{j,S}\to0\,,\label{eq:imageseq}\\
 0&\to V^S_{j,q}\to H^S_{j,q}\xto{\partial_q}
                         (B_j/D_{j,S})[p^q]\to0\,,\label{eq:quotseq}
\end{align}
and~$\partial_q^{-1}\big((W_j/D_{j,S})[p^q]\big)=H^W_{j,q}$. In particular,~$V^S_{j,q}$ is free over~$A_q$ of rank~$r+|S|$, and its reduction modulo~$p^h$ for~$1\le h\le q$ equals~$V^S_{j,h}$.
\end{prop}
\begin{proof}
We suppress~$j$ and set~$D=D_{j,S}\subset B=B_j$,~$W=W_j$,~$L=L_j$,~$\Lambda=\Lambda_{j,S}$, and~$\mathcal T=\mathcal T_j$. For~$h\in\{c_0,q+c_0\}$, localization gives the exact sequence
\begin{equation*}
 0\to H_h^\varnothing\to H_h^S\xto{\alpha_h}Y_S/p^h
 \xto{g}B\to H^2(U_S,A_h(j))\,,
\end{equation*}
where the two boundary maps~$g$ coincide on~$Y_S$ because reduction acts as the identity on~$B$; consequently~$\im\alpha_h=\Lambda/p^hY_S$ and~$p^{q+c_0}Y_S\subset p^q\Lambda\subset\Lambda$. Given~$x\in V_q^S$, choose a lift~$\hat x\in H^S_{q+c_0}$ and a representative~$\lambda\in\Lambda$ of~$\alpha_{q+c_0}(\hat x)$, and set~$\wt\alpha(x)=\lambda\bmod p^q\Lambda$, which is independent of~$\lambda$ for fixed~$\hat x$. If a second lift in~$H^1(U_S,A_{q+c_0}(j))$ differs modulo~$p^q$ by the reduction of some~$t\in\mathcal T$, subtracting the image of~$t$ at level~$q+c_0$ preserves the residue (since~$t$ lives on~$U$) and makes the difference vanish in~$H^1(U_S,A_q(j))$, so the difference comes from~$H^1(U_S,A_{c_0}(j))$ via
\begin{equation}\label{eq:twolevels}
 0\to A_{c_0}(j)\xto{p^q} A_{q+c_0}(j)\to A_q(j)\to0\,,
\end{equation}
whose residue at level~$q+c_0$ lies in~$p^q\Lambda/p^{q+c_0}Y_S$. Thus~$\wt\alpha$ is well defined, and lifting elements of~$\Lambda/p^{q+c_0}Y_S$ along~$\alpha_{q+c_0}$ gives the surjectivity of~$\wt\alpha$.

If~$\wt\alpha(x)=0$, then~$\lambda=p^q\lambda_0$ for some~$\lambda_0\in\Lambda$; choosing~$y\in H_{c_0}^S$ with~$\alpha_{c_0}(y)=\lambda_0\bmod p^{c_0}Y_S$ gives~$\alpha_{q+c_0}(\hat x-p^q y)=\lambda-p^q\lambda_0\equiv0\pmod{p^{q+c_0}Y_S}$, so~$\hat x-p^q y\in H_{q+c_0}^\varnothing$ still reduces to~$x$. Applying Lemma~\ref{lem:coeffchange}(1) on~$U$ with~$n=q+c_0$ and~$h=q$ modulo integral torsion yields
\begin{equation*}
\begin{tikzcd}[column sep=small]
 0\arrow[r]& L/p^{q+c_0}\arrow[r]\arrow[d]&
 H_{q+c_0}^{\varnothing}\arrow[r]\arrow[d]&
 B[p^{q+c_0}]\arrow[r]\arrow[d,"p^{c_0}"]&0\\
 0\arrow[r]& L/p^q\arrow[r]&H_q^{\varnothing}\arrow[r]&B[p^q]\arrow[r]&0\,,
\end{tikzcd}
\end{equation*}
where the rightmost vertical map vanishes since~$p^{c_0}B=0$ and the leftmost is surjective, identifying~$\ker\wt\alpha$ with~$L/p^q$ and proving~\eqref{eq:imageseq}.

Next, the connecting map of~\eqref{eq:twolevels} has kernel~$V_q^S$ (since integral torsion lifts and is annihilated), and its image equals the kernel of the middle vertical map in the localization diagram
\begin{equation}\label{eq:reslevels}
\begin{tikzcd}[column sep=1.75em,row sep=large]
 0\arrow[r]&B/D\arrow[r]\arrow[d,"p^q"']&
 H^2(U_S,A_{c_0}(j))\arrow[r]\arrow[d]&
 E_{c_0}\arrow[d,hook,"p^q"]\\
 0\arrow[r]&B/D\arrow[r]&H^2(U_S,A_{q+c_0}(j))\arrow[r]&E_{q+c_0}\,,
\end{tikzcd}
\end{equation}
where~$E_h=\bigoplus_{s\in S}H^1(k_s,A_h(j-1))$. Because~$p^{c_0}B=0$, Lemma~\ref{lem:coeffchange}(2) identifies the left vertical map with multiplication by~$p^q$. Moreover, by~\eqref{eq:deep}, Frobenius acts trivially on~$A_h(j-1)$ at each~$s\in S$, so evaluation at Frobenius identifies~$E_h$ with~$A_h^S$ at both levels. In these coordinates the right vertical map is the injection~$p^q:A_{c_0}\to A_{q+c_0}$ in each coordinate; hence the middle vertical kernel equals~$(B/D)[p^q]$, proving~\eqref{eq:quotseq}. Comparing the multiplication-by-$p^q$ sequence on~$\Z_p(j)$ at each~$v\mid p$ with~\eqref{eq:twolevels} identifies the local finite connecting map with the injective reduction of~$H^2(F_v,\Z_p(j))[p^q]$. Since~$D$ vanishes above~$p$, the joint local kernel inside~$(B/D)[p^q]$ is~$(W/D)[p^q]$, and hence~$\partial_q^{-1}\big((W/D)[p^q]\big)=H^W_{j,q}$.

Finally, for~$1\le h\le q$, comparing~\eqref{eq:twolevels} with its counterpart at~$h$ gives~$\partial_h(\bar x)=p^{q-h}\partial_q(x)$ on~$H^S_{j,q}$. Reducing lifts and residues simultaneously induces ordinary reduction on~\eqref{eq:imageseq}. Since~$L/p^q$ and~$\Lambda/p^q\Lambda$ are free~$A_q$-modules of ranks~$r$ and~$|S|$,~\eqref{eq:imageseq} splits over~$A_q$ and reduces to an isomorphism~$V_q^S/p^h V_q^S\cong V_h^S$.
\end{proof}

Ordinary residues in~$Y_S/p^q Y_S$ are recovered by composing~$\wt\alpha$ with the reduced inclusion~$\Lambda_{j,S}/p^q\Lambda_{j,S}\to Y_S/p^q Y_S$, whose determinant equals~$p^{\len D_{j,S}}$ up to a unit. We distinguish two kernels on~$V^S_{j,q}$. The kernel of~$\wt\alpha$ is~$L_j/p^q$, the reduction of the integral kernel~$L_j$, by~\eqref{eq:imageseq}. The kernel of the ordinary residue map~$V^S_{j,q}\to Y_S/p^qY_S$ is~$\wt\alpha^{-1}\big((\Lambda_{j,S}\cap p^qY_S)/p^q\Lambda_{j,S}\big)$, and it may be larger. For example, if~$|S|=1$,~$\Lambda_{j,S}=pY_S$, and~$q=1$, then the reduced inclusion is zero, so every class in~$V^S_{j,1}$ has zero ordinary residue although~$\Lambda_{j,S}/p\Lambda_{j,S}\ne0$.

\subsection{The rows~\texorpdfstring{$m_{js}$}{mjs}}

At each place~$s\in S$ we combine the normalized valuation with an additive character on~$F_s^\times$ to form a two-parameter family of local conditions.

\begin{defn}[Residue logarithms and marks]\label{def:logarithm}
At~$s\in S$, let~$\alpha_s$ denote the normalized valuation. A residue logarithm of height~$q$ is a group homomorphism~$f_s:F_s^\times\to A_q$ that is surjective on~$\OO_s^\times$, and a mark extending~$f_s|_{\OO_s^\times}$ is any homomorphism of the form~$M_s=f_s+z_s\alpha_s$ with~$z_s\in A_q$. For a logarithm of height~$Q_2$ we use the same symbol for its reductions to~$A_h$ ($1\le h\le Q_2$).
\end{defn}

Because principal units admit unique~$p^q$-th roots,~$f_s|_{\OO_s^\times}$ factors through~$k_s^\times$, and any two extensions of~$f_s|_{\OO_s^\times}$ to~$F_s^\times$ differ by an~$A_q$-multiple of~$\alpha_s$. Via the generator~$\zeta_s$ fixed in Section~\ref{sec:criterion}, Kummer theory identifies~$F_s^\times/F_s^{\times p^q}$ with~$H^1(F_s,A_q(j))$ by~$t\mapsto\Kum(t)\otimes\zeta_s^{\otimes(j-1)}$, where~$\Kum(t)$ is represented by~$g\mapsto g(t^{1/p^q})/t^{1/p^q}$ and tame inertia is normalized to take value~$\zeta_s\bmod p^q$ on~$p^q$-th roots of a uniformizer so that the residue equals~$+\alpha_s(t)$. Rescaling~$\zeta_s$ by a unit of~$\Z_p$ multiplies both coordinates by the~$(1-j)$-th power of that unit.
\begin{notation}[Rows and determinants]\label{not:rows}
Because an integral torsion generator of~$\mathcal T_j$ is unramified at~$s$ and takes Frobenius value~$\big((Ns)^j-1\big)/p^{w_j}\equiv0\pmod{p^q}$ by~\eqref{eq:deep}, the local functionals~$\alpha_s,f_s,M_s$ descend to~$H^S_{j,q}$. We denote these descended functionals by~$\alpha_{js},f_{js},M_{js}$, and we use the same symbols for their restrictions to subgroups such as~$V_j=V^S_{j,q}$.

Over~$X_S=\prod_{s\in S}\PP^1_{A_q}$ with projections~$\pr_s:X_S\to\PP^1_{A_q}$, line bundles~$\pr_s^*\OO(1)$, and homogeneous coordinates~$(x_s:y_s)$, the local conditions in weight~$j$ are cut out by
\begin{equation*}
 V_j\otimes\OO_{X_S}\longrightarrow\bigoplus_{s\in S}\pr_s^*\OO(1)\,,
 \qquad m_{js}=x_s\alpha_{js}+y_s M_{js}\,.
\end{equation*}
Fixing ordered~$A_q$-bases of each~$V_j$, an ordering of~$S$, and an ordered~$r$-tuple~$\rho_j$ in~$V_j^\vee=\Hom_{A_q}(V_j,A_q)$ for each~$j\in J$, we form the section
\begin{equation}\label{eq:Lpoly}
 \mathcal L_S(\rho;x,y)=
 \prod_{j\in J}\det\begin{pmatrix}\rho_j\\(m_{js})_{s\in S}\end{pmatrix}
 \ \in\ H^0\big(X_S,\mathscr D_S\big)\,,\qquad
 \mathscr D_S=\bigotimes_{s\in S}\pr_s^*\OO(1)^{\otimes l}\,.
\end{equation}
\end{notation}
\phantomsection\label{def:closing}Specializing~$(x_s:y_s)=(1:0)$ across a subset of~$S$ reduces the corresponding rows to~$\alpha_{js}$ and imposes zero ordinary residue in~$Y_S/p^qY_S$ at these places, not the condition~$\wt\alpha=0$. In particular, when each~$\rho_j$ restricts to a dual basis of~$L_j/p^q$, specializing~$(x_s:y_s)=(1:0)$ at all~$s\in S$ evaluates~\eqref{eq:Lpoly} to~$p^{d_S}$ up to a unit by~\eqref{eq:imageseq}.

\begin{notation}[Graded exterior algebra]\label{not:graded}
We assign~$V_j^\vee$ degree~$2j-1$ in the exterior algebra~$\mathcal E_S=\bigwedge_{A_q}\big(\bigoplus_{j\in J}V_j^\vee\big)$, and we extend~\eqref{eq:Lpoly} by zero on summands of~$\mathcal E_S^d$ with other row multiplicities.
\end{notation}

\begin{prop}\label{prop:proportionality}
Assume that for every~$j\in J$ and~$s\in S$ the reduced rows
\begin{equation}\label{eq:indep}
 \alpha_{js},\quad M_{js},\quad
 (\alpha_{jt}+Z_t M_{jt})_{t\ne s}
\end{equation}
are linearly independent over the rational function field~$k(Z_t:t\ne s)$ in indeterminates~$Z_t$. Then every~$\OO_{X_S}$-linear morphism~$\mathcal M:\mathcal E_S^d\otimes\OO_{X_S}\to\mathscr D_S$ annihilating all exterior products that contain some~$m_{js}$ in local coordinates satisfies~$\mathcal M=\eta_S\mathcal L_S$ for a unique scalar~$\eta_S\in A_q$.
\end{prop}
\begin{proof}
On the open locus of simultaneous surjectivity, let~$\mathscr N_j$ be the kernel in weight~$j$. Killing products containing~$m_{js}$ makes~$\mathcal M$ factor through the exterior algebra on~$\bigoplus_j\mathscr N_j^\vee$. Since each~$\mathscr N_j$ has rank~$r$, the top weighted degree of this algebra~$d=r\sum_{j\in J}(2j-1)$ requires~$r$ rows in each weight. Taking determinants in the kernel sequences gives
\[
 \bigotimes_j\det\mathscr N_j^\vee
 \cong\Big(\bigotimes_j\det V_j^\vee\Big)\otimes\mathscr D_S\,.
\]
In the chosen bases,~\eqref{eq:Lpoly} thus generates the line of maps to~$\mathscr D_S$. This proves the assertion for~$S=\varnothing$.

For nonempty~$S$, fix~$s\in S$, set~$(x_t,y_t)=(1,Z_t)$ for~$t\ne s$, and invert the product of minors witnessing~\eqref{eq:indep} across~$j\in J$ to obtain a ring~$D'$. Over~$\PP^1_{D'}$ in coordinate~$s$, the two rows~$\alpha_{js},M_{js}$ at~$s$ and the rows~$\alpha_{jt}+Z_tM_{jt}$ at~$t\ne s$ span a rank-$(|S|+1)$ direct summand in each weight, so the map cutting out the~$|S|$ local conditions is everywhere surjective on~$\PP^1_{D'}$ and the proportionality factor lies in~$H^0(\PP^1_{D'},\OO)=D'$. Repeating this variable-by-variable replacement from one tuple~$Z$ of affine indeterminates to an independent tuple~$Z'$ gives, for~$a,a'\in\mathcal E_S^d$,~$\mathcal M(a;Z)\mathcal L_S(a';Z')=\mathcal L_S(a;Z)\mathcal M(a';Z')$ after minors that are nonzero modulo~$p$ are inverted. Since such minors act injectively on each~$p$-power graded piece of~$A_q[Z,Z']$, the polynomial identity holds in~$A_q[Z,Z']$ itself, and choosing~$a'$ so that~$\mathcal L_S(a';Z')$ has a unit coefficient yields~$\mathcal M=\eta_S\mathcal L_S$ with~$\eta_S\in A_q$ unique.
\end{proof}

\begin{rem}\label{rem:formal}
Working with formal polynomials in Proposition~\ref{prop:proportionality} rather than with pointwise values over~$\F_p$ is essential once~$m\ge p+2$, since forms such as~$X^pY-XY^p\in H^0(\PP^1,\OO(p+1))$ vanish on~$\PP^1(\F_p)$ without vanishing identically. The pointwise interpolation in Section~\ref{sec:mark} is applied only to a separate polynomial of degree strictly below~$p$ in each variable.
\end{rem}

%% file: lichtenbaum/sections/selection.tex
\section{Choosing the auxiliary primes}\label{sec:selection}

Comparing the Chern pairing with the section~$\mathcal L_S$ of~\eqref{eq:Lpoly} requires generic linear independence of the local rows over a rational function field, but applying Proposition~\ref{prop:scalar}(2) requires one tuple of marks over the residue field itself. In two Chebotarev steps, we construct a finite set~$S$ of auxiliary primes that serves both purposes; the residue-field evaluation is postponed to Section~\ref{sec:mark}.

\begin{notation}[Cyclotomic fields]\label{not:cyclotomic}
Let~$F$ be any totally imaginary number field with~$r=r_2(F)$ complex places. Its cyclotomic image~$\Gamma_F=\kappa(G_F)\subset\Z_p^\times$ is either procyclic ($\epsilon=0$) or, for~$p=2$, of the form~\eqref{eq:sign} for some~$n\ge2$ ($\epsilon=1$). Set~$F_\infty=F(\mu_{p^\infty})$ and
\begin{equation}\label{eq:L}
 L=\begin{cases}F(\mu_p)&\epsilon=0\,,\\F(i)&\epsilon=1\,,\end{cases}
 \quad e=[L:F]\,,\quad a=v_p(|\mu(L)|)\,,\quad \Gamma_L=\Gal(F_\infty/L)\,,
\end{equation}
where we identify~$\Gamma_L$ with the procyclic subgroup~$\kappa(G_L)\cong\Z_p$.
\end{notation}
Thus~$L=F$ when~$p=2$ and~$\Gamma_F$ is procyclic, even if~$i\notin F$. Under~\eqref{eq:sign}, we have~$e=2$ and~$a=n$. Whenever~$F\in\mathcal F_{p,j_0}$, every place above~$p$ splits completely in~$L/F$ and~$r\ge2$.
\begin{notation}[Unramified characters]\label{not:characters}
For any finite set~$T$ of places of~$F$ disjoint from~$p$, with pullback~$T_L$ to~$L$, inflation--restriction (using~$\operatorname{cd}_p\Gamma_L=1$ and the containment of the inertia groups at places~$v\nmid p$ inside~$G_{F_\infty}$) identifies the finite-dimensional~$k$-vector space
\begin{align*}
 \mathcal X_T&=\{\xi\in\Hom_{\mathrm{cts}}(G_{F_\infty},k)^{G_L}:
                      \xi\text{ is unramified outside }p,T\}\\
 &=H^1(\Spec\OO_L[1/p]\sm T_L,k)/\Hom_{\mathrm{cts}}(\Gamma_L,k)\,,
\end{align*}
and we set~$\mathcal X=\mathcal X_\varnothing$.
\end{notation}
For~$c_0$ and~$S$ satisfying the hypotheses of~\eqref{eq:resmap} and a weight~$j$, we set~$\beta_{j,S}=\len(W_j/D_{j,S})$ as in Notation~\ref{def:resindices}.

\begin{prop}\label{prop:selection}
Let~$F$ be a totally imaginary number field with~$r=r_2(F)\ge1+\epsilon$. Fix finitely many weights~$j\ge2$, choose~$c_0\ge1$ such that~$p^{c_0}$ annihilates~$B_j$ and~$H^2(F_v,\Z_p(j))$ for all~$v\mid p$ as in Section~\ref{sec:criterion}, and fix a precision~$q\ge1$ together with any lower bound on~$v_p(Ns-1)$.
\begin{enumerate}[label=(\arabic*)]
\item There exists a finite set~$S$ of places of~$F$, disjoint from~$p$ and any prescribed finite set, whose norms satisfy the given bound and~\eqref{eq:deep}, such that, for every chosen weight,~$\beta_{j,S}\le\epsilon$ and
\begin{equation}\label{eq:rankI}
 \dim_k\langle\alpha_{js},f_{js}:s\in I\rangle\ge |I|+1
 \qquad(\varnothing\ne I\subseteq S)
\end{equation}
on~$V^S_{j,1}$; in particular~\eqref{eq:indep} holds, and a subset~$C\subset S$ realizes a basis of~$\mathcal X^\vee$ together with all pairwise sums of distinct basis elements via Frobenius evaluation at chosen places of~$L$.
\item If in addition~$\kappa(G_{F_v})\subset 1+2^n\Z_2$ for every~$v\mid2$ when~$\epsilon=1$ (in particular whenever~$F\in\mathcal F_{p,j_0}$), then for every chosen weight
\begin{equation}\label{eq:betaj}
 \beta_{j,S}=\len(W_j/D_{j,S})=\epsilon\,.
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
\proofstep{1}{Frobenius conditions} Set~$h=c_0+1$, pick~$n_1$ with~$1+p^{n_1}\Z_p\subset\Gamma_L$, where~$n_1\ge1$ for odd~$p$ and~$n_1\ge2$ for~$p=2$, and raise the required lower bound on~$v_p(Ns-1)$ to at least~$h+\max(c_0,n_1,\max_j w_j)$. A basis of~$\mathcal X^\vee$ augmented by all sums of two distinct basis elements has two properties. First, any two nonzero vectors of~$\mathcal X$ are detected simultaneously by at least one listed functional (either by a single basis functional or by the sum of two from their supports). Second, on any subspace~$\mathcal B\subset\mathcal X$ of dimension at least~$2$, no vector can take value~$1$ under every listed functional nonzero on~$\mathcal B$ (as two functionals independent on~$\mathcal B$ and their sum cannot all equal~$1$).

Because evaluation maps~$G_{F_\infty}$ surjectively onto~$\mathcal X_T^\vee$, we may lift the listed functionals on~$\mathcal X$ to~$G_{F_\infty}$ and apply Chebotarev's density theorem in the finite Galois extension cutting out the prescribed lower bound on~$v_p(Ns-1)$ together with~$G_L$-extensions of a basis of~$\mathcal X$ and their conjugates. This application of the theorem gives distinct primes~$C$ and Frobenius lifts~$\varphi_s$ ($s\in C$, fixed by a chosen place above~$s$). Since~$\kappa(\varphi_s)\in\Gamma_L^{p^h}$ by this lower bound and any two continuous extensions~$\wt\xi:G_L\to k$ of~$\xi\in\mathcal X_T$ differ by a character of~$\Gamma_L$ vanishing on~$\Gamma_L^{p^h}$, the value~$\mathrm{ev}_s(\xi):=\wt\xi(\varphi_s)$ is independent of the choice of~$\wt\xi$. We transport a single global generator of~$\Z_p(1)$ to each place via the embeddings used for Frobenius (inducing the generators~$\zeta_s$ of Section~\ref{sec:criterion}) and choose tame inertia elements~$\tau_s$ at~$s\in C$ that evaluate Kummer classes as normalized valuations. We next apply Chebotarev to~$\mathcal X_C$ with the same lower bound on~$v_p(Ns-1)$ to select one further prime~$t\notin C$ whose Frobenius lift~$\varphi_t$ realizes~$\prod_{s\in C}\tau_s\in G_{F_\infty}$ (evaluating each extended character to the sum of its inertia values across~$C$). Set~$S=C\sqcup\{t\}$ and define~$f_s$ at~$s\in S$ by arithmetic Frobenius evaluation in Kummer coordinates.

To see why these mod-$p$ prescriptions also detect higher-precision classes, take~$(T,s)=(\varnothing,s)$ with~$s\in C$ or~$(T,s)=(C,t)$, and let~$x\in H^1(U_T,A_h(i))$ for an integer~$i$. The logarithm identifies the~$p^h$-power map on~$1+p^{n_1}\Z_p$ with multiplication by~$p^h$ on~$p^{n_1}\Z_p$. The image~$1+p^{n_1+h}\Z_p$ of this map contains~$\kappa(\varphi_s)=Ns$ by the lower bound on~$v_p(Ns-1)$. Choose~$g\in G_L$ with~$\kappa(g)=\exp(p^{-h}\log(Ns))\in1+p^{n_1}\Z_p\subset\Gamma_L$. Then~$\rho_s=\varphi_s g^{-p^h}\in G_{F_\infty}$. Since~$\kappa(g)^i\equiv1\pmod p$, each of the~$h$ geometric sums in~$x(g^{p^h})=x(g)\prod_{\nu=0}^{h-1}(1+\kappa(g)^{ip^\nu}+\cdots+\kappa(g)^{i(p-1)p^\nu})$ is divisible by~$p$, forcing~$x(g^{p^h})=0$ and~$x(\varphi_s)=x(\rho_s)$. In particular, whenever~$p\,x|_{G_{F_\infty}}=0$, the divided restriction~$p^{1-h}x|_{G_{F_\infty}}$ (via~$k\xto{\sim}p^{h-1}A_h$) is~$G_L$-invariant because~$\mu_p\subset L$, so~$x(\varphi_s)$ equals~$p^{h-1}$ times the prescribed Frobenius value of~$p^{1-h}x|_{G_{F_\infty}}$, and the same holds at all precisions~$\le h$.

\proofstep{2}{The obstruction in degree two} For~$T\in\{C,S\}$, finite Poitou--Tate duality~\cite[I, Theorem 4.10(a)]{Milne} between~$A_h(j)$ and~$A_h(1-j)$ identifies the dual of~$W_j/D_{j,T}$ with
\begin{equation*}
 Z(T)=\ker\left(H^1(U_T,A_h(1-j))\longrightarrow
                \bigoplus_{v\mid p\ \text{or}\ v\in T} H^1(F_v,A_h(1-j))\right)\,,
\end{equation*}
because local vanishing at~$s\in T$ is equivalent to zero residue (as $H^2(k_s,A_h(j))=0$), cutting $H^2(U_T,A_h(j))$ down to the image~$B_j/D_{j,T}$ of $H^2(U,A_h(j))=B_j$ by~\eqref{eq:resmap}. Moreover, $H^2(F_v,\Z_p(j))\into H^2(F_v,A_h(j))$ is injective at every~$v\mid p$, so imposing vanishing above~$p$ leaves~$W_j/D_{j,T}$.

Any~$y\in Z(T)$ is unramified at~$T$ and must restrict trivially to~$G_{F_\infty}$, since otherwise a~$p$-power multiple of~$y|_{G_{F_\infty}}$ would have order~$p$ and be detected at some~$s\in C$ by Step~1. Thus~$y$ is inflated from~$\Gamma_F$, and~$Z(T)$ injects into~$H^1(\Gamma_F,D')$ for~$D'=(\Q_p/\Z_p)(1-j)$ because any kernel from~$H^0(F,D')/p^h$ injects into~$H^0(F_v,D')/p^h=H^0(F_v,D')$ at~$v\mid p$ (killed by~$p^{c_0}$). When~$\Gamma_F$ is procyclic, a generator minus~$1$ acts surjectively on~$D'$ (as~$j\ne1$), so~$H^1(\Gamma_F,D')=0$. Under~\eqref{eq:sign}, the principal factor~$1+2^n\Z_2$ similarly has trivial~$H^1$, and what remains is~$H^1$ of a cyclic group of order~$2$ on finite cyclic invariants, which has length at most~$1$. This proves~$\beta_{j,S}\le\epsilon$. Under the additional hypothesis of~(2) when~$\epsilon=1$, the decomposition images in~$\Gamma_F$ lie in~$\Gamma_{F,n}=1+2^n\Z_2$ both above~$2$ (by hypothesis) and at~$T$ (by the bound~$v_2(Ns-1)\ge h+n_1\ge n$ of Step~1), so inflation gives an injection
\begin{equation}\label{eq:signobstruction}
 H^1\big(\Gamma_F/\Gamma_{F,n},A_h(1-j)^{\Gamma_{F,n}}\big)\into Z(T)\,,
\end{equation}
whose source has order~$2$ for both parities of~$j$, establishing~\eqref{eq:betaj}. Moreover, since every inflated class vanishes on~$G_{F_\infty}$, the relation~$x(\varphi_t)=x(\rho_t)$ forces such a class to vanish at~$t$ as well. Hence~$Z(C)=Z(S)$ and~$D_{j,C}=D_{j,S}$, the map~$\Lambda_{j,S}\to\Z_p$ at~$t$ is surjective with kernel~$\Lambda_{j,C}$, and~\eqref{eq:imageseq} gives
\begin{equation}\label{eq:close-t}
 0\to V^C_{j,1}\to V^S_{j,1}\xto{\alpha_{jt}} k\to0\,.
\end{equation}

\proofstep{3}{Relations among valuations} Suppressing~$j$ on the rows, set~$\mathcal D=\{\delta\in k^S:\sum_{s\in S}\delta_s\alpha_s=0\text{ on }V=V^S_{j,1}\}$. The common kernel on~$V$ of the rows~$\alpha_s$ ($s\in S$) has dimension~$(r+|S|)-(|S|-\dim\mathcal D)=r+\dim\mathcal D$ by Proposition~\ref{prop:residue}, is unramified outside~$p$, and restricts to a subspace~$\mathcal B\subset\mathcal X$ satisfying
\begin{equation}\label{eq:Bdim}
 \dim\mathcal B\ge r+\dim\mathcal D-\epsilon\,.
\end{equation}
The kernel of restriction to~$G_{F_\infty}$ comes from~$H^1(\Gamma_F,k(j))$, which has dimension~$0$ or~$1$ when~$\epsilon=0$ and dimension~$2$ when~$\epsilon=1$. Whenever~$w_j>0$, Lemma~\ref{lem:completion} gives~$w_j=\min_{\gamma\in\Gamma_F}v_p(\gamma^j-1)$, and this minimum is necessarily attained on any topological generating set of~$\Gamma_F$. Hence the reduced integral torsion cocycle~$(\kappa^j-1)/p^{w_j}$ (already quotiented out of~$V$) is nonzero on at least one generator and removes one dimension from~$H^1(\Gamma_F,k(j))$. This proves~\eqref{eq:Bdim}.

To construct an injection~$\mathcal D\into\mathcal X$,~$\delta\mapsto\bar y_\delta$, pull a relation~$\sum_{s\in S}\delta_s\alpha_s=0$ back to~$H^1(U_S,A_h(j))$ (whose mod-$p$ reduction factors through~$V$ because~$h=c_0+1$). We use local reciprocity~$\operatorname{rec}_s$ normalized to send uniformizers to arithmetic Frobenius, identify~$A_h\cong p^{-h}\Z/\Z$, and write an unramified class~$\psi_s\in H^1(F_s,A_h(1-j))$ in its Tate basis as a character~$\chi_s:G_{F_s}\to A_h$. Then local duality~\cite[III, Proposition 3.6 and proof of Proposition 4.3]{MilCFT} gives, for~$z\in F_s^\times$ with Kummer class~$\Kum(z)$ modulo~$p^h$-th powers and for the local invariant map~$\operatorname{inv}_s$,
\begin{equation*}
 \operatorname{inv}_s\big(\psi_s\smile(\Kum(z)\otimes\zeta_s^{\otimes(j-1)})\big)
    =\frac{\chi_s(\operatorname{rec}_s z)}{p^h}
    =\frac{\chi_s(\varphi_s)\alpha_s(z)}{p^h}
\end{equation*}
(as confirmed by~$d(\wt\chi\smile z^{1/p^h})=c\smile z-\chi_s\smile\Kum(z)$ for~$c=d\wt\chi/p^h$, where~$z^{1/p^h}$ is a chosen~$p^h$-th root of~$z$, viewed as an~$\overline F_s^\times$-valued~$0$-cochain). For~$\psi_s$ chosen unramified with~$\chi_s(\varphi_s)=p^{h-1}\delta_s$ at~$s\in S$ and~$0$ above~$p$, the sum of local invariants against every global class vanishes, so Poitou--Tate exactness~\cite[I, Theorem 4.10]{Milne} supplies~$y\in H^1(U_S,A_h(1-j))$ with these local restrictions. For a relation with local row~$\delta_s\alpha_s+\omega_s f_s$ over~$k$, we prescribe instead
\[
 \chi_s(\operatorname{rec}_s z)=p^{h-1}
        \big(\delta_s\alpha_s(z)+\omega_s f_s(z)\big).
\]
The first equality in the local pairing applies to this character, which has order dividing~$p$ and is ramified exactly when~$\omega_s\ne0$, since~$f_s$ maps the units onto~$k$. Thus Poitou--Tate exactness gives a global lift in this case as well.

For either lift, $py$ is unramified and locally trivial at $S$, so Step~1 forces~$py|_{G_{F_\infty}}=0$. For a relation among valuations, set~$\bar y_\delta=p^{1-h}y|_{G_{F_\infty}}\in\mathcal X$. Then~$p^{h-1}\mathrm{ev}_s(\bar y_\delta)=y(\rho_s)=y(\varphi_s)=p^{h-1}\delta_s$ for all~$s\in C$, so~$\bar y_\delta$ is well defined and linear in~$\delta$, and the map~$\delta\mapsto\bar y_\delta$ is injective (if~$\bar y_\delta=0$, then~$y$ is inflated and hence vanishes at all of~$S$).

\proofstep{4}{Every subset} Given~$\varnothing\ne I\subseteq S$, set~$\mathcal D_I=\mathcal D\cap k^I$. If there exists~$0\ne\delta\in\mathcal D_I$, then for each~$0\ne \xi_0\in\mathcal B$ some~$s\in C$ detects~$\xi_0$ and~$\bar y_\delta$ simultaneously, forcing~$\delta_s=\mathrm{ev}_s(\bar y_\delta)\ne0$ and hence~$s\in I\cap C$. Thus~$(\mathrm{ev}_s)_{s\in I\cap C}$ is injective on~$\mathcal B$. On the common kernel of the~$\alpha_s$ ($s\in S$), a class is unramified at each~$s\in C$, so by Step~1 its value under~$f_s$ is a nonzero constant multiple of~$\mathrm{ev}_s$ of its restriction to~$G_{F_\infty}$. Hence~$(f_s)_{s\in I\cap C}$ has rank~$\dim\mathcal B$ on this kernel. This kernel is contained in the common kernel of the~$\alpha_s$ ($s\in I$), so~$(f_s)_{s\in I\cap C}$ has rank at least~$\dim\mathcal B$ on the latter. Since the valuations~$\alpha_s$ ($s\in I$) span dimension~$|I|-\dim\mathcal D_I$ on~$V$, the combined rank of the rows~$\alpha_s$ ($s\in I$) and~$f_s$ ($s\in I\cap C$) is at least~$|I|-\dim\mathcal D_I+\dim\mathcal B\ge |I|+r-\epsilon+\dim\mathcal D-\dim\mathcal D_I\ge |I|+1$ by~\eqref{eq:Bdim} and~$r\ge1+\epsilon$.

Assume instead that~$\mathcal D_I=0$, and suppose toward a contradiction that every~$f_s$ ($s\in I$) lies in~$\langle\alpha_v:v\in I\rangle$. If~$t\notin I$, applying Step~3 to such a relation for one~$s\in I$ produces a dual class~$y$ trivial at~$t$, ramified among~$C$ only at~$s$ (since~$f_s$ is nontrivial on~$\OO_s^\times$), and satisfying~$py|_{G_{F_\infty}}=0$, contradicting the Frobenius prescription~$0=y(\varphi_t)=\sum_{v\in C}y(\tau_v)=y(\tau_s)\ne0$. If~$t\in I$, then no~$s\in C$ detecting~$\mathcal B$ can lie in~$I$, and on~$V^C_{j,1}$ the choice of~$\varphi_t$ gives~$f_t=\sum_{s\in C}\alpha_s$. We write~$f_t=\sum_{s\in I}a_s\alpha_s$ on~$V$ (with~$a_s=0$ for~$s\notin I$). Then~$\sum_{s\in C}(1-a_s)\alpha_s$ vanishes on~$V^C_{j,1}=\ker\alpha_t$, so by~\eqref{eq:close-t} it equals~$c_t\alpha_t$ for a unique~$c_t\in k$. This gives a relation~$\sum_{s\in C}(1-a_s)\alpha_s-c_t\alpha_t=0$ on~$V$ having coefficient~$1-a_s=1$ at every~$s\in C$ detecting~$\mathcal B$ (at least one exists since~$\dim\mathcal B\ge r-\epsilon\ge1$). Hence~$\dim\mathcal D\ge1$ and~$\dim\mathcal B\ge2$, contradicting the second property in Step~1 for~$\bar y_\delta$.

Finally, we fix~$s\in S$ and pass to the quotient by the two independent rows~$\alpha_{js},M_{js}$. Then condition~\eqref{eq:rankI} on subsets containing~$s$ shows that every nonempty subset of the remaining~$|S|-1$ pairs spans at least its cardinality, so the argument of Hall's marriage theorem selects one independent row from each remaining pair (choosing first inside any minimal tight proper subset, and replacing~$f_{jv}$ by~$M_{jv}$ without altering pair spans). This selection yields a nonzero minor over~$k(Z_{s'}:s'\ne s)$ and proves~\eqref{eq:indep}.
\end{proof}

Whenever Proposition~\ref{prop:selection} is applied, we keep the subset~$C\subset S$, the Frobenius lifts~$\varphi_s$ and the evaluations~$\mathrm{ev}_s(\xi)=\wt\xi(\varphi_s)$ on~$\mathcal X$ ($s\in C$), and the residue logarithms~$f_s$ ($s\in S$) given by arithmetic Frobenius evaluation, all constructed in Step~1 of its proof.

%% file: lichtenbaum/sections/planes.tex
\section{Two local quotients from one auxiliary field}\label{sec:planes}

At the places above~$p$ we need two compatible systems of local rows: one acting on the torsion-free part of~$H^1(F_v,\Z_p(j))$ in the Chern pairing, and another acting on local units in the fixed-point calculation. Over an auxiliary number field having a single place above~$p$ with completion~$\mathcal K$, we construct both systems simultaneously so that their kernels cut out the same Kummer subgroup, and we also obtain the arithmetic group used for the local class in Part~III.

\subsection{Local coordinates}

\begin{notation}[Local Kummer coordinates]\label{not:kummer}
Let~$\mathcal K$ be the common local field of~\eqref{eq:working}, and write~$[\mathcal K:\Q_p]=2r'$. From now on, we set~$a'=n$ and fix a primitive~$p^{a'}$-th root of unity~$\zeta\in\mathcal K$. By local duality and the local Euler characteristic formula~\cite[I, Corollary 2.3 and Theorem 2.8]{Milne},~$X_{\mathcal K,j}=H^1(\mathcal K,\Z_p(j))_{\tf}$ is free over~$\Z_p$ of rank~$2r'$. For~$1\le h\le a'$, we set
\begin{equation*}
 D_h(\mathcal K)=\mathcal K^\times/\mathcal K^{\times p^h}\,,\qquad
 D_h^\circ(\mathcal K)=\im\big(\OO_{\mathcal K}^\times\to D_h(\mathcal K)\big)\,,\qquad
 P_h(\mathcal K)=A_h\cdot[\zeta]\,,
\end{equation*}
suppressing~$\mathcal K$ when clear, expressing Tate twists in Kummer coordinates via~$\zeta^{p^{a'-h}}$, and taking orthogonals with respect to the Hilbert symbol valued additively in~$A_h$.
\end{notation}

\begin{lem}\label{lem:root}
Inside~$D_h$, the image of~$H^1(\mathcal K,\Z_p(j))$ is~$P_h^\perp$ and the torsion of~$H^1(\mathcal K,\Z_p(j))$ maps onto~$P_h$. Hence there is an induced isomorphism~$X_{\mathcal K,j}/p^h\cong P_h^\perp/P_h$, and~$P_h^\perp/P_h$ carries a perfect alternating pairing.
\end{lem}
\begin{proof}
For~$i\in\{j,1-j\}$, the restriction of~$H^1(\mathcal K,\Z_p(i))$ to the cyclotomic kernel takes values in homomorphisms to a free~$\Z_p$-module and therefore kills torsion. Hence the torsion of~$H^1(\mathcal K,\Z_p(i))$ is inflated from~$\kappa(G_{\mathcal K})=1+p^{a'}\Z_p=\overline{\langle g\rangle}$ and equals~$\Z_p/(g^i-1)\Z_p$ of length~$a'+v_p(i)$, whose reduction modulo~$p^h$ has length~$h$ and is spanned in Kummer coordinates by~$[\zeta]$ of order~$p^h$ (as~$a'$ is maximal). Because the integral cup product into~$H^2(\mathcal K,\Z_p(1))=\Z_p$ annihilates torsion, pairing~$H^1(\mathcal K,\Z_p(j))$ against reduced torsion in twist~$1-j$ shows that the image of~$H^1(\mathcal K,\Z_p(j))$ lies in~$P_h^\perp$, with matching colength~$\len H^2(\mathcal K,\Z_p(j))[p^h]=h$ by local duality and the nondegeneracy of the Hilbert pairing. Since~$P_h$ is an isotropic direct summand, the induced pairing on~$P_h^\perp/P_h$ is perfect, and for~$p=2$ the identity~$(x,x)=(x,-1)$ together with~$[-1]\in P_h$ makes it alternating.
\end{proof}

We set~$\mathscr C_{\mathcal K}=(\OO_{\mathcal K}^\times)^\wedge_p/\mu(\mathcal K)\{p\}$. The normalized logarithmic norm
\begin{equation}\label{eq:normalized}
 \lambda=p^{-a'}\log_p N_{\mathcal K/\Q_p}:\mathscr C_{\mathcal K}\longrightarrow\Z_p
\end{equation}
is surjective (i.e.\ primitive), because local reciprocity identifies~$p^{a'}\lambda$ up to sign with~$\log_p\circ\,\kappa$ on inertia and~$\kappa(I_{\mathcal K})=1+p^{a'}\Z_p$ by~\eqref{eq:inertia}.

\subsection{Primes in an auxiliary field}\label{sec:auxprimes}

We next construct an auxiliary totally imaginary number field~$F'$ realizing~$\mathcal K$ at a unique prime above~$p$, together with auxiliary places parameterizing the resulting Kummer quotients.

\begin{setup}[Auxiliary field and places]\label{hyp:auxiliary}
We make the following choices.
\begin{enumerate}[label=(\arabic*)]
\item We choose a totally imaginary field~$F'\supset\mu_{p^{a'}}$ having a unique place~$\mathfrak p\mid p$ and an isomorphism~$F'_{\mathfrak p}\cong\mathcal K$, and we set~$F'^{(t)}=F'(\mu_{p^{a'+t}})$.
\item We select distinct finite places~$w',u'\nmid p$ of distinct residue characteristics, with the residue characteristic of~$u'$ exceeding~$m[F':\Q]+1$ for the largest rank~$m$ in use, such that
\begin{equation}\label{eq:auxwu}
 v_p(Nw'-1)=v_p(Nu'-1)=a'\,,\qquad
 (b')=u'/w'\,,\qquad b'\in F'^\times\cap\mathcal K^{\times p^{a'}}\,.
\end{equation}
\item We fix~$Q'\ge1$ and~$Q''\ge Q'+\lfloor\log_p l\rfloor$ for the largest rank~$m=l+1$ in use, and we let~$J^+$ be the finite list of weights used in the selections, including the representatives in Setup~\ref{hyp:global}. The remaining auxiliary primes are chosen away from~$2p,w',u'$, and every such prime~$s$ is required to split completely in~$F'(\sqrt[p^{a'}]{b'})$ and to satisfy
\begin{equation}\label{eq:auxdepth}
 v_p(Ns-1)\ \ge\
 \max\big\{Q''+Q',\,a'+Q'',\,a'+Q'+\max_{j\in J^+}v_p(j)\big\}\,.
\end{equation}
\end{enumerate}
\end{setup}

To construct~$F'$, we approximate the minimal polynomial of a generator of~$\mathcal K/\Q_p(\mu_{p^{a'}})$ by a monic polynomial of the same degree over~$\Q(\mu_{p^{a'}})$. By Krasner's lemma, a sufficiently close root generates~$\mathcal K$ locally. This gives global irreducibility, total imaginarity since~$\mu_{p^{a'}}\subset F'$, and a unique place~$\mathfrak p$ above~$p$ with~$F'_{\mathfrak p}\cong\mathcal K$. By~\eqref{eq:inertia} and the inclusion~$\mu_{p^{a'}}\subset F'$,
\[
 1+p^{a'}\Z_p=\kappa(I_{\mathcal K})
 \subseteq\kappa(G_{F'})\subseteq 1+p^{a'}\Z_p\,.
\]
Thus inertia at~$\mathfrak p$ maps onto $\Gal(F'_\infty/F')$ for~$F'_\infty=F'(\mu_{p^\infty})$, so~$F'_\infty/F'$ is totally ramified there. Choosing~$w'$ with nontrivial Frobenius in~$F'^{(1)}/F'$ and then~$u'$ in the ray class of~$w'$ modulo a high power of~$\mathfrak p$ (preserving Frobenius in~$F'^{(1)}/F'$ and taking the residue characteristic~$l_{u'}$ of~$u'$ arbitrarily large) ensures~\eqref{eq:auxwu} and the torsion-freeness of the congruence subgroup at~$u'$ as in Lemma~\ref{lem:levelorder}.

\begin{notation}[Units and ideal classes]\label{not:integers}
For any finite set~$T$ of finite places of~$F'$ (and analogously over any number field), let~$\OO_{F',T}$ be the ring of~$T$-integers, and set~$E'(T)=(\OO_{F',T}^\times/\mu(F'))\otimes\Z_p$,~$D_{\cl}=\Cl(\OO_{F'})\{p\}$, and~$c_{\cl}=\dim_k(D_{\cl}/pD_{\cl})$.
\end{notation}

\begin{lem}\label{lem:cycloeval}
For any finite set~$T$ of finite places of~$F'$, any~$h\ge1$, and a fixed generator of~$\mu_{p^h}$, evaluating Kummer cocycles induces a surjection~$G_{F'_\infty}\onto\Hom_{\Z_p}(E'(T),A_h)$.
\end{lem}
\begin{proof}
By inflation--restriction, the kernel of $H^1(F',\mu_{p^h})\to\Hom_{\mathrm{cts}}(G_{F'_\infty},\mu_{p^h})$ is inflated from $H^1(\Gamma_{F'},\mu_{p^h})\cong A_h/(g-1)A_h$ (where~$v_p(g-1)=a'$), which has length~$\min(h,a')$. Because every element of~$\mu(F')$ has~$p^h$-th roots in~$F'_\infty$ and~$\mu(F')\cap F'^{\times p^h}=\mu(F')^{p^h}$, the image of~$\mu(F')$ in~$F'^\times/F'^{\times p^h}$ already has length~$\min(h,a')$ and exhausts this kernel even when~$h>a'$. Since~$E'(T)/p^h\into F'^\times/(\mu(F')F'^{\times p^h})$ is injective by valuations outside~$T$, we obtain an injection~$E'(T)/p^h\into\Hom_{\mathrm{cts}}(G_{F'_\infty},A_h)$, whose dual evaluation map~$G_{F'_\infty}\to\Hom_{\Z_p}(E'(T),A_h)$ has trivial annihilator and is therefore surjective.
\end{proof}

\begin{notation}[The sets~$C_*$ and~$S_*$]\label{def:auxsets}
For pairwise disjoint prime sets~$S',B_*$ and a prime~$w_*$ of~$F'$, we set
\begin{equation*}
 C_*=B_*\sqcup\{w_*\}\,,\qquad S_*=S'\sqcup C_*\,,\qquad
 \OO'=\OO_{F',S_*}\,,\qquad E^\sharp=E'(S_*\cup\{\mathfrak p\})\,.
\end{equation*}

For a set~$T$ of places, we write~$\alpha_T=(\alpha_s)_{s\in T}$ and~$M_{*,T}=(M_{*,s})_{s\in T}$ (for the residue logarithms~$M_{*,s}$ of Lemma~\ref{lem:auxprimes}) for the tuples of rows indexed by~$T$, and similarly for other rows indexed by places.
\end{notation}

\begin{lem}\label{lem:auxprimes}
There exist pairwise disjoint prime sets~$S',B_*$ and a prime~$w_*$ satisfying Setup~\ref{hyp:auxiliary}, with~$|S'|=c_{\cl}$ and~$|B_*|=r'-1$, such that, for~$C_*,S_*,\OO',E^\sharp$ as in Notation~\ref{def:auxsets}, there are residue logarithms~$M_{*,s}:F_s^{\prime\times}\to A_{Q''}$ of height~$Q''$ ($s\in S_*$) satisfying
\begin{align}
 \Cl(\OO_{F',S'})\{p\}&=\Cl(\OO')\{p\}=\Cl(\OO'[1/p])\{p\}=0\,,\label{eq:classaux}\\
 M_{*,w_*}(x)&=-v_{\mathfrak p}(x)\bmod p^{Q''}\qquad (x\in E^\sharp)\,,\label{eq:speciallog}\\
 (\alpha_{C_*},M_{*,C_*},M_{*,S'})&: E^\sharp/p\xto{\ \sim\ }
                 k^{C_*}\oplus k^{C_*}\oplus k^{S'}\,.\label{eq:smallbasis}
\end{align}
\end{lem}
\begin{proof}
Let~$Z$ be the finite-dimensional Kummer space of classes in $F'^\times/(\mu(F')F'^{\times p})$ having valuation divisible by~$p$ at every finite place. Then~$Z$ fits into $0\to E'(\varnothing)/p\to Z\to D_{\cl}[p]\to0$ via $x\mapsto[\operatorname{div}(x)/p]$, which gives~$\dim_k Z=r'-1+c_{\cl}$. We fix~$\zeta^{p^{a'-1}}\in\mu_p$ to align local Tate generators. The unramified characters~$\Hom(D_{\cl},k)$ embed into~$Z$ (as~$[\zeta]$ is ramified at~$\mathfrak p$) and~$Z\into\Hom_{\mathrm{cts}}(G_{F'_\infty},k)$ by the kernel computation in the proof of Lemma~\ref{lem:cycloeval} at~$h=1$. We extend a basis of~$\Hom(D_{\cl},k)$ to~$Z$, realize the dual basis on~$G_{F'_\infty}$, adjust lifts by inertia at~$u'$ to enforce splitting in~$F'(\sqrt[p^{a'}]{b'})$ (totally ramified at~$u'$, where the other fields are unramified), and apply Chebotarev with the lower bound~\eqref{eq:auxdepth}. This procedure produces~$S'$ ($c_{\cl}$ places) and~$B_*$ ($r'-1$ places) together with residue logarithms~$M_{*,s}$ lifting the Frobenius evaluations. Because~$S'$ spans~$D_{\cl}/pD_{\cl}$,~\eqref{eq:classaux} holds and~$E'(S')/p\xto{\sim}Z$. Indeed, for an~$S'$-unit~$x$, the class of~$\operatorname{div}(x)$ is zero and the classes of the places in~$S'$ form a basis of~$D_{\cl}/pD_{\cl}$, so every valuation of~$x$ is divisible by~$p$ and~$x$ defines an element of~$Z$. If~$x$ is a~$p$-th power up to~$\mu(F')$, then its~$p$-th root is again an~$S'$-unit, which gives injectivity, and both sides have dimension~$r'-1+c_{\cl}$. This yields
\begin{equation}\label{eq:smallE}
 (M_{*,s})_{s\in S'\sqcup B_*}:E'(S')/p\xto{\ \sim\ } k^{S'\sqcup B_*}\,.
\end{equation}

Next, we apply Lemma~\ref{lem:cycloeval} to~$T=S'\sqcup B_*\sqcup\{\mathfrak p\}$,~$h=Q''$, and the functional~$-v_{\mathfrak p}:E'(T)\to A_{Q''}$; adjusting the resulting element of~$G_{F'_\infty}$ by inertia at~$u'\notin T$ to fix~$\sqrt[p^{a'}]{b'}$ and applying Chebotarev with the lower bound~\eqref{eq:auxdepth} furnishes~$w_*$. On units at~$w_*$, the Frobenius exponent of~$\bar x^{(Nw_*-1)/p^{Q''}}$ defines a surjective residue logarithm agreeing with~$-v_{\mathfrak p}$ on~$E'(T)$ and annihilating~$\mu(F')$. Since~$E^\sharp$ is obtained from~$E'(T)$ by adjoining one element~$z$ with~$\alpha_{w_*}(z)=1$ by~\eqref{eq:classaux}, adjusting an extension~$M$ to~$M+(-v_{\mathfrak p}(z)-M(z))\alpha_{w_*}$ achieves~\eqref{eq:speciallog}. Combining~\eqref{eq:smallE} and~\eqref{eq:speciallog} across the exact valuation sequence
\begin{equation}\label{eq:auxvals}
 0\to E'(S')\to E^\sharp\xto{(\alpha_{C_*},v_{\mathfrak p})}
 \Z_p^{C_*}\oplus\Z_p\to0
\end{equation}
gives~\eqref{eq:smallbasis}.
\end{proof}

We fix~$S',B_*,w_*$ and residue logarithms~$M_{*,s}$ as in Lemma~\ref{lem:auxprimes}.

\subsection{Complementary submodules}\label{sec:complements}

\begin{notation}[Auxiliary cohomology]\label{not:auxcoh}
For~$1\le h\le Q'$, we set~$U'=\Spec \OO'[1/p]$ and~$Y'_{j,h}=H^1(U',A_h(j))/\infla H^1(\Gamma_{F'},A_h(j))$, which removes reductions of integral torsion and admits a localization map~$\ell'_j:Y'_{j,h}\to X_{\mathcal K,j}/p^h$.
\end{notation}

\begin{lem}\label{lem:Yaux}
The localization homomorphism~$\ell'_j$ is well defined, each~$Y'_{j,h}$ ($1\le h\le Q'$) is free over~$A_h$ of rank~$r'+|S_*|$ with natural reduction~$Y'_{j,h}/p^{h'}\cong Y'_{j,h'}$, and for~$h\le a'$ Kummer theory identifies~$Y'_{j,h}$ with~$(\OO'[1/p]^\times/\mu(F'))/p^h$.
\end{lem}
\begin{proof}
Because $H^0(F',A_h(1-j))=H^0(\mathcal K,A_h(1-j))$, Poitou--Tate duality implies that $H^2(U',A_h(j))\to\bigoplus_{s\in S_*}H^2(F'_s,A_h(j))$ is surjective, and at~$h=1$ the kernel of this map vanishes by~\eqref{eq:classaux}. Induction along $0\to A_{h-1}(j)\xto{p}A_h(j)\to A_1(j)\to0$ bounds~$\len H^2(U',A_h(j))$ by~$h|S_*|=\sum_{s\in S_*}\len H^2(F'_s,A_h(j))$, making this localization map an isomorphism on~$H^2$ on which coefficient inclusions act injectively. Consequently, reduction on~$H^1(U',A_h(j))$ (and on the inflated cyclic subgroup) is surjective, and restriction to~$G_{F'_\infty}$ embeds~$Y'_{j,h}$ into~$\Hom_{\mathrm{cts}}(G_{F'_\infty},A_h(j))$. Hence we obtain short exact sequences $0\to Y'_{j,h-1}\xto{p}Y'_{j,h}\to Y'_{j,1}\to0$. For~$h\le a'$, Kummer theory and~\eqref{eq:classaux} identify~$Y'_{j,h}$ with~$(\OO'[1/p]^\times/\mu(F'))/p^h$ of rank~$r'+|S_*|$, and Nakayama's lemma together with the length~$h(r'+|S_*|)$ gives freeness for all~$h\le Q'$. Finally, the integral~$H^2$-boundary of any class in~$H^1(U',A_h(j))$ is killed by~$p^h$ at~$S_*$, where global dual invariants in~$(\Q_p/\Z_p)(1-j)$ land inside~$p^h$-multiples of the local invariants by~\eqref{eq:auxdepth}. Reciprocity therefore forces the boundary at~$\mathfrak p$ to annihilate all dual invariants and to vanish. Hence every class lifts integrally at~$\mathfrak p$, and~$\ell'_j$ is well defined.
\end{proof}

\begin{notation}[Local images of the two kernels]\label{not:auximages}
We denote the valuation and mark rows reduced to~$A_{Q'}$ on~$Y'_{j,Q'}$ by~$\alpha_s,M_{*,s}$, suppressing~$j$; these rows vanish on~$\infla H^1(\Gamma_{F'},A_{Q'}(j))$ by the argument of Step~1 of Proposition~\ref{prop:selection} with~$h=Q'$ and~$n_1=a'$. Indeed,~\eqref{eq:auxdepth} gives~$Ns\in(1+p^{a'}\Z_p)^{p^{Q'}}$, and inflated classes vanish on inertia and on this power. Let~$M_*$ denote the full tuple of mark rows across~$S_*$. We set~$K_{*,j}=\ker M_*$,~$K_{0,j}=\ker(\alpha_{C_*},M_{*,S'})$, and~$L_{\bullet,j}=\ell'_j(K_{\bullet,j})$. For~$1\le h\le\min(a',Q')$, we let~$J_h(\mathcal K)\subset P_h^\perp$ be the preimage of~$L_{*,j}\bmod p^h$.
\end{notation}

\begin{prop}\label{prop:planes}
For the primes and rows of Lemma~\ref{lem:auxprimes}, simultaneously in all weights under consideration,
\begin{equation}\label{eq:auxbasis}
 (\alpha_{C_*},M_{*,C_*},M_{*,S'})\colon
 Y'_{j,Q'}\xto{\ \sim\ } A_{Q'}^{C_*}\oplus A_{Q'}^{C_*}\oplus A_{Q'}^{S'}\,.
\end{equation}
The map~$\ell'_j$ is injective on~$K_{*,j}$ and~$K_{0,j}$ and induces
\begin{equation}\label{eq:twoL}
 X_{\mathcal K,j}/p^{Q'}=L_{*,j}\oplus L_{0,j}\,.
\end{equation}
Moreover, for~$1\le h\le\min(a',Q')$, the submodule~$J_h(\mathcal K)$ is independent of~$j$ and satisfies~$P_h\subset J_h(\mathcal K)\subset D_h^\circ\cap P_h^\perp$.
\end{prop}
\begin{proof}
Modulo~$p$,~\eqref{eq:auxbasis} reduces to the isomorphism~\eqref{eq:smallbasis} by Lemma~\ref{lem:Yaux}, so the map in~\eqref{eq:auxbasis} is an isomorphism of free~$A_{Q'}$-modules of equal rank. In these coordinates,~$K_{*,j}$ and~$K_{0,j}$ are the first and second summands, each of rank~$r'$. Thus
\[
 \ker\big(M_{*,S'}:Y'_{j,Q'}\to A_{Q'}^{S'}\big)=K_{*,j}\oplus K_{0,j}\,.
\] For~$x\in K_{*,j}$ and~$y\in K_{0,j}$, global Hilbert reciprocity modulo~$p$ (using that~$-1$ is a local square at~$S_*$ when~$p=2$ by~\eqref{eq:auxdepth}, that~$M_{*,S'}$ vanishes on both, and that~$M_{*,C_*}(x)=\alpha_{C_*}(y)=0$) gives
\begin{equation*}
 (\ell'_j x,\ell'_j y)_{\mathcal K}=\sum_{s\in C_*} u_s\alpha_s(x)M_{*,s}(y)\,,\qquad u_s\in k^\times\,,
\end{equation*}
and self-pairings inside~$K_{*,j}$ or~$K_{0,j}$ vanish identically. The nondegeneracy of this cross-pairing modulo~$p$ via~\eqref{eq:auxbasis} forces~$\ell'_j$ to map~$K_{*,j}\oplus K_{0,j}$ isomorphically onto~$X_{\mathcal K,j}/p^{Q'}$, proving~\eqref{eq:twoL}. Finally, for~$h\le\min(a',Q')$, the rows of~\eqref{eq:auxbasis} agree across all twists in Kummer coordinates on~$E^\sharp/p^h$ up to placewise unit rescalings, so~$J_h(\mathcal K)$ is independent of~$j$. Since~$v_{\mathfrak p}\equiv -M_{*,w_*}\equiv0\pmod{p^h}$ on~$K_{*,j}$ by~\eqref{eq:speciallog}, adjusting representatives by~$p^h$-multiples via~\eqref{eq:auxvals} shows~$J_h(\mathcal K)\subset D_h^\circ\cap P_h^\perp$.
\end{proof}

We choose surjective~$\Z_p$-linear rows~$\Pi_{\mathcal K,j}:X_{\mathcal K,j}\onto\Z_p^{r'}$ reducing modulo~$p^{Q'}$ to~$0$ on~$L_{*,j}$ and to~$M_{*,C_*}\circ(\ell'_j)^{-1}$ on~$L_{0,j}$, and on~$\mathscr C_{\mathcal K}$ (where~$\mathscr C_{\mathcal K}/p^h=D_h^\circ/P_h$) we choose~$r'$ rows~$\Pi_{\mathcal K}^*:\mathscr C_{\mathcal K}\onto\Z_p^{r'}$ with~$\lambda$ of~\eqref{eq:normalized} as the first row and kernel~$J_h(\mathcal K)/P_h$ modulo~$p^h$ for~$1\le h\le H:=\min(a',Q')$. The module~$J_H(\mathcal K)/P_H$ is free of rank~$r'$ by~\eqref{eq:twoL}, hence splits in~$D_H^\circ/P_H$ by the self-injectivity of~$A_H$. The valuation adjustment above gives a completed~$S_*$-unit representative~$x$ of each class. By~\eqref{eq:auxdepth},
\[
 p^{a'}\lambda(x)=\sum_{s\in S_*}v_s(x)\log_p(Ns)\in p^{a'+Q'}\Z_p\,.
\]
Thus~$\lambda\bmod p^H$ belongs to the annihilator of this summand. By~\eqref{eq:normalized}, $\lambda\bmod p^H$ is primitive, so we extend it to a basis of the annihilator and lift the other rows integrally. Reduction in Kummer coordinates gives the required kernels at all smaller~$h$. Let~$\pr_h:P_h^\perp\onto P_h^\perp/P_h=X_{\mathcal K,j}/p^h$ be the canonical projection. Then we obtain for~$1\le h\le\min(a',Q')$
\begin{equation}\label{eq:J}
 \{x\in P_h^\perp:(\Pi_{\mathcal K,j}\bmod p^h)\pr_h(x)=0\}
     =J_h(\mathcal K)=\{x\in D_h^\circ:\Pi_{\mathcal K}^*(x)\equiv0\pmod{p^h}\}\,.
\end{equation}

\subsection{Vanishing of the valuation coordinates}\label{sec:closeaux}

\begin{notation}[The ring~$\OO_0$]\label{not:second}
We set~$\OO_0=\OO_{F',S'\cup\{w'\}}$. On~$F'^\times$, the localization~$\loc_{\mathfrak p}$ takes values in~$D_1=D_1(\mathcal K)$ through~$F'_{\mathfrak p}\cong\mathcal K$.
\end{notation}
Passing to the complementary summand~$L_{0,j}$ in~\eqref{eq:twoL} yields a second mod-$p$ unit isomorphism used in Section~\ref{sec:tests}.

\begin{corollary}\label{cor:auxclose}
One has~$\Cl(\OO_0)\{p\}=0$, and
\begin{equation}\label{eq:auxunit}
 E'(S'\cup\{w'\})/p\xto{(\loc_{\mathfrak p}\bmod J_1,\,M_{*,S'})}
 D_1^\circ/J_1\oplus k^{S'}
\end{equation}
is an isomorphism, whose source coincides with the mod-$p$ reduction of the units of~$\OO_0$ congruent to~$1$ modulo~$u'$.
\end{corollary}
\begin{proof}
We set~$E^+=E'(S_*\cup\{\mathfrak p,w'\})/p$ and~$T_0=k^{S'}\oplus k^{C_*}$. Then the map~$(\loc_{\mathfrak p}\bmod J_1,M_{*,S'},\alpha_{C_*})$ sits in the following commutative diagram with exact rows
\begin{equation*}
\begin{tikzcd}[column sep=small]
 E^\sharp/p \arrow[r,hook]\arrow[d]& E^+
  \arrow[r,"v_{w'}"]\arrow[d]& k \arrow[d,"\sim"]\\
 (P_1^\perp/J_1)\oplus T_0 \arrow[r,hook]&
 (D_1/J_1)\oplus T_0 \arrow[r]& D_1/P_1^\perp\,,
\end{tikzcd}
\end{equation*}
where~$v_{w'}$ is surjective by~\eqref{eq:classaux} and identifies~$k\xto{\sim}D_1/P_1^\perp$ by reciprocity against~$\zeta$ (a~$p$-th power at~$S_*$ generating~$k_{w'}^\times\{p\}$). On~$\ker v_{w'}=E^\sharp/p$, the rows~$(M_{*,S'},\alpha_{C_*})$ are surjective by~\eqref{eq:smallbasis} and cut out the reduction of~$K_{0,j}$. On the reduction of~$K_{0,j}$, the remaining row~$\loc_{\mathfrak p}\bmod J_1$ is an isomorphism onto~$P_1^\perp/J_1$ by~\eqref{eq:twoL}. The left vertical map is therefore an isomorphism, and exactness gives the same conclusion for the middle one. Because~$J_1\subset D_1^\circ$, the map~$(v_{\mathfrak p},\alpha_{C_*})$ is surjective modulo~$p$ and hence over~$\Z_p$. This surjectivity gives~$\Cl(\OO_0)\{p\}=0$ and allows~$\ker(v_{\mathfrak p},\alpha_{C_*})=E'(S'\cup\{w'\})$ to commute with mod-$p$ reduction, which yields~\eqref{eq:auxunit}. Finally,~$\mu(F')$ surjects onto~$k_{u'}^\times\{p\}$ by~\eqref{eq:auxwu}, so imposing congruence to~$1$ at~$u'$ kills torsion after~$p$-adic completion.
\end{proof}

%% file: lichtenbaum/sections/units.tex
\section{One choice of local conditions and the comparison with units}\label{sec:units}

Returning to~$F\in\mathcal F_{p,j_0}$, we now select a single tuple of marks~$(M_s)_{s\in S}$ at which the valuation of~$p^{\beta_S}D_S$ (Definition~\ref{def:respoly}) is strictly less than~$b$, and then equate the resulting cohomology determinants modulo~$p^b$ with determinants on congruence unit groups of~$L$.

\subsection{The places and the levels}

We first record the global primes, transported local coordinates above~$p$, and common precision bounds over~$F$.

\begin{setup}[Global places and precision]\label{hyp:global}
We make the following choices.
\begin{enumerate}[label=(\arabic*)]
\item We consider all ranks through~$m_{\max}=\max(m,e)$ when~$\epsilon=0$ and through~$m_{\max}=m$ when~$\epsilon=1$. When choosing primes and rows, we enlarge the weight list~$2,\ldots,m_{\max}$ so that it contains at least one representative~$j\ge2$ of every residue class modulo~$e$, including both parities when~$\epsilon=1$.
\item We fix a common precision~$Q\ge H_m+\expo+b+1$ valid across these ranks, with~$c_0$ chosen for the enlarged list of weights.
\item We carry out the construction of Section~\ref{sec:planes} once for~$\mathcal K$ at precision~$Q'\ge n$ across all weights. Transporting~$\Pi_{\mathcal K,j},\Pi_{\mathcal K}^*$ along the fixed isomorphisms~$F_v\cong\mathcal K$ ($v\mid p$, where~$a_v=n\ge a\ge b$), we obtain local maps~$\Pi_{v,j},\Pi_v^*$ with direct sums~$\Pi_j,\Pi^*$; similarly,~$D_h(F_v)$,~$P_h(F_v)$,~$J_h(F_v)$ and~$D_h^\circ(F_v)$ denote the transports of~$D_h(\mathcal K)$,~$P_h(\mathcal K)$,~$J_h(\mathcal K)$ and~$D_h^\circ(\mathcal K)$.
\item We select~$w$ as in Section~\ref{sec:criterion} and set~$\phi=v_p(\Phi_m(Nw))$ for each rank, where~$\Phi_m$ is the~$m$-th cyclotomic polynomial. We take~$Q_1\ge\max(n,a+1)$ so large that~$Q_1-Q$ is at least~$c_0$,~$v_p(m!)$,~$\phi$, and the exponents killing integral torsion in two degrees of the continuous cohomology of~$\SL_m(\OO_{\mathcal K})$; this lower bound is made explicit in~\eqref{eq:globalheight}, once these exponents are introduced in Notation~\ref{not:free}. We take~$Q_2\ge Q_1+\lfloor\log_p(m_{\max}-1)\rfloor$.
\item We choose~$S$ by Proposition~\ref{prop:selection} away from~$w$ and the primes above~$2p$, imposing~\eqref{eq:deep} at every required precision and~$v_p(Ns-1)\ge\max(2a,Q_1+Q_2)$ for~$s\in S$.
\item Every place above~$p$ splits completely in~$L/F$ by the local roots-of-unity hypothesis, and every~$s\in S$ does so by the lower bound on~$v_p(Ns-1)$ in~(5). We choose one place of~$L$ above each consistently with the Frobenius lifts, and align their local Tate generators~$\zeta_s$ modulo~$p^b$ with a single global generator of~$\mu_{p^b}(L)$.
\end{enumerate}
\end{setup}

In class groups below, place sets in subscripts denote their pullbacks to the indicated field.

\begin{lem}\label{lem:classfields}
For the places of Setup~\ref{hyp:global},
\begin{equation}\label{eq:classL}
 \Cl(\OO_{L,S\cup\{w\}})\{p\}=0\,,\qquad
 \Cl(\OO_{F,S\cup\{w\}})\{p\}=0\,,
\end{equation}
and when~$\epsilon=1$ one also has~$\Cl(\OO_{L,S})\{2\}=0$.
\end{lem}
\begin{proof}
Any unramified~$k$-valued character of~$G_L$ trivial above~$C$ restricts to an element of~$\mathcal X$ on~$G_{F_\infty}$. The Frobenius evaluations~$\mathrm{ev}_s$ ($s\in C$) of Proposition~\ref{prop:selection}, which include a basis of~$\mathcal X^\vee$, vanish on this element, so the character factors through~$\Gamma_L$. When~$\epsilon=0$, Frobenius above~$w$ generates~$\Gamma_L$ (as the~$e$-th power of a topological generator of~$\Gamma_F$). When~$\epsilon=1$, dyadic inertia already generates~$\Gamma_L$. In both cases, class field theory therefore gives the assertions over~$L$. Any unramified abelian~$p$-extension of~$F$ split at~$S\cup\{w\}$ trivializes over~$L$ and splits at the inert place~$w$, which forces it to be trivial.
\end{proof}

We choose~$u\ne w$ in the ray class of~$w$ modulo a sufficiently high power of the primes in~$S$ and above~$p$ so that
\begin{equation}\label{eq:ray}
 (b_0)=u/w\,,\qquad b_0\in F_v^{\times p^a}\quad(v\mid p\text{ or }v\in S)\,,
\end{equation}
taking the residue characteristic of~$u$ large enough to eliminate torsion both in the congruence subgroup of~$\SL_m$ and in~$u$-congruent units while preserving~\eqref{eq:rootlength}.

\subsection{A simultaneous choice over the residue field}\label{sec:mark}

\begin{notation}[Localization of the rows]\label{not:localization}
Under~\eqref{eq:deep}, for~$1\le q\le Q$ we form the composite
\begin{equation*}
 V^S_{j,q}\ \subseteq\ H^W_{j,q}
    \xto{\ell_j}\bigoplus_{v\mid p}X_{F_v,j}/p^q
    \xto{\Pi_j\bmod p^q} A_q^r\,,
\end{equation*}
where~$\ell_j$ localizes a representative, takes its unique integral lift modulo~$p^q$ at each~$v\mid p$, and projects to~$X_{F_v,j}/p^q$ (killing reduced global torsion), with~$X_{F_v,j}=H^1(F_v,\Z_p(j))_{\tf}$ as in Section~\ref{sec:planes}.
\end{notation}

\begin{defn}[The polynomial~\texorpdfstring{$D_S$}{DS}]\label{def:respoly}
Set~$r_S=r+|S|$ and let~$\Pi\ell$ denote the collection of rows~$\Pi_j\ell_j$ ($j\in J$). Fixing an ordering of~$S$ and~$A_Q$-bases of the free modules~$V^S_{j,Q}$ of~\eqref{eq:V}, we define
\begin{equation}\label{eq:D}
 D_{j,S}^V(x,y)=\det\begin{pmatrix}\Pi_j\ell_j\\(x_s\alpha_{js}+y_s M_{js})_{s\in S}\end{pmatrix}_{\!V^S_{j,Q}}\,,
 \quad D_S=\prod_{j\in J} D_{j,S}^V=\mathcal L_S(\Pi\ell;x,y)\,,
\end{equation}
which is homogeneous of degree~$l$ in each pair~$(x_s,y_s)$ and changes by a single unit under basis changes.
\end{defn}

\begin{defn}[Combined localization]\label{def:combloc}
For~$1\le h\le t_0=1+2\epsilon$, we define the combined localization homomorphism
\begin{equation*}
 \loc_{j,h}:V^S_{j,h}\longrightarrow
 T_h=\bigoplus_{v\mid p}P_h(F_v)^\perp/P_h(F_v)\oplus
             \bigoplus_{s\in S} A_h^2\,,
\end{equation*}
with components~$\ell_j$ above~$p$ and~$(\alpha_{js},f_{js})$ at~$S$, where~$T_h$ is free of rank~$2r_S$ and is the orthogonal direct sum of the displayed local factors for the local cup-product pairings. We set~$h_\epsilon=1+\epsilon$ and
\begin{equation*}
 \gamma_j=\dim_k\ker\loc_{j,1}\,,\qquad
 \mathcal R_j=(\im\loc_{j,h_\epsilon})[p]\subset T_{h_\epsilon}[p]\cong T_1\,,
\end{equation*}
identifying~$T_{h_\epsilon}[p]$ with~$T_1$ via~$p^\epsilon z\leftrightarrow z\bmod p$.
\end{defn}

\begin{lem}\label{lem:paired}
One has~$\gamma_j\le\epsilon$,~$\dim_k\mathcal R_j=r_S$, and an injection
\begin{equation}\label{eq:injectionX}
 \ker(\alpha_S:\mathcal R_j\to k^S)\into\mathcal X
\end{equation}
under which~$f_s$ ($s\in C$) agrees with the prescribed Frobenius evaluation up to a nonzero scalar. Whenever~$j+j'\equiv1\pmod e$, the local cup products in twists~$j,j'$ induce a perfect pairing on~$T_1$ satisfying~$\mathcal R_j^\perp=\mathcal R_{j'}$.
\end{lem}
\begin{proof}
For~$h\in\{1,h_\epsilon\}$, any class in~$\ker\loc_{j,h}$ lives on~$U$ and must vanish on~$G_{F_\infty}$ (otherwise a~$p$-power multiple of order~$p$ would be detected at~$C$ by Step~1 of Proposition~\ref{prop:selection}), so it is inflated from~$\Gamma_F$. When~$\epsilon=0$, reduced integral torsion already exhausts the inflated subgroup at~$h=1$ ($\gamma_j=0$). When~$\epsilon=1$, we write~$\Gamma_F=\langle -1\rangle\times\overline{\langle g\rangle}$ with~$g$ generating~$1+2^n\Z_2$. Subtracting a multiple of the reduced torsion cocycle~$(\kappa^j-1)/2^{w_j}$ sets the~$g$-coordinate to zero for even~$j$, and the~$(-1)$-coordinate to zero for odd~$j$, so~$\gamma_j\le1$. Modulo~$4$, applying the cocycle identity to~$(-1)^2=1$ (even~$j$) or~$(-1)g=g(-1)$ with~$g^j\equiv1\pmod4$ (odd~$j$) shows that the remaining coordinate is even, so~$\ker\loc_{j,h_\epsilon}\subset p V^S_{j,h_\epsilon}$ by Proposition~\ref{prop:residue}. In Smith bases lifted via Proposition~\ref{prop:residue}, no column vanishes and the nonunit diagonal entries when~$\epsilon=1$ are~$\gamma_j$ copies of~$2$, which gives~$\dim_k\mathcal R_j=r_S$.

For~\eqref{eq:injectionX}, any vector in~$\ker(\alpha_S|_{\mathcal R_j})$ has the form~$\loc_{j,h_\epsilon}(x)$ with~$x$ unramified at~$S$ and (when~$\epsilon=1$) reducing into~$\ker\loc_{j,1}$. Hence the map~$x\mapsto p^{-\epsilon}x|_{G_{F_\infty}}\in\mathcal X$ is well defined, since both~$\mathcal T_j$ and~$\ker\loc_{j,h_\epsilon}$ vanish on~$G_{F_\infty}$. It is injective, since any class inflated from~$\Gamma_F$ vanishes at~$S$ by~\eqref{eq:deep} and lands in local torsion above~$p$. By Step~1 of Proposition~\ref{prop:selection} at~$h=h_\epsilon$, it sends~$f_s$ ($s\in C$) to a nonzero multiple of~$\mathrm{ev}_s$. Finally, given representatives~$x\in V^S_{j,h_\epsilon}$ and~$x'\in V^S_{j',h_\epsilon}$ of elements of~$\mathcal R_j,\mathcal R_{j'}$ with~$j+j'\equiv1\pmod e$, we lift them to precision~$t_0=2\epsilon+1$ (where~$A_{t_0}(j+j')\cong A_{t_0}(1)$ over~$F$ and~$-1$ is a~$p^{t_0}$-th power at~$S$). Both local images in~$T_{t_0}$ lie in~$p^\epsilon T_{t_0}$ independently of the lifts modulo~$p^{\epsilon+1}$, so dividing global reciprocity by~$p^{2\epsilon}$ shows~$\mathcal R_j\subset\mathcal R_{j'}^\perp$, and equality of dimensions gives~$\mathcal R_j^\perp=\mathcal R_{j'}$.
\end{proof}

\begin{defn}[A choice of marks]\label{def:marks}
A choice of marks, denoted~$\star$, specifies one row~$M_s=f_s+z_s\alpha_s$ at each~$s\in S$ using the same coefficient~$z_s$ across all weights in the coordinates given by the generators~$\zeta_s$; evaluating~\eqref{eq:D} at~$(x_s,y_s)=(0,1)$ with these rows, we set~$\nu_S=v_p\big(p^{\beta_S}D_S(\star)\big)$ in~$A_Q$.
\end{defn}

\begin{prop}\label{prop:mark}
In Setup~\ref{hyp:global} there exists a choice of marks~$\star$ such that every weight under consideration satisfies
\begin{equation}\label{eq:nu}
 v_p D_{j,S}^V(\star)=\gamma_j\,,\qquad
 \nu_S
       =\beta_S+\sum_{j\in J}\gamma_j\le 2\epsilon l=b-1\,.
\end{equation}
\end{prop}
\begin{proof}
For any paired weights~$j,j'$ with~$j+j'\equiv1\pmod e$ and any nonzero mod-$p$ row chosen in each local plane at~$s\in S$, let~$W_0\subset T_1$ be the direct sum of the kernels of these rows with~$\bigoplus_{v\mid p}J_1(F_v)/P_1(F_v)$. Then~$W_0=W_0^\perp$ by Proposition~\ref{prop:planes}, whence~$\dim_k(\mathcal R_j\cap W_0)=\dim_k(T_1/(\mathcal R_{j'}+W_0))=\dim_k(\mathcal R_{j'}\cap W_0)$. Starting from the rows~$\alpha_{js}$ at all~$s\in S$ and repeatedly intersecting~$\mathcal R_j\cap W_0$ and~$\mathcal R_{j'}\cap W_0$ with~$\ker f_s$ for primes~$s\in C$ simultaneously detecting nonzero vectors in both spaces via~\eqref{eq:injectionX}, we obtain a subset~$I\subseteq C$ such that~$(f_s)_{s\in I}$ forms a dual basis on both initial intersections. We replace~$\alpha_s$ by~$f_s$ on~$I$. Then pairing any~$x$ in the new weight-$j$ kernel against~$y$ varying over the initial weight-$j'$ kernel gives~$\sum_{s\in I}u_s\alpha_s(x)f_s(y)=0$ ($u_s\in k^\times$), which forces~$\alpha_s(x)=0$ for all~$s\in I$ and hence~$x=0$.

Consequently, the determinant on~$\mathcal R_j$ with rows~$\bar\Pi_j=\Pi_j\bmod p$ and~$(f_s+z_s\alpha_s)_{s\in S}$ has a nonzero coefficient at~$\prod_{s\notin I}z_s$, and weights in the same residue class modulo~$e$ share a partner~$j'$ and hence the same zero locus in~$k^S$. Multiplying one determinant polynomial per paired residue class (counting self-paired classes once) yields a nonzero polynomial over~$k$ of degree at most~$e\le p-1$ (for~$\epsilon=0$) or~$1$ (for~$\epsilon=1$) in each~$z_s$, which cannot vanish identically on~$k^S$. A nonvanishing tuple lifted to~$A_{Q_2}$ gives a unit determinant on~$\mathcal R_j$ and hence valuation~$\gamma_j$ on~$V^S_{j,Q}$ (since~$Q>\gamma_j$). Together with~\eqref{eq:betaj}, this proves~\eqref{eq:nu}.
\end{proof}

\subsection{Units in a cyclic extension}\label{sec:rayunits}

\begin{defn}[Congruence units]\label{def:congunits}
Let~$\Delta=\Gal(L/F)$, let~$\mathfrak u$ be the unique place of~$L$ above~$u$, and let~$E_F,E_L$ be the groups of~$S\cup\{w\}$-units of~$F,L$ congruent to~$1$ modulo~$u,\mathfrak u$ (the same symbols are used for their~$p$-adic completions, where torsion vanishes for large~$l_u$). We set~$Y=E_L$ after completion and~$Y_\chi=\{y\in Y:\delta y=\chi(\delta)y\text{ for all }\delta\in\Delta\}$ for~$\chi:\Delta\to\Z_p^\times$. When~$\epsilon=1$, we write~$\Delta=\{1,\sigma\}$ and let~$\chi_\pm$ be the characters with~$\chi_\pm(\sigma)=\pm1$. Then~$Y_+=Y_{\chi_+}=E_F$ and~$Y_-=Y_{\chi_-}=\ker(N_{L/F}:Y\to E_F)$. Dirichlet's unit theorem shows that each~$Y_\chi$ has~$\Z_p$-rank~$r_S$ (the unique place above~$w$ compensating for the trivial summand removed by the product formula), and we set~$(Y/p^b)^\chi=\{y\in Y/p^b:\delta y=\chi(\delta)y\text{ for all }\delta\in\Delta\}$. Let~$\chi_j:\Delta\to\Z_p^\times$ be the Teichm\"uller lift of~$\kappa^{1-j}\bmod p$ when~$\epsilon=0$ and~$\chi_j(\sigma)=(-1)^{1-j}$ when~$\epsilon=1$, so that~$\chi_j\equiv\kappa^{1-j}\pmod{p^b}$.
\end{defn}

When~$\epsilon=1$ and~$\Delta=\langle\sigma\rangle$ has order~$2$,~$L/F$ is unramified everywhere (unramified outside~$2$ and split above~$2$), and Lemma~\ref{lem:classfields} shows that~$L$ is the maximal unramified abelian~$2$-extension of~$F$ split at~$S$, so~$\Cl(\OO_{F,S})\{2\}\cong\Delta$. For a primitive~$2^n$-th root of unity~$\zeta\in L$, the~$\sigma$-invariant ideal~$(1+\zeta)$ descends to an ideal~$\mathfrak a$ of~$\OO_{F,S}$ supported above~$2$. Taking norms shows that~$\mathfrak a^2$ is principal. The class of~$\mathfrak a$ thus lies in the~$2$-primary part, where its Artin symbol is trivial since all primes above~$2$ split, and we write~$\mathfrak a=(z_{\mathfrak a})$. Then~$y_{\mathfrak a}=(1+\zeta)/z_{\mathfrak a}\in\OO_{L,S}^\times$ satisfies~$y_{\mathfrak a}/\sigma y_{\mathfrak a}=\zeta$. We fix these~$\zeta$ and~$y_{\mathfrak a}$ when~$\epsilon=1$.

\begin{lem}\label{lem:regular}
The module~$Y$ is free of rank~$r_S$ over~$\Z_p[\Delta]$, the inclusion of congruence units induces an isomorphism
\begin{equation}\label{eq:raykernel}
 Y/p^b\cong\ker\big(\OO_{L,S\cup\{w\}}^\times/p^b
                           \longrightarrow k_{\mathfrak u}^\times/p^b\big)\,,
\end{equation}
and~$(Y/p^b)^\chi=Y_\chi/p^b$ for every character~$\chi$.
\end{lem}
\begin{proof}
When~$\epsilon=0$,~$e\mid p-1$ makes~$\Z_p[\Delta]$ a product of copies of~$\Z_p$, so equal~$\Z_p$-ranks give freeness, and~$\mu(L)\{p\}$ of order~$p^a$ surjects onto~$k_{\mathfrak u}^\times\{p\}$ because~$(Nu)^e$ generates~$\Gamma_L$. When~$\epsilon=1$, for~$\zeta$ and~$y_{\mathfrak a}$ as fixed before the lemma, reduction gives~$\bar y_{\mathfrak a}^{1-Nu}=\bar\zeta$ of order~$2^n$. As~$v_2(Nu-1)=1$, the~$2$-part of the order of~$\bar y_{\mathfrak a}$ is~$2^{n+1}=|k_{\mathfrak u}^\times\{2\}|$. Thus the completed~$S\cup\{w\}$-units surject onto~$k_{\mathfrak u}^\times\{p\}$ with kernel~$Y$ in both cases. Since~$\mu_{p^b}(L)$ maps isomorphically onto~$k_{\mathfrak u}^\times[p^b]$ ($b\le a$), the connecting map into~$Y/p^b$ vanishes, which proves~\eqref{eq:raykernel}.

To prove freeness when~$\epsilon=1$, we write any discrete norm-one congruence unit~$t$ as~$t=x/\sigma x$ by Hilbert's Theorem~90. The ideal of~$x$ outside~$S\cup\{w\}$ is invariant and descends by unramifiedness to an ideal~$\mathfrak c$ of~$\OO_{F,S\cup\{w\}}$. We have~$\mathfrak c^2=(N_{L/F}x)$ in~$\OO_{F,S\cup\{w\}}$, so~\eqref{eq:classL} makes~$\mathfrak c$ principal. Dividing~$x$ by a generator gives an~$S\cup\{w\}$-unit with the same quotient~$t$. Since~$t\equiv1$ at~$\mathfrak u$, the residue of~$x$ lies in~$k_u^\times$. As~$v_2(Nu-1)=1$, after a change of sign it has odd order~$d_0$. Then~$x'=x^{d_0}$ is a congruence unit and~$t^{d_0}=x'/\sigma x'$. Tensoring the norm sequence with~$\Z_2$ preserves the kernel, and~$d_0$ is a unit in~$\Z_2$. Hence~$Y_-=(1-\sigma)Y$ and~$Y_\Delta\xto{\sim}N_{L/F}Y\supset 2E_F$. Since~$N_{L/F}Y$ is free of rank~$r_S$, lifting a basis of~$Y_\Delta$ to~$Y$ over the local ring~$\Z_2[\Delta]$ gives~$Y\cong\Z_2[\Delta]^{r_S}$ by Nakayama's lemma and~$\Z_2$-ranks, whence~$N_{L/F}Y=E_F$ and the eigenspaces~$(z,z)$ and~$(z,-z)$ commute with reduction modulo~$2^b$.
\end{proof}

\subsection{The kernel before imposing the rows at~\texorpdfstring{$S$}{S}}

We evaluate local maps on~$Y_\chi$ at the chosen places of~$L$ above~$p$ and~$S$.

\begin{prop}\label{prop:kernel}
There is an isomorphism
\begin{equation}\label{eq:kernel}
 K_{j,S}:=\ker\big(\Pi_j\ell_j:H^W_{j,b}\to A_b^r\big)
 \xto{\ \sim\ }
 \ker\big(\Pi^*:Y_{\chi_j}/p^b\to A_b^r\big)
\end{equation}
compatible with~$(\alpha_{js},M_{js})$ and~$(\alpha_s,M_s)$ at every~$s\in S$.
\end{prop}
\begin{proof}
By~\eqref{eq:rootlength}, the isomorphism~$H^0(F,(\Q_p/\Z_p)(j))\xto{\sim}H^0(F_u,(\Q_p/\Z_p)(j))$ identifies~$\mathcal T_j/p^b$ with~$H^1_{\un}(F_u,A_b(j))$, giving each class in~$K_{j,S}$ a unique cohomology representative vanishing at~$u$. Moreover, restriction identifies~$K_{j,S}$ with the corresponding kernel on~$\wt U=U_{S\cup\{w\}}$. Indeed, the integral~$H^2$-obstruction of any class on~$\wt U$ lifting integrally above~$p$ vanishes above~$p$ and pairs trivially with global dual invariants at~$S$ by~\eqref{eq:deep}. By reciprocity, it therefore pairs trivially at~$w$, which forces integral (hence unramified) liftability and zero residue at~$w$ by~\eqref{eq:rootlength}.

We set~$T=A_b(j)$ and let~$\wt U_L$ be the pullback of~$\wt U$ to~$L$. Since~$\mu_{p^b}\subset L$, we have~$T^{G_L}=T^{G_{L_{\mathfrak u}}}=T$ with their induced~$\Delta$-actions. The decomposition group at~$u$ is all of~$\Delta$, so restriction is the identity on the outer terms of the following inflation--restriction diagram.
\begin{equation*}
\begin{tikzcd}[column sep=small,row sep=large]
 0\arrow[r]&H^1(\Delta,T)\arrow[r]\arrow[d,equal]&
 H^1(\wt U,T)\arrow[r]\arrow[d]&
 H^1(\wt U_L,T)^\Delta\arrow[r]\arrow[d]&
 H^2(\Delta,T)\arrow[d,equal]\\
 0\arrow[r]&H^1(\Delta,T)\arrow[r]&
 H^1(F_u,T)\arrow[r]&H^1(L_{\mathfrak u},T)^\Delta\arrow[r]&H^2(\Delta,T)
\end{tikzcd}
\end{equation*}
Restriction identifies the kernels of the two middle vertical maps. In fact, an invariant class on~$\wt U_L$ vanishing at~$\mathfrak u$ has zero transgression by the right square. We lift this class to~$\wt U$ and subtract the unique inflated class matching its value at~$u$, using the left square. The same square gives uniqueness of the adjusted lift. Over~$L$, integral liftability above~$p$ together with~$\Pi_j=0$ cuts the local Kummer images down to~$J_b(F_v)\subset D_b^\circ(F_v)$ by Lemma~\ref{lem:root} and~\eqref{eq:J}, so all valuations outside~$S,w$ are divisible by~$p^b$. By~\eqref{eq:classL}, every representative can be modified by a~$p^b$-th power to an~$S\cup\{w\}$-unit whose triviality at~$\mathfrak u$ matches~\eqref{eq:raykernel} by Hensel's lemma. Moreover, the~$\Delta$-invariance of~$\Kum(x)\otimes\zeta_s^{\otimes(j-1)}$ cuts out~$(Y/p^b)^{\chi_j}=Y_{\chi_j}/p^b$ by Lemma~\ref{lem:regular} with~$\Pi^*=0$ by~\eqref{eq:J}.
\end{proof}

\subsection{A constant factor in the determinant}

\begin{defn}[The unit determinant]\label{def:Bfix}
Fixing an ordered~$\Z_p$-basis of each~$Y_\chi$, we define
\begin{equation}\label{eq:Bfix}
 B_{\chi,S}^{\fix}(x,y)
   =\det\begin{pmatrix}\Pi^*\\(x_s\alpha_s+y_sM_s)_{s\in S}\end{pmatrix}_{\!Y_\chi/p^b}\,.
\end{equation}
\end{defn}

\begin{prop}\label{prop:unitdet}
For each weight~$j$ and for the product over~$j\in J$,
\begin{align}
 p^{\beta_{j,S}}D_{j,S}^V(x,y)&\unit B^{\fix}_{\chi_j,S}(x,y)\pmod {p^b}\,,\label{eq:oneunit}\\
 p^{\beta_S}D_S(x,y)&\unit\prod_{j=2}^m B^{\fix}_{\chi_j,S}(x,y)\pmod {p^b}\,,\label{eq:unitdet}
\end{align}
and in particular~$v_p B^{\fix}_{\chi_j,S}(\star)=\beta_{j,S}+\gamma_j\le 2\epsilon$.
\end{prop}
\begin{proof}
Because~$A_b$ is self-injective and~$V^S_{j,b}$ is free, the exact sequence~$0\to V^S_{j,b}\to H^W_{j,b}\to(W_j/D_{j,S})[p^b]\to0$ of Proposition~\ref{prop:residue} splits. We write~$(W_j/D_{j,S})[p^b]=\bigoplus_{i=1}^t A_b/(p^{h_i})$ ($1\le h_i\le b$). Applying the exact functor~$\Hom_{A_b}(-,A_b)$ to~\eqref{eq:kernel} yields two constant-matrix presentations of~$K_{j,S}^\vee$, the first with some constant block~$U_0$:
\begin{equation*}
 \begin{pmatrix}
 (\Pi_j\ell_j|_{V^S_{j,b}})^{\top}&0\\
 U_0&\diag(p^{h_i})
 \end{pmatrix}: A_b^{r+t}\to A_b^{r_S+t}\,,\qquad
 (\Pi^*|_{Y_{\chi_j}})^{\top}: A_b^r\to A_b^{r_S}\,.
\end{equation*}
We split off unit pivots as identity summands. Then lifting the fixed isomorphism of cokernels to an automorphism of the remaining free targets (invertible because it is invertible modulo~$p$) equates the images of both relation matrices. Completing minimal lifted generators of that common image to bases of the two equal-rank free sources identifies the two presentations by constant invertible row and column matrices after adjoining~$t$ identity summands to the second. We append the~$|S|$ columns lifting~$(x_s\alpha_s+y_s M_s)_{s\in S}$ on~$K_{j,S}^\vee$ to both sides. After the constant transformations, the resulting columns differ only by~$A_b[x,y]$-linear combinations of the relation columns (Proposition~\ref{prop:kernel}), so the two square determinants agree up to a constant unit of~$A_b^\times$. Expanding the first enlarged matrix
\begin{equation*}
 \begin{pmatrix}
   (\Pi_j\ell_j|_{V^S_{j,b}})^{\top}&0&\big((x_s\alpha_{js}+y_s M_{js})|_{V^S_{j,b}}\big)^{\top}\\
   U_0&\diag(p^{h_i})&*
 \end{pmatrix}
\end{equation*}
along its middle~$t$ columns gives~$0$ on both sides whenever some~$h_i=b$ (in which case~$\beta_{j,S}\ge b$ and~$p^{\beta_{j,S}}=0$ in~$A_b$). Otherwise, the expansion multiplies the complementary minor~$D_{j,S}^V\bmod p^b$ by~$\prod_{i=1}^t p^{h_i}=p^{\beta_{j,S}}$. This proves~\eqref{eq:oneunit}, hence~\eqref{eq:unitdet}, and, via~\eqref{eq:nu}, the valuation bound.
\end{proof}

\subsection{Sharpness of the valuation bound for \texorpdfstring{$p=2$}{p = 2}}\label{sec:lastdigit}

Although the upper bound~$\nu_S\le b-1$ in~\eqref{eq:nu} suffices to prove Theorem~\ref{conj:main}, the independent sign case actually reaches~$\nu_S=b-1$. The common valuation~$b-1$ can be detected modulo~$2^b$ but not modulo~$2^{b-1}$.

\begin{corollary}\label{cor:sharp}
When~$\epsilon=1$, every coefficient of~$B_{\chi,S}^{\fix}$ is divisible by~$4$ for both characters~$\chi\in\{\chi_+,\chi_-\}$, so~$\gamma_j=1$ for every weight in the list and~$\nu_S=b-1$.
\end{corollary}
\begin{proof}
Taking~$\lambda_v$ of~\eqref{eq:normalized} as the first row at each~$v\mid2$ and replacing one of them by~$\lambda_\Sigma=\sum_{v\mid2}\lambda_v$ preserves~$B_{\chi,S}^{\fix}$ up to a unit. We show that~$\lambda_\Sigma$ is even on both~$Y_+$ and~$Y_-$ and that dividing this row by~$2$ produces a mod-$2$ kernel vector annihilated identically in~$(x_s,y_s)$.

We set~$d_{\mathfrak a}=N_{L/F}y_{\mathfrak a}=\zeta^{-1}y_{\mathfrak a}^2$ with~$\zeta$ and~$y_{\mathfrak a}$ as fixed before Lemma~\ref{lem:regular}. For~$x\in Y_+=E_F$, the product formula and~$v_2(Ns-1)\ge2n$ at~$S$ give
\[
 \lambda_\Sigma(x)\equiv c_w v_w(x)\pmod4,\qquad c_w=2^{-n}\log_2(Nw)\in\Z_2^\times
\]
since~$v_2(Nw+1)=n$. The class of~$w$ generates the~$2$-part of~$\Cl(\OO_{F,S})$ by inertness, so~$v_w(x)$ is even. As the order of~$\bar y_{\mathfrak a}$ has~$2$-part~$2^{n+1}$ and~$v_2(Nu+1)=n$, the order of~$\bar d_{\mathfrak a}=\bar y_{\mathfrak a}^{1+Nu}$ has~$2$-part~$2$. An odd power~$x_0$ of~$-d_{\mathfrak a}$ therefore belongs to~$E_F$. Now~$v_w(x_0)=0$, so~$(\lambda_\Sigma/2)(x_0)\equiv0\pmod2$. The square class of~$x_0$ over~$L$ is~$[\zeta]\ne0$ by maximality of~$n$. The remaining rows vanish on this class modulo~$2$, since the rows above~$2$ kill roots of unity and~$\zeta$ is a square at every place of~$S$.

For~$Y_-$, we show that any~$z\in\OO_{L,S\cup\{w\}}^\times$ with~$N_{L/F}z=\pm1$ has~$\lambda_\Sigma(z)$ even. We use quartic Hilbert symbols~$(d_{\mathfrak a},z)_{4,v'}\in\mu_4$ over~$L$, at the place~$v'$ of~$L$ above each~$v\mid2$ chosen in Setup~\ref{hyp:global}~(6)~\cite[VIII, \S5, 5.8--5.10]{MilCFT}. The automorphism~$\sigma$ fixes~$d_{\mathfrak a}$, sends~$z$ to~$\pm z^{-1}$ (with~$-1$ a fourth power in~$L$ since~$\mu_8\subset L$), and inverts~$\mu_4$, which makes the two symbols above each split place equal. The symbols at~$S$ have order dividing~$2$ (as~$d_{\mathfrak a}$ is locally a square), and~$v_w(d_{\mathfrak a})=v_w(z)=0$, so reciprocity gives
\begin{equation*}
 1=\prod_{v\mid2}(d_{\mathfrak a},z)_{4,v'}^2
  =\prod_{v\mid2}(\zeta,z)_{2,v'}
  =(-1)^{\lambda_\Sigma(z)}
\end{equation*}
(applying local reciprocity to~$\sqrt{\zeta}$, since~$1+2^n\Z_2$ modulo~$2^{n+1}$ is detected by~$\lambda_v\bmod2$). Because~$v_2((Nu)^2-1)=n+1$ makes~$\zeta$ a square in~$k_{\mathfrak u}$,~\eqref{eq:raykernel} modulo~$2$ and Lemma~\ref{lem:regular} lift~$[\zeta]$ to a discrete norm-one congruence unit~$t=\zeta z^2$ with~$z\in\OO_{L,S\cup\{w\}}^\times$ and~$N_{L/F}z=\pm1$. Hence~$\frac12\lambda_\Sigma(t)=\lambda_\Sigma(z)$ is even, and~$t$ again represents~$[\zeta]\ne0$ and vanishes modulo~$2$ under all remaining rows. Consequently,~$4\mid B_{\chi,S}^{\fix}$, and since~$\beta_{j,S}=1$ and~$b\ge3$, Proposition~\ref{prop:unitdet} and~\eqref{eq:nu} force~$\gamma_j=1$ and~$\nu_S=b-1$.
\end{proof}

%% file: lichtenbaum/sections/cycles.tex
\section{A fundamental class with coefficients in parabolic chains}\label{sec:cycles}

To evaluate the Chern classes on arithmetic quotients of~$\SL_m$, we begin by constructing a relative fundamental class in which a flag of~$t$ proper rational parabolics contributes~$t$ to the homological degree and a cellular cochain of degree~$i$ on a finite-place building contributes~$-i$. After we pass to the reduced category whose morphisms are taken modulo the unipotent radical at the source, the subcomplex of proper flags has vanishing homology in degrees~$d$ and~$d-1$ for our torsion-free level coefficients by~\eqref{eq:facebound}, so the relative class admits a unique absolute lift before the level is augmented.

\subsection{The relative class}

\begin{notation}[Symmetric space and compactification]\label{not:symmetric}
Let~$G=\SL_m$, let~$H=G(F)$ with the discrete topology, and set
\begin{equation*}
 X=\prod_{\tau:F\into\C\,/\,c}\SL_m(\C)/\SU(m)\,,\qquad
 M_\infty=\overline X^{\bs}\,,
\end{equation*}
fixing one embedding in each conjugate pair together with an ordering and orientation of the factors, which~$H$ preserves, where~$c$ denotes complex conjugation. We write~$\tau$ rather than~$\sigma$ for complex embeddings in this section and in Section~\ref{sec:periods}, because~$\sigma$ denotes cells here and circle suspensions there. Thus~$r_{\tau,j}$ is the regulator~$r_{\sigma,j}$ of~\eqref{eq:reg} at~$\sigma=\tau$. Here~$M_\infty$ is the Borel--Serre partial compactification of~$X$ for~$\operatorname{Res}_{F/\Q}G$, a contractible space whose closed faces are contractible, are indexed by the proper~$F$-parabolic subgroups of~$G$, and are closed under nonempty intersection~\cite[\S\S7.1--7.6, 8.3.1, 8.4.1 and 8.6.4]{BS}.
\end{notation}
For any torsion-free arithmetic subgroup, the quotient is a compact~$d$-dimensional manifold with corners~\cite[Theorem 9.3 and \S9.5]{BS} (see also~\cite[\S2, properties 2.1--2.4 and Theorem 2]{Serre} for face incidence and compactness, and~\cite[\S4.1]{Jan} for corner coordinates).

\begin{notation}[Rational flags]\label{not:parabolics}
Let~$\mathrm{Par}^+$ be the poset of~$F$-parabolic subgroups of~$G$ ordered by inclusion (allowing~$G$, which corresponds to the empty flag in~$F^m$), set~$\mathrm{Par}=\mathrm{Par}^+\sm\{G\}$, and define
\begin{equation*}
 \mathscr S_F=\cone\big(C_*(|\mathrm{Par}|,\Z)\longrightarrow\Z\big)=C_*(|\mathrm{Par}^+|,|\mathrm{Par}|)\,,
\end{equation*}
where~$[P_0<\cdots<P_{t-1}]$ lies in degree~$t$ and the differential is the alternating sum of deletions down to the empty flag in degree zero.
\end{notation}
Resolving~$\partial M_\infty$ by chains of closed faces with coefficients in the singular chains of the smallest face produces an augmentation to~$C_*(\partial M_\infty)$ that is a quasi-isomorphism by the face covering (or by a face-compatible triangulation). Augmenting each contractible face to a point yields~$C_*(|\mathrm{Par}|,\Z)$ compatibly with the quasi-isomorphism~$C_*(M_\infty)\to\Z$, and passing to mapping cones identifies~$\mathscr S_F$ with~$C_*(M_\infty,\partial M_\infty)$ in the derived category of~$H$-modules.

\begin{notation}[Finite places and level]\label{not:buildings}
For a finite set~$T$ of finite places of~$F$, let~$\buildings_T$ be the product of the affine buildings of~$G(F_s)$ for~$s\in T$, ordered as in~\eqref{or:ambient}; when~$T=\varnothing$, it is a single point. At each~$s$, vertices are homothety classes of~$\OO_s$-lattices, and simplices are lattice chains between a lattice and its uniformizer multiple. The vertices within each simplex are ordered by type, that is, by the determinant valuation of a lattice basis modulo~$m$. Let~$\A_{F,f}^T$ be the ring of finite adeles away from~$T$. Placing cellular~$i$-cochains in homological degree~$-i$, we set
\begin{equation*}
 B_T^{\mathrm{cell}}=C_c^\bullet(\buildings_T,\Z)\,,\qquad
 \mathscr W_K=\Z[G(\A_{F,f}^T)/K]\,,\qquad V_{T,K}=B_T^{\mathrm{cell}}\otimes \mathscr W_K
\end{equation*}
for a compact open subgroup~$K\subset G(\A_{F,f}^T)$ having first principal congruence level at a prime~$u\notin T$ chosen as in Section~\ref{sec:criterion}.
\end{notation}
For a cell~$\sigma$ of~$\buildings_T$ and a coset~$gK$, let $\Lambda_{\sigma,g}\subset H$ be their joint stabilizer. Both~$\Lambda_{\sigma,g}$ and, for every rational parabolic subgroup~$P$, the image of~$\Lambda_{\sigma,g}\cap P(F)$ in~$P(F)/R_{\mathrm u}(P)(F)$ are torsion-free. Indeed, the eigenvalue argument of Section~\ref{sec:criterion} applies to~$F^m$ and to each successive quotient of the flag stabilized by~$P$, using the lattices induced by~$g_u\OO_u^m$.

\begin{prop}\label{prop:sew}
There is a unique class
\begin{equation}\label{eq:bTK}
 \mathbf b_{T,K}\in H_d(H;\mathscr S_F\otimes V_{T,K})
\end{equation}
whose restriction to every~$H$-orbit of pairs of a vertex and a coset is the positive relative fundamental class, and~$H_n(H;\mathscr S_F\otimes V_{T,K})=0$ for all~$n>d$.
\end{prop}
\begin{proof}
We filter~$\mathscr S_F\otimes V_{T,K}$ by cellular degree and fix an~$i$-cell~$\sigma$ and a coset~$gK$. Because~$\sigma$ has a compact open stabilizer at~$T$,~$\Lambda_{\sigma,g}$ is arithmetic, and Shapiro's lemma identifies the~$E^1$-term in column~$i$ and total degree~$j$ with
\begin{equation*}
 \bigoplus_{[\sigma,gK]} H_{j+i}(\Lambda_{\sigma,g};\mathscr S_F)\otimes\mathrm{or}(\sigma)\,,
\end{equation*}
where~$\mathrm{or}(\sigma)$ is the orientation line of~$\sigma$ and the sum is finite because there are finitely many cell types and strong approximation for~$\SL_m$ makes each double coset space finite~\cite[\S6]{BS2}. Since~$H_{j+i}(\Lambda_{\sigma,g};\mathscr S_F)\cong H_{j+i}(\Lambda_{\sigma,g}\backslash M_\infty,\partial)$ vanishes for~$j+i>d$ and is generated by the manifold orientation for~$j+i=d$, total degrees above~$d$ vanish and only~$i=0$ contributes to total degree~$d$. Because each edge has incidence numbers of opposite signs at its two endpoints,~$d^1$ on column~$0$ computes the difference of the finite-cover transfers to each edge stabilizer. Since finite-cover transfer carries the fundamental class to the fundamental class on every connected component by local degree, the prescribed family of vertex orientations lies in~$\ker d^1$. Higher outgoing differentials land in~$H_{d-1+i}(\Lambda_{\sigma,g};\mathscr S_F)=0$ ($i\ge2$), and there are no incoming differentials into column~$0$. Hence both claims hold.
\end{proof}

\subsection{A category of rational flags}\label{sec:parcat}

\begin{defn}[Parabolic chains]\label{def:chains}
To compare group chains with parabolic chains compatibly with cap products, we work over an arbitrary commutative coefficient ring~$D$. We use an algebraic form of the category of rational parabolics whose morphisms are taken modulo the unipotent radical at the source (compare Jansen's description of the reductive Borel--Serre compactification for neat subgroups~\cite[Theorem 4.3]{Jan}). For any subgroup~$J_0\subset H$ and~$P\in\mathrm{Par}^+$ with unipotent radical~$R_{\mathrm u}(P)$, we set~$N_P=J_0\cap R_{\mathrm u}(P)(F)$ and define categories~$\mathcal D_{J_0}$ and~$\mathcal R_{J_0}$ on the object set~$\mathrm{Par}^+$ by
\begin{align*}
 \mathcal D_{J_0}(P,P')&=\{g\in J_0:gPg^{-1}\subseteq P'\}\,,\\
 \mathcal R_{J_0}(P,P')&=\mathcal D_{J_0}(P,P')/N_P\,,
\end{align*}
taking orbits~$[g]=gN_P$ under right multiplication by~$N_P$ so that~$g^{-1}N_{P'}g\subset N_P$ makes matrix multiplication well defined. Given a bounded complex~$V$ of left~$D[J_0]$-modules, the assignment
\begin{equation*}
 P\longmapsto V_{N_P}\,,\qquad
 [g]:P\to P'\longmapsto\big([v]\mapsto[g^{-1}v]\big)\,,
\end{equation*}
defines a contravariant coefficient system on~$\mathcal R_{J_0}$ using ordinary coinvariants. Let~$\mathscr C_{J_0}(V)$ be the normalized chain complex of~$\mathcal R_{J_0}$ with these coefficients, let~$\mathscr C_{J_0,\partial}(V)$ be its quotient by strings of proper parabolics, and let~$\pr_\partial:\mathscr C_{J_0}(V)\to\mathscr C_{J_0,\partial}(V)$ be the relative projection. In~$\mathscr C_{J_0}(V)$, a string of~$n$ arrows carries a terminal coefficient in~$V_{N_{P_n}}$; the last face pulls the coefficient back along the last arrow, the earlier faces leave it unchanged, and the internal differential acts with sign~$(-1)^n$.

We denote the one-object category with automorphism group~$J_0$, as well as its bar nerve, by~$BJ_0$. For a complex~$W$ of left~$D[J_0]$-modules, we set~$\mathscr H_{J_0}(W)=D\otimes^{\mathbf L}_{D[J_0]}W$. Inclusion at the object~$G$ induces~$\mathrm{inc}_V:C_*(J_0;V)\to\mathscr C_{J_0}(V)$. Consider the chains of~$\mathcal D_{J_0}$ with terminal coefficients in~$V$. On these chains, the projection to~$\mathscr C_{J_0}(V)$, which applies~$V\to V_{N_P}$ at the terminal object~$P$, is chain homotopic to the composite of~$\mathrm{inc}_V$ with the map to~$C_*(J_0;V)$ induced by the functor~$\mathcal D_{J_0}\to BJ_0$ that forgets the objects. The homotopy is given by the natural transformation~$1:P\to G$ from the identity functor of~$\mathcal D_{J_0}$ to the functor factoring through~$BJ_0$.
\end{defn}

\begin{lem}\label{lem:slice}
We use~$C_*(J_0;W)$ as the bar model for~$\mathscr H_{J_0}(W)$. There is a natural quasi-isomorphism~$\lambda_V$
\begin{equation}\label{eq:slice}
 C_*(J_0;\mathscr S_F\otimes V)\cong\mathscr C_{J_0,\partial}(V)
\end{equation}
under which~$\pr_\partial\circ\mathrm{inc}_V$ corresponds to the insertion~$\varnothing$ of the empty flag, and cap product with a constant-coefficient cohomology class on~$\mathcal R_{J_0}$ corresponds to cap product with its restriction to~$BJ_0$. Specifically, the square
\begin{equation}\label{eq:slicesquare}
\begin{tikzcd}[column sep=large,row sep=large]
 \mathscr H_{J_0}(V) \arrow[r,"\varnothing"] \arrow[d,"\mathrm{inc}_V"']
       & \mathscr H_{J_0}(\mathscr S_F\otimes V) \arrow[d,"\lambda_V","\sim"']\\
 \mathscr C_{J_0}(V)\arrow[r,"\pr_\partial"'] & \mathscr C_{J_0,\partial}(V)
\end{tikzcd}
\end{equation}
commutes in~$\mathrm D(D)$.
\end{lem}
\begin{proof}
In the comma category~$\mathcal A=\mathcal R_{J_0}/G$, an arrow~$(P,[g])\to(P',[g'])$ exists precisely when~$gPg^{-1}\subset g'P'(g')^{-1}$ and then equals~$[(g')^{-1}g]$, so~$\rho(P,[g])=gPg^{-1}$ is a~$J_0$-equivariant equivalence onto~$\mathrm{Par}^+$ restricting to an equivalence on the full subcategory~$\mathcal A^\circ$ of proper parabolics. Because~$\rho$ admits a non-equivariant section, the induced equivariant quasi-isomorphism
\[
 C_*(\mathcal A,\mathcal A^\circ;D)\longrightarrow \mathscr S_F\otimes D
\]
is a~$D$-linear chain homotopy equivalence and remains one after tensoring over~$D$ with~$V$.

We lift any string in~$\mathcal R_{J_0}$ by choosing the extra arrow~$[g]$ at its terminal object (with identities lifting to identities). Every string that is nonzero in~$\mathscr C_{J_0,\partial}$ must end at~$G$ because no arrow leaves~$G$ for a proper parabolic, so the lifts of such a string form a free transitive~$J_0$-set. Under~$g\otimes v\mapsto g\otimes g^{-1}v$, the diagonal tensor product with~$V$ decomposes in each degree into induced~$D[J_0]$-modules whose higher~$J_0$-homology vanishes by Shapiro's lemma. Because the double complex is bounded below, augmentation from derived to ordinary~$J_0$-coinvariants is a quasi-isomorphism sending the orbit of a lifted string with coefficient~$v$ to the projected string with terminal coefficient~$g^{-1}v$. Deleting a terminal arrow~$\gamma$ either shifts the terminal lift to~$g\gamma$ and the coefficient to~$\gamma^{-1}g^{-1}v$, matching the last face downstairs, or kills both sides in the relative quotient. This roof defines~$\lambda_V$ and proves~\eqref{eq:slice}. The lifts over~$G$ form the free contractible nerve~$EJ_0$, whose quotient is~$BJ_0$, and the map to~$\mathscr S_F$ sends every vertex over~$G$ to the empty flag. This proves~\eqref{eq:slicesquare}.

To check compatibility with cap products, we form the action category of~$J_0$ on~$\mathcal A$, whose arrows~$(h,[\gamma])$ satisfy~$[g'\gamma]=[hg]$. This category admits functors~$F_0,F_1$ to~$\mathcal R_{J_0}$ sending~$(h,[\gamma])$ to~$[\gamma]$ and to~$h$ at~$G$, linked by the natural transformation with components~$[g]$. For a string with group arrows~$h_1,\ldots,h_n$ and slice objects~$x_i$, we set~$y_i=h_n\cdots h_{i+1}x_i$. This assignment gives the diagonal of the two-sided bar construction with slice string~$y_0\to\cdots\to y_n$. The last face acts by~$h_n^{-1}$ on the remaining objects and the terminal coefficient. The other faces preserve the terminal object and its coefficient. In the Alexander--Whitney cut at~$i$, we retain the first~$i$ group arrows and transport the slice tail and coefficient by~$(h_n\cdots h_{i+1})^{-1}$. Passage to ordinary coinvariants retains only~$i=0$. This common transport cancels in~$g^{-1}v$ for the last lift~$g$, and the projected arrows remain~$[\gamma_1],\ldots,[\gamma_n]$. Thus capping with~$F_0^*\alpha$ before projection agrees with capping with~$\alpha$ after projection. For~$F_1^*\alpha$ with~$\deg\alpha=a$, cuts with~$i<a$ vanish on the bar factor, and cuts~$i\ge a$ match cut~$i-a$ after capping on the diagonal.

Let~$\Upsilon_\alpha$ denote scalar evaluation of~$\alpha$ on vertices~$0,\ldots,a$ paired with retention of vertices~$a,\ldots,n$ and the terminal coefficient. Then the alternating coboundary~$\delta$ satisfies
\[
 \Upsilon_\alpha\partial=\Upsilon_{\delta\alpha}+(-1)^a\partial \Upsilon_\alpha\,,
\]
the last face of~$\delta\alpha$ canceling the first face of the retained tail and~$(-1)^a(-1)^{n-a}=(-1)^n$ matching internal differentials. On a string~$x_0\to\cdots\to x_k$, the prism~$\mathscr P$ summing~$F_0x_0\to\cdots\to F_0x_i\xto{[g_i]}F_1x_i\to\cdots\to F_1x_k$ with signs~$(-1)^i$ satisfies~$\partial\mathscr P+\mathscr P\partial=F_1-F_0$ on scalar chains, so for a cocycle~$\alpha$, setting~$b=\alpha\mathscr P$ (zero when~$a=0$) gives
\[
 \Upsilon_{F_1^*\alpha}-\Upsilon_{F_0^*\alpha}=\Upsilon_b\partial+(-1)^a\partial \Upsilon_b\,.
\]
Because~$\mathscr P$ enters only in the scalar evaluation and the retained tail stays inside the input string (hence stays proper on proper strings),~$\Upsilon_b$ descends to a chain homotopy on the relative quotient even though~$F_1$ sends every object to~$G$.
\end{proof}

\begin{lem}\label{lem:last}
We filter category chains by the number of noninvertible arrows and set~$J_P=J_0\cap P_0(F)$ for a strict flag~$P_0<\cdots<P_t$. Then the associated graded of the projection from~$\mathcal D_{J_0}$ to~$\mathcal R_{J_0}$ is naturally quasi-isomorphic to the direct sum over~$J_0$-conjugacy classes of strict flags of
\begin{equation}\label{eq:last}
 C_*(J_P;V)\longrightarrow
 C_*(J_P/N_{P_t};V_{N_{P_t}})
\end{equation}
shifted up by~$t$ in homological degree. Moreover, for any permutation module~$D[\Sigma]$, choosing one representative~$x$ of each~$J_0$-orbit gives a chain homotopy equivalence
\begin{equation}\label{eq:perm}
 \mathscr C_{J_0}(D[\Sigma])\simeq
       \bigoplus_{[x]\in J_0\backslash\Sigma} C_*(\mathcal R_{(J_0)_x};D)
\end{equation}
compatible with restriction to the proper subcategories.
\end{lem}
\begin{proof}
We pass to a skeleton and fix~$t$ noninvertible arrows with~$a_i$ automorphisms at vertex~$i$ ($0\le i\le t$). Composing two strict arrows or deleting an outer strict arrow lowers the filtration, and the remaining faces multiply adjacent automorphisms or compose them with the strict arrows (acting on~$V$ at vertex~$t$). Multiplying the summand of tuple~$(a_0,\ldots,a_t)$ by~$(-1)^{\sum_{i=0}^t(t-i)a_i}$ shifts the sign exponent~$i+\sum_{j<i}a_j$ by~$t-i$ whenever~$a_i$ drops by~$1$ and turns the internal sign~$(-1)^{t+\sum a_i}$ into the~$t$-shifted total bar differential, so the Eilenberg--Zilber theorem identifies the graded piece with the bar complex for the product of vertex automorphism groups acting on strict strings via~$g_i\mapsto h_i g_i h_{i-1}^{-1}$.

Transporting each object along the composite of the subsequent arrows represents every orbit by a strict inclusion flag~$P_0<\cdots<P_t$ with identity arrows up to~$J_0$-conjugacy, independently of unipotent radical ambiguities because~$R_{\mathrm u}(P_i)$ acts trivially on flag refinements. Lifting an automorphism of this flag in~$\mathcal R_{J_0}$ to~$h\in J_0$ at~$P_t$ forces the earlier components to be~$hN_{P_i}$ successively (as~$N_{P_{i+1}}\subset N_{P_i}$), so~$h$ normalizes and hence lies in every~$P_i$. Thus the unreduced stabilizer is~$J_P$, the reduced stabilizer is~$J_P/N_{P_t}$, and the terminal coefficient projection is~$V\to V_{N_{P_t}}$. Shapiro's lemma yields~\eqref{eq:last}.

For~\eqref{eq:perm}, chains in~$\mathscr C_{J_0}(D[\Sigma])$ correspond to strings decorated at their terminal object~$P$ by an orbit in~$N_P\backslash\Sigma$ pulled back along the string. We choose a representative~$x$ in each~$J_0$-orbit on~$\Sigma$. Then every decorated object is isomorphic to one decorated by~$[x]$, and morphisms between objects decorated by~$[x]$ are represented by elements of~$(J_0)_x$ modulo~$N_P\cap(J_0)_x$. For each orbit, the inclusion of the full subcategory decorated by~$[x]$ is therefore an equivalence. The isomorphisms to the chosen decorations conjugate the underlying parabolics and thus preserve properness. Hence the inclusion induces a chain homotopy equivalence of pairs for $\mathrm{Par}^+$ and~$\mathrm{Par}$. Replacing~$x$ by~$gx$ identifies the stabilizers by conjugation by~$g$. Under this identification the two inclusions are naturally isomorphic, with components induced by~$g$, and hence induce homotopic maps of pairs.
\end{proof}

\subsection{Keeping the level}

We now bound the homological dimension of the subcategory of proper parabolics and show that~$\mathbf b_{T,K}$ lifts uniquely to~$\mathscr C_H(V_{T,K})$ before the augmentation~$\mathscr W_K\to\Z$ sending every coset to~$1$ is applied; we denote this lift by~$\mathfrak c_{T,K}$.

\begin{prop}\label{prop:absolute}
For~$\mathscr C_H(V_{T,K})$, relative projection to~$\mathscr C_{H,\partial}(V_{T,K})$ is an isomorphism on homology in degrees~$\ge d-1$; in particular,~$\mathbf b_{T,K}$ admits a unique lift
\begin{equation*}
 \mathfrak c_{T,K}\in H_d(\mathscr C_H(V_{T,K}))\,,
\end{equation*}
which is integral and compatible with change of coefficient ring.
\end{prop}
\begin{proof}
By~\eqref{eq:perm} applied in each cellular degree, it suffices to bound the homology of the proper subcomplex for an arithmetic cell stabilizer~$\Lambda$. In~\eqref{eq:last} with~$P_t$ proper, we set~$a(P)=|\{\text{diagonal blocks of }P\}|-1$ and~$n(P)=\dim_F R_{\mathrm u}(P)$. After the flag is conjugated to standard block form over~$F$, the group~$\Lambda$ is commensurable with~$\SL_m(\OO_F)$, so its Levi image in~$P_0$ is commensurable with the group of integral invertible block matrices of total determinant~$1$. Hence this Levi image is discrete, torsion-free by our choice of level at~$u$, and satisfies the unit norm equation~$\prod_{\tau\bmod c}|\det g_{h,\tau}|^2=1$ on every block~$g_h$ of size~$m_h$. Rescaling the~$h$-th block simultaneously across all embeddings by positive reals~$z_h$ with~$\prod_h z_h^{m_h}=1$ rescales those products by~$z_h^{2rm_h}$, selecting a unique coset modulo the positive real split center of dimension~$a(P_0)$ and leaving compact isotropy. Since determinant-one positive Hermitian block tuples have dimension~$r(\sum_h m_h^2-1)$ and imposing~$a(P_0)$ independent log-norm equations leaves a contractible product of a real vector space with block symmetric spaces, the Levi quotient of~$\Lambda\cap P_0(F)$ acts properly and freely on a contractible space of dimension~$d-2rn(P_0)-a(P_0)$; here we use~$2n(P_0)=m^2-\sum_h m_h^2$.

Meanwhile, the unipotent kernel in~$(\Lambda\cap P_0(F))/N_{P_t}$ is commensurable with the integral block subgroup of~$R_{\mathrm u}(P_0)/R_{\mathrm u}(P_t)$. Reducing blocks successively away from the diagonal into~$\OO_F$-fundamental domains exhibits this kernel as a uniform lattice acting freely on a contractible real unipotent group of dimension~$2r(n(P_0)-n(P_t))$. Combining the Lyndon--Hochschild--Serre spectral sequence with the shift~$t\le a(P_0)-a(P_t)$ bounds the homological dimension of each summand of~\eqref{eq:last} with~$P_t$ proper by
\begin{equation}\label{eq:facebound}
 d-2r n(P_t)-a(P_t)\le d-3\,.
\end{equation}
Since cellular cochains only lower total degree and all filtrations are finite, the proper subcomplex has zero homology in degrees~$\ge d-2$, so relative projection is an isomorphism in degrees~$\ge d-1$.

Because these free resolutions work over~$\Z$ and commute with base change to any commutative ring~$D$ on all permutation modules of cosets, cells, and unipotent orbits, both Lemma~\ref{lem:slice} and the pair sequence commute with~$-\otimes_\Z D$. In Proposition~\ref{prop:sew}, positive cellular columns vanish in total degree~$d$ over~$D$ for the same dimension reason, integral vertex orientations map to~$D$-orientations, and edge transfers sum lifts with coefficient~$1$; thus~$\mathfrak c_{T,K}$ maps to the unique lift over~$D$.
\end{proof}

\begin{notation}[Level maps and vertices]\label{not:vertices}
For~$K'\subset K$, let~$\pi^*$ sum the~$K'$-coset lifts of a~$K$-coset and let~$\pi_*$ be coset projection. At a place~$s\notin T$, let~$o_s$ be the standard lattice vertex of~$\buildings_{\{s\}}$, set~$K_s=G(\OO_s)$, and define
\begin{equation}\label{eq:vertex}
 \eta_s:B_{\{s\}}^{\mathrm{cell}}\to\Z[G(F_s)/K_s]\,,\qquad
 f\longmapsto\sum_{gK_s}f(go_s)[gK_s]\,,
\end{equation}
concentrated in cellular degree zero.
\end{notation}

\begin{lem}\label{lem:changelevel}
For~$K'\subset K$ and~$K^+$ away from~$T\cup\{s\}$, one has
\begin{align}
 \pi^*\mathfrak c_{T,K}&=\mathfrak c_{T,K'}\,,&
 \pi_*\mathfrak c_{T,K'}&=[K:K']\,\mathfrak c_{T,K}\,,\label{eq:level}\\
 (\eta_s)_*\mathfrak c_{T\cup\{s\},K^+}&=\mathfrak c_{T,K^+ K_s}\,.\label{eq:closecell}
\end{align}
\end{lem}
\begin{proof}
At every vertex, summing over the~$K'$-lifts of a~$K$-coset implements finite-cover transfer of local degree~$1$, producing the positive relative orientation at level~$K'$, and~$\pi_*\pi^*$ multiplies by~$[K:K']$. Under~\eqref{eq:vertex}, the coefficient of~$[gK_s]$ evaluates degree-zero cochains at the single vertex~$go_s$, whose stabilizer~$gK_sg^{-1}$ turns the joint arithmetic stabilizer into that of~$K^+K_s$ with matching orientation. Propositions~\ref{prop:sew} and~\ref{prop:absolute} then identify the resulting classes and their unique absolute lifts.
\end{proof}

\subsection{Augmenting the level}

The augmentation~$\mathscr W_K\to\Z$ sending every coset to~$1$ maps~$\mathscr C_H(V_{T,K})$ into~$\mathscr C_H(B_T^{\mathrm{cell}})$; compare Clausen and Jansen~\cite[Theorem 5.15]{CJ} for general linear groups over rings with many units. We establish the determinant-one comparison directly in the presence of cellular coefficients at~$T$.

\begin{prop}\label{prop:allpoints}
Let~$L_T$ be the product of the distinct residue characteristics of places in~$T$. The inclusion
\begin{equation}\label{eq:fieldchains}
 \mathrm{inc}_{B_T^{\mathrm{cell}}}: C_*(H;B_T^{\mathrm{cell}})\longrightarrow
                   \mathscr C_H(B_T^{\mathrm{cell}})
\end{equation}
is a quasi-isomorphism over~$\Z[1/L_T]$; in particular, it is a quasi-isomorphism over~$\Z$ when~$T=\varnothing$ and over~$A_q$ whenever~$T$ contains no place above~$p$.
\end{prop}
\begin{proof}
Applying~\eqref{eq:perm} and Shapiro's lemma in each cellular degree reduces the claim to comparing the two sides of~\eqref{eq:last} with trivial coefficients~$\Z[1/L_T]$ for~$J_0=H\cap K_T$, where~$K_T$ stabilizes a cell of~$\buildings_T$ and no integrality condition is imposed away from~$T$. Projecting~$J_P$ and~$J_P/N_{P_t}$ onto their common image~$\bar J_P$ in a rational Levi factor of~$P_0$ leaves kernels~$D_1=N_{P_0}$ and~$D_2=D_1/N_{P_t}$. We choose a central split Levi cocharacter~$\lambda$ having strictly positive weights on~$R_{\mathrm u}(P_0)$ (for instance, strictly decreasing integral block exponents of weighted sum zero), filter~$D_1$ by the subgroups~$D_{1,\ge k}$ of weights~$\ge k$ ($k\in\Z$), and filter~$D_2$ by the preimages of the induced filtration on the algebraic quotient~$R_{\mathrm u}(P_0)/R_{\mathrm u}(P_t)$. Because commutators add weights, both filtrations are central with successive quotients contained in finite direct sums of~$(F,+)$. For~$h=1,2$, we write~$D_{h,\ge k}$ for the~$k$-th term of the filtration of~$D_h$.

For any positive integer~$n$ prime to~$L_T$ and any~$x\in D_1$, the polynomial exponential~$\exp(n^{-1}\log x)$ lies in~$R_{\mathrm u}(P_0)(F)$ and belongs at~$T$ to the pro-$L_T$ closure of~$x^\Z$, providing an~$n$-th root in~$D_1$ and similarly on every filtration layer of~$D_1$ and~$D_2$. Each successive quotient~$B_0$ is therefore uniquely divisible by primes outside~$L_T$, so writing~$B_0$ as a filtered union of finitely generated free abelian subgroups shows that~$H_i(B_0,\Z[1/L_T])=\bigwedge_\Z^i B_0\otimes\Z[1/L_T]$ is a~$\Q$-vector space for every~$i>0$.

Now we choose an integer~$k_0>1$ congruent to~$1$ modulo a high power at~$T$ so that~$\lambda(k_0)\in J_0$. On~$H_i$ of a layer of weight~$c$,~$\lambda(k_0)$ acts as multiplication by~$k_0^{ci}$. We induct up the central extensions~$1\to D_{h,\ge k}/D_{h,\ge k+1}\to D_h/D_{h,\ge k+1}\to D_h/D_{h,\ge k}\to1$. The quotient~$D_h/D_{h,\ge k}$ acts trivially on the new layer~$D_{h,\ge k}/D_{h,\ge k+1}$, and flatness over~$\Z[1/L_T]$ makes the~$E^2$-page a tensor product on which weights add. Every term of positive total degree contains at least one~$\Q$-vector space factor of positive weight, no differential from~$E^2$ onward touches~$(0,0)$, and all remaining differentials are~$\Q$-linear, so~$H_j(D_h,\Z[1/L_T])$ ($j>0$,~$h=1,2$) is a~$\Q$-vector space carrying a finite filtration with strictly positive weights. Consequently,~$\lambda(k_0)-1$ is invertible on~$H_j(D_h,\Z[1/L_T])$ with~$\bar J_P$-equivariant inverse by centrality, and inner conjugation by~$\lambda(k_0)\in \bar J_P\cdot D_1$ acts as the identity on~$H_i(\bar J_P,H_j(D_h,\Z[1/L_T]))$; hence
\begin{equation*}
 H_i(\bar J_P,H_j(D_h,\Z[1/L_T]))=0\qquad(j>0,\ h=1,2)\,.
\end{equation*}
Therefore both projections to~$\bar J_P$ induce homology isomorphisms, and the finite filtrations establish~\eqref{eq:fieldchains} over~$\Z[1/L_T]$. Termwise freeness then gives the base change to~$A_q$ when~$p\nmid L_T$.
\end{proof}

\begin{notation}[Augmented classes]\label{not:augmented}
Let~$c_{T,K}\in H_d(H;B_T^{\mathrm{cell}}\otimes\Z[1/L_T])$ be the image of~$\mathfrak c_{T,K}$ under the augmentation~$\mathscr W_K\to\Z$ followed by~$\mathrm{inc}_{B_T^{\mathrm{cell}}}^{-1}$, and at~$T=\varnothing$ set~$c_G(K)=c_{\varnothing,K}\in H_d(H,\Z)$, which by Lemma~\ref{lem:slice} satisfies
\begin{equation}\label{eq:empty}
 \varnothing_* c_G(K)
   =\sum_{[g]\in H\backslash G(\A_{F,f})/K}
       (\Gamma_g\to H)_*[\Gamma_g\backslash M_\infty,\partial]
 \quad\text{in }H_d(H;\mathscr S_F)\,,\qquad \Gamma_g=H\cap gKg^{-1}\,.
\end{equation}
\end{notation}

\subsection{Evaluation on a flag}\label{sec:cut}

Finally, we compare evaluation on a rational flag with inclusion at~$G$ in the form needed at the place~$w$ in~\eqref{eq:eulerlevel}. Given~$J_0\subset H$ and bounded~$H$-complexes~$B,V$ over~$D$, let~$\mathscr S(P)$ ($P\in\mathrm{Par}^+$) denote the augmented chains on proper parabolics containing~$P$ (including~$P$ itself when~$P\ne G$), and let~$y:\mathscr S_F\otimes B\to D$ be a~$J_0$-equivariant chain map such that~$\mathrm{ev}_\varnothing(b)=y(\varnothing,b)$ is~$H$-equivariant and
\begin{equation}\label{eq:yunip}
 y(z,nb)=y(z,b)\qquad(z\in \mathscr S(P),\ n\in R_{\mathrm u}(P)(F))\,.
\end{equation}
Let~$L_y:\mathscr C_{J_0}(B\otimes V)\to C_*(J_0;V)$ be the composite of relative projection,~\eqref{eq:slice}, and~$y\otimes1$, and let
\[
 \iota_{\mathrm{grp}}:C_*(J_0;V)\to C_*(H;V)\,,\qquad
 \iota_{\mathrm{cat}}:\mathscr C_{J_0}(B\otimes V)
                     \to\mathscr C_H(B\otimes V)
\]
be the maps induced by~$J_0\subset H$. For an~$H$-complex~$W$ over~$D$, we write~$\mathscr C_{J_0|H}(W)$ for the complex of chains on~$\mathcal R_{J_0}$ whose terminal coefficient at~$P$ is taken in the coinvariants under~$R_{\mathrm u}(P)(F)$ instead of under~$N_P$.

\begin{lem}\label{lem:cut}
In~$\mathrm D(D)$ one has
\begin{align}
 L_y \mathrm{inc}_{B\otimes V}&=C_*(J_0;\mathrm{ev}_\varnothing\otimes1)\,,&
 \mathrm{inc}_V\iota_{\mathrm{grp}} L_y&=\mathscr C_H(\mathrm{ev}_\varnothing\otimes1)\iota_{\mathrm{cat}}\,,\label{eq:cut}
\end{align}
and the second identity already holds on~$\mathscr C_{J_0|H}(B\otimes V)$, with the same relative projection used in~$L_y$.
\end{lem}
\begin{proof}
The first identity follows immediately from~\eqref{eq:slicesquare}. For the second, we set~$W=B\otimes V$ and factor~$\iota_{\mathrm{cat}}$ through~$\mathscr C_{J_0|H}(W)$ in two steps. We first enlarge terminal coinvariants from~$N_P$ to~$R_{\mathrm u}(P)(F)$, which acts as the identity on the relative quotient where the terminal object is~$G$, and then include arrows into~$\mathcal R_H$. We form the intermediate complex
\begin{equation*}
 I(W)=C_*\big(\mathcal R_{J_0}; P\mapsto \mathscr S(P)\otimes W_{R_{\mathrm u}(P)(F)}\big)
\end{equation*}
with inverse-arrow transport on~$\mathscr S(P)$ (well defined because~$R_{\mathrm u}(P)(F)$ fixes every coarsening of~$P$). Let~$\delta$ insert~$\varnothing$ and let~$\pr_I$ retain only strings ending at~$G$. Because~$\mathscr S(P)$ is contractible with initial object~$P$ for every~$P\ne G$, filtering~$\ker \pr_I$ by string length yields acyclic columns, and relative projection factors as
\begin{equation}\label{eq:middlecut}
 \mathscr C_{J_0|H}(W)\xto{\delta} I(W)
           \xrightarrow[\sim]{\pr_I}\mathscr C_{J_0,\partial}(W)\,.
\end{equation}
Moreover, the map~$Y:I(W)\to\mathscr C_{J_0|H}(V)$,~$z\otimes[b\otimes v]\mapsto y(z,b)[v]$, is well defined by~\eqref{eq:yunip} and~$J_0$-equivariance of~$y$, commutes with differentials (as~$y$ annihilates the total differential on~$\mathscr S(P)\otimes B$, leaving sign~$(-1)^t$ on~$v$ across length-$t$ strings), and satisfies~$Y\delta=\mathscr C_{J_0|H}(\mathrm{ev}_\varnothing\otimes1)$.

To identify~$Y\pr_I^{-1}$ with relative evaluation, we set~$\mathcal A=\mathcal R_{J_0}/G$ with the full subcategory~$\mathcal A^\circ$ of proper parabolics,~$\rho(P,[g])=gPg^{-1}$, and~$I'=C_*(\mathcal A;\mathscr S(\rho(-)))$, and consider the diagram
\begin{equation}\label{eq:cutdiagram}
\begin{tikzcd}[column sep=large,row sep=large]
 \mathscr H_{J_0}(\mathscr S_F\otimes W) \arrow[d,"\lambda_W"']
 & \mathscr H_{J_0}(I'\otimes W)
   \arrow[l,"\sim"'] \arrow[d,"\lambda'_W"] \arrow[r,"y"]
 & \mathscr H_{J_0}(V) \arrow[d,"\mathrm{inc}_V"]\\
 \mathscr C_{J_0,\partial}(W)
 & I(W) \arrow[l,"\pr_I"] \arrow[r,"Y"']
 & \mathscr C_{J_0|H}(V)\,,
\end{tikzcd}
\end{equation}
where the upper left arrow discards strings ending over~$\mathcal A^\circ$ and applies the slice comparison. Filtering the kernel of this arrow before the comparison by string length gives the same contraction as for~$\pr_I$, now prepending~$\rho(P,[g])$ to each flag at a proper terminal object.

For~$\lambda'_W$, we pass to ordinary coinvariants and transport~$z\in\mathscr S(\rho(P,[g]))$ and~$x\in W$ by~$g^{-1}$ at~$(P,[g])$, so that~$g^{-1}z\in\mathscr S(P)$. Replacing~$g$ by~$gn$ for~$n\in N_P$ fixes~$g^{-1}z$, since~$n^{-1}\in R_{\mathrm u}(P)(F)$ fixes every coarsening of~$P$, and changes~$g^{-1}x$ by~$(n^{-1}-1)g^{-1}x$, which is zero in~$W_{R_{\mathrm u}(P)(F)}$. The last face uses~$(g\gamma)^{-1}=\gamma^{-1}g^{-1}$ for the last arrow~$[\gamma]$. This transport gives~$\lambda_W$ after relative projection, which proves commutativity of the left square.

On the right,~$y(g^{-1}z,g^{-1}b)[g^{-1}v]=y(z,b)[g^{-1}v]$. Thus both paths first evaluate on the flag factor and~$B$, leaving two maps out of~$\mathscr H_{J_0}(C_*(\mathcal A)\otimes V)$. One augments the slice and applies~$\mathrm{inc}_V$ with the change of terminal coinvariants. The other passes to ordinary coinvariants and uses~$[g^{-1}v]$. The inclusion of the lifts of~$G$ into~$\mathcal A$ is equivariant and induces a chain homotopy equivalence after the action is forgotten, since both nerves are contractible. After tensoring with~$V$, this inclusion therefore induces an isomorphism on derived coinvariants. On these lifts both maps are the bar model of~$\mathrm{inc}_V$, which proves commutativity of the right square of~\eqref{eq:cutdiagram}.

Finally, transporting the top row of~\eqref{eq:cutdiagram} along~$\rho:\mathcal A\xto{\sim}\mathrm{Par}^+$ reduces the comparison before~$y$ to the roof~$C_*(\mathrm{Par}^+,\mathrm{Par})\xleftarrow{\sim}C_*(\mathrm{Par}^+;\mathscr S(-))\to \mathscr S_F$. On strings ending at~$P_t=G$, the~$J_0$-equivariant chain map
\begin{equation}\label{eq:diagonal}
 [P_0<\cdots<P_t]\longmapsto
 \sum_{i=0}^t [P_0<\cdots<P_i]\otimes[P_i<\cdots<P_{t-1}]
\end{equation}
(with an empty second factor at~$i=t$, adjacent internal endpoint deletions canceling with signs~$(-1)^i$ and~$(-1)^{i-1}$) provides a section of the left arrow whose composite with horizontal augmentation and~$\mathscr S(P_0)\to \mathscr S_F$ retains~$i=0$ and returns the identity on~$C_*(\mathrm{Par}^+,\mathrm{Par})$. Hence the top row of~\eqref{eq:cutdiagram} equals~$\mathscr H_{J_0}(y\otimes1)$, and precomposing the bottom row with~\eqref{eq:middlecut} before mapping into~$\mathcal R_H$ yields the second identity of~\eqref{eq:cut}.
\end{proof}

%% file: lichtenbaum/sections/periods.tex
\section{The integral Chern classes and the real volume}\label{sec:periods}

To compute the integer~$I_m$ of Definition~\ref{def:indices} in~\eqref{eq:closed}, we fix three compatible normalizations. We pair integral group homology directly with the motivic Chern class before passing to the Chern character, and we integrate over a circle to normalize the suspended integral topological class on the compact unitary group. We then compare the resulting invariant form on the symmetric space with Tamagawa measure. In this way every factorial entering formula~\eqref{eq:newton} is tracked before reduction to \'etale cohomology with~$A_q$-coefficients.

\subsection{A pairing with integral cycles}

\begin{notation}[Motivic Chern classes]\label{not:slant}
We set~$\mathscr M_j=M^1_j(F)_{\tf}$. Any representation~$\rho:\mathcal G\to\GL_N(F)$ of a discrete group~$\mathcal G$ induces a homomorphism
\begin{equation}\label{eq:slant}
 h_j:H_{2j-1}(\mathcal G,\Z)\longrightarrow H^1_{\mathrm M}(F,\Z(j))=M^1_j(F)\,,
 \qquad z\longmapsto c_j^{\mathrm M}(\rho)/z\,.
\end{equation}
\end{notation}
Specifically, we view~$B_\bullet\mathcal G$ as the simplicial Nisnevich sheaf on smooth~$F$-schemes whose degree-$a$ term is~$\coprod_{\mathcal G^a}\Spec F$. Then the transition matrices of~$\rho$ define a morphism in the~$\mathbb A^1$-homotopy category from~$\operatorname{hocolim} B_\bullet\mathcal G$ to the algebraic~$K$-theory space, which we compose with the integral Chern operation on~$\Z\times\mathrm{Gr}$ uniquely determined by~$c_j$ on~$K_0$~\cite[Proposition 3.1.5 and Theorem 6.2.1.2]{Riou}. Mapping out of the coproducts and the homotopy colimit lands in degree~$2j$ of the product total complex
\begin{equation*}
 \RH_\Z\big(C_*(B\mathcal G,\Z),\RG_{\mathrm M}(F,\Z(j))\big)
\end{equation*}
with~$C_*(B\mathcal G,\Z)$ placed in nonpositive cohomological degrees: if~$E$ is a complex computing derived sections over~$\Spec F$ of a fibrant motivic Eilenberg--Mac Lane object in weight~$j$, the normalized skeletal tower~$\prod_{0\le a\le s}\Hom_\Z(C_a(B\mathcal G,\Z),E^{n-a})$ has surjective transition maps, so its ordinary inverse limit computes the homotopy limit even when~$E$ is unbounded below. Precomposing with a finitely supported integral cycle~$\Z[2j-1]\to C_*(B\mathcal G,\Z)$ then gives~\eqref{eq:slant} via Lemma~\ref{lem:completion}, annihilating boundaries.

To fix the finite-coefficient comparison, we recall that the comparison with Bloch's cycle complex over fields~\cite[Theorem 19.1 and the diagram before Theorem 19.8]{MVW} via equidimensional cycles on~$\mathbb A^j$ and affine invariance commutes with finite separable field extensions, hence sheafifies on the small \'etale site of~$F$ and tensors with the two-term free resolution~$[\Z\xto{p^q}\Z]$ (in degrees~$-1,0$) of~$A_q$. In weight~$1$, tensoring~$\mathbf G_m[-1]$ with~$[\Z\xto{p^q}\Z]$ makes the internal differential~$-p^q$ in additive notation with~$\mu_{p^q}$ in degree~$0$, so a line-bundle transition cocycle~$L$ with local lift~$p^q\wt r=L$ has total differential~$-L+\delta\wt r$ and reduces to its Kummer \v Cech boundary~$\delta\wt r$. Taking cup powers identifies the weight-$j$ reduction with~$\mu_{p^q}^{\otimes j}$~\cite[Theorem 4.1, Corollary 4.8 and Theorem 10.3]{MVW}. Because~$G_F\to\pi_1(U)$ is surjective and locally constant sheaves on~$U$ are determined on a geometric generic fiber (with transition~$q+1\to q$ acting by~$\zeta\mapsto\zeta^p$ on each factor), this generic identification uniquely fixes the isomorphism on~$U$ in Lemma~\ref{lem:completion} across all weights and precisions. Applying the coefficient morphism to field complexes before totalization yields, for every integral cycle~$z$, a commutative square
\begin{equation*}
\begin{tikzcd}[column sep=large,row sep=large]
 H^{2j}_{\mathrm M}(B_\bullet\mathcal G,\Z(j)) \arrow[r,"/z"] \arrow[d] &
 H^1_{\mathrm M}(F,\Z(j)) \arrow[d] \\
 H^{2j}_{\et}(B_\bullet\mathcal G,A_q(j)) \arrow[r,"/z"] &
 H^1(F,A_q(j))\,.
\end{tikzcd}
\end{equation*}
For a cycle of degree~$n$, the right column is~$H^{2j-n}_{\mathrm M}(F,\Z(j))\to H^{2j-n}(F,A_q(j))$, with both horizontal maps evaluated on the same finite chain for all~$q$.

With the Tate generators~$\zeta_{s,q}=\zeta_s\bmod p^q$ of~$\mu_{p^q}$ (so~$\zeta_{s,q+1}^p=\zeta_{s,q}$), where~$\zeta_s$ is fixed in Section~\ref{sec:criterion}, and with the Kummer normalization of Section~\ref{sec:residues}, a transition function~$t$ with~$\wt r^{p^q}=t$ has mixed Kummer component~$\gamma\mapsto\gamma\wt r/\wt r$ written against~$\zeta_{s,q}^{\otimes(j-1)}$: a uniformizer evaluates to~$\zeta_{s,q}$ on the specified tame generator (giving residue~$+1$), a diagonal flag transition gives the Kummer cocycle of its diagonal entries (used in the proof of Lemma~\ref{lem:locprod}), and rescaling~$\zeta_{s,q}$ by~$u\in A_q^\times$ multiplies weight-$j$ coordinates by~$u^{1-j}$. We take the coefficient differential before the alternating simplicial coboundary~$(-1)^b\delta$ in coefficient degree~$b$. Then multiplication by~$(-1)^{a(a+1)/2}$ in simplicial degree~$a$ converts~$(-1)^b$ into~$-(-1)^{a+b}$ for internal~$\Hom$ on both rows of the square. We write~$c_j^{\et}$ for the \'etale Chern class with~$A_q(j)$-coefficients; for~$\rho$ as in~\eqref{eq:slant}, the class~$c_j^{\et}(\rho)$ lies in~$H^{2j}_{\et}(B_\bullet\mathcal G,A_q(j))$.

\begin{lem}\label{lem:realizations}
Under the comparison with \'etale cohomology modulo~$p^q$, the homomorphism~$h_j$ of~\eqref{eq:slant} coincides with slant evaluation of~$c_j^{\et}(\rho)$ on the same integral cycle. On the Hurewicz image of~$x\in K_{2j-1}(F)$ in~$H_{2j-1}(\GL(F),\Z)$, one has
\begin{equation}\label{eq:newton}
 h_j(\mathrm{Hur}\,x)=(-1)^{j-1}(j-1)!\,\ch_j^{\mathrm M}(x)
                    \quad\text{in } \mathscr M_j\otimes\Q\,,
\end{equation}
and the Deligne realization of~$\ch_j^{\mathrm M}(x)$ at any complex embedding is the Beilinson regulator of~$x$.
\end{lem}
\begin{proof}
We carry out the splitting argument on the full simplicial diagram~$B_\bullet\mathcal G$, since agreement on individual simplices does not determine the slant product. By the two-variable form of~\cite[Theorem 6.2.1.2 and \S6.2.2]{Riou}, the Whitney sum formula holds on the representing space, and for any short exact sequence~$0\to V'\to V\to V''\to0$ of~$\mathcal G$-equivariant bundles the Rees bundle~$V'[T]+TV[T]\subset V[T]$ over~$\mathbb A^1$ commutes with transitions and connects~$V$ at~$T=1$ to~$V'\oplus V''$ at~$T=0$. On the universal line diagram~$B_\bullet\mathbf G_m$, we use the \v Cech nerve of the frame bundle~$\mathbb A^{j+1}\sm\{0\}\to\PP^j$ of~$\OO(-1)$. Its degree-$a$ term consists of tuples~$(x_0,\ldots,x_a)$ of points on a common line. Sending such a tuple to~$(x_0,x_1/x_0,\ldots,x_a/x_{a-1})$ identifies this term with~$(\mathbb A^{j+1}\sm\{0\})\times\mathbf G_m^a$. The projections to~$\mathbf G_m^a=(B_\bullet\mathbf G_m)_a$ form a simplicial map, inducing quasi-isomorphisms in motivic weights~$\le j$ in every simplicial degree by affine invariance and codimension-$(j+1)$ localization~\cite[17.4 and Theorem 19.1]{MVW} and hence on homotopy limits. Thus a line bundle has its first class in weight~$1$ and vanishing higher classes.

At one step~$\pi:P=\PP_X(V)\to X$ of the tower of projective bundles for an equivariant rank-$N$ bundle~$V$ over smooth~$X/F$, we set~$C(X,h)=\RG_{\mathrm M}(X,\Z(h))$ with inverse-pullback~$\mathcal G$-action so that the product total complex on~$\mathcal G^\bullet\times X$ computes~$\RH_{\Z[\mathcal G]}(\Z,C(X,h))$ via the bar resolution. Pulling back the universal quotient line equips~$P$ with~$t:\Z\to C(P,1)[2]$ in~$\mathrm D(\Z[\mathcal G])$, whose iterated equivariant Alexander--Whitney powers~$t^i$ combine with~$\pi^*$ to give
\[
 \bigoplus_{i=0}^{N-1} C(X,j-i)[-2i]
     \xto{\ \sum_i t^i\smile\pi^*(-)\ } C(P,j)
\]
in~$\mathrm D(\Z[\mathcal G])$, with negative weights zero. Because forgetting the~$\mathcal G$-action recovers the projective bundle isomorphism~\cite[Theorem 15.12]{MVW}, the cone is acyclic in~$\mathrm D(\Z[\mathcal G])$ and the~$i=0$ summand makes~$\pi^*$ a split injection after~$\RG(\mathcal G,-)$. On each such~$X$, we compare the two sides by the change of topology~$\RG_{\mathrm M}(X,\Z(h))\to\RG_{\et}(X,(\Z(h)\otimes A_q)_{\et})$ followed by the inverse of the quasi-isomorphism~$A_q(h)\to(\Z(h)\otimes A_q)_{\et}$ of~\cite[Theorem 10.3]{MVW}. We invert it on complexes of sheaves on smooth~$F$-schemes and only then totalize over the~$\mathcal G$-diagram. The comparison is therefore natural for pullbacks and products, and at~$X=\Spec F$ it is the Kummer comparison fixed above. Repeating the construction with~$C(X,h)=\RG_{\et}(X,A_q(h))$ (retaining negative Tate twists and using the Kummer class of the quotient line for~$t$) yields the underlying sheaf isomorphism~$\bigoplus_{i=0}^{N-1}A_q(j-i)[-2i]\xto{\sim}\mathbf R\pi_*A_q(j)$ on~$X_{\et}$ by proper base change~\cite[Tag 095T]{Stacks} and the projective bundle theorem~\cite[Theorem 23.2]{MilEt} ($1/p\in\OO_X$), so~$\pi^*$ is again split injective on~$\RG(\mathcal G,-)$. Iterating up this tower of projective bundles filters the pullback of~$V$ into line quotients where the Whitney formula expresses both classes as the~$j$-th elementary symmetric polynomial in weight-one classes that match under Kummer reduction, which proves the first assertion via the commutative square before Lemma~\ref{lem:realizations}.

For~\eqref{eq:newton}, passing to the group completion of~$\coprod_N B\GL_N(F)$ sends~$g\in\GL_N(F)$ in component zero to~$(g,1)$ on~$(F^N,F^N)$, subtracting a trivial rank-$N$ bundle without altering positive Chern classes and, on passing to the direct limit in~$N$, inducing the homology equivalence to~$B\GL(F)^+$~\cite[IV, Theorem 4.9]{Weibel}. Hence pulling the Chern operation back along a sphere representing~$x\in K_{2j-1}(F)$ computes slant evaluation on~$\mathrm{Hur}\,x$. Let~$s_j$ denote the~$j$-th power sum of Chern roots. We write the additive character in weight~$j$ as~$a_j s_j$ ($a_0=1$). Then testing~$s_j$ on~$([\OO(1)]-1)\boxtimes[L]$ over~$\PP^1$ gives~$(t+c_1(L))^j-c_1(L)^j=jt\,c_1(L)^{j-1}$, so Bott stabilization yields~$ja_j=a_{j-1}$ and~$a_j=1/j!$~\cite[Proposition 6.2.2.1 and Lemma 6.2.3.2]{Riou}. On a sphere, all products of positive reduced classes vanish, so Newton's identity~$s_j=(-1)^{j-1}jc_j$ gives~\eqref{eq:newton}.

Finally, rationalizing the field comparison via the ring-spectrum equivalence between Beilinson and rational motivic cohomology~\cite[Corollary 16.1.7]{CD} over the perfect field~$F$, one has~$\Hom_{\mathrm{SH}(F)}(\mathrm{BGL},H\Q)=\Q$~\cite[Theorem 6.2.3.6, Definition 6.2.3.9 and Remark 6.2.3.10]{Riou}. Since both our character and the weight-zero projection of~\cite[(5.5)]{Sch} send~$1$ to~$1$ and use the same Bott suspension, they coincide in all weights, identifying Deligne realization with the Beilinson regulator by~\cite[Proposition 5.5 and Theorems 5.6(iii) and 5.7]{Sch} (or, after base change to~$\C$, by~\cite[Theorem 3.5]{BF}).
\end{proof}

We take~$\rho$ in~\eqref{eq:slant} to be the standard representation of~$H=\SL_m(F)$. Then each functional~$\lambda\in\Hom_\Z(\mathscr M_j,\Z)$ in an ordered dual~$\Z$-basis of~$\mathscr M_j$ ($j\in J$) defines a homomorphism~$H_{2j-1}(H,\Z)\xto{h_j}M^1_j(F)\onto \mathscr M_j\xto{\lambda}\Z$ (through which the real functionals of the next subsection also factor). Lifting these $r(m-1)$ homomorphisms, $r$ in each weight, to~$H^{2j-1}(H,\Z)$ via the universal coefficient sequence and evaluating their ordered cup product on~$c_G(K)$ produces the integer~$I_m$ of Definition~\ref{def:indices} up to orientation sign.

\begin{lem}\label{lem:tensor}
Evaluating the ordered cup product of integral lifts of the functionals~$\lambda h_j$ on~$c_G(K)$ is independent of the chosen lifts, multilinear, and alternating within each weight, and hence is represented by a tensor
\begin{equation*}
 Z_G(K)\in\bigotimes_{j\in J}\det_\Z \mathscr M_j\,;
\end{equation*}
moreover, the same evaluation modulo~$p^q$ is computed by any classes in~$H^{2j-1}(H,A_q)$ inducing the reduced functionals~$\lambda h_j\bmod p^q$ on~$H_{2j-1}(H,\Z)$.
\end{lem}
\begin{proof}
By naturality for $\Z\to\Q$, the ambiguity in an integral lift maps to $\Ext^1_\Z(H_{2j-2}(H,\Z),\Q)=0$, since $\Q$ is injective. A product containing such an ambiguity therefore evaluates on $c_G(K)$ to an integer with zero image in $\Q$. This proves independence. Multilinearity follows by adding lifts, and alternation follows in the same way from the vanishing of odd squares over $\Q$. For coefficients $A_q$, we first reduce any integral lift of $\lambda h_j$. The difference from the prescribed class in~$H^{2j-1}(H,A_q)$ lies in the universal-coefficient kernel. It lifts to the integral kernel by the coefficient sequence for multiplication by $p^q$, since $\Ext^2_\Z(H_{2j-2}(H,\Z),\Z)=0$. Adjusting each integral lift in this way and reducing the evaluation proves the assertion.
\end{proof}

\subsection{The real functionals~$\mathrm{reg}_{\tau,j}$}

\begin{notation}[The functionals~$\mathrm{reg}_{\tau,j}$]\label{not:real}
We set~$t_i=(2\pi\sqrt{-1})^i$,~$\mathrm{proj}_i(z)=(z+(-1)^i\bar z)/2$, and~$\mathrm{reg}_{\tau,j}(x)=r_{\tau,j}(x)/t_{j-1}$ at a complex embedding~$\tau$ (using~$\mathrm{proj}_{j-1}$ in the regulator).
\end{notation}
On~$\mathrm U(N)$, let~$\sigma c_j$ be the circle suspension of the integral topological Chern class obtained by integrating the Chern class of the bundle~$(1,k,v)\sim(0,k,kv)$ over~$[0,1]\times \mathrm U(N)\times\C^N$ along~$S^1$. We represent~$\sigma c_j$ by averaging over left and right translations. Inversion acts on bi-invariant $n$-forms by $(-1)^n$ and commutes with $d$, so these forms are closed. Averaging a primitive shows that an exact bi-invariant form vanishes, giving uniqueness.

Pulling this form back at the origin of~$\GL_N(\C)/\mathrm U(N)$ along~$A\mapsto 2\sqrt{-1}A$ for Hermitian~$A$ (where~$A$ is the velocity of~$\exp(tA)\mathrm U(N)$, corresponding to~$2A$ in positive Hermitian coordinates~$P=gg^*$) and translating defines an invariant form~$\xi_j$. Integrating~$\xi_j$ over the affine simplices
\begin{equation}\label{eq:simplex}
 P(u)=\sum_{i=0}^n u_i g_i g_i^*\,,\qquad u_i\ge0\,,\qquad\sum_i u_i=1\,,
\end{equation}
associated to homogeneous bar tuples~$(g_0,\ldots,g_n)$ defines a group cohomology class~$b(\xi_j)$, written~$b_\tau(\xi_j)$ after applying~$\tau$ (and normalized on~$\SL_m(\C)/\SU(m)$ via the homotopy~$(\det P)^{-t/m}P$ to~$(\det P)^{-1/m}P$).

\begin{prop}\label{prop:pi}
For the standard bundle, and by pullback for any representation~$\rho:\mathcal G\to\GL_N(F)$ of a discrete group, every~$z\in H_{2j-1}(\mathcal G,\Z)$ satisfies
\begin{equation}\label{eq:pi}
 \mathrm{reg}_{\tau,j}h_j(z)=\pm\pi\,\langle b_\tau(\xi_j),z\rangle\,,
\end{equation}
with a sign depending only on the weight-$j$ suspension and Chern class conventions.
\end{prop}
\begin{proof}
Both sides of~\eqref{eq:pi} are invariant under direct sum with trivial lines and vanish on block-sum Pontryagin products of positive-degree cycles in~$H_*(\GL(F),\Q)$: on the right,~$\sigma c_j$ (and hence its unique bi-invariant representative) is primitive under block sum because every positive Chern class of the glued bundle over~$S^1\times \mathrm U(N)$ contains the~$S^1$ factor. On the left, the Whitney formula on an exterior product of integral cycles of degrees~$n,n'>0$ produces terms of positive weights~$i,j-i$, each the image under cup product of an element of~$\varprojlim_q\big(H^{2i-n}(F,A_q(i))\otimes H^{2(j-i)-n'}(F,A_q(j-i))\big)$, whose degree sum is~$1$, so one factor either has negative degree or has degree zero in a positive weight~$h$. Here we set~$w_h=\len_{\Z_p}H^0(F,(\Q_p/\Z_p)(h))$ for every~$h\ge1$, so that~$w_1=v_p(|\mu(F)|)$. In degree zero the transition from~$q+w_h$ to~$q$ vanishes, since the invariants in~$A_{q+w_h}(h)$ are divisible by~$p^q$. Since~$H^1(U,\Z_p(j))\into H^1(F,\Z_p(j))$ is injective by inflation and~$\mathscr M_j$ embeds into its~$p$-adic completion by Lemma~\ref{lem:completion},~$h_j$ vanishes in~$\mathscr M_j$ on decomposable cycles. In the connected commutative and cocommutative Hopf algebra~$H_*(\GL(F),\Q)$ with convolution~$f*g=(\text{block sum})\circ(f\otimes g)\circ\Delta$, the polynomial series~$\Upsilon(t)=\sum_{a\ge0}\binom{t}{a}(\id-\eta\eps)^{*a}$ satisfies~$\Delta\Upsilon(t)=(\Upsilon(t)\otimes\Upsilon(t))\Delta$ for all~$t\in\Z_{\ge0}$ and hence identically, so~$\Upsilon'(0)x$, which is congruent to~$x$ modulo decomposables, is primitive for~$x$ of positive degree. By the rational Hurewicz theorem on the~$H$-space~$B\GL(F)^+$~\cite[IV, discussion before Theorem 1.17]{Weibel}, primitives coincide with the rational spherical image, which reduces~\eqref{eq:pi} to~$z=\mathrm{Hur}\,x$ for~$x\in K_{2j-1}(F)$.

By Burgos Gil's comparison~\cite[Theorem 10.9]{BG} with the conventions of~\cite[Definition 3.19, Lemma 3.20 and Theorem 3.21]{Tamme}, the Borel regulator~$r_{\mathrm{Bo}}$ in~$\R(j-1)$ equals twice the Beilinson regulator~$r_{\mathrm{Beil}}$ and is represented in absolute Lie algebra cohomology by
\begin{equation*}
 -2c_{\mathrm{Bo}}\,\mathrm{proj}_{j-1}T\,,\qquad
 c_{\mathrm{Bo}}=\frac{(j-1)!}{(2j-1)!}\,,\qquad T=\Tr((g^{-1}dg)^{2j-1})\,.
\end{equation*}
Write~$T_i=\pr_i^*T$ ($i=1,2$) for the pullback of~$T$ along the~$i$-th projection~$\pr_i:\mathrm U(N)^2\to \mathrm U(N)$. Under complexification~$Z\mapsto(Z,-Z^*)$,~$T$ maps to~$T_1$, and conjugation on the second factor introduces~$2j-1$ minus signs together with transpose reversal of sign~$(-1)^{(2j-1)(j-1)}=(-1)^{j-1}$ (total sign~$(-1)^j$). Hence~$-2c_{\mathrm{Bo}}\,\mathrm{proj}_{j-1}T$ is sent to the form~$-c_{\mathrm{Bo}}(T_1-T_2)$ on~$\mathrm U(N)^2$. Let~$\mu_{\mathrm U}:\mathrm U(N)^2\to\mathrm U(N)$ be the map~$(k_1,k_2)\mapsto k_1k_2^{-1}$, and let~$s_{\mathrm U}(k)=(k,1)$. The map~$\mu_{\mathrm U}$ identifies the quotient of~$\mathrm U(N)^2$ by the diagonal, which is the compact dual of~$\GL_N(\C)/\mathrm U(N)$, with~$\mathrm U(N)$. Under this identification, the map from relative to absolute Lie algebra cohomology is~$\mu_{\mathrm U}^*$. Since~$\mu_{\mathrm U}s_{\mathrm U}=\id$, the map~$s_{\mathrm U}^*$ is a left inverse of~$\mu_{\mathrm U}^*$. Hence applying~$s_{\mathrm U}^*$ to the image~$[-c_{\mathrm{Bo}}(T_1-T_2)]$ of the relative class recovers the relative class. Since~$s_{\mathrm U}^*T_1=T$ and~$s_{\mathrm U}^*T_2=0$, the relative class is~$[-c_{\mathrm{Bo}}T]$, and
\begin{equation*}
 \mu_{\mathrm U}^*[-c_{\mathrm{Bo}}T]=[-c_{\mathrm{Bo}}(T_1-T_2)]\,.
\end{equation*}
This is an equality of cohomology classes on~$\mathrm U(N)^2$, not of differential forms.

We equip the glued bundle over~$[0,1]\times \mathrm U(N)$ with the connection~$d_{\mathrm{dR}}+u\theta$ ($\theta=k^{-1}dk$ for~$k\in\mathrm U(N)$,~$u$ smooth from~$0$ to~$1$ and locally constant near~$0,1$) of curvature~$du\wedge\theta+(u^2-u)\theta^2$. Then integrating~$\frac{1}{j!}\Tr(\text{curv}^j)$ over~$S^1$ picks up~$j$ cyclically equivalent~$du$-terms of integral~$\frac{j}{j!}\int_0^1 (u^2-u)^{j-1}\,du=(-1)^{j-1}c_{\mathrm{Bo}}$. Because the glued bundle is trivial along~$\{0\}\times \mathrm U(N)$, pairwise products of its positive Chern classes vanish, so Newton's identity~$\sigma\ch_j=(-1)^{j-1}\sigma c_j/(j-1)!$ and the~$c_1$ normalization~\cite[Remark 2.20]{Tamme} show that~$-c_{\mathrm{Bo}}T$ represents~$\pm t_j\sigma c_j/(j-1)!$. Relative cochains are $\mathrm U(N)^2$-invariant forms on the quotient, that is, bi-invariant forms on~$\mathrm U(N)$, and they have zero differential. By the uniqueness shown above, the relative class is therefore represented by the bi-invariant form~$-c_{\mathrm{Bo}}T$ itself. Since the differential of~$\mu_{\mathrm U}$ sends~$(\sqrt{-1}A,-\sqrt{-1}A)$ to~$2\sqrt{-1}A$, pulling this representative back to~$A$ contributes~$(\sqrt{-1})^{-(2j-1)}t_j/t_{j-1}=\pm2\pi$.

Finally, passing to group cohomology as in~\cite[Proposition 3.18]{Tamme} by setting~$a_{\le0}=1$,~$a_{\le i}=a_1\cdots a_i$ on~$[a_1|\cdots|a_n]$ (corresponding to arrows~$a_i^{-1}$ in Section~\ref{sec:parcat}) and trivializing at vertex~$n$ via~$a_{\le n}^{-1}\cdot\sum_i u_i a_{\le i}a_{\le i}^*$ reproduces~\eqref{eq:simplex} by~$G$-invariance and yields
\begin{equation*}
 r_{\mathrm{Bo}}(x_\tau)=\pm\frac{2\pi t_{j-1}}{(j-1)!}
                       \langle b_\tau(\xi_j),\mathrm{Hur}\,x\rangle\,,
\end{equation*}
where~$x_\tau$ denotes~$\tau_*x\in K_{2j-1}(\C)$.
Combining this formula with~\eqref{eq:newton} and~$r_{\mathrm{Bo}}=2r_{\mathrm{Beil}}$ gives~$\mathrm{reg}_{\tau,j}h_j(\mathrm{Hur}\,x)=\frac{(-1)^{j-1}(j-1)!}{2t_{j-1}}r_{\mathrm{Bo}}(x_\tau)=\pm\pi\langle b_\tau(\xi_j),\mathrm{Hur}\,x\rangle$. This proves~\eqref{eq:pi}; the sum over a conjugate pair in~\eqref{eq:reg} contributes a further factor of~$2$.
\end{proof}

\subsection{Integrating the product on the relative class}

Returning to~$X$ from Section~\ref{sec:cycles}, we set~$\Omega=\bigwedge_{\tau,j}\xi_{j,\tau}$ by pulling the forms~$\xi_j$ back from the factors.

\begin{lem}\label{lem:geo}
With the product ordering in Definition~\ref{def:indices}, one has
\begin{equation}\label{eq:geometric}
 \left\langle\smile_{\tau,j}b_\tau(\xi_j),c_G(K)\right\rangle
       =\sum_{[g]}\int_{\Gamma_g\backslash X}\Omega\,.
\end{equation}
\end{lem}
\begin{proof}
Inductive barycentric coning in products of simplices constructs a chain homotopy between the geometric diagonal and the Alexander--Whitney sum of front- and back-face products, so evaluating closed forms along~\eqref{eq:simplex} carries wedge product to cup product and identifies~$\smile_{\tau,j}b_\tau(\xi_j)$ with~$b(\Omega)$. At a rational parabolic of block sizes~$n_1,\ldots,n_h$, we write the positive split central coordinate shared across complex places as~$(a_i\,1_{n_i})$ with~$\prod_i a_i^{n_i}=1$ and set~$x_i=a_{i+1}/a_i\ge0$ and~$d_i=n_1+\cdots+n_i$. Then conjugation on the~$(i,k)$ unipotent blocks gives
\begin{align*}
 \Omega
 &=\prod_{i<k}(a_k/a_i)^{2r n_i n_k}\,
      dn\wedge\bigwedge_{i<h}\frac{dx_i}{x_i}\wedge\eta\\
 &=dn\wedge\bigwedge_{i<h}x_i^{2r d_i(m-d_i)-1}dx_i\wedge\eta\,,
\end{align*}
where~$dn$ is a Haar form on the unipotent radical and~$\eta$ is a smooth top form on the remaining Levi symmetric space. Because every exponent~$2rd_i(m-d_i)-1$ is a positive integer,~$\Omega$ extends compatibly across all Borel--Serre corners to an~$H$-invariant smooth top form~$\bar\Omega$ vanishing on~$\partial M_\infty$.

We replace singular chains in the face resolution of Section~\ref{sec:cycles} by smooth singular chains~$C_*^{\mathrm{sm}}(M_{P_0})$ on closed faces~$M_{P_0}$ ($P_0<\cdots<P_s$). Then the cone of augmentation to~$C_*^{\mathrm{sm}}(M_\infty)$ maps quasi-isomorphically both to~$\mathscr S_F\otimes\R$ (by collar contractibility) and to~$C_*^{\mathrm{sm}}(M_\infty,\partial M_\infty)$ (by collared gluing of faces). Stokes' theorem makes~$(x,y)\mapsto\int_x\bar\Omega$ a cocycle on this cone pulling back along~$\varnothing$ to~$b(\Omega)$. On each torsion-free arithmetic quotient~$\Gamma_g\backslash M_\infty$, coinvariants of these free~$\R[\Gamma_g]$-complexes compute quotient chains, and multiplying~$\bar\Omega$ by compactly supported interior cutoffs~$0\le\chi_n\le1$ tending to~$1$ identifies evaluation on~$[\Gamma_g\backslash M_\infty,\partial]$ with~$\int_{\Gamma_g\backslash X}\Omega$ by the local degree formula and dominated convergence (since~$\bar\Omega$ vanishes on~$\partial M_\infty$). Summing via~\eqref{eq:empty} gives~\eqref{eq:geometric}.
\end{proof}

\subsection{Fixing the volume by the first column}\label{sec:firstcol}

We set~$U_h=\SU(h)$.

\begin{lem}\label{lem:suspchern}
For all~$m\ge1$ (taking the empty product to be~$1$ when~$m=1$), one has
\begin{equation}\label{eq:compact}
 \left|\int_{U_m}\bigwedge_{j=2}^m\sigma c_j\right|=1\,.
\end{equation}
\end{lem}
\begin{proof}
For~$h\ge2$, we choose a smooth function~$\lambda:[0,1]\to[0,1]$ increasing from~$0$ to~$1$, constant near the endpoints, and crossing~$1/2$ transversely at a single point~$t_0$. On the glued rank-$h$ bundle over~$S^1\times U_h$, the section~$(1-\lambda(t))ke_1+\lambda(t)e_1$ ($k\in U_h$) vanishes precisely where~$t=t_0$ and~$ke_1=-e_1$. The differential in~$k$ spans the tangent hyperplane to~$S^{2h-1}$ at~$-e_1$, since~$k\mapsto ke_1$ is a submersion. The derivative in~$t$ is~$2\lambda'(t_0)e_1\ne0$, which gives transversality. Since~$c_h$ is the oriented Euler class, its circle suspension~$\sigma c_h$ is Poincar\'e dual up to sign to one fiber of~$U_h\to S^{2h-1}$ with multiplicity~$1$, so capping with~$\sigma c_h$ restricts integration from~$U_h$ to a translated copy of~$U_{h-1}$. Translation is homotopic to the identity, and the standard representation restricts to a trivial line plus the standard representation of~$U_{h-1}$. The remaining classes therefore pull back to their rank-$(h-1)$ counterparts, and induction from~$U_1$ yields~\eqref{eq:compact}.
\end{proof}

\phantomsection\label{def:measures}We set~$G_h=\SL_h$ and~$D=m^2-1$, and we fix local measures recursively by choosing the integral top invariant differential~$\omega_h$ on~$G_h$ ($\omega_1=1$) determined at the identity by the integral Lie-lattice coordinates
\begin{equation*}
 \begin{pmatrix}a&z\\ x&M-aE_{11}\end{pmatrix},\qquad
 M\in\mathfrak{sl}_{h-1}\,,
\end{equation*}
taken in the order~$(a,x,z,M)$ using~$\omega_{h-1}$ on~$M$ (bi-invariant because the adjoint determinant is~$1$). At a finite place~$v$, we give~$\OO_v$ additive mass~$1$. At a complex place, we normalize~$|\omega_h|_\C$ using twice Lebesgue measure on each complex coordinate, let~$du_h$ be the ordinary absolute value of~$\omega_h$ on a real tangent basis of~$U_h$, and set~$\Xi_h=\int_{U_h}du_h$.

\begin{lem}\label{lem:firstcolumn}
For~$G_m=\SL_m$ equipped with these local measures, one has
\[
 \Xi_m=\prod_{h=2}^m\big((2\pi)^h/(h-1)!\big)\,;
\]
the local volume at a finite place~$v$ is
\begin{equation}\label{eq:finvolume}
 \vol_{|\omega_m|_v}G_m(\OO_v)=\prod_{h=2}^m(1-(Nv)^{-h})\,,
\end{equation}
and at a complex place, with~$\Omega_m=\bigwedge_{j=2}^m\xi_j$ and the probability Haar measure~$dk=du_m/\Xi_m$ on~$U_m$, one has
\begin{equation}\label{eq:cvolume}
 |\omega_m|_\C=\Xi_m^2|\Omega_m|\,dk\,.
\end{equation}
\end{lem}
\begin{proof}
Because~$\operatorname{Stab}_{G_h}(e_1)$ is the semidirect product of the additive group of row vectors of length~$h-1$ with~$G_{h-1}$ acting with determinant~$1$, the tangent decomposition above identifies the quotient measure on the first-column orbit with~$h$-coordinate additive measure. At a finite place~$v$, primitive columns in~$\OO_v^h$ admit integral sections over the opens where some entry is a unit and have total additive measure~$1-(Nv)^{-h}$. Since the row coordinates have measure~$1$, each fiber has measure~$\vol G_{h-1}(\OO_v)$, which gives~\eqref{eq:finvolume} by induction from~$G_1$. At a complex place, skew-adjointness sets~$a=\sqrt{-1}\,t$ and~$z=-\bar x^{\top}$, each coordinate of~$x$ contributing a factor~$2$ from~$dx\wedge d\bar x$, so integrating over~$S^{2h-1}$ gives~$\Xi_h/\Xi_{h-1}=2^{h-1}\cdot 2\pi^h/(h-1)!$ and hence~$\Xi_m=\prod_{h=2}^m(2\pi)^h/(h-1)!$. On real bases~$A,B$ of~$\mathfrak{su}_m$, squared-determinant normalization gives~$|\omega_m|_\C(A,\sqrt{-1}B)=2^D du_m(A)du_m(B)$, and Lemma~\ref{lem:suspchern} and the pullback~$A\mapsto 2\sqrt{-1}A$ give~$|\Omega_m|(\sqrt{-1}B)=2^D du_m(B)/\Xi_m$, yielding~\eqref{eq:cvolume}.
\end{proof}

\subsection{The adelic integral}

To track the discriminant and level factors under our local normalizations, we record the classical inductive calculation of the Tamagawa number of~$G_h=\SL_h$~\cite[Chapter 4, \S5.6, (143)]{Igusa}. We set~$\Delta_F=|\operatorname{disc}F|$ and define
\begin{equation}\label{eq:measures}
 dx=\Delta_F^{-1/2}\prod_v dx_v\,,\qquad
 dg_h=\Delta_F^{-(h^2-1)/2}\prod_v|\omega_h|_v\,,\qquad
 t'_h=\vol_{dg_h}(G_h(F)\backslash G_h(\A_F))\,.
\end{equation}

\begin{lem}\label{lem:adelic}
For~$G_h=\SL_h$ equipped with the adelic measure~$dg_h$ of~\eqref{eq:measures} and the local measures of Section~\ref{sec:firstcol}, one has~$t'_h=1$ for every~$h\ge1$.
\end{lem}
\begin{proof}
We argue by induction on~$h$. Since~$G_1$ is trivial, we have~$t'_1=1$. We may therefore assume~$h\ge2$ and~$t'_{h-1}=1$. Our complex measure gives~$\OO_F$ covolume~$\sqrt{\Delta_F}$ at infinity, so~$\vol_{dx}(F\backslash\A_F)=1$. Unfolding over the single~$G_h(F)$-orbit~$F^h\sm\{0\}$ gives, for any nonnegative~$\Phi$ on~$\A_F^h$,
\begin{equation}\label{eq:unfold}
 \int_{G_h(F)\backslash G_h(\A_F)}\Theta_\Phi(g)\,dg_h
   =t'_{h-1}\int_{\A_F^h}\Phi\,dx^h\,,\qquad
 \Theta_\Phi(g)=\sum_{x\in F^h\sm\{0\}}\Phi(g^{-1}x)\,,
\end{equation}
because the stabilizer quotient has volume~$t'_{h-1}$, its codimension~$h$ matches~$\Delta_F^{-h/2}$ in~$dx^h$, and vectors primitive at almost all finite places have full additive measure in~$\A_F^h$ by~$\sum_{v\nmid\infty}(Nv)^{-h}<\infty$.

Choosing a nonnegative smooth compactly supported~$\phi$ on~$(\A_{F,\infty}^h)\sm\{0\}$ ($\A_{F,\infty}=\prod_{v\mid\infty}F_v$) of positive integral and taking the trace-pairing Fourier transform with character~$\exp(-2\pi\sqrt{-1}\,\cdot)$ (for which twice Lebesgue measure on~$\C$ is self-dual since the trace matrix is~$\diag(2,-2)$), we set
\begin{equation*}
 \Phi=\phi\,\one_{\widehat{\OO}_F^{\,h}}\,,\qquad
 \Psi=\Delta_F^{-h/2}\widehat\phi\,\one_{(\widehat{\mathfrak d^{-1}})^h}\,,
\end{equation*}
where~$\mathfrak d^{-1}$ is the inverse different and hats denote finite-adelic completions. Because~$g_\infty^{-1}(F^h\cap g_f\widehat{\OO}_F^{\,h})$ has covolume~$\Delta_F^{h/2}$ with trace-dual lattice corresponding to~$(g^{-1})^{\top}$ and~$\mathfrak d^{-1}$, Poisson summation gives~$\Phi(0)+\Theta_\Phi(g)=\Psi(0)+\Theta_\Psi((g^{-1})^{\top})$, with~$\int\Phi\,dx^h=\Psi(0)>0$ and~$\int\Psi\,dx^h=\Phi(0)=0$. Since~$g\mapsto(g^{-1})^{\top}$ preserves~$dg_h$ and~$|\Theta_\Psi|\le\Theta_{|\Psi|}$,~\eqref{eq:unfold} for~$\Phi$ and~$|\Psi|$ gives~$L^1$-integrability of both theta sums, and then~\eqref{eq:unfold} also holds for~$\Psi$. Hence the nonzero constant difference~$\Psi(0)-\Phi(0)$ of the theta sums forces~$t'_h<\infty$ and~$(\Phi(0)-\Psi(0))t'_h=(\Phi(0)-\Psi(0))t'_{h-1}$, whence~$t'_h=t'_{h-1}=1$.
\end{proof}

\begin{theorem}[The archimedean evaluation of~$I_m$]\label{thm:closed}
Let~$F$ be totally imaginary and~$m\ge2$, set~$K_f=\prod_{v\nmid\infty}\SL_m(\OO_v)$, and let~$K\subset K_f$ be the first principal congruence subgroup at a prime~$u$ of residue characteristic exceeding~$m[F:\Q]+1$. The integer~$I_m$ representing~$Z_G(K)$ in the integral bases of Definition~\ref{def:indices} satisfies
\[
 |I_m|=[K_f:K]\prod_{j=2}^m
       \frac{|\zeta_F^*(1-j)|}{R_j(F)}\,;
\]
if~$u$ also satisfies the cyclotomic conditions of Lemma~\ref{lem:levelorder}, then~$v_p[K_f:K]=\sum_{j=2}^m w_j$.
\end{theorem}
\begin{proof}
Decomposing~$t'_m=1$ of Lemma~\ref{lem:adelic} over double cosets~$[g]\in H\backslash G(\A_{F,f})/K$ and compact maximal subgroups at infinity via~\eqref{eq:finvolume}--\eqref{eq:cvolume} (with trivial finite stabilizers and matching orientations) gives
\begin{equation*}
 1=\frac{\Delta_F^{-D/2}\Xi_m^{2r}}{[K_f:K]}
        \prod_{j=2}^m\zeta_F(j)^{-1}
        \left|\sum_{[g]}\int_{\Gamma_g\backslash X}\Omega\right|\,.
\end{equation*}
From the functional equation of~$\Delta_F^{s/2}(2(2\pi)^{-s}\Gamma(s))^r\zeta_F(s)$, the leading coefficient at~$s=1-j$ is
\begin{equation*}
 |\zeta_F^*(1-j)|=\Delta_F^{j-1/2}\zeta_F(j)
             \left(2\pi\left(\frac{(j-1)!}{(2\pi)^j}\right)^2\right)^r\,,
\end{equation*}
whose discriminant powers match~$D=\sum_{j=2}^m(2j-1)$. Meanwhile, changing from the integral dual bases of~$\mathscr M_j$ to the functionals~$2\mathrm{reg}_{\tau,j}$ of~\eqref{eq:reg} multiplies~$|I_m|$ by~$\prod_{j=2}^m R_j$ by Lemma~\ref{lem:tensor}, so Proposition~\ref{prop:pi} and Lemma~\ref{lem:geo} yield
\begin{equation}\label{eq:closed-volume}
 |I_m|\prod_{j=2}^m R_j
  =(2\pi)^{r(m-1)}\left|\sum_{[g]}\int_{\Gamma_g\backslash X}\Omega\right|
  =[K_f:K]\prod_{j=2}^m|\zeta_F^*(1-j)|\,.
\end{equation}
Dividing by~$\prod_{j=2}^m R_j$ and using~\eqref{eq:q} gives the formula for~$|I_m|$, and Lemma~\ref{lem:levelorder} gives~$v_p[K_f:K]$.
\end{proof}

%% file: lichtenbaum/sections/flags.tex
\section{Local classes from flags with determinant frames}\label{sec:flags}

At each finite place~$s\nmid p$, we construct the class~$\mathscr Y_s(X,Y)$ of Definition~\ref{def:localpoly} so that its two endpoints play complementary roles; this class enters the Chern pairing (Notation~\ref{def:ordinary}) at~$s$. At~$(X,Y)=(1,0)$, we replace the~$X^l$-coefficient by the sum of all type-zero vertices to restore the level~$G(\OO_s)$ at~$s$ (Lemma~\ref{lem:changelevel}). At~$(X,Y)=(0,1)$, we retain the cochain built from determinant frames so that it can be evaluated on rational flags and restricted along partial flags on individual chambers.

\begin{setup}[The local logarithm]\label{hyp:log}
For~$m\ge2$, set~$q=Ns$ and~$A=A_{Q_1}$, and let~$\buildings_s$ be the affine building of~$\SL_m(F_s)$. Let~$\alpha$ be the normalized valuation on~$F_s^\times$, and choose a homomorphism~$M:F_s^\times\to A_{Q_2}$ surjective on~$\OO_s^\times$. Assume that~$q$ is odd (as may be arranged when selecting~$s$) and that
\begin{equation}\label{eq:height}
 Q_2\ge Q_1+\lfloor\log_p l\rfloor\,,\qquad v_p(q-1)\ge Q_2+Q_1
\end{equation}
hold, and fix a uniformizer~$\varpi\in F_s^\times$ satisfying~$M(\varpi)=0$.
\end{setup}

Because principal units form a pro-(residue-characteristic) group of order prime to~$p$,~$M|_{\OO_s^\times}$ factors through~$k_s^\times$ and kills~$-1$ both for odd~$p$ and (since~$2^{Q_2}\mid(q-1)/2$) for~$p=2$.

\begin{defn}[Determinant frames and framed flags]\label{def:frames}
In Setup~\ref{hyp:log}, we fix either of the finite-target homomorphisms
\begin{equation*}
 \eta=(\alpha\bmod p^{Q_2},M),\quad D=A_{Q_2}^2\,,\qquad\text{or}\qquad
 \eta=M,\quad D=A_{Q_2}\,.
\end{equation*}
For a proper nonzero subspace~$W\subset F_s^m$, a nonzero vector of~$\det W$ modulo multiplication by~$\ker\eta$ is called a frame on~$W$, and the frames on~$W$ form a~$D$-torsor. A flag of proper nonzero subspaces equipped with a frame on each step is called a framed flag; its face maps forget a single subspace and its frame.
\end{defn}

\subsection{A polynomial on the flags of a finite set}

\begin{notation}[Chamber coordinates]\label{not:chamber}
We first consider the simplicial complex of nonempty proper subsets~$I\subset\{1,\ldots,m\}$ carrying a label in~$D$ at each vertex, ordered by inclusion with the empty simplex in degree~$0$, so that maximal simplices have degree~$l=m-1$ and correspond to pairs~$(\sigma,\mathbf d)$ of a permutation~$\sigma\in\mathfrak S_m$ and labels~$\mathbf d=((d'_k,d''_k))_{1\le k<m}$ on the successive initial segments of~$\sigma$. Choosing integer lifts of~$D=A_{Q_2}^2$ and introducing variables~$X,Y,t,z_1,\ldots,z_m$, set
\begin{align*}
 Z_i(u)&=1+tuz_i\,,&
 \Delta(z)&=\prod_{i<j}(z_i-z_j)\,,&
 z^\rho&=z_1^{m-1}z_2^{m-2}\cdots z_{m-1}\,,\\
 \Delta_\sigma&=\prod_{a+1<c}(z_{\sigma_a}-z_{\sigma_c})\,.
\end{align*}
\end{notation}

\begin{defn}[The chamber polynomial]\label{def:chamberpoly}
Writing~$(i,j)=(\sigma_k,\sigma_{k+1})$ in the~$k$-th factor and expanding negative powers at~$t=0$, define
\begin{align}
 B_{\sigma,\mathbf d}&=\prod_{k=1}^l Z_i(X+Y)
       \left(\frac{Z_i(X)}{Z_j(X)}\right)^{d'_k}
       \left(\frac{Z_i(Y)}{Z_j(Y)}\right)^{d''_k}\,,\nonumber\\
 \mathscr V_m(\sigma,\mathbf d)&=[t^l z^\rho]\,\Delta_\sigma B_{\sigma,\mathbf d}\,,\label{eq:Cmark}
\end{align}
which is a homogeneous polynomial of degree~$l$ in~$(X,Y)$ over~$\Z$ (equal to~$1$ when~$m=1$). We denote its specialization at~$(X,Y)=(0,1)$ by~$\mathscr V_m^M$. This specialization depends only on~$(d''_k)$ and defines a cochain on single-label flags.
\end{defn}

\begin{lem}\label{lem:vander}
Modulo~$p^{Q_1}$, the cochain~\eqref{eq:Cmark} is independent of the integer lifts of~$\mathbf d$, its top cohomology class transforms by~$\operatorname{sgn}$ under~$\mathfrak S_m$ and is invariant under label translations
\begin{equation}\label{eq:framechange}
 d_I\longmapsto d_I+\sum_{i\in I}\beta_i\,,\qquad
 \beta_i\in D\,,\quad\sum_i \beta_i=0\,,
\end{equation}
and the difference operators~$\delta_k$ adding~$(u'_k,u''_k)$ to the~$k$-th label minus the original value satisfy
\begin{equation}\label{eq:fulldiff}
 \delta_1\cdots\delta_l \mathscr V_m(\sigma,\mathbf d)=
           \operatorname{sgn}(\sigma)\prod_{k=1}^l(Xu'_k+Yu''_k)\,.
\end{equation}
\end{lem}
\begin{proof}
Since~$v_p\binom{p^{Q_2}}{i}\ge Q_2-v_p(i)\ge Q_1$ for~$1\le i\le l$ by~\eqref{eq:height}, raising any series with constant term~$1$ to the~$p^{Q_2}$-th power yields~$1$ modulo~$(p^{Q_1},t^{l+1})$, giving lift-independence. For any top cycle~$c=(c_{\sigma,\mathbf d})$ over~$A$, specializing~$z_i=z_j$ in~$\sum_{\sigma,\mathbf d}c_{\sigma,\mathbf d}\Delta_\sigma B_{\sigma,\mathbf d}$ kills terms where~$i,j$ are nonadjacent via~$\Delta_\sigma$, but adjacent occurrences are symmetric in~$i,j$, independent of the intervening label, and cancel by~$\partial c=0$. Successive division by~$z_i-z_j$ over~$A$ (each remaining difference staying a non-zero-divisor on subsequent diagonals), together with the homogeneous~$z$-degree~$\deg\Delta-l+h$ at~$t^h$ and~$[z^\rho]\Delta=1$, gives
\begin{equation}\label{eq:vander}
 \sum_{\sigma,\mathbf d}c_{\sigma,\mathbf d}\Delta_\sigma B_{\sigma,\mathbf d}
          =\Delta(z)\,t^l \mathscr V_m(c)\pmod {t^{l+1}}\,.
\end{equation}
Permuting letters transforms~$\Delta(z)$ by~$\operatorname{sgn}$. Lifting~$\beta_i$ in~\eqref{eq:framechange} to integer tuples of sum zero multiplies every~$B_{\sigma,\mathbf d}$ by the same series of constant term~$1$, leaving~$\mathscr V_m(c)$ unchanged on all top cycles and hence in top cohomology by self-injectivity of~$A$. Finally, applying~$\delta_k$ to the~$k$-th factor contributes the leading term~$t(z_i-z_j)(Xu'_k+Yu''_k)$, so~$\delta_1\cdots\delta_l$ supplies all~$l$ adjacent factors missing from~$\Delta_\sigma$ to form~$\operatorname{sgn}(\sigma)\Delta(z)$ and yields~\eqref{eq:fulldiff}.
\end{proof}

\begin{lem}\label{lem:blockdiff}
Given an ordered partition of~$\{1,\ldots,m\}$ into internally ordered blocks~$E_1,\ldots,E_h$ of sizes~$n_1,\ldots,n_h$ and single-label top cycles~$c_i$ on each~$E_i$, concatenating the~$c_i$ in block order (adjoining~$E_1\cup\cdots\cup E_{i-1}$ to every subset in~$E_i$ without altering its label) and inserting the label difference~$[0]-[-1]$ at each step~$E_1\cup\cdots\cup E_i$ ($1\le i<h$) between blocks produces a top cycle~$c$ satisfying
\begin{equation}\label{eq:blockdiff}
 \mathscr V_m^M(c)=\operatorname{sgn}(E_1,\ldots,E_h)\prod_{i=1}^h\mathscr V_{n_i}^M(c_i)\,,
\end{equation}
where~$\operatorname{sgn}(E_1,\ldots,E_h)$ is the sign of the concatenated list of letters; in particular,~$\mathscr V_m^M$ takes the value~$1$ on the alternating sum of all full flags with zero labels.
\end{lem}
\begin{proof}
Deleting a step inside a block produces~$\partial c_i=0$, and deleting a step between blocks augments~$[0]-[-1]$ to~$0$; hence~$c$ is a cycle. Setting~$Z_i=1+tz_i$ and dividing~\eqref{eq:vander} at~$(0,1)$ by~$t^l\Delta(z)$ expresses~$\mathscr V_m^M(c)$ as the constant term in~$t$ of the regular series
\begin{equation}\label{eq:laurent}
 \sum_{\sigma,\mathbf d}c_{\sigma,\mathbf d}\operatorname{sgn}(\sigma)
       \prod_{k=1}^l \frac{(Z_i/Z_j)^{d''_k}}{1-Z_j/Z_i}\,;
\end{equation}
at each such step,~$([0]-[-1])$ turns the numerator into~$1-(Z_i/Z_j)^{-1}=1-Z_j/Z_i$, canceling the denominator and factoring~\eqref{eq:laurent} into the block sums to give~\eqref{eq:blockdiff}. Specializing~$z_m=0$ in the~$t^l$-coefficient of~\eqref{eq:vander} for zero labels retains only permutations ending in~$m$ and factors out~$\prod_{i<m}z_i$ on both sides, giving~$1$ by induction from~$m=1$.
\end{proof}

\subsection{The flag cochain complex}\label{sec:flagcoh}

\begin{notation}[Flag and building complexes]\label{not:flagchains}
Let~$E_\eta^i$ ($i\ge1$) be the~$A$-module of locally constant~$A$-valued functions on framed flags of~$i$ proper subspaces in~$F_s^m$ (for the local-field topology on finite frame covers), with~$E_\eta^0=A$ at the empty flag and alternating deletion pullback as coboundary. With cohomological indexing,~$B_s=C_c^\bullet(\buildings_s,A)$ sits in degrees~$0,\ldots,l$ and~$C_s=\Hom_A(B_s,A)$ is the complex of locally finite chains in degrees~$-l,\ldots,0$. Group cohomology of~$H_s=\SL_m(F_s)$ (or of matrices in~$\GL_m(F_s)$ with~$M(\det)=0$ when~$\eta=M$) is taken for the discrete topology on~$H_s$, but continuity of flag maps such as the sections of Section~\ref{sec:moving} uses the~$F_s$-analytic topology. Following~\eqref{or:chains}, a~$t$-chain~$u$ pairs against a~$t$-cochain~$f$ (with standard alternating coboundaries on~$E_\eta$ and~$B_s$) via
\begin{equation}\label{eq:evalsign}
 u\otimes f\longmapsto s_t f(u)\,,\qquad
 s_t=(-1)^{t(t-1)/2}\,,
\end{equation}
since~$s_{t-1}+(-1)^t s_t=0$, matching the dual-complex convention of Section~\ref{sec:euler} and agreeing with ordinary evaluation at~$t=0$.
\end{notation}

\begin{lem}\label{lem:flagcoh}
The cohomology of~$E_\eta$ is concentrated in degree~$l$, and for any discrete group~$\mathcal G$ acting through~$H_s$ there is a canonical isomorphism
\begin{equation}\label{eq:chambergroup}
 H^0(\mathcal G,\Hom_A(B_s,E_\eta))\cong
 Z_l^{\lf}(\buildings_s,H^l(E_\eta))^{\mathcal G}\,,
\end{equation}
where~$Z_l^{\lf}$ denotes locally finite top cycles and~$H^0(\mathcal G,-)$ is group hypercohomology.
\end{lem}
\begin{proof}
Without frames, fixing a reference full flag and filtering by functions supported in the open union of Bruhat cells of dimension~$\ge i$ gives a subcomplex filtration (since forgetting flag steps never increases Bruhat dimension) whose~$i$-th graded piece is the direct sum of~$C_c^\infty$ on closed dimension-$i$ Bruhat strata. If a stratum across retained dimensions~$J\subseteq\{1,\ldots,l\}$ is represented by the permutation~$w$ increasing on~$J$-intervals, then upper unitriangular elimination parametrizes the cell by inversions of~$w$; forgetting a flag step preserves dimension precisely when~$w$ loses no inversion, identifying all copies across~$\mathrm{Des}(w)\subseteq J\subseteq\{1,\ldots,l\}$ ($\mathrm{Des}(w)=\{i:w(i)>w(i+1)\}$) with the differential inserting missing indices~$j$ with sign~$(-1)^{|\{i\in J:i<j\}|}$. Whenever~$w$ has a non-descent~$j_0$, deleting~$j_0$ with the same sign contracts that~$w$-summand, leaving only the longest element in degree~$l$.

With frames restored, choosing local frame origins over finite clopen partitions of each Grassmannian splits label functions into constants plus functions vanishing at the origin. Because deletion pullbacks insert the constant~$1$ on new steps, the subset~$I$ of origin-vanishing steps is preserved by the differential. Over clopen adapted-basis charts on~$I$-flags, refinements decompose topologically into products of flags in the successive subquotients, so locally constant functions decompose as finite sums of tensor products of the unframed interval complexes shifted by~$|I|$. Contracting any factor other than top degree leaves cohomology concentrated in degree~$|I|+\sum(\dim(\text{subquotient})-1)=l$, and passing to the filtered colimit over partitions proves concentration in degree~$l$. Because~$B_s$ is bounded and termwise free over~$A$, the~$H_s$-equivariant projection~$E_\eta\to H^l(E_\eta)[-l]$ remains a quasi-isomorphism under~$\Hom_A(B_s,-)$ and under the~$\mathcal G$-bar resolution. The only term in total degree zero is the chamber term in group degree zero. Its cocycles are precisely the elements killed by both the group coboundary and~$\partial^{\lf}$, giving~\eqref{eq:chambergroup}. Under this isomorphism, the cycle corresponding to a class represented after projection by~$f:B_s^l\to H^l(E_\eta)$ has coefficient~$f(\one_\sigma)$ at each chamber~$\sigma$ oriented in type order, where~$\one_\sigma$ is the characteristic cochain of~$\sigma$.
\end{proof}

\subsection{From a chamber to a flag}

Representing an oriented chamber of~$\buildings_s$ in cyclic type order starting at type~$0$ by a periodic lattice chain
\begin{equation}\label{eq:chain}
 L_0\supset L_1\supset\cdots
   \supset L_m=\varpi L_0
\end{equation}
with~$\det L_0=\OO_s$, we choose bases of the residue lines~$L_{i-1}/L_i$ whose exterior product~$\omega$ satisfies~$\eta(\omega/\omega_{\mathrm{std}})=0$ for the standard volume~$\omega_{\mathrm{std}}$. For any subspace~$W\subset F_s^m$ of dimension~$k$, the saturated intersection~$W\cap L_0$ has one-dimensional graded pieces along a~$k$-element subset~$I\subset\{1,\ldots,m\}$, and lifting the chosen residue bases in~$I$ in increasing order determines a determinant generator~$e_W$ of~$W\cap L_0$ up to~$\pm(1+\varpi\OO_s)\subset\ker\eta$. To any frame~$\omega_W$ in the sense of Definition~\ref{def:frames}, we assign the relative label~$d_k=\eta(\omega_W/e_W)\in D$. Because~$W\subset W'$ induces nested position sets without disturbing other labels and the assignment is locally constant on adapted-basis charts, pulling back~\eqref{eq:Cmark} produces a top cochain in~$E_\eta^l$ whose class in~$H^l(E_\eta)$ is independent of the residue bases by~\eqref{eq:framechange} and Lemma~\ref{lem:vander}. We denote the resulting chamber values by~$\mathcal Y_\eta(X,Y)$ for two labels and by~$\mathcal Y_M$ for one label.

\begin{prop}\label{prop:chamber}
In Setup~\ref{hyp:log}, choose for each oriented chamber~\eqref{eq:chain} residue bases whose exterior product~$\omega$ satisfies~$\eta(\omega/\omega_{\mathrm{std}})=0$, and evaluate the polynomial~\eqref{eq:Cmark} on the successive positions of a full flag together with the relative labels~$\eta(\omega_W/e_W)$ of frames~$\omega_W$ in Definition~\ref{def:frames}. For~$H_s=\SL_m(F_s)$ acting on~$\buildings_s$ and on framed flags, these chamber values define an invariant cycle and hence a class
\begin{equation*}
 \mathcal Y_\eta(X,Y)\in H^0(H_s,\Hom_A(B_s,E_\eta))[X,Y]
\end{equation*}
for two labels and~$\mathcal Y_M$ for one label, whose specialization~$\mathcal Y_\eta(0,1)$ is the pullback of~$\mathcal Y_M$ along the map forgetting the valuation coordinate.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:flagcoh}, we have only to verify cancellation across every codimension-one wall. When the wall retains type~$0$, two adjacent residue lines coalesce into a~$k_s$-plane with area-normalized basis~$(a,b)$, whose~$q+1$ lines~$\ell$ are spanned by~$v_\infty=a$ and~$v_x=b+xa$ ($x\in k_s$) with area-determined quotient bases. We compare all~$q+1$ chamber refinements via a common reference map to labeled subsets (using~$v_{D'}$ whenever a flag step meets the plane in a line~$D'$, compatibly with deletions). The unique line~$D'$ occurring in a full flag experiences no position swap at~$\ell=D'$, but at every~$\ell\ne D'$ the two adjacent positions swap and the label shifts by~$\eta(\det(v_\ell,v_{D'}))$. If~$D'=\infty$, all~$q\equiv1\pmod{p^{Q_1}}$ shifts vanish. If~$D'=y\in k_s$, then~$\ell=\infty$ gives shift~$0$ and~$x-y\in k_s^\times$ hits each value of~$M$ equally often~$(q-1)/p^{Q_2}\equiv0\pmod{p^{Q_1}}$ times with zero valuation shift. Thus the wall sum equals the pullback of~$\mathscr V_m+\sigma_0^*\mathscr V_m$ (up to common incidence sign) for the adjacent transposition~$\sigma_0$, which vanishes in~$H^l(E_\eta)$ by Lemma~\ref{lem:vander}.

When the wall omits type~$0$, we reindex from~$L_1$ in order~$2,\ldots,m,1$ with the last residue basis scaled by~$\varpi$; since~$[W\cap L_0:W\cap L_1]$ equals~$q$ or~$1$ according as position~$1$ occurs or not, the old label is recovered by~$T_1$ adding~$\eta(\varpi)$ on subsets containing~$1$. Let~$T_m$ add~$\eta(\varpi)$ on subsets containing~$m$, and let~$\sigma_0=(m,1)$. Repeating the residue-plane sum on positions~$(m,1)$ leaves~$T_1^*\mathscr V_m+\sigma_0^*T_1^*\mathscr V_m=T_1^*\mathscr V_m+T_m^*\sigma_0^*\mathscr V_m$, which vanishes in~$H^l(E_\eta)$ because~$T_1T_m^{-1}$ is of the form~\eqref{eq:framechange} and~$\sigma_0^*$ acts by~$-1$; specialization at~$(0,1)$ holds already on cochains by~\eqref{eq:Cmark}.
\end{proof}

\begin{lem}\label{lem:shiftchamber}
The class~$\mathcal Y_M$ of Proposition~\ref{prop:chamber} is invariant under any linear automorphism~$g\in\GL_m(F_s)$ whose determinant, measured against the standard volume, satisfies~$M(\det g)=0$.
\end{lem}
\begin{proof}
Setting~$a=\alpha(\det g)$ and reindexing the transformed chain from~$gL_{-a}$ restores the unit determinant ideal, cyclically rotates the residue lines by~$a$ up to powers of~$\varpi$, and preserves the~$M$-label of the exterior product because~$M(\varpi)=M(\det g)=0$. Since~$W\cap L_{i+m}=\varpi(W\cap L_i)$, every subspace~$W$ undergoes the same cyclic rotation of positions with unchanged~$M$-label, and the rotation sign on~$H^l(E_\eta)$ for~$\eta=M$ in Lemma~\ref{lem:vander} cancels the cyclic orientation sign on the chamber, giving invariance via~\eqref{eq:chambergroup}.
\end{proof}

\subsection{Restriction along the full flag variety}\label{sec:moving}

\begin{notation}[Flags and apartment coordinates]\label{not:apartment}
Throughout this subsection, we take~$H_s=\SL_m(F_s)$. For a profinite space~$\Sigma$, we denote the locally constant functions from~$\Sigma$ into a discrete group by~$C_{\loc}(\Sigma,-)$ (applied termwise to complexes). Let~$\mathcal F$ be the~$F_s$-points of the full flag variety of~$F_s^m$, set~$\mathcal L=C_{\loc}(\mathcal F,A)$, let~$P\subset H_s$ be the upper triangular Borel subgroup with unipotent radical~$R_{\mathrm u}(P)$, and choose a continuous section~$\wt u:\mathcal F\to H_s$ of~$H_s\to H_s/P$ via local bases on a clopen partition. For any discrete group~$\mathcal G\to H_s$, let~$t_i(g,x)$ be the~$i$-th diagonal entry of~$\wt u(x)^{-1}g\wt u(g^{-1}x)\in P$, and set~$\wt a_i(g,x)=\alpha(t_i(g,x))\in\Z$,~$a_i=\wt a_i\bmod p^{Q_1}$, and~$b_i=M(t_i)\bmod p^{Q_1}$; triangularity makes~$\wt a_i,a_i,b_i$ one-cocycles for~$(gf)(x)=f(g^{-1}x)$ with~$\sum_{i=1}^m\wt a_i=0$ and~$\sum_{i=1}^m b_i=0$. Let~$\mathcal A$ be the standard apartment, identified with the hyperplane~$\sum_i\kappa_i=0$ in~$\R^m$. The vertex represented by~$\bigoplus_{i=1}^m\varpi^{n_i}\OO_s$ in the standard coordinates of~$F_s^m$, with~$n_i\in\Z$, has coordinates~$\kappa_i=n_i-\frac1m\sum_{j=1}^m n_j$.
\end{notation}
Thus the differences~$\kappa_i-\kappa_j$ are integral at every vertex, and the vertices with integral coordinates are precisely those of type zero. We first record a simultaneous splitting of a flag and a lattice chain over any nonarchimedean local field.

\begin{lem}\label{lem:flagchain}
Let~$E$ be a nonarchimedean local field with valuation ring~$\OO_E$ and uniformizer~$\varpi_0$. For any subspace flag~$0=W_0\subset W_1\subset\cdots\subset W_d=E^m$ and any periodic lattice chain~$L_0\supset L_1\supset\cdots\supset L_r=\varpi_0 L_0$ in~$E^m$, there exists an ordered~$\OO_E$-basis~$(e_1,\ldots,e_m)$ of~$L_0$ such that each~$W_i$ is spanned over~$E$ by~$(e_1,\ldots,e_{\dim W_i})$ and, within the period~$0\le k\le r$, each~$L_k$ is spanned over~$\OO_E$ by a subset of~$(e_1,\ldots,e_m)$ together with~$\varpi_0 L_0$ (other periods scaling by powers of~$\varpi_0$).
\end{lem}
\begin{proof}
In~$\bar L_0=L_0/\varpi_0 L_0$, the saturated residue subspaces~$(W_i\cap L_0)/\varpi_0(W_i\cap L_0)$ ($0\le i\le d$) and~$L_k/\varpi_0 L_0$ ($0\le k\le r$) form two flags. We choose a basis of~$\bar L_0$ simultaneously splitting the subquotients~$(W_i\cap L_k)/(W_{i-1}\cap L_k+W_i\cap L_{k+1})$ for~$1\le i\le d$ and~$0\le k<r$, lift each vector into~$W_i\cap L_k$, and order the lifts so that~$W_1,\ldots,W_d$ appear as initial segments. By Nakayama's lemma, the lifts form an~$\OO_E$-basis of~$L_0$ that spans each~$W_i$ over~$E$ and each~$L_k$ ($0\le k\le r$) modulo~$\varpi_0 L_0$.
\end{proof}

\begin{lem}\label{lem:apartment}
Assigning to every~$R_{\mathrm u}(P)$-translate of an oriented cell of~$\mathcal A$ the coefficient of that cell defines a chain map~$J_{\mathcal A}$ on locally finite~$A$-chains carrying the locally finite fundamental cycle~$[\mathcal A]$ of~$\mathcal A$ to a~$P$-invariant cycle.
\end{lem}
\begin{proof}
We apply Lemma~\ref{lem:flagchain} to the standard flag in~$F_s^m$ and the periodic lattice chain of any simplex. Let~$g\in\GL_m(F_s)$ be the matrix whose columns in the standard coordinates of~$F_s^m$ are the resulting basis. Then~$g$ is upper triangular, and~$g^{-1}$ carries the chain into~$\mathcal A$. We write~$g=nd$ with~$n\in R_{\mathrm u}(P)$ and~$d$ diagonal. Since~$d$ preserves~$\mathcal A$, every simplex lies in the~$R_{\mathrm u}(P)$-orbit of a unique apartment simplex, which is recovered via lattice ideals on the graded lines of the standard flag; types, and hence orientations, are preserved. For any face~$\tau\subset\sigma$ in~$\mathcal A$, the number of~$R_{\mathrm u}(P)$-lifts of~$\sigma$ above a lift of~$\tau$ is~$[(R_{\mathrm u}(P))_\tau:(R_{\mathrm u}(P))_\sigma]$. Since~$(R_{\mathrm u}(P))_v$ at a vertex with coordinates~$(\kappa_i)$ is cut out by~$\varpi^{\kappa_i-\kappa_j}\OO_s$ on entries~$i<j$, Haar measure shows that this index is a power of~$q\equiv1\pmod{p^{Q_1}}$. Hence~$J_{\mathcal A}$ is a chain map, and its value on~$[\mathcal A]$ is preserved by diagonal translations and hence by~$P$.
\end{proof}

For a geometric~$t$-chain~$Z$, let~$\mathscr R_t(Z)$ be its coefficient functional,~$\mathscr R_t(Z)(a)=a(Z)$, and let~$\mathscr I_t(Z)=s_t \mathscr R_t(Z)$ be its image under~\eqref{eq:evalsign}. Thus~$d \mathscr I_t=\mathscr I_{t-1}\partial$. We orient~$[\mathcal A]_{\mathrm{geo}}$ by the first~$l$ coordinates~$\kappa_1,\ldots,\kappa_l$, set~$Z(x)=\wt u(x)J_{\mathcal A}[\mathcal A]_{\mathrm{geo}}$, and define in~$\Hom_A(B_s,\mathcal L)^{-l}$
\[
 o_{\mathrm{geo}}(x)=\mathscr I_l(Z(x)),\qquad
 o(x)=s_l o_{\mathrm{geo}}(x)=\mathscr R_l(Z(x)).
\]
The coefficients are locally constant by the continuity of~$\wt u$ and the openness of cell stabilizers. Both functionals are~$\mathcal G$-invariant by Lemma~\ref{lem:apartment} and the fact that~$\wt u(x)^{-1}g\wt u(g^{-1}x)\in P$.

\begin{defn}[The local polynomial class]\label{def:localpoly}
For~$\mathcal G$ acting through~$H_s$, let~$\mathbf v_0\in H^0(\mathcal G,C_s)$ be the sum of all type-zero vertices. We define~$\mathscr Y_s(X,Y)\in H^0(\mathcal G,C_s)[X,Y]$ by projecting~$E_\eta\to A$ at the empty flag on~$\mathcal Y_\eta(X,Y)$ and replacing the~$X^l$-coefficient of the projected polynomial by~$\mathbf v_0$. We denote its~$Y^l$-coefficient (arising from~$\mathcal Y_M$) by~$Y_{M,s}$. In rank~$n\ge2$ we also write~$Y^{(n)}_{M,s}$ for this coefficient, and we set~$Y^{(1)}_{M,s}=1$.
\end{defn}

\begin{lem}\label{lem:binomcob}
Let a discrete or profinite group~$\mathcal G$ act on a set~$\Sigma$ (continuously when~$\Sigma$ is topological), and consider the algebras~$C_{\loc}(\Sigma,A_h)$ and~$C_{\loc}(\Sigma,A_{h+1})$ of (locally constant) functions from~$\Sigma$ to~$A_h$ and~$A_{h+1}$ under~$(gf)(x)=f(g^{-1}x)$; in the profinite case, assume further that~$C_{\loc}(\Sigma,A_h)$ and~$C_{\loc}(\Sigma,A_{h+1})$ are discrete continuous~$\mathcal G$-modules and that the cocycles below are continuous. If a~$1$-cocycle~$c:\mathcal G\to C_{\loc}(\Sigma,A_h)$ lifts to a~$1$-cocycle~$\wt c:\mathcal G\to C_{\loc}(\Sigma,A_{h+1})$, then~$\psi_c(g)(x)=\binom{\wt c(g)(x)}{2}\bmod p^h$ (via integer representatives) defines a continuous~$C_{\loc}(\Sigma,A_h)$-valued~$1$-cochain independent of integer lifts such that~$(\delta\psi_c)(g,g')=-c(g)\,g c(g')$; in particular,~$c\smile c=0$ in~$H^2(\mathcal G,C_{\loc}(\Sigma,A_h))$ for all primes~$p$, including~$p=2$.
\end{lem}
\begin{proof}
For~$z\in\Z$ and~$m'=p^{h+1}$,~$\binom{z+m'}{2}-\binom{z}{2}=m'z+\binom{m'}{2}$ is divisible by~$p^h$ (as~$v_2\binom{2^{h+1}}{2}=h$ when~$p=2$), so~$\psi_c$ factors through the discrete map~$C_{\loc}(\Sigma,A_{h+1})\to C_{\loc}(\Sigma,A_h)$ applied to~$\wt c$ (preserving local constancy on~$\Sigma$ and continuity on~$\mathcal G$). Pointwise expansion of~$\binom{u+v}{2}=\binom{u}{2}+\binom{v}{2}+uv$ along~$\wt c(gg')\equiv\wt c(g)+g\wt c(g')\pmod{p^{h+1}}$ then gives~$(\delta\psi_c)(g,g')=g\psi_c(g')-\psi_c(gg')+\psi_c(g)=-c(g)\,gc(g')$ in~$C_{\loc}(\Sigma,A_h)$.
\end{proof}

\begin{prop}\label{prop:move}
For~$\mathscr Y_s(X,Y)$ of Definition~\ref{def:localpoly} and~$o=s_l o_{\mathrm{geo}}$ above, coefficient extension~$A\to\mathcal L$ yields
\begin{equation}\label{eq:move}
 \overline{\mathscr Y_s(X,Y)}=o\smile\prod_{i=1}^l (Xa_i+Yb_i)
      \quad\text{in } H^0(\mathcal G,\Hom_A(B_s,\mathcal L))[X,Y]\,,
\end{equation}
matching~$\mathbf v_0$ at~$(1,0)$; moreover, at~$(0,1)$ the formula holds for any homomorphism~$\mathcal G\to\{g\in\GL_m(F_s):\det g\in\OO_s^\times,\ M(\det g)=0\}$ using the same section~$\wt u$.
\end{prop}
\begin{proof}
Placing group cochains first so that bidegree~$(n,n')$ has total differential~$d_{\mathrm{tot}}=\delta+(-1)^n d_{\mathrm{int}}$ and cup-product sign~$(-1)^{n'k}$ against~$(k,k')$, we identify chains with functionals via~\eqref{eq:evalsign}. On~$\R$ with unit translation~$\tau$, the~$1$-chain~$b^{\mathrm{ch}}=\sum_{h\in\Z}(-h)[h,h+1]$ satisfies~$\partial b^{\mathrm{ch}}=\sum_{h\in\Z}[h]$ and~$(\tau^{N_\tau}-1)b^{\mathrm{ch}}=N_\tau[\R]$ for~$N_\tau\in\Z$, so in the~$i$-th apartment coordinate the point sum~$\partial b_i^{\mathrm{ch}}$ satisfies~$\partial b_i^{\mathrm{ch}}=d_{\mathrm{tot}}b_i^{\mathrm{ch}}-\delta b_i^{\mathrm{ch}}$ with~$\delta b_i^{\mathrm{ch}}(g)=a_i(g)[\R]$. Taking external chain products across~$1\le i\le l$ and replacing~$\partial b_i^{\mathrm{ch}}$ successively by~$-\delta b_i^{\mathrm{ch}}$ shifts each subsequent group degree past earlier~$1$-chains (contributing~$s_l$) and moves all~$l$ group degrees past~$[\mathcal A]_{\mathrm{geo}}$ (contributing~$(-1)^{l^2}$), so the combined sign is~$(-1)^l s_l(-1)^{l^2}=s_l$. After transport and application of~$\mathscr I_l$, the result is
\[
 s_l \mathscr I_l(Z)\smile a_1\smile\cdots\smile a_l
 =o\smile a_1\smile\cdots\smile a_l
\]
up to total coboundaries. Subdividing unit cubes of~$\mathcal A$ along the affine walls~$\kappa_i-\kappa_j\in\Z$ ($\kappa_m=-\sum_{i<m}\kappa_i$) provides a common refinement, compatible with translations, into which both cubical and simplicial chains embed quasi-isomorphically. To see this, filter by the dimension of the original cells. For each cell the relative chains of its subdivision retract onto its orientation line in the degree of that cell. Tensoring these split equivalences with~$\mathcal L$, under the cocycle action of~$(\wt a_i(g,x))_{i\le l}$, and taking products over cells preserves quasi-isomorphisms. Applying~$\wt u(x)J_{\mathcal A}$ via Lemma~\ref{lem:apartment} sends the integral point sum to~$\mathbf v_0$ and matches~$o=s_l o_{\mathrm{geo}}$ at~$(1,0)$.

Next, restricting~$E_\eta$ to subsets of the steps of~$x\in\mathcal F$ while retaining all frame labels gives a~$\mathcal G$-equivariant $A$-linear map
\begin{equation}\label{eq:labeltensor}
 E_\eta\longrightarrow
 \bigotimes_{k=1}^l[\mathcal L\to\operatorname{Map}(D,\mathcal L)]
\end{equation}
with the tensor product taken over~$\mathcal L$ in degrees~$0,1$ per factor. Here~$g$ translates the~$k$-th label in the basis~$\wt u(x)$ by~$\sum_{i\le k}\eta(t_i(g,x))$. The projection of each factor to the free~$\mathcal L$-module~$(\operatorname{Map}(D,\mathcal L)/\mathcal L)[-1]$ is a quasi-isomorphism preserved by~$\Hom_A(B_s,-)$ and the~$\mathcal G$-bar resolution, so total-degree-$0$ classes are detected on chambers against products of label differences. We set~$f(a,b)=Xa+Yb$. A coordinate chamber whose graded lines meet the standard flag in the axis permutation~$\gamma$ records the flag positions~$\gamma^{-1}$, so by~\eqref{eq:fulldiff} its quotient value is~$\operatorname{sgn}(\gamma)[f]^{\otimes l}$. For~$\gamma=1$, the chamber edge matrix, whose~$(i,k)$ entry ($1\le i,k\le l$) is~$1-k/m$ for~$i\le k$ and~$-k/m$ for~$i>k$, reduces by column differences to~$1_l-\frac1m\one\one^{\top}$ of determinant~$1/m>0$. Since~$\gamma$ acts on the sum-zero hyperplane with determinant~$\operatorname{sgn}(\gamma)$ (unchanged on~$R_{\mathrm u}(P)$-orbits), the chamber signs are the coefficients of~$\mathscr R_l(Z)$. Passing from the map to the tensor product via~$(c\otimes e)(a)=(-1)^{|e||a|}c(a)e$ thus gives
\[
 (-1)^{l^2}\mathscr R_l(Z)\otimes[f]^{\otimes l}
   =(-1)^l s_l o_{\mathrm{geo}}\otimes[f]^{\otimes l}.
\]
We set~$f_i=Xa_i+Yb_i$ and~$f_{\le k}=\sum_{i\le k}f_i$. The total cocycle~$(f,-f_{\le k})$ in bidegrees~$(0,1)\oplus(1,0)$ lifts~$[f]$ and evaluates at the empty flag to~$-f_{\le k}$, the~$l$ minus signs canceling~$(-1)^l$ to give~$o\smile f_{\le1}\smile\cdots\smile f_{\le l}$.

Finally, we set~$\wt{\mathcal L}=C_{\loc}(\mathcal F,A_{Q_1+1})$, lift~$a_i$ to~$\wt a_i\bmod p^{Q_1+1}$ in~$\wt{\mathcal L}$, and lift~$b_i$ to~$\wt{\mathcal L}$ by lifting~$M\bmod p^{Q_1}$ to~$A_{Q_1+1}$ on~$\varpi$ and on a generator of~$k_s^\times$ (well defined since~$p^{Q_1+1}\mid q-1$ by~\eqref{eq:height}) and composing with~$t_i$. Applying Lemma~\ref{lem:binomcob} to~$c=a_i,b_i\in Z^1(\mathcal G,\mathcal L)$ and their lifts~$\wt c\in Z^1(\mathcal G,\wt{\mathcal L})$ gives~$a_i^2=b_i^2=0$ in~$H^2(\mathcal G,\mathcal L)$, whence~$f_i^2=X^2a_i^2+XY(a_ib_i+b_ia_i)+Y^2b_i^2=0$ by graded commutativity. Subtracting earlier partial sums from~$f_{\le l},\ldots,f_{\le2}$ turns~$f_{\le1}\smile\cdots\smile f_{\le l}$ into~$f_1\smile\cdots\smile f_l$, which proves~\eqref{eq:move}. The same argument applies at~$(0,1)$ with~$D=A_{Q_2}$ and~$f(b)=b$ on the enlarged determinant-unit group. There,~$\wt u(x)^{-1}g\wt u(g^{-1}x)$ lies in the upper triangular subgroup of~$\GL_m(F_s)$, and~$\sum_i\wt a_i=\alpha(\det g)=0$ and~$\sum_ib_i=M(\det g)=0$ since~$\det g\in\OO_s^\times$ and~$M(\det g)=0$.
\end{proof}

%% file: lichtenbaum/sections/ordinary.tex
\section{The Chern pairing}\label{sec:ordinary}

To pass from the classes~$\mathscr Y_s(X,Y)$ of Definition~\ref{def:localpoly} to a global pairing on the relative fundamental class, we verify the annihilation hypothesis of Proposition~\ref{prop:proportionality} and track the precision loss. Over~$\mathcal L=C_{\loc}(\mathcal F,A_{Q_1})$, the cup product of~$XT_j+YF_j^M$ (with~$T_j,F_j^M$ of Notation~\ref{not:chrows}) with~$\mathscr Y_s(X,Y)$ vanishes, and integrating over~$\mathcal F$ multiplies constants by~$m!$. Hence~$m!$ annihilates every coefficient of the product over~$A_{Q_1}$, and all scalar evaluations vanish modulo~$p^Q$ once~$Q_1\ge Q+v_p(m!)$.

\subsection{Chern classes in a continuous family}

Let~$\Sigma$ be a profinite space and~$E$ a nonarchimedean local field of characteristic zero. We denote the ring of continuous~$E$-valued functions on~$\Sigma$ by~$C(\Sigma,E)$, and we use~$C_{\loc}(\Sigma,-)$ as in Section~\ref{sec:moving}.

\begin{lem}\label{lem:families}
At every~$x\in \Sigma$, the stalk of~$C(\Sigma,E)$ is a Henselian local ring with residue field~$E$, and constant pullback on finite clopen partitions induces a natural multiplicative quasi-isomorphism
\begin{equation}\label{eq:germ}
 C_{\loc}(\Sigma,\RG(E,A_{Q_1}(j)))\xto{\ \sim\ }
       \RG_{\et}(\Spec C(\Sigma,E),A_{Q_1}(j))\,.
\end{equation}
\end{lem}
\begin{proof}
At~$x\in \Sigma$, evaluation splits by constants, and nonvanishing continuous functions are invertible on clopen neighborhoods, giving a local stalk with residue field~$E$. Given a monic polynomial~$f$ over a clopen neighborhood of~$x$ whose specialization~$f_x$ has a simple root~$a\in E$, set~$c=f'_x(a)^{-1}$ and~$T_y(z)=z-cf_y(z)$. Because~$1-c(f_y(z)-f_y(z'))/(z-z')$ vanishes at~$(x,a,a)$, shrinking to a closed ball~$B(a,t)$ and a clopen neighborhood where this divided difference has norm~$\le\delta<1$ and~$|cf_y(a)|\le t$ makes~$T_y$ map~$B(a,t)$ into itself with uniform Cauchy iterates~$|T_y^{n+1}(a)-T_y^n(a)|\le\delta^nt$, converging continuously to a root germ~\cite[Tag 04GE]{Stacks}.

Since every open cover of a clopen subset refines to a finite disjoint clopen partition on which both sides of~\eqref{eq:germ} turn finite disjoint unions into products, taking clopen sections is exact. On stalks at~$x$, the affine limit theorem~\cite[Tag 09YQ]{Stacks} passes to the Henselian germ ring, where Gabber's rigidity theorem~\cite[Tag 09ZI]{Stacks} for the torsion sheaf~$A_{Q_1}(j)$ makes residue evaluation an isomorphism inverted by constant pullback (for a functorial model one may restrict injectives from the big \'etale site~\cite[Tags 0758, 0DDH and 0DDI]{Stacks}).
\end{proof}

Applying Lemma~\ref{lem:families} to~$\Sigma=K_\circ^a$ for any compact subgroup~$K_\circ\subset\GL_m(E)$ in each simplicial degree~$a$ pulls the \'etale Chern class of the universal matrix diagram back to continuous group cochains of~$K_\circ$ with values in~$\RG(E,A_{Q_1}(j))$, restricting at points to the discrete Chern class. Exhausting~$\GL_m(E)^a$ by compact open subsets (with surjective transition maps on~$C_{\loc}$ via extension by zero, eliminating~$\varprojlim^1$) extends this construction to~$\GL_m(E)$; below we use continuous classes on compact groups above~$p$ and discrete classes away from~$p$.

\subsection{The local product}

\begin{notation}[Chern rows at a finite place]\label{not:chrows}
In the setting of Section~\ref{sec:moving} with~$A=A_{Q_1}$ over~$F_s$ and fixed Tate generators, let~$\mathcal G\to\SL_m(F_s)$ be a homomorphism from a discrete group and let~$T_j,F_j^M\in H^{2j-1}(\mathcal G,A)$ denote the slant evaluations of~$c_j^{\et}$ followed by~$\alpha$ and~$M$, respectively, in the Kummer coordinates of Section~\ref{sec:residues} (by self-injectivity of~$A$, we identify~$\Hom_A(H_{2j-1}(\mathcal G,A),A)$ with~$H^{2j-1}(\mathcal G,A)$).
\end{notation}

\begin{lem}\label{lem:locprod}
Under~\eqref{eq:height}, we have, coefficientwise in~$H^*(\mathcal G,C_s)[X,Y]$,
\begin{align}
 m!\,(XT_j+YF_j^M)\smile \mathscr Y_s(X,Y)&=0\,,\label{eq:kills}\\
 m!\left(\smile_{j=2}^m T_j\right)\smile
            (Y_{M+z\alpha,s}-Y_{M,s})&=0\qquad(z\in A_{Q_2})\,.\label{eq:slope}
\end{align}
\end{lem}
\begin{proof}
We apply~\eqref{eq:germ} with~$\Sigma=\mathcal F$ across the action groupoid~$\mathcal G^\bullet\times\mathcal F$ (taking products over the discrete sets~$\mathcal G^a$, with finite diagonals preserving the quasi-isomorphism on totalization). Then the continuous basis change~$\wt u(x)$ over~$C(\mathcal F,F_s)$ triangulates the standard bundle with diagonal line quotients~$t_i$, so the Whitney formula (or~$\mathbb A^1$-invariance from~$P$ to its torus) computes~$c_j^{\et}$ from the~$t_i$. We choose continuous~$p^{Q_1}$-th roots~$r_i(g,x)$ of~$t_i(g,x)$ over a single finite extension of~$F_s$ (via roots of~$\varpi$ and of a residue-unit generator together with unique division on principal units, setting~$r_m=\prod_{i<m}r_i^{-1}$) and use the total differential~$d_{\mathrm{Gal}}+(-1)^{n'} d_{\mathcal G}$ in bidegree~$(n,n')=(\text{group},\text{Galois})$. Then the Kummer boundary~\cite[Tag 03PK]{Stacks} has~$(2,0)$ and~$(1,1)$ components
\begin{equation*}
 \xi_i(g,h;x)=\frac{r_i(g,x)r_i(h,g^{-1}x)}{r_i(gh,x)}\,,
 \qquad k_i(g,\gamma;x)=\frac{\gamma r_i(g,x)}{r_i(g,x)}\,,
\end{equation*}
both locally constant in~$x$ (being~$\mu_{p^{Q_1}}$-valued) with no~$(0,2)$ term. Because~$\mu_{p^{Q_1}}\subset F_s$, we have~$d_{\mathrm{Gal}}\xi_i=0$ and hence~$d_{\mathcal G} k_i=0$ as well as~$d_{\mathcal G}\xi_i=d_{\mathrm{Gal}}k_i=0$, with~$\sum_{i=1}^m\xi_i=\sum_{i=1}^m k_i=0$ additively and Kummer functionals sending~$k_i$ to~$a_i,b_i$.

Let $e_j$ be the $j$-th elementary symmetric polynomial in $x_1,\ldots,x_m$, let $e_j^0$ be its restriction to $x_m=-\sum_{i=1}^l x_i$, and write $e_j^0(\xi)$ for its value at $x_i=\xi_i$ ($i\le l$). The functional representing $\RG(F_s,A(j))\to A[-1]$ retains Galois degree one. In the Whitney product this selects a single $k_i$ among the even total degree factors. Since $k_m=-\sum_{i\le l} k_i$, the coefficient of $k_i$ for $i\le l$ is obtained by substituting into $\partial_i e_j-\partial_m e_j$, which gives $\partial_i e_j^0$ by the chain rule. The passages from ordinary cycles to internal $\Hom$ with signs $(-1)^{n(n+1)/2}$ and $(-1)^{nn'}$ give a common sign. After extension to $\mathcal L$,
\begin{equation}\label{eq:chernmove}
 \overline{XT_j+YF_j^M}
  =\pm\sum_{i=1}^l \partial_i e_j^0(\xi)\smile(Xa_i+Yb_i).
\end{equation}
For $f_i=Xa_i+Yb_i$, combining~\eqref{eq:chernmove} with~\eqref{eq:move} gives summands $\partial_i e_j^0(\xi)\smile f_i\smile o\smile f_1\smile\cdots\smile f_l$. Moving the two copies of $f_i$ together kills each summand by $f_i^2=0$. Setting~$(X,Y)=(1,0)$ across~$2\le j\le m$ leaves every remaining term of~$\overline{\smile_{j=2}^m T_j}$ divisible by~$a_1\smile\cdots\smile a_l$, which annihilates every term of~$\overline{Y_{M+z\alpha,s}-Y_{M,s}}$ (each containing at least one~$a_i$).

In residue charts on~$\mathcal F$, we give every congruence ball mass~$1$ in~$A$. Each ball is a disjoint union of~$q^{\binom m2}$ balls at the next level, so these masses are additive since~$q\equiv1\pmod{p^{Q_1}}$. On sufficiently small balls, an analytic change of coordinates maps a ball onto a translate of its image under the derivative. By the elementary divisors of the derivative, the number of balls of any sufficiently small common radius in this image is a power of~$q$. Thus the measure is independent of charts and invariant under~$\SL_m(F_s)$. The total mass of this measure is the number of full flags over the residue field of~$F_s$, $\prod_{i=1}^m(1+q+\cdots+q^{i-1})\equiv m!\pmod{p^{Q_1}}$. Integration over~$\mathcal F$ cell by cell therefore composes with constant extension as multiplication by~$m!$, proving~\eqref{eq:kills}--\eqref{eq:slope}.
\end{proof}

\subsection{Extending the rows over the rational boundary}

We return to~$H=\SL_m(F)$ and a finite set~$T$ of finite places disjoint from~$p$, with~$A=A_{Q_1}$. Then Proposition~\ref{prop:allpoints} at~$T=\varnothing$ yields
\begin{equation}\label{eq:fslant}
 H_{2j-1}(\mathcal R_H,A)\xto{\ \sim\ } H_{2j-1}(H,A)
               \xto{c_j^{\et}/(-)} H^1(F,A(j))\,,
\end{equation}
induced on chains (in nonpositive degrees) by~$C_*(H,A)\to\RG(F,A(j))[2j]$.

\begin{lem}\label{lem:unram}
Whenever~$\Gamma\subset H$ stabilizes an~$\OO_v$-lattice at every closed point~$v\in U_T$, the restriction of~\eqref{eq:fslant} to~$H_{2j-1}(\mathcal R_\Gamma,A)$ lands in~$H^1(U_T,A(j))$, and its localization vanishes at any~$v\in U_T$ where~$\Gamma$ acts trivially on the residue space of that lattice.
\end{lem}
\begin{proof}
We fix a closed point $v\in U_T$. We use $(J_0,K_v^0)=(H,\SL_m(F_v))$ or take $J_0=\Gamma$ and let $K_v^0$ be the lattice stabilizer (or its first principal congruence subgroup if $\Gamma$ acts trivially on the residue space). In each case $J_0$ maps into $K_v^0$. We form the discrete category $\widehat{\mathcal R}(J_0,K_v^0)$ by attaching to each arrow~$[g]:P\to P'$ of~$\mathcal R_{J_0}$ a matrix~$g_v\in g\,R_{\mathrm u}(P)(F_v)\cap K_v^0$ composed by multiplication, with the forgetful functor~$f:\widehat{\mathcal R}(J_0,K_v^0)\to\mathcal R_{J_0}$. Choosing lifts~$\wt a$ of arrows~$a$ out of~$P$ in~$P\downarrow f$ ($\wt\id=\id$) produces a retraction~$P\downarrow f\to BU_v^0$ onto~$U_v^0=R_{\mathrm u}(P)(F_v)\cap K_v^0$ via~$h\mapsto(\wt a'_v)^{-1}h_v\wt a_v$ linked to~$\id_{P\downarrow f}$ by~$\wt a$. Filtering~$U_v^0$ centrally by block height yields torsion-free additive subquotients (either~$F_v$-vector spaces or compact~$\OO_v$-submodules) on which multiplication by~$p$ is invertible since~$v\nmid p$. Thus their positive integral exterior-power homology is uniquely~$p$-divisible, and the Lyndon--Hochschild--Serre spectral sequence gives~$H_{>0}(U_v^0,A)=0$. The double complex of strings~$P_0\to\cdots\to P_i\to fY_0$ and~$Y_0\to\cdots\to Y_{i'}$ then shows that~$f$ induces an~$A$-homology isomorphism.

For~$J_0=H$ and~$K_v^0=\SL_m(F_v)$, the composite~$BH\xto{\iota_{BH}}\widehat{\mathcal R}(H,\SL_m(F_v))\xto{f_H}\mathcal R_H$ sending~$g$ to~$([g],g)$ at~$G$ is a homology isomorphism by Proposition~\ref{prop:allpoints}, and the comma-category calculation for~$(H,\SL_m(F_v))$ gives the same conclusion for~$f_H$, so~$(\iota_{BH})_*$ is an isomorphism. Since~$m_v:\widehat{\mathcal R}(J_0,K_v^0)\to BK_v^0$ satisfies~$m_v\iota_{BH}=(H\into\SL_m(F_v))$, base change of the standard bundle gives~$c_{j,F_v}^{\et}/(m_v)_*z=\loc_v(\sigma_F((f_H)_*z))$ across~$H_{2j-1}(\widehat{\mathcal R}(H,\SL_m(F_v)),A)$, where~$\sigma_F$ is~\eqref{eq:fslant}. Lifting any class of~$H_{2j-1}(\mathcal R_\Gamma,A)$ along~$f_*^{-1}$ for the lattice stabilizer~$K_v^0$ therefore computes~$\loc_v\circ\sigma_F|_{\mathcal R_\Gamma}$ via the standard~$\OO_v$-bundle, landing in~$H^1(\OO_v,A(j))$ (and at the first principal congruence level reducing to a trivial bundle with trivial action over~$k_v$, hence vanishing in~$H^1(\OO_v,A(j))\xto{\sim}H^1(k_v,A(j))$ by Henselian rigidity~\cite[Tag 09ZI]{Stacks}). Because inertia at every~$v\in U_T$ acts trivially on~$A(j)$ and even coboundaries vanish on inertia, cocycles unramified across~$U_T$ vanish on all inertia subgroups and their closed normal hull, descending uniquely to~$H^1(U_T,A(j))$ by inflation.
\end{proof}

At places~$v\mid p$ (where compact additive subgroups such as~$\Z_p$ have~$H^1_{\mathrm{cts}}(\Z_p,k)\ne0$), we instead pull continuous Chern classes of compact open subgroups back to~$B\Gamma$, matching~\eqref{eq:fslant} via~\eqref{eq:germ}.

\subsection{A scalar at high precision}

\begin{defn}[The pairing before descent]\label{def:fieldtrace}
For each~$s\in T$, we fix the data of Setup~\ref{hyp:log}. We fix a level~$K^T$ away from~$T$ that keeps the first principal congruence level at the prime~$u\notin T$ of Notation~\ref{not:buildings}, set~$K=K^T\prod_{s\in T}G(\OO_s)$, and take an ordered tuple of functionals~$\rho_{ji,Q_1}\in\Hom_{A_{Q_1}}(H^T_{j,Q_1},A_{Q_1})$ of total degree~$\sum(2j-1)=d$. Pulling each~$\rho_{ji,Q_1}$ back to~$H^1(U_T,A_{Q_1}(j))$ and extending along inflation to~$H^1(F,A_{Q_1}(j))$ by self-injectivity of~$A_{Q_1}$ produces cohomology classes $a_{ji,Q_1}\in H^{2j-1}(\mathcal R_H,A_{Q_1})$ via~\eqref{eq:fslant}. Capping their cup product with~$\mathfrak c_{T,K^T}$, augmenting~$\mathscr W_{K^T}$, inverting~\eqref{eq:fieldchains} into $H_0(H;\allowbreak B_T^{\mathrm{cell}}\otimes A_{Q_1})$, and pairing cellwise against $\boxtimes_{s\in T}\mathscr Y_s(x_s,y_s)$ defines a polynomial $P_{T,Q_1}(\rho_{Q_1};x,y)$.
\end{defn}

\begin{lem}\label{lem:fieldtrace}
The polynomial~$P_{T,Q_1}(\rho_{Q_1};x,y)$ is independent of the extensions of~$\rho_{ji,Q_1}$ to~$H^1(F,A_{Q_1}(j))$ and satisfies
\begin{equation}\label{eq:fieldtrace}
 P_{T,Q_1}(\rho_{Q_1};x,y)=
 \left\langle\left(\smile_{j,i}a_{ji,Q_1}|_{BH}\right)
       \smile\left(\boxtimes_{s\in T}\mathscr Y_s(x_s,y_s)\right),c_{T,K^T}\right\rangle\,.
\end{equation}
\end{lem}
\begin{proof}
Decomposing~$\mathscr W_{K^T}$ into~$H$-orbits~$H/\Gamma$ as in~\eqref{eq:perm} while retaining~$B_T^{\mathrm{cell}}$ identifies each orbit summand with~$\mathscr C_\Gamma(B_T^{\mathrm{cell}})$ compatibly with initial-arrow scalar cap products, and on~$\mathcal R_\Gamma$, Lemma~\ref{lem:unram} shows that~$a_{ji,Q_1}|_{\mathcal R_\Gamma}$ depends only on~$\rho_{ji,Q_1}$ on~$H^T_{j,Q_1}$. Augmenting~$\mathscr W_{K^T}$ commutes with the terminal face and does not touch the initial scalar arrows. Since augmentation sends~$\mathfrak c_{T,K^T}$ to~$(\mathrm{inc}_{B_T^{\mathrm{cell}}})_*c_{T,K^T}$ by definition, Lemma~\ref{lem:slice} pulls the scalar cup product back to~$BH$ at~$G$ and yields~\eqref{eq:fieldtrace}.
\end{proof}

Assume also~\eqref{eq:deep} at precision~$Q_1$, with~$T$ in place of~$S$. We extend~$x_s\alpha_{js}+y_s M_{js}$ to~$F$ via~$\loc_s$ (which annihilates~$\mathcal T_j/p^{Q_1}$ by~\eqref{eq:deep}). Then Lemmas~\ref{lem:locprod} and~\ref{lem:fieldtrace} show that~$m!$ annihilates~$P_{T,Q_1}$ whenever~$x_s\alpha_{js}+y_s M_{js}$ appears among the rows, and that when all the rows~$\alpha_{js}$ at~$s$ appear, shifting~$M_s\mapsto M_s+z\alpha_s$ ($z\in A_{Q_2}$) at~$(0,1)$ changes~$P_{T,Q_1}$ by a class killed by~$m!$.

\begin{notation}[Divisible coefficients]\label{not:divisible}
We set~$D_\infty=\Q_p/\Z_p$ and~$\mathcal H_j(Z)=H^1(Z,D_\infty(j))$.
\end{notation}

\begin{lem}\label{lem:restrictrows}
Assume~\eqref{eq:deep} at precision~$Q_1$ and~\eqref{eq:height} at every~$s\in T$. Whenever
\begin{equation}\label{eq:ordinarydepth}
 Q_1\ge Q+\max\{c_0,v_p(m!)\}\,,
\end{equation}
the reduction~$P_{T,Q_1}\bmod p^Q$ of~\eqref{eq:fieldtrace} descends to a morphism~$\mathcal E_T^d\to H^0(X_T,\mathscr D_T)$ for~$V_j=V^T_{j,Q}$ as in Proposition~\ref{prop:proportionality} with~$T$ in place of~$S$, annihilating every exterior product containing~$m_{js}=x_s\alpha_{js}+y_s M_{js}$. Here the precision is~$Q$ in~$\mathcal E_T^d$,~$\mathscr D_T$,~$X_T$, and~$V^T_{j,Q}$, and~$Q_1$ in~$H^T_{j,Q_1}$.
\end{lem}
\begin{proof}
On~$Z=U_T$, with~$\mathrm{red}$ the reduction modulo~$p^h$ and~$\pi$ the projection, comparing the exact sequences
\[
\begin{tikzcd}[column sep=1.65em,row sep=1.35em]
0\ar[r] & \Z_p(j)\ar[r]\ar[d,"\mathrm{red}"'] &
 \Q_p(j)\ar[r]\ar[d,"\pi\circ p^{-h}"] & D_\infty(j)\ar[r]\ar[d,equal] & 0\\
0\ar[r] & A_h(j)\ar[r,"\iota_h"'] & D_\infty(j)\ar[r,"p^h"'] &
 D_\infty(j)\ar[r] & 0
\end{tikzcd}
\]
identifies~$\im(H^1(Z,A_h(j))\to\mathcal H_j(Z))$ with~$\mathcal H_j(Z)[p^h]$ and the kernel of~$H^1(Z,A_h(j))\to\mathcal H_j(Z)$, namely~$\im(H^0(Z,D_\infty(j))\to H^1(Z,A_h(j)))$, with~$\mathcal T_j/p^h$ (since~$H^0(Z,\Q_p(j))=0$ and~$H^1(Z,\Z_p(j))/\mathcal T_j$ is torsion-free), giving
\begin{equation}\label{eq:degreeone}
 H^T_{j,h}=\mathcal H_j(U_T)[p^h]\,.
\end{equation}
Let~$\iota_{h,Q_1}:A_h\into A_{Q_1}$ be the embedding~$x\mapsto p^{Q_1-h}\wt x$. Then~\eqref{eq:degreeone} identifies~$\iota_{Q,Q_1}:H^T_{j,Q}\to H^T_{j,Q_1}$ with the~$p^Q$-torsion inclusion, so that~$\iota_{Q,Q_1}\circ\mathrm{red}=p^{Q_1-Q}$. Given~$\rho\in V_j^\vee$, we extend~$\rho$ by self-injectivity of~$A_{Q_1}$ to~$\rho_{Q_1}\in\Hom_{A_{Q_1}}(H^T_{j,Q_1},A_{Q_1})$ satisfying~$\rho_{Q_1}(\iota_{Q,Q_1}x)=\iota_{Q,Q_1}\rho(x)$ for~$x\in V_j$. With all other inputs and one polynomial coefficient fixed, biduality on~$H^T_{j,Q_1}$ represents~$P_{T,Q_1}$ as evaluation at some~$d_{Q_1}\in H^T_{j,Q_1}$; since~$Q_1-Q\ge c_0$ forces~$\mathrm{red}\,d_{Q_1}\in V_j$, we obtain
\begin{equation}\label{eq:bidual}
 \iota_{Q,Q_1}\big(P_{T,Q_1}(\rho_{Q_1})\bmod p^Q\big)
 =\rho_{Q_1}(p^{Q_1-Q}d_{Q_1})
 =\iota_{Q,Q_1}\big(\rho(\mathrm{red}\,d_{Q_1})\big)\,,
\end{equation}
proving descent to~$V_j^\vee$ row by row (before ring reduction~$A_{Q_1}\to A_Q$). For two identical rows we choose the same lift. Graded commutativity then makes twice the product zero, since the corresponding class has odd degree. After evaluation in~\eqref{eq:fieldtrace}, each polynomial coefficient~$a\in A_{Q_1}$ therefore satisfies~$2a=0$. Thus~$a=0$ for odd~$p$, whereas $a\in 2^{Q_1-1}A_{Q_1}$ for~$p=2$. In either case the reduction modulo~$p^Q$ vanishes by~\eqref{eq:ordinarydepth} and~$c_0\ge1$. For a row~$m_{js}$, we choose the lift via~$\loc_s$. By~\eqref{eq:kills}, each coefficient~$a$ after evaluation satisfies~$m!a=0$, so~$a\in p^{Q_1-v_p(m!)}A_{Q_1}$ and again~$a$ vanishes modulo~$p^Q$ by~\eqref{eq:ordinarydepth}.
\end{proof}

\begin{notation}[The Chern pairing]\label{def:ordinary}
At the precisions of Lemma~\ref{lem:restrictrows}, we call the descended reduction modulo~$p^Q$ of~$P_{T,Q_1}(\rho_{Q_1};x,y)$ the Chern pairing and denote it by~$P_T^{\ord}(\rho;x,y)\in H^0(X_T,\mathscr D_T)$.
\end{notation}

\begin{theorem}[The Chern pairing]\label{thm:ordinary}
Let~$S$ be chosen as in Proposition~\ref{prop:selection}, and take~$K^S$ in Definition~\ref{def:fieldtrace} so that~$K^S\prod_{s\in S}G(\OO_s)$ is the level~$K$ of Setup~\ref{hyp:dimension}. At the precisions of Lemma~\ref{lem:restrictrows} and for fixed~$A_Q$-bases of~$V_j$, the Chern pairing of Notation~\ref{def:ordinary} satisfies
\begin{equation}\label{eq:ord}
 P_S^{\ord}(\rho;x,y)=\eta_S\mathcal L_S(\rho;x,y)\,,\qquad
                p^{d_S}\eta_S\unit I_m\pmod {p^Q}\,,
\end{equation}
for a unique scalar~$\eta_S\in A_Q$; in particular, evaluating at the marks~$\star$ of~\eqref{eq:nu} with~$O=P_S^{\ord}(\Pi\ell;\star)$ and~$D=D_S(\star)$ yields~$p^{d_S}O\unit I_mD\pmod{p^Q}$, establishing the first congruence of~\eqref{eq:twotraces}.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:proportionality} applied to Lemma~\ref{lem:restrictrows} gives~$P_S^{\ord}=\eta_S\mathcal L_S$ with unique~$\eta_S\in A_Q$. We choose~$r$ rows~$\rho_j$ per weight restricting on~$L_j/p^Q$ to reduced integral dual bases of~$\mathscr M_j$ via~\eqref{eq:imageseq} (in bases adapted to~$L_j/p^Q$ and lifted from~$\Lambda_{j,S}/p^Q\Lambda_{j,S}$) and specialize~$(x_s:y_s)=(1:0)$ across~$S$. Then the rows~$\alpha_{js}$ vanish on~$L_j/p^Q$, and the remaining diagonal block reduces~$\Lambda_{j,S}\into Y_S$ of determinant~$p^{\len D_{j,S}}$ up to a unit, giving~$\mathcal L_S(\rho;1,0)\unit p^{d_S}$. For~$P_S^{\ord}$,~$\mathscr Y_s(1,0)=\mathbf v_0$ restores~$G(\OO_s)$ at every~$s\in S$ by Lemma~\ref{lem:changelevel}, reducing~\eqref{eq:fieldtrace} to evaluation on~$c_G(K)$. Because~\eqref{eq:fslant} on integral~$(2j-1)$-cycles computes the reduction of~\eqref{eq:slant} to \'etale cohomology with finite coefficients by Lemma~\ref{lem:realizations} and agrees modulo~$p^Q$ with the dual~$\mathscr M_j$-bases, Lemma~\ref{lem:tensor} identifies~$P_S^{\ord}(\rho;1,0)$ with~$I_m\bmod p^Q$. This proves~$p^{d_S}\eta_S\unit I_m\pmod{p^Q}$ and hence~$p^{d_S}O\unit I_m D\pmod{p^Q}$.
\end{proof}

\begin{corollary}\label{cor:ordinary}
Let~$F$ be totally imaginary and let~$K\subset K_f$ be the first principal congruence level at a prime~$u\nmid p$ of residue characteristic exceeding~$m[F:\Q]+1$. For any finite set~$S$ disjoint from~$p$ and~$u$ satisfying the hypotheses of Sections~\ref{sec:residues} and~\ref{sec:flags} on~$v_p(Ns-1)$ and on the residue characteristic at the precisions of Lemma~\ref{lem:restrictrows} together with~\eqref{eq:indep} in every weight, take~$K^S$ in Definition~\ref{def:fieldtrace} so that~$K^S\prod_{s\in S}G(\OO_s)=K$. If~$Q\ge d_S$, then
\[
 v_p\left([K_f:K]\prod_{j=2}^m q_j(F)\right)
  =v_p(I_m)\ \ge\ \sum_{j=2}^m\len D_{j,S}\,.
\]
In particular, whenever~$r\ge1+\epsilon$ (with~$\epsilon$ from Definition~\ref{def:independent}), choosing~$S$ via Proposition~\ref{prop:selection}(1) gives
\[
 v_p(I_m)\ \ge\ \sum_{j=2}^m\max\{0,\len W_j-\epsilon\}\,.
\]
\end{corollary}
\begin{proof}
Both~\eqref{eq:imageseq} and~\eqref{eq:dimension} hold for any totally imaginary~$F$, with~$c_0$ chosen for its finitely many global and local groups in the weights under consideration. For the present~$S$, the assumed independence~\eqref{eq:indep} allows us to apply Proposition~\ref{prop:proportionality} to Lemma~\ref{lem:restrictrows}, giving~$P_S^{\ord}=\eta_S\mathcal L_S$. As in the proof of Theorem~\ref{thm:ordinary}, we choose rows restricting to reduced integral dual bases on~$L_j/p^Q$ and specialize to~$(x_s:y_s)=(1:0)$ for every~$s\in S$. The determinant contributes~$p^{d_S}$ up to a unit, and Lemma~\ref{lem:changelevel} restores the level at each~$s$, giving~$p^{d_S}\eta_S\unit I_m\pmod{p^Q}$. Since~$Q\ge d_S$, we obtain~$p^{d_S}\mid I_m$ in~$\Z_p$. Theorem~\ref{thm:closed} gives the asserted formula for~$|I_m|$. When~$r\ge1+\epsilon$, taking~$Q>H_m$ and applying Proposition~\ref{prop:selection}(1) directly to~$F$ away from~$p,u$ produces~$S$ satisfying~\eqref{eq:indep} and~$\len(W_j/D_{j,S})\le\epsilon$ for~$2\le j\le m$, whence~$\len D_{j,S}\ge\max\{0,\len W_j-\epsilon\}$.
\end{proof}

\begin{rem}
Total imaginarity alone does not guarantee~\eqref{eq:indep} when~$r=1=\epsilon$. For example, let~$p=2$ and~$F=\Q(\sqrt{-3})$. Then~$2$ is inert in~$F$, the bound~$x^2-xy+y^2\le3/4$ on~$|x|,|y|\le1/2$ shows that~$\OO_F$ is Euclidean, and~$\OO_F[1/2]^\times/(\OO_F[1/2]^\times)^2=\langle -1,2\rangle$. By Kummer theory,~$H^1(U,k(j))$ is generated in every weight by~$-1$ and~$2$, and both become squares at every~$s$ with~$Ns\equiv1\pmod8$, since~$\sqrt2=\zeta_8+\zeta_8^{-1}\in F_s$. Hence all rows at~$S$ annihilate~$L_j/2\subset V^S_{j,1}$ and have combined rank~$\le|S|$ (here~$B_j[2]=0$ because~$L_j/2$ and~$\mathcal T_j/2$ already exhaust~$H^1(U,k(j))$).
\end{rem}

\begin{rem}
The local operations in Theorem~\ref{thm:ordinary} have analogues in two other settings. Restricting to a Borel stabilizer at~$Ns\equiv1\pmod{p^{Q_1}}$, cupping with a torus class, and summing over~$k_s$-flags parallel the derived Hecke operators of~\cite[(22)--(23) and \S4.1]{Ven}. There~$p\nmid m!$ is assumed, whereas we retain~$v_p(m!)$ in~\eqref{eq:ordinarydepth}. Recording unramified and tame-residue coordinates to bound torsion lengths from the evaluation of~$I_m$ in Theorem~\ref{thm:closed} echoes the finite--singular comparison of~\cite[Definition 1.4 and Corollary 13.1(i)]{MR}.
\end{rem}

\subsection{Integral rows with the level retained}\label{sec:introws}

\begin{notation}[The duals~$\Theta_j(Z)$]\label{not:dualrows}
To cap with~$p$-adic integral rows before augmenting~$\mathscr W_{K^T}$ or evaluating chambers, we set~$\Theta_j(Z)=\Hom_{\Z_p}(\mathcal H_j(Z),D_\infty)$ for~$Z=U_T$,~$F$, or~$F_v$.
\end{notation}

\begin{lem}\label{lem:liftrows}
Restriction to~$p^h$-torsion identifies~$\Theta_j(Z)/p^h$ with~$\Hom_{A_h}(\mathcal H_j(Z)[p^h],A_h)$, and for~$Z=U_T$ or~$F_v$ there is an exact sequence
\begin{equation}\label{eq:localext}
 0\to H^2(Z,\Z_p(j))^\#\to\Theta_j(Z)\to
            (H^1(Z,\Z_p(j))_{\tf})^\vee\to0\,,
 \qquad M^\#=\Hom_{\Z_p}(M,D_\infty)\,.
\end{equation}
\end{lem}
\begin{proof}
Injectivity of~$D_\infty$ over~$\Z_p$ makes restriction~$\Theta_j(Z)\to\Hom_{A_h}(\mathcal H_j(Z)[p^h],A_h)$ surjective, and any functional killing~$\mathcal H_j(Z)[p^h]$ factors through~$p^h:\mathcal H_j(Z)\to p^h\mathcal H_j(Z)$ and extends to~$p^h\Theta_j(Z)$. For~$Z=U_T$ or~$F_v$, finiteness of~$H^2(Z,\Z_p(j))$ makes the sequence~$0\to H^1(Z,\Z_p(j))_{\tf}\otimes_{\Z_p}D_\infty\to\mathcal H_j(Z)\to H^2(Z,\Z_p(j))\to0$ exact, and its Pontryagin dual gives~\eqref{eq:localext} via~$\operatorname{End}_{\Z_p}(D_\infty)=\Z_p$.
\end{proof}

We fix lifts in~$\Theta_j(F_v)$ of the rows of~$\Pi_{v,j}$; by Lemma~\ref{lem:liftrows}, the mod-$p^h$ reductions of these lifts evaluate~$\Pi_{v,j}$ on locally integrally liftable classes. Because any discrete category~$\mathcal C$ satisfies
\begin{equation}\label{eq:dualcats}
 H^i(\mathcal C,\Z_p)=\Hom_{\Z_p}(H_i(\mathcal C,D_\infty),D_\infty)
\end{equation}
termwise via~$\operatorname{End}_{\Z_p}(D_\infty)=\Z_p$ (dualizing~$A_h\into D_\infty$ to reduction modulo~$p^h$) and~\eqref{eq:fslant} passes to the colimit over~$h$, extending any~$\mathbf r\in\Theta_j(U_T)$ to~$\Theta_j(F)$ defines~$a(\mathbf r)\in H^{2j-1}(\mathcal R_H,\Z_p)$ whose restriction to each~$\mathcal R_\Gamma$, for~$\Gamma$ as in Lemma~\ref{lem:unram}, is independent of the extension by Lemma~\ref{lem:unram}.

\begin{lem}\label{lem:ctsrow}
For any compact subgroup~$K_\circ\subset\GL_m(F_v)$ ($v\mid p$) and any discrete subgroup~$\Gamma\subset H$ whose image lies in~$K_\circ$, each~$\mathbf r_v\in\Theta_j(F_v)$ defines a class in~$H^{2j-1}_{\mathrm{cts}}(K_\circ,\Z_p)$ whose pullback to~$B\Gamma$ agrees with~$a(\mathbf r_v\circ\loc_v)|_{B\Gamma}$. Here~$a(\mathbf r_v\circ\loc_v)$ is formed using the indicated functional on~$\mathcal H_j(F)$ itself.
\end{lem}
\begin{proof}
We set~$C_h^\bullet=C^\bullet_{\mathrm{cts}}(G_{F_v},A_h(j))$ and define~$C_\infty^\bullet$ similarly with~$D_\infty(j)$. We identify~$A_h$ with~$D_\infty[p^h]$ by~$\iota_h(x)=p^{-h}\wt x\bmod\Z_p$, with the corresponding twist on Galois cochains. We pull~$\mathbf r_v$ back to~$Z^1(C_\infty^\bullet)$ and extend it to a~$\Z_p$-linear map~$\lambda_\infty:C_\infty^1\to D_\infty$ by injectivity. The map~$\lambda_\infty$ kills boundaries, and its restriction to~$C_h^1$ takes values in~$D_\infty[p^h]$ and hence gives a map of complexes~$\lambda_h:C_h^\bullet\to A_h[-1]$. For~$n\ge h$, let~$r_{n,h}$ denote reduction on cochains or scalars. For~$c\in C_n^1$ we have
\begin{equation}\label{eq:continuousrows}
 \iota_h\lambda_h(r_{n,h}c)
 =\lambda_\infty(p^{n-h}\iota_n c)
 =p^{n-h}\iota_n\lambda_n(c)
 =\iota_h r_{n,h}\lambda_n(c).
\end{equation}
Two extensions differ by a map vanishing on~$Z^1(C_\infty^\bullet)$. This difference factors through~$\im d^1$, and the resulting map extends to~$C_\infty^2$ by injectivity, which gives a homotopy restricting to every~$h$.

We apply~$\lambda_h$ to the continuous Chern class obtained from~\eqref{eq:germ} at level~$h$, using the slant convention of Section~\ref{sec:periods}. In each simplicial degree, this operation is postcomposition on locally constant functions. Naturality of the Chern class under reduction and~\eqref{eq:continuousrows} give compatible classes in~$H^{2j-1}_{\mathrm{cts}}(K_\circ,A_h)$ for all~$h$.

We take an open normal uniform pro-$p$ subgroup~$V$ of~$K_\circ$. Its mod-$p$ cohomology is exterior on~$\dim V$ generators of degree one~\cite[V, Proposition 2.5.7.1]{Laz}, \cite[Theorem 5.1.5]{SW}. Induction on~$h$ and the spectral sequence for~$V\subset K_\circ$ with finite quotient give the finiteness of every~$H^i_{\mathrm{cts}}(K_\circ,A_h)$. The cochains reduce surjectively by lifting finitely many values, and the inverse systems of these finite cohomology groups have vanishing~$\varprojlim^1$, so the compatible classes determine a unique class in~$H^{2j-1}_{\mathrm{cts}}(K_\circ,\Z_p)$. On a finite-coefficient cycle of~$B\Gamma$, restriction of the simplicial bundle gives the map~\eqref{eq:fslant} followed by localization and the prescribed row. Every~$D_\infty$-homology class comes from some~$A_h$ by exactness of filtered colimits, so~\eqref{eq:dualcats} gives the asserted equality over~$\Z_p$.
\end{proof}

\begin{notation}[Integral rows]\label{not:integral}
For an ordered tuple~$\mathbf r=(\mathbf r_{ji})$ with~$\mathbf r_{ji}\in\Theta_j(U_T)$ and~$\sum_{j,i}(2j-1)=d$, we set
\begin{equation}\label{eq:cap}
 Z_{T,K^T}(\mathbf r)=
     \left(\smile_{j,i}a(\mathbf r_{ji})\right)\cap\mathfrak c_{T,K^T}
        \in H_0(\mathscr C_H(V_{T,K^T})\otimes\Z_p).
\end{equation}
\end{notation}
The class~$Z_{T,K^T}(\mathbf r)$ is independent of the field extensions of~$\mathbf r_{ji}$ (via the~$\mathcal R_\Gamma$-orbit decomposition over~$\Z_p$ and~\eqref{eq:dualcats}) and commutes with~\eqref{eq:level} and~\eqref{eq:closecell}. After augmentation,~$\mathrm{inc}_{B_T^{\mathrm{cell}}}^{-1}$, and pairing modulo~$p^{Q_1}$ with~$\boxtimes_{s\in T}\mathscr Y_s(x_s,y_s)$, it evaluates to~$P_{T,Q_1}(\mathbf r\bmod p^{Q_1};x,y)$. Here~$\mathbf r_{ji}\bmod p^{Q_1}$ is viewed in~$\Hom_{A_{Q_1}}(H^T_{j,Q_1},A_{Q_1})$ by Lemma~\ref{lem:liftrows} and~\eqref{eq:degreeone}. At the precisions of Lemma~\ref{lem:restrictrows}, we set
\begin{equation*}
 \rho_{ji}=(\mathbf r_{ji}\bmod p^Q)|_{V^T_{j,Q}}\,.
\end{equation*}
Then~$\mathbf r_{ji}\bmod p^{Q_1}$ is an extension~$\rho_{ji,Q_1}$ of~$\rho_{ji}$ as in the proof of Lemma~\ref{lem:restrictrows}, and Notation~\ref{def:ordinary} gives
\begin{equation*}
 P_{T,Q_1}(\mathbf r\bmod p^{Q_1};x,y)\bmod p^Q=P_T^{\ord}(\rho;x,y)\,.
\end{equation*}
The value depends on the rows~$\mathbf r$. For~$T=S$ and the rows~$\mathbf r$ of Notation~\ref{not:localchern}, we have~$\rho=\Pi\ell$, the rows of~\eqref{eq:D}, since the lifts fixed above evaluate~$\Pi_{v,j}$ on locally integrally liftable classes. When two sets~$T$ are compared, as in Proposition~\ref{prop:eulercap}, the rows on both sides are restrictions of the same elements of~$\Theta_j(F)$.

%% file: lichtenbaum/sections/euler.tex
\section{The Euler factor at an additional place}\label{sec:euler}

At the auxiliary prime~$w\nmid p$, we construct an integral pairing between rational flags and the building~$\buildings_w$ for arbitrary~$q=Nw$. On the locally finite fundamental cycle of any apartment, this pairing evaluates with degree~$1$ up to orientation. At the empty flag, it induces a map~$\mathrm{ev}_\varnothing:C_c^\bullet(\buildings_w,\Z)\to\Z$ such that~$\Phi_m(q)\mathrm{ev}_\varnothing$ is equivariantly chain homotopic to~$\Phi_m(q)e_w \mathbf v_0$ for the~$m$-th cyclotomic polynomial~$\Phi_m$ and the type-zero vertex sum~$\mathbf v_0$. Keeping standard level above~$p$ until the comparison~\eqref{eq:edge} has been applied, we cancel the extra~$p$-power dividing~$\Phi_m(q)$ at higher precision in Corollary~\ref{cor:prelocal}.

\subsection{Sectors in the building}

We set~$C=C_*(\buildings_w,\Z)$,~$L=C_*^{\lf}(\buildings_w,\Z)$, and~$B=C_c^\bullet(\buildings_w,\Z)$, placing~$B_{-j}=C_c^j(\buildings_w,\Z)$ with the dual differential~$d_Ba=(-1)^{j+1}a\partial$ so that~$a^\vee=(-1)^{t(t+1)/2}a$ for~$\deg a=t$ satisfies~$(-1)^{t^2}a^\vee(u)=(-1)^{t(t-1)/2}a(u)=s_ta(u)$ on~$t$-chains~$u$, recovering~\eqref{eq:evalsign}. Let~$\mathscr S_w$ denote the augmented chain complex of flags~$\mathcal W=(W_1,\ldots,W_t)$ of proper nonzero subspaces of~$F_w^m$ in degree~$t$ with single-subspace deletion boundary. For~$P\in\mathrm{Par}$, let~$W(P)$ be the smallest nonzero member of its flag, extended to~$F_w$. The map~$W_*:\mathscr S_F\to\mathscr S_w$ sends~$[P_0<\cdots<P_{t-1}]$ to~$[W(P_0),\ldots,W(P_{t-1})]$, with repetitions giving zero. The map~$W_*$ is a chain map since~$P\subseteq P'$ gives~$W(P)\subseteq W(P')$.

\begin{lem}\label{lem:sectors}
There is a chain map~$\Psi:\mathscr S_w\otimes C\to L$, equivariant for type-preserving linear automorphisms, with the following properties. Its component~$\Psi_\varnothing:C\into L$ at the empty flag is the standard inclusion, and its value~$\Psi_{\mathcal W}\sigma$ on a flag~$\mathcal W$ of length~$t$ and simplex~$\sigma$ is~$(-1)^t$ times the oriented sector swept out from~$\sigma$ in the directions of~$\mathcal W$. Moreover, whenever a finite type-preserving group fixes both~$\sigma$ and~$\mathcal W$,~$\Psi_{\mathcal W}\sigma$ coincides with the corresponding sector inside the fixed subcomplex.
\end{lem}
\begin{proof}
We represent apartment points~$x$ as additive norms~$\sum_i a_i e_i\mapsto\min_i(v_w(a_i)+x_i)$ modulo~$\R\one$, where~$v_w$ is the normalized valuation of~$F_w$. Then Lemma~\ref{lem:flagchain} supplies an ordered basis~$(e_1,\ldots,e_m)$ of~$F_w^m$ in which each~$W_i$ is an initial segment and~$\sigma$ lies in the associated apartment. For~$u=(u_1,\ldots,u_t)\in\R_{\ge0}^t$, we set
\begin{equation}\label{eq:sector}
 h_{\mathcal W}(u,x)=x+\sum_{i=1}^t u_i\one_{\{1,\ldots,\dim W_i\}}
                    \quad\text{in }\R^m/\R\one\,.
\end{equation}
If~$e'_j=\sum_i a_{ij}e_i$ is a second adapted basis with~$v_w(a_{ij})+x_i\ge x'_j$ whenever~$a_{ij}\ne0$, block upper triangularity forces the added coordinates~$d_i(u)$ in~\eqref{eq:sector} to satisfy~$d_i(u)\ge d_j(u)$ on nonzero entries. This preserves both norm inequalities and shows that~$h_{\mathcal W}$ is basis-independent, with~$u_i=0$ deleting~$W_i$.

Orienting~$\R_{\ge0}^t\times\sigma$ by~$(u_1,\ldots,u_t,\sigma)$ as in~\eqref{or:sector}, we subdivide along integer~$u_i$-hyperplanes and preimages of target affine walls into a locally finite family of bounded polytopes. We assign to each face~$\mathcal Q$ the vertex~$v(\mathcal Q)$ of least type in the minimal closed simplex carrying the image under~$h_{\mathcal W}$ of the barycenter of~$\mathcal Q$, and we define for~$n=t+\dim\sigma$
\[
 \Psi_{\mathcal W}\sigma=(-1)^t
 \sum_{\mathcal Q_0<\cdots<\mathcal Q_n}\epsilon(\mathcal Q_\bullet)
            [v(\mathcal Q_0),\ldots,v(\mathcal Q_n)]\,,
\]
where~$\epsilon(\mathcal Q_\bullet)\in\{\pm1\}$ compares ordered barycenters with the product orientation and degenerate simplices vanish. Because relative interiors map into open simplices, all cuts and least-type vertices restrict intrinsically to shared simplex faces and parameter faces~$u_i=0$, and recovering~$u_i$ from coordinate jumps across~$\mathcal W$ bounds the parameters meeting the compact closed star of any target simplex, ensuring local finiteness. Internal faces cancel in pairs, the~$\sigma$-boundary carries sign~$(-1)^t$, and the outward normal~$-\partial/\partial u_i$ at~$u_i=0$ contributes~$(-1)^i$ against~$(-1)^{t-1}$. Hence~$\partial\Psi_{\mathcal W}-(-1)^t\Psi_{\mathcal W}\partial=\sum_{i=1}^t(-1)^{i-1}\Psi_{\mathcal W\sm W_i}$. At~$t=0$ the only nondegenerate term starts at the vertex of greatest type and adds the other vertices in decreasing order. The barycentric orientation sign cancels the reversal, so~$\Psi_\varnothing\sigma=\sigma$. When a finite type-preserving group fixes~$\sigma$ and~$\mathcal W$, pointwise invariance of~$h_{\mathcal W}(u,x)$ fixes every minimal carrier simplex pointwise and keeps all cuts and least-type vertices inside the fixed subcomplex.
\end{proof}

Because~$C\to\Z$ is a quasi-isomorphism,~$\Psi$ represents a roof~$\mathscr S_w\xleftarrow{\sim}\mathscr S_w\otimes C\xto{\Psi}L$ in the equivariant derived category.

\begin{lem}\label{lem:transportsector}
The roof~$\mathscr S_w\xleftarrow{\sim}\mathscr S_w\otimes C\xto{\Psi}L$ of Lemma~\ref{lem:sectors} restricts to any closed contractible subcomplex stable under the acting group and under~$h_{\mathcal W}$ in the chosen directions. This roof is natural under projective coordinate changes intertwining type-preserving actions (including cyclic shifts of types).
\end{lem}
\begin{proof}
Replacing~$C$ by~$C_*(\buildings'_w,\Z)$ on a closed contractible~$h_{\mathcal W}$-stable subcomplex~$\buildings'_w$ (such as the convex fixed locus of a finite group) preserves the augmentation quasi-isomorphism and lands in~$C_*^{\lf}(\buildings'_w,\Z)\subset L$. Under a projective change of type order, the two least-type vertex maps on the barycentric subdivision are contiguous within each minimal carrier simplex, so the simplicial prism between them respects parameter faces, stays locally finite by the same compact-star parameter bound, and (multiplied by~$(-1)^t$) furnishes an equivariant chain homotopy on~$\mathscr S_w\otimes C$ identifying the two derived morphisms.
\end{proof}

To turn the roof into an explicit chain map required by Lemma~\ref{lem:cut}, we pair~$B$ with~$L$ and define~$B\to B\otimes C$ on~$a\in B_{-j}$ by
\begin{equation}\label{eq:awsector}
 a\longmapsto
 \sum_{\substack{i\ge0\\\dim\tau=j+i}}(-1)^{(j+1)i}
  a(\tau_{[0,j]})\tau^*\otimes\tau_{[j,j+i]}\,,
\end{equation}
where~$\tau^*$ is dual to~$\tau$ and~$\tau_{[h,k]}$ is the face spanning vertices~$h,\ldots,k$ in type order.

\begin{lem}\label{lem:sectoraw}
The formula~\eqref{eq:awsector} defines a chain map whose composite with augmentation~$C\to\Z$ is~$\id_B$ and whose equivariant derived class is independent of which type comes first.
\end{lem}
\begin{proof}
We dualize the first factor of the Alexander--Whitney diagonal on a~$(j+i+1)$-simplex. Then deleting vertex~$r\le j$ in~$\tau^*$ carries sign exponent~$(j+1)i+j+i+1+r\equiv j+1+(j+2)i+r\pmod2$ matching~$d_B$. For~$r\ge j+1$, deleting~$r$ in~$\tau^*$ and deleting~$r$ from the tail give the same face with the opposite parities~$(j+1)i+j+i+1+r$ and~$(j+1)(i+1)+i+1+r$, so these two terms cancel. Deleting the first vertex~$r=j$ of the tail carries the exponent~$(j+2)i\bmod 2$ and supplies the terminal face of~$a(\tau_{[0,j+1]})$ in~$d_Ba$. Local finiteness makes the sum finite, and augmentation retains only~$i=0$ to return~$a$. Cyclically shifting the type order re-forms~\eqref{eq:awsector} with the same positional signs and still inverts the unique augmentation~$C\to\Z$ in the equivariant derived category.
\end{proof}

Applying~\eqref{eq:awsector} to~$B\otimes\mathscr S_w$, braiding~$C$ past~$\mathscr S_w$, and evaluating against~$\Psi$ gives at~$|\mathcal W|=j$ the locally constant flag functional
\begin{equation}\label{eq:localeuler}
 Z_{\mathcal W}(a)=\sum_{i,\tau}(-1)^i a(\tau_{[0,j]})
                  \tau^*(\Psi_{\mathcal W}\tau_{[j,j+i]})\,,
\end{equation}
in the order~$B\otimes\mathscr S_w$. We extend~$Z$ linearly in the flag. For a flag~$\mathcal W$ of length~$j$ and~$a\in B_{-j}$, the interchange of factors gives
\[
 \wt y_w(\mathcal W\otimes a)=(-1)^{j^2}Z_{\mathcal W}(a)\,,\qquad
 y_w=\wt y_w\circ(W_*\otimes1)\,.
\]
Extending by zero in other degrees gives the chain maps
\begin{equation}\label{eq:pairsector}
 \wt y_w:\mathscr S_w\otimes B\longrightarrow\Z\,,\qquad
 y_w:\mathscr S_F\otimes B\longrightarrow\Z\,,\qquad \mathrm{ev}_\varnothing:B\to\Z\,,\qquad \mathrm{ev}_\varnothing(a)=Z_\varnothing(a)\,,
\end{equation}
with~$y_w$ satisfying~\eqref{eq:yunip} because~$R_{\mathrm u}(P)(F)$ fixes every coarsening of~$P$.

\subsection{The two evaluations}

When~$F_w^m$ splits into an ordered direct sum of lines, the spherical and affine apartments carry compatible orientations up to a single common sign.

\begin{lem}\label{lem:aptvalue}
For any direct-sum decomposition of~$F_w^m$ into ordered lines, pairing~$\wt y_w$ of~\eqref{eq:pairsector} with the alternating sum over~$\mathfrak S_m$ of the corresponding full flags evaluates~$B$ on the locally finite fundamental cycle of the associated affine apartment up to one orientation sign. If the lines are defined over~$F$, the same holds for~$y_w$ on the barycentric subdivision of the corresponding alternating sum of rational flags.
\end{lem}
\begin{proof}
We replace~$C$ in the roof of Lemma~\ref{lem:sectors} by the chains of the affine apartment for the stabilizer of the ordered line decomposition. Then the~$m!$ Weyl sectors from a fixed apartment vertex tile the apartment once with~$\mathfrak S_m$-parameter signs canceling the alternating sum, and starting chains of positive degree vanish in top locally finite apartment homology by dimension; thus the pairing factors equivariantly through augmentation of the starting chains. Indeed, let~$A_{\mathrm{apt}}$ be the alternating sum of the full flags, which have length~$l=m-1$. Since~$\partial A_{\mathrm{apt}}=0$ and~$\Psi(A_{\mathrm{apt}}\otimes[v,v'])=0$ in degree~$l+1$ for every edge~$[v,v']$ of the building, the chain map identity gives~$0=(-1)^l\bigl(\Psi(A_{\mathrm{apt}}\otimes v')-\Psi(A_{\mathrm{apt}}\otimes v)\bigr)$. Thus, by connectedness, in the sole surviving term~$i=0$ of~\eqref{eq:localeuler} for~$j=l$, we may replace the last vertex of each chamber by a fixed apartment vertex.

For rational lines, we regard each subflag of a full flag as the parabolic subgroup stabilizing it. The barycentric subdivision of the flag is then a chain in~$\mathscr S_F$. Exactly one maximal chain of faces in this subdivision, obtained by deleting the smallest subspace successively, is sent by~$W_*$ to a nondegenerate flag. This flag is the original one, with coefficient one. Hence~$y_w=\wt y_w\circ(W_*\otimes1)$ reduces the second assertion to the first.
\end{proof}

At the empty flag,~\eqref{eq:localeuler} specializes to
\begin{equation}\label{eq:emin}
 Z_\varnothing=\sum_{\tau\subset\buildings_w}(-1)^{\dim\tau}[\min\tau]\,.
\end{equation}
We encode the sum~$\mathbf v_i$ of all type-$i$ vertices by~$Y^i\in\Z[Y]/(Y^m-1)$ (so~$\mathbf v_0$ corresponds to~$1$), and we denote the number of~$i$-planes in~$k_w^h$ by~$\qbin{h}{i}_q$. We now identify~$Z_\varnothing$ modulo equivariant boundaries.

\begin{lem}\label{lem:edges}
The vertex chain~\eqref{eq:emin} corresponds to~$P_m(Y)=\prod_{i=1}^{m-1}(Y-q^i)$ in~$\Z[Y]/(Y^m-1)$, and
\begin{equation}\label{eq:edge}
 \Phi_m(q)\big(\mathrm{ev}_\varnothing-e_w \mathbf v_0\big):B\longrightarrow\Z
\end{equation}
is~$\SL_m(F_w)$-equivariantly chain null-homotopic.
\end{lem}
\begin{proof}
We compute the coefficient of each vertex separately. Fix a vertex~$v=[L]$ of type~$h$. The simplices~$\tau$ with~$\min\tau=v$ correspond to flags in~$L/\varpi_w L\cong k_w^m$ with codimensions in~$\{1,\ldots,n\}$ ($n=l-h$), hence, after passing to annihilators in the dual space, to flags of dimensions in~$\{1,\ldots,n\}$, including the empty flag for the vertex itself. For a fixed~$i$-plane, $1\le i\le n$, the alternating sum over flags ending there is its subspace-lattice M\"obius value $(-1)^i q^{\binom{i}{2}}$. Telescoping via~$\qbin{m}{i}_q=\qbin{m-1}{i-1}_q+q^i\qbin{m-1}{i}_q$ gives the coefficient~$c_{m,n}=\sum_{i=0}^n\qbin{m}{i}_q(-1)^i q^{\binom{i}{2}}=(-1)^n q^{\binom{n+1}{2}}\qbin{m-1}{n}_q$ at~$Y^{m-1-n}$, which satisfies~$c_{m,n}=c_{m-1,n}-q^{m-1}c_{m-1,n-1}$ by~$\qbin{m-1}{n}_q=\qbin{m-2}{n}_q+q^{m-1-n}\qbin{m-2}{n-1}_q$ and hence builds~$P_m(Y)=\prod_{i=1}^{m-1}(Y-q^i)$ from~$P_1=1$.

Because the sum of oriented edges from type~$h$ to type~$h+t$ ($1\le t<m$) has boundary~$\qbin{m}{t}_q(\mathbf v_{h+t}-\mathbf v_h)$, we set~$D=\Z[z]$,~$\mathscr A=D[Y]/(Y^m-1)$, and~$I=\sum_{t=1}^{m-1}\qbin{m}{t}_z(Y^t-1)\mathscr A$. We identify $\mathscr A$ with the free $D$-module on $\Z/m\Z$. For each $\ell^{n_\ell}\parallel m$ and $1\le i\le n_\ell$, we split the projection $D[\Z/\ell^i\Z]\to D[\Z/\ell^{i-1}\Z]$ as a map of $D$-modules by lifting each basis element to its least nonnegative representative. The bottom summand at $i=0$ and the successive kernels give a decomposition in which projection to level $j$ kills exactly the summands of levels $i>j$. Tensoring these decompositions via the Chinese remainder theorem gives a decomposition $\mathscr A=\bigoplus_{f\mid m}\mathscr A_f$ into free~$D$-modules such that~$\ker(\mathscr A\to D[Y]/(Y^\delta-1))=\bigoplus_{f\nmid \delta}\mathscr A_f$ for every~$\delta\mid m$,~$\mathscr A_1=D\cdot1$, and~$(Y^t-1)\mathscr A=\bigoplus_{f\nmid t}\mathscr A_f$. For each~$1<f\mid m$, the exponent~$\lfloor m/\delta\rfloor-\lfloor t/\delta\rfloor-\lfloor(m-t)/\delta\rfloor$ of~$\Phi_\delta(z)$ ($\delta>1$) in~$\qbin{m}{t}_z$ shows that~$\Phi_{(f)}=\prod_{f\mid \delta\mid m}\Phi_\delta(z)$ divides~$\qbin{m}{t}_z$ whenever~$f\nmid t$.

At a maximal ideal of residue characteristic~$\ell$, if~$\bar z\ne0$ has order~$o_z$, the indices~$\delta$ for which~$\Phi_\delta(z)$ lies in the ideal form the chain~$o_z\ell^i$ ($i\ge0$). For~$\bar z=0$ the chain is empty. We take~$t$ to be the largest member of this chain such that~$t\mid m$ and~$f\nmid t$, or~$1$ if no such member exists. For~$\delta>1$ in the chain, the exponent above is~$1$ precisely when~$t\bmod \delta>m\bmod \delta$. It is zero if~$\delta\mid t$. If~$\delta>t$ and~$\delta\nmid m$, then~$t\mid \delta$ and~$t\mid m$, so~$m\bmod \delta$ is a positive multiple of~$t$. This leaves the indices~$\delta\mid m$ with~$f\mid \delta$, by maximality of~$t$. Thus~$\qbin{m}{t}_z/\Phi_{(f)}$ is a local unit. Hence~$(\qbin{m}{t}_z:f\nmid t)=(\Phi_{(f)})$ and~$I=\bigoplus_{1<f\mid m}\Phi_{(f)} \mathscr A_f$.

We set~$P(Y)=\prod_{i=1}^{m-1}(Y-z^i)$. Then~$P(Y)-P(1)$ has zero~$\mathscr A_1$-component, and for every~$1<\delta\mid m$ with~$\delta<m$ its reduction modulo~$(Y^\delta-1,\Phi_\delta(z))$ vanishes because~$\prod_{i=1}^\delta(Y-z^i)\equiv Y^\delta-1\pmod{\Phi_\delta(z)}$. Hence the~$\mathscr A_f$-component of~$P(Y)-P(1)$ is divisible by~$\prod_{f\mid \delta\mid m,\,\delta<m}\Phi_\delta(z)=\Phi_{(f)}/\Phi_m(z)$, and~$\Phi_m(z)(P(Y)-P(1))$ lies in~$I$. Specializing~$z=q$ (where~$P_m(1)=e_w$) produces an~$\SL_m(F_w)$-invariant locally finite edge chain~$E$ with~$\partial E=\Phi_m(q)(Z_\varnothing-e_w \mathbf v_0)$, so~$a\mapsto -a(E)$ on~$B_{-1}$ gives the desired homotopy.
\end{proof}

\subsection{Restoring level at~$w$ after applying a Chern class}

\begin{notation}[Level at the auxiliary place]\label{not:sector}
Let~$K^+$ be the compact open level away from~$S\cup\{w\}$ such that~$K^+\prod_{s\in S\cup\{w\}}G(\OO_s)$ is the level~$K$ of Setup~\ref{hyp:dimension}. Thus~$K^+$ is standard above~$p$ and keeps the first principal congruence level at the prime~$u\notin S\cup\{w\}$ of Notation~\ref{not:buildings}. We set~$K^S=K^+K_w$ with~$K_w=G(\OO_w)$ the stabilizer of~$o_w$, set~$V=B_S^{\mathrm{cell}}\otimes \mathscr W_{K^+}$, and let~$\pi_w:V_{S,K^S}\to V$ forget the~$w$-coset. In the notation of Section~\ref{sec:cut}, we set
\begin{equation}\label{eq:zw}
 z_w=L_{y_w}\mathfrak c_{S\cup\{w\},K^+}
       \in H_d(H;V)=\bigoplus_{[g]}H_d(\Gamma_g;B_S^{\mathrm{cell}})\,,
\end{equation}
where~$[g]\in H\backslash G(\A_{F,f}^{S\cup\{w\}})/K^+$ and~$\Gamma_g=H\cap gK^+g^{-1}$ imposes no integrality at~$w$.
\end{notation}

\begin{lem}\label{lem:closeprime}
In~$H_d(\mathscr C_H(V))$, we have
\begin{equation}\label{eq:eulerlevel}
 \Phi_m(q)(\mathrm{inc}_V)_*z_w
  =\Phi_m(q)e_w(\pi_w)_*\mathfrak c_{S,K^S}\,.
\end{equation}
\end{lem}
\begin{proof}
By~\eqref{eq:cut},~$(\mathrm{inc}_V)_*z_w$ is induced by~$\mathrm{ev}_\varnothing$ of~\eqref{eq:pairsector}, which after multiplication by~$\Phi_m(q)$ is equivariantly homotopic on terminal coinvariants to~$\Phi_m(q)e_w \mathbf v_0$ by~\eqref{eq:edge}. Since~$\pi_w\circ\eta_w$ evaluates degree-zero cochains on~$\mathbf v_0$ and vanishes elsewhere,~\eqref{eq:closecell} yields~\eqref{eq:eulerlevel}.
\end{proof}

\begin{notation}[Local Chern products]\label{not:localchern}
At each~$v\mid p$, we set~$G_v^1=\SL_m(\OO_v)$ and~$d_v=r_v(m^2-1)$, and we let~$a_v^{\ord}\in H^{d_v}_{\mathrm{cts}}(G_v^1,\Z_p)$ be the cup product of the continuous integral Chern classes from~\eqref{eq:localext} lifting~$\Pi_{v,j}$. We set~$a_p=\boxtimes_{v\mid p}a_v^{\ord}$, which acts on the~$[g]$-summand of~\eqref{eq:zw} via~$\gamma\mapsto(g_v^{-1}\gamma g_v)_{v\mid p}$ (well defined because~$w\nmid p$ and~$K^+$ is standard above~$p$). Let~$\mathbf r$ be the global rows obtained by pulling back along~$\loc_v$ the lifts in~$\Theta_j(F_v)$ of the rows of~$\Pi_{v,j}$ fixed in Section~\ref{sec:introws}, ordered accordingly, and absorb any fixed overall sign into the orientation.
\end{notation}

\begin{prop}\label{prop:eulercap}
For the cup product~$a_p$ and its ordered rows~$\mathbf r$, set~$q=Nw$, so that~$\phi=v_p(\Phi_m(q))$ (Setup~\ref{hyp:global}). Then
\begin{equation}\label{eq:eulercap}
 p^\phi(\mathrm{inc}_V)_*(a_p\cap z_w)=
      p^\phi e_w(\pi_w)_* Z_{S,K^S}(\mathbf r)
                        \quad\text{in }H_0(\mathscr C_H(V)\otimes\Z_p)\,.
\end{equation}
\end{prop}
\begin{proof}
We use the same extensions of~$\mathbf r$ to~$\Theta_j(F)$ on both sides. On each summand~$\Gamma_g$ of~\eqref{eq:zw}, the constant matrix~$g_v\in\SL_m(F_v)$ intertwines~$\iota_{v,g}(\gamma)=g_v^{-1}\gamma g_v\in G_v^1$ with~$\Gamma_g\subset\SL_m(F_v)$. Hence base change of the standard bundle and~\eqref{eq:germ} equate~\eqref{eq:fslant} composed with~$\loc_v$ and the local row on every~$A_h$-cycle of~$B\Gamma_g$ with~$\iota_{v,g}$-pullback of the continuous row of Lemma~\ref{lem:ctsrow} via~\eqref{eq:continuousrows}. Passing to the~$D_\infty$-colimit via~\eqref{eq:dualcats} identifies~$\big(\smile_{j,i}a(\mathbf r_{ji})\big)|_{B\Gamma_g}$ with~$\iota_{p,g}^*a_p$ over~$\Z_p$, where~$\iota_{p,g}=(\iota_{v,g})_{v\mid p}$. We apply the orbit decomposition~\eqref{eq:perm} together with Shapiro's lemma, as in the proof of Lemma~\ref{lem:fieldtrace}, with~$T=S\cup\{w\}$ and~$B_S^{\mathrm{cell}}$-coefficients. Under this decomposition, cap product commutes both with~$\mathrm{inc}_V$ on~$z_w$ and with~$\pi_w$ into~\eqref{eq:cap}, so capping~\eqref{eq:eulerlevel} with~$\smile a(\mathbf r_{ji})$ and dividing by the~$\Z_p$-unit~$\Phi_m(q)/p^\phi$ gives~\eqref{eq:eulercap}.
\end{proof}

\begin{defn}[The finite-coefficient pairing]\label{def:fixedtrace}
For arbitrary finite-coefficient classes~$c_v\in H^{d_v}_{\mathrm{cts}}(G_v^1,A_h)$ ($Q_1\ge h$, reducing~$\mathscr Y_s(x_s,y_s)$ from~$A_{Q_1}$ to~$A_h$), we define the multilinear pairing
\begin{equation}\label{eq:fixedtrace}
 \mathcal M_{S,h}\big((c_v)_v;x,y\big)=
 \left\langle \boxtimes_{s\in S}\mathscr Y_s(x_s,y_s),
      \mathrm{aug}_*\big((\boxtimes_{v\mid p}c_v)\cap z_w\big)\right\rangle
 \quad\text{in }A_h[x_s,y_s:s\in S]\,,
\end{equation}
where~$\mathrm{aug}_*$ is induced by the map~$\mathscr W_{K^+}\to\Z$ sending each coset to~$1$, with coefficients in~$A_h$.
\end{defn}

\begin{corollary}\label{cor:prelocal}
Whenever~$Q_1\ge Q+\max\{c_0,v_p(m!),\phi\}$, we have
\begin{equation}\label{eq:prelocal}
 \mathcal M_{S,Q_1}\big((a_v^{\ord}\bmod p^{Q_1})_v;x,y\big)
          \equiv e_w P_S^{\ord}(\Pi\ell;x,y)\pmod{p^Q}\,.
\end{equation}
\end{corollary}
\begin{proof}
Reducing~\eqref{eq:eulercap} modulo~$p^{Q_1}$, augmenting~$\mathscr W_{K^+}$ (which undoes~$\mathrm{inc}_V$ on the left via~$\mathrm{inc}_{B_S^{\mathrm{cell}}}^{-1}$ and composes with~$\pi_w$ on the right as the full augmentation of~$\mathscr W_{K^S}$ in~\eqref{eq:cap}), and pairing against~$\boxtimes_{s\in S}\mathscr Y_s(x_s,y_s)$ shows that~$p^\phi$ annihilates the difference of the two~$A_{Q_1}$-polynomials. Hence this difference lies in~$p^{Q_1-\phi}A_{Q_1}\subset p^Q A_{Q_1}$, and Lemma~\ref{lem:restrictrows} identifies the reduced right-hand side modulo~$p^Q$ with~$e_w P_S^{\ord}(\Pi\ell;x,y)$.
\end{proof}

To evaluate~\eqref{eq:fixedtrace} by fixed points in Part~III, we next construct local classes with finite coefficients on~$G_v^1$ (Definition~\ref{def:jstar}, transported in Definition~\ref{def:dagger}) whose images in the reduction modulo~$p^b$ of~$H^{d_v}_{\mathrm{cts}}(G_v^1,\Z_p)_{\tf}$ (Lemma~\ref{lem:measure}) compare with~$a_v^{\ord}$, while keeping these classes themselves prior to torsion-free projection for the Part~IV fixed-point calculation.

%% file: lichtenbaum/sections/adjoint.tex
\section{The local class from the arithmetic quotient}\label{sec:adjoint}

\begin{setup}[Local groups]\label{hyp:localgroups}
Returning to the auxiliary field~$F'$ of Section~\ref{sec:planes} with unique prime~$\mathfrak p\mid p$ and completion~$\mathcal K=F'_{\mathfrak p}$, we set
\begin{equation}\label{eq:Gmu}
 \mu=\mu_{p^{a'}}(\mathcal K)\,,\qquad
 G_\mu=\{g\in\GL_m(\OO_{\mathcal K}):\det g\in\mu\}\,,\qquad G^1=\SL_m(\OO_{\mathcal K})\,,
\end{equation}
both of~$p$-adic analytic dimension~$2d'$ where~$d'=r'(m^2-1)$, fix~$A=A_{Q'}$, and recall~$Q''\ge Q'+\lfloor\log_p l\rfloor$ from Setup~\ref{hyp:auxiliary}.
\end{setup}

In Part~IV we evaluate our local class on subgroups containing~$p$-torsion, where restriction to torsion-free open subgroups loses characters of finite direct factors such as~$C_p\times\Z_p^2\to C_p$. We therefore construct the transpose of restriction from~$G_\mu$ to an arithmetic group while retaining the finite quotient action throughout.

\subsection{A rational flag with one determinant frame at each step}\label{sec:ideals}

\begin{notation}[Ideal representatives]\label{not:representatives}
Let~$D'=\Cl(\OO')$ have exponent~$n_{\cl}$, which is prime to~$p$ by~\eqref{eq:classaux}, and set~$f_*=M_{*,w_*}$. By weak approximation, we choose for each~$\mathbf c\in D'$ a fractional~$\OO'$-ideal~$\mathfrak i_{\mathbf c}$ in class~$\mathbf c$ satisfying
\begin{equation}\label{eq:ideals}
 \mathfrak i_{\mathbf c}^{n_{\cl}}=(h_{\mathbf c})\,,\qquad f_*(h_{\mathbf c})=0\,,
                \qquad \mathfrak i_0=\OO'\,,\quad h_0=1\,,
\end{equation}
where we view~$\mathfrak i_{\mathbf c}$ as a submodule of~$F'$.
\end{notation}
Replacing~$\mathfrak i_{\mathbf c}$ by~$(x)\mathfrak i_{\mathbf c}$ for~$x\in F'^\times$ replaces~$h_{\mathbf c}$ by~$x^{n_{\cl}}h_{\mathbf c}$ up to a unit and hence shifts~$f_*(h_{\mathbf c})$ by~$n_{\cl}f_*(x)$, since~$f_*$ kills~$\OO'^\times$. Multiplication identifies $\mathfrak i_{\mathbf c}\otimes_{\OO'}F'_{w_*}$ with $F'_{w_*}$. We use the preimage of $1$ under this identification in every rank. Given any projective~$\OO'$-lattice~$\mathcal P$ and any rational subspace~$W$ of~$\mathcal P\otimes_{\OO'}F'$ whose intersection~$\mathcal P\cap W$ has determinant class~$\mathbf c\in D'$, any~$\OO'$-isomorphism~$\iota_W:\mathfrak i_{\mathbf c}\xto{\sim}\det_{\OO'}(\mathcal P\cap W)$ endows~$W_{w_*}$ with the determinant frame of~$(\iota_W\otimes 1)(1)$. Since~$f_*$ kills~$\OO'^\times$ by~\eqref{eq:speciallog}, this frame is independent of~$\iota_W$, commutes with lattice isomorphisms and step deletions, and is fixed by unipotent radicals of rational parabolics (including on coarsenings).

\begin{notation}[The auxiliary arithmetic group]\label{not:auxgroup}
Choosing a Sylow~$p$-subgroup~$P_*\subset\GL_m(k_{u'})$ containing the diagonal~$p$-subgroup, we set
\begin{equation*}
 \Lambda=\{g\in\GL_m(\OO'):\det g\in\mu,\ \bar g_{u'}\in P_*\}\,,
 \qquad \rho_{\mathfrak p}:\Lambda\longrightarrow G_\mu\,,\quad g\longmapsto g_{\mathfrak p}\,.
\end{equation*}
We set~$P_*^1=P_*\cap\SL_m(k_{u'})$. For a rank other than~$m$, the same definition is used with~$m$ replaced by that rank. We set~$B_s=C_c^\bullet(\buildings_s,A)$ ($s\in S_*$) and~$B_{S_*}=\bigotimes_{s\in S_*}B_s$, and take~$\mathcal P=(\OO')^m$.
\end{notation}
Because every residue logarithm at~$S_*$ kills~$\mu$ by~\eqref{eq:auxdepth}, pairing the class~$\mathcal Y_{f_*}$ of Proposition~\ref{prop:chamber} at~$w_*$ against rational flags via the map~$W_*$ of Section~\ref{sec:euler}, which takes the smallest nonzero step, equipped with these frames, and evaluating~$\mathcal Y_{M_{*,s}}$ at~$s\in S_*\sm\{w_*\}$ on the empty flag defines a morphism
\begin{equation}\label{eq:input}
 Y_*:\mathscr S_{F'}\otimes B_{S_*}\longrightarrow A
                     \quad\text{in }\mathrm D(A[\Lambda])\,.
\end{equation}
We may likewise keep the framed flag variables at~$s\ne w_*$ unspecialized until the final step, when passing to central quotients or fixed subspaces.

\subsection{The empty flag at~$w_*$}\label{sec:markedcut}

Whenever all accompanying cohomology classes extend across the rational parabolic category of~$H'=\SL_m(F')$, the framed evaluation at~$w_*$ reduces to its value~$e_*$ at the empty flag, as at the remaining places of~$S_*$. We set~$S_0=S_*\sm\{w_*\}$ and~$B_{S_0}=\bigotimes_{s\in S_0}B_s$.

\begin{lem}\label{lem:markedcut}
For any subgroup~$H'_0\subset H'$ stabilizing~$(\OO')^m$ with inclusion~$\iota:H'_0\into H'$, let~$L_*^{H'_0}$ denote relative projection followed on group chains by framed-flag pairing at~$w_*$. Then
\begin{equation}\label{eq:markedcut}
 (\mathrm{inc}_{B_{S_0}})_*\iota_* L_*^{H'_0}
   =\mathscr C_{H'}(e_*\otimes1)_*\iota_*
   =(\mathrm{inc}_{B_{S_0}})_*\, C_*(H';e_*\otimes1)_*
                    (\mathrm{inc}_{B_{w_*}\otimes B_{S_0}})_*^{-1}\iota_*
\end{equation}
as homomorphisms~$H_*(\mathscr C_{H'_0}(B_{w_*}\otimes B_{S_0}))\to H_*(\mathscr C_{H'}(B_{S_0}))$, both maps~$\mathrm{inc}$ in the last expression being homology isomorphisms.
\end{lem}
\begin{proof}
Let~$\varphi$ denote~$W_*$ followed by~\eqref{eq:ideals}-framing on~$E=E_{f_*}$. Then~\eqref{eq:evalsign} defines a chain map~$y:\mathscr S_{F'}\otimes E\to A$,~$y(u,c)=s_t c(\varphi u)$ ($u\in\mathscr S_{F'}$ of degree~$t$,~$c\in E^t$, since~$s_{t-1}+(-1)^t s_t=0$), satisfying~\eqref{eq:yunip} because~$R_{\mathrm u}(P)(F')$ acts with determinant~$1$ on every step of~$P$ and~$y(\varnothing,-)$ is the~$H'$-equivariant degree-$0$ projection. Meanwhile,~$\mathcal Y_{f_*}$ is represented via~\eqref{eq:chambergroup} and Lemma~\ref{lem:flagcoh} by the cohomological roof
\begin{equation}\label{eq:roof}
 B_{w_*}\longrightarrow H^l(B_{w_*})[-l]\longrightarrow
                     H^l(E)[-l]\xleftarrow{\sim} E
\end{equation}
(panel boundaries killing~$dB_{w_*}^{l-1}$), whose backward quasi-isomorphism persists on the relative group-chain model after tensoring with~$B_{S_0}$ and taking derived~$H'_0$-coinvariants.

To invert~\eqref{eq:roof} on terminal coefficients of~$\mathscr C_{H'}$, we observe that for a rational parabolic~$P$ of~$H'$ and any smooth~$R_{\mathrm u}(P)(F'_{w_*})$-module~$M$ (every vector having open stabilizer), weak approximation on upper block entries in~$R_{\mathrm u}(P)(F')$ finds~$\gamma\in R_{\mathrm u}(P)(F')$ simultaneously matching a neighborhood of~$n\in R_{\mathrm u}(P)(F'_{w_*})$ on~$x\in M$ and stabilizing a finite expression~$v\in B_{S_0}$ at~$S_*\sm\{w_*\}$. Then~$[(nx-x)\otimes v]=[\gamma(x\otimes v)-x\otimes v]=0$. For any~$\delta\in R_{\mathrm u}(P)(F')$ we can therefore replace~$\delta x$ by~$x$ in~$[\delta x\otimes\delta v]=[x\otimes v]$. Hence
\begin{equation}\label{eq:separate}
 (M\otimes B_{S_0})_{R_{\mathrm u}(P)(F')}=
          M_{R_{\mathrm u}(P)(F'_{w_*})}\otimes(B_{S_0})_{R_{\mathrm u}(P)(F')}\,.
\end{equation}
We write~$R_{\mathrm u}(P)(F'_{w_*})=\bigcup_i K_i$ as an increasing union of compact open conjugates of the integral radical. Averaging on smooth modules over~$K_i$ identifies coinvariants with invariants and is exact, since the finite quotients used have order prime to~$p$. Thus~$M\mapsto\varinjlim_i M_{K_i}=M_{R_{\mathrm u}(P)(F'_{w_*})}$ is exact, in particular on the complexes involving~$E$ and~$T_E=H^l(E)[-l]$. Moreover,~$(B_{S_0})_{R_{\mathrm u}(P)(F')}$ is termwise free on the orbits of cells oriented by type order. We set~$W(C)=C\otimes B_{S_0}$. Filtering by string length, we therefore find that all three vertical maps in
\begin{equation*}
\begin{tikzcd}[column sep=large,row sep=large]
 \mathscr C_{H'_0,\partial}(W(E))\arrow[d,"\sim"']&
 \mathscr C_{H'_0|H'}(W(E))\arrow[l,"\pr_\partial"']\arrow[r,"\iota"]\arrow[d,"\sim"]&
 \mathscr C_{H'}(W(E))\arrow[d,"\sim"]\\
 \mathscr C_{H'_0,\partial}(W(T_E))&
 \mathscr C_{H'_0|H'}(W(T_E))\arrow[l,"\pr_\partial"]\arrow[r,"\iota"']&
 \mathscr C_{H'}(W(T_E))
\end{tikzcd}
\end{equation*}
are quasi-isomorphisms. Applying the~$R_{\mathrm u}(P)(F')$-coinvariant form of~\eqref{eq:cut} along the top row, precomposing with the inverse middle vertical map and the forward arrows of~\eqref{eq:roof} from~$\mathscr C_{H'_0}(W(B_{w_*}))$, and commuting~$\mathrm{inc}$ across the roof via Proposition~\ref{prop:allpoints} yields both equalities in~\eqref{eq:markedcut}.
\end{proof}

\subsection{Duality with the finite group action}\label{sec:dualkernel}

Following the orientation conventions summarized in Appendix~\ref{sec:orders}, an~$a$-chain has boundary~$\partial$ and internal-$\Hom$ dual differential~$f\mapsto(-1)^{a+1}f\partial$, linked to ordinary~$a$-cochains ($f\mapsto f\partial$) by the multiplicative rescaling
\begin{equation}\label{eq:homsgn}
 f\longmapsto\tau_a f\,,\qquad
 \tau_a=(-1)^{a(a+1)/2}\,,
\end{equation}
since~$\tau_{a+b}=(-1)^{ab}\tau_a\tau_b$ absorbs the diagonal tensor sign~$(-1)^{ab}$. Arithmetic traces evaluate internal~$\Hom$ on fundamental classes, and local coordinate-product orientations assign trace~$1$ to the corresponding ordinary cup product and its image under~\eqref{eq:homsgn}.

\begin{notation}[Dimension and shifts]\label{not:dualdimension}
We denote the arithmetic duality dimension by~$d_0$ ($d_0=d'$ in~\eqref{eq:input}) and set~$C[s]^i=C^{i+s}$ with differential~$(-1)^s d_C$. For a group~$J$ acting on a set and an element~$x$ of that set, we write~$J_x$ for the stabilizer of~$x$ in~$J$.
\end{notation}

\begin{hyp}[Duality at small levels]\label{hyp:small}
Let~$\omega:\Lambda\to G_\circ$ be a homomorphism with torsion-free kernel from a discrete group~$\Lambda$ to a compact~$p$-adic analytic group~$G_\circ$ of dimension~$D$ satisfying~$\det\operatorname{Ad}=1$. For sufficiently small torsion-free open normal~$V\subset G_\circ$, set~$\Gamma_V=\omega^{-1}(V)$.

Let~$\mathcal B$ be a bounded~$\Lambda$-complex of termwise free~$A$-modules reduced from an integral complex ($\mathcal B=\mathscr S_{F'}\otimes B_{S_*}$ in~\eqref{eq:input}), and set~$(-)^\vee=\RH_A(-,A)$.

For each sufficiently small~$V$, we assume that~$\Gamma_V$ has an oriented fundamental class of degree~$d_0$ with the following two properties.
\begin{enumerate}[label=(\arabic*)]
\item It is compatible with transfer to deeper levels and finite-index subgroups (all having finite cellular models).
\item Its cap product induces an isomorphism
\begin{equation}\label{eq:arithpd}
 \RG(\Gamma_V,A)[d_0]\xto{\sim} C_*(\Gamma_V;\mathcal B)
 \quad\text{in }\mathrm D(A[\Lambda/\Gamma_V])\,.
\end{equation}
Moreover, for every finite-index subgroup~$\Gamma'\subset\Gamma_V$, the cap product with the fundamental class transferred to~$\Gamma'$ as in~(1) is an isomorphism~$\RG(\Gamma',A)[d_0]\xto{\sim}C_*(\Gamma';\mathcal B)$ in~$\mathrm D(A)$.
\end{enumerate}
\end{hyp}
The first assertion of condition~(2) does not imply the second. For example, let~$p$ be odd, let~$G_\circ=1$ and~$\Lambda=\Z$ with~$d_0=1$, and let~$\mathcal B=A\oplus A_-$, where a generator of~$\Lambda$ acts on~$A_-$ by~$-1$. Take the positive fundamental class of the circle in the first summand. Then~$C_*(\Z;A_-)$ is the complex~$A\to A$ given by multiplication by~$-2$, which is acyclic, so the cap product for~$\Lambda$ is an isomorphism. For~$\Gamma'=2\Z$, the summand~$A_-$ becomes trivial and~$C_*(2\Z;A_-)$ has nonzero homology, so the cap product for~$\Gamma'$ is not surjective. The sheet formula~\eqref{eq:sheets} below uses condition~(2) for the subgroups~$\omega_t^{-1}(V)=\Lambda_t\cap\Gamma_V$.

To accommodate centralizers where~$\omega:\Lambda\to G_\circ$ may have a torsion-free kernel, we apply local duality at small open normal subgroups~$V\subset G_\circ$ and retain the~$G_\circ/V$-action on cochains. Here~$G_\mu$ itself contains~$\diag(\zeta_p,1,\ldots,1)$ for a primitive~$p$-th root of unity~$\zeta_p$. The group of order~$p$ generated by this element, and hence~$G_\mu$, has infinite~$p$-cohomological dimension, whereas deep congruence subgroups~$V\subset G_\mu$ are torsion-free with~$\rho_{\mathfrak p}$ injective.

\begin{lem}\label{lem:arithpd}
The arithmetic homomorphism~$\rho_{\mathfrak p}:\Lambda\to G_\mu$ at~$\mathfrak p$ with~$\mathcal B=\mathscr S_{F'}\otimes B_{S_*}$ satisfies Hypothesis~\ref{hyp:small} with~$d_0=d'=r'(m^2-1)$.
\end{lem}
\begin{proof}
We shrink~$V$ so that~$\det|_V=1$ and cell stabilizers in~$\Gamma_V$ act freely on~$M_\infty$ for~$F'$, and we compute both sides on~$E\Lambda$. In the cellular filtration of Proposition~\ref{prop:sew} at~$S_*$, elementary-matrix generation and Chinese remainder approximation in~$\OO'$ give finitely many~$\Gamma_V$-orbits of cells. In this filtration,~$D_V=C_*(\Gamma_V;\mathcal B)$ lies in~$\mathrm D^{\ge-d'}$, only vertices contribute in degree~$-d'$, and edge transfers match positive orientations. Therefore~$\Hom_{\mathrm D(A[\Lambda/\Gamma_V])}(A[d'],D_V)=H^{-d'}(D_V)^{\Lambda/\Gamma_V}$ furnishes a unique equivariant fundamental morphism compatible with finite-cover transfer, and this morphism defines~\eqref{eq:arithpd} via the diagonal action. We replace~$A$ on the left of~\eqref{eq:arithpd} by~$C^\bullet(\buildings_{S_*},A)$ (contractibility) acting by cup product on~$B_{S_*}$, and filter by cellular degree~$\ge i$. Then the graded map on each~$i$-cell~$\sigma$ with final factorwise vertex~$x$ sums front-face evaluations over~$[g\Gamma_x]\mapsto\sum_{h\in\Gamma_x/\Gamma_\sigma}[gh\Gamma_\sigma]$ ($\Gamma=\Gamma_V$), which Shapiro's lemma identifies with Poincar\'e--Lefschetz duality~$\RG(\Gamma_\sigma,A)[d'-i]\xto{\sim}C_*(\Gamma_\sigma;\mathscr S_{F'})[-i]$ on~$\Gamma_\sigma\backslash M_\infty$ tensored with~$\mathrm{or}(\sigma)$. Hence~\eqref{eq:arithpd} is an isomorphism on~$\Gamma_V$. The same argument applies to every finite-index subgroup~$\Gamma'\subset\Gamma_V$ with the transferred fundamental class, since~$\Gamma'$ has finitely many orbits of cells and its cell stabilizers are subgroups of those of~$\Gamma_V$. This proves the second assertion of condition~(2).

For the finite cellular models in condition~(1), we note that~$\Gamma_V\subset\SL_m(\OO')$ since~$\det|_V=1$. It has finite index there, since the condition at~$u'$ defines a subgroup of finite index and~$V$ is open in the compact group~$G_\mu$. Since~$\rho_{\mathfrak p}$ is injective on~$\Gamma_V$ and~$V$ is torsion-free, every finite-index subgroup~$\Gamma'\subseteq\Gamma_V$ is torsion-free. By~\cite[Proposition 6.10, the remark following it, and \S6.11]{BS2},~$\Gamma'$ acts properly, hence freely, on the contractible space~$M_\infty\times\buildings_{S_*}$, with compact triangulable quotient. This quotient is a finite cellular model of~$B\Gamma'$, and the cellular chains of its universal cover give the finite free resolutions used in Proposition~\ref{prop:sheets}.
\end{proof}

On small open subgroups~$V\subset G_\circ$, Lazard's duality theorem~\cite[\S2, Lemmas 2.1 and 6.1]{Huber} with~$\det\operatorname{Ad}=1$ supplies top traces compatible with reduction of coefficients
\begin{equation}\label{eq:localpd}
 \Tr_V:H^D_{\mathrm{cts}}(V,A)\xto{\sim} A\,,
 \qquad \Tr_V\cor_{V'}^V=\Tr_{V'}\quad(V'\subset V)\,,
\end{equation}
inducing perfect cup-product duality and canonical truncation morphisms~$\RG_{\mathrm{cts}}(V,A)\to A[-D]$.

\subsection{Transposition on all components}\label{sec:transpose}

\begin{notation}[Cochains at a finite level]\label{not:cochains}
We set~$L=G_\circ/V$, with underlying set~$X_V$. Let~$\bar\omega_{G_\circ}:G_\circ\to L$ be the natural quotient map, and set~$\bar\omega_\Lambda=\bar\omega_{G_\circ}\circ \omega$. For~$J=G_\circ,\Lambda$, let~$J\times L$ act on~$X_V$ and~$A^{X_V}$ by~$(g,\ell)x=\bar\omega_J(g)x\ell^{-1}$ and~$((g,\ell)u)(x)=u(\bar\omega_J(g)^{-1}x\ell)$, and define in~$\mathrm D(A[L])$
\begin{align*}
 \mathcal N(V)&=\RG_{\mathrm{cts}}(G_\circ,A^{X_V})\,,\\
 \mathcal C(V)&=\RG(\Lambda,A^{X_V})\,,&
 \mathcal T(V)&=\RG(\Lambda,A^{X_V}\otimes\mathcal B^\vee)\,,
\end{align*}
with restriction~$a(V):\mathcal N(V)\to\mathcal C(V)$.
\end{notation}
The~$\Lambda$-orbit of~$1\in X_V$ is the subgroup~$\omega(\Lambda)V/V\cong\Lambda/\Gamma_V$ of~$L$. We first dualize~\eqref{eq:arithpd} on the summand of~$A^{X_V}$ supported on this orbit, equivariantly for~$\omega(\Lambda)V/V$, and then coinduce the resulting morphism from~$\omega(\Lambda)V/V$ to~$L$. Right translation by~$\ell\in L$ carries this summand to the summand supported on~$\omega(\Lambda)V\ell^{-1}/V$, so~$L$ acts only after coinduction. Composing the coinduced morphism with~$a(V)^\vee[-d_0]$ and inverse local cup-product duality~\eqref{eq:localpd} (always placing the cochain argument first) gives
\begin{equation}\label{eq:transpose}
 F_V:\mathcal T(V)\xto{\sim}\mathcal C(V)^\vee[-d_0]
  \xto{a(V)^\vee[-d_0]}\mathcal N(V)^\vee[-d_0]
  \xto{\sim}\mathcal N(V)[D-d_0]
\end{equation}
in~$\mathrm D(A[L])$. Because~$J\times L$ acts transitively on~$X_V$ with point stabilizer~$\operatorname{graph}(\bar\omega_J)$ at~$1\in X_V$, Shapiro's lemma gives mutually inverse identifications~$\RG(L,\RG(J,A^{X_V}\otimes-))\cong\RG(J\times L,A^{X_V}\otimes-)\cong\RG(J,-)$ on~$\mathcal B^\vee$ and on~$A$ (continuous for~$J=G_\circ$). Taking~$L$-invariants first leaves constants in~$A^{X_V}$. Hence applying~$H^*(L,-)$ to~\eqref{eq:transpose} yields
\begin{equation}\label{eq:Jf}
 J_\omega:H^i(\Lambda,\mathcal B^\vee)\longrightarrow H^{i+D-d_0}_{\mathrm{cts}}(G_\circ,A)\,.
\end{equation}
We write~$s=D-d_0$ for the shift in~\eqref{eq:transpose}.

\begin{defn}[The local class]\label{def:jstar}
With~$A=A_{Q'}$,~$G_\mu,G^1$ as in~\eqref{eq:Gmu},~$D=2d'$, and~$d_0=d'$, applying~\eqref{eq:Jf} for~$\rho_{\mathfrak p}:\Lambda\to G_\mu$ to~$Y_*\in H^0(\Lambda,\mathcal B^\vee)$ of~\eqref{eq:input} defines
\begin{equation}\label{eq:jstar}
 j_{*,m}=J_{\rho_{\mathfrak p}}(Y_*)\in H^{d'}_{\mathrm{cts}}(G_\mu,A)\,,
 \qquad \mathfrak j_{\mathcal K,m}=\res_{G^1} j_{*,m}\,.
\end{equation}
\end{defn}

\begin{lem}\label{lem:adjointbefore}
Let~$t^{\mathrm a}_V:\mathcal T(V)\to A[-d_0]$ be fundamental-class evaluation summed over components, and let~$t^{\mathrm p}_V:\mathcal N(V)\to A[-D]$ be the local trace. Then~$F_V$ is uniquely characterized in~$\mathrm D(A[L])$ by the commutative diagram
\begin{equation}\label{eq:adjointidentity}
\begin{tikzcd}[column sep=4.7em,row sep=2.5em]
 \mathcal N(V)\otimes_A^{\mathbf L}\mathcal T(V)
   \arrow[r,"1\otimes F_V"]\arrow[d,"a(V)\otimes 1"']&
 \mathcal N(V)\otimes_A^{\mathbf L}\mathcal N(V)[s]
   \arrow[d,"{t^{\mathrm p}_V[s]\circ\mathrm{cup}}"]\\
 \mathcal C(V)\otimes_A^{\mathbf L}\mathcal T(V)
   \arrow[r,"{t^{\mathrm a}_V\circ\mathrm{cup}}"']&
 A[-d_0]\,,
\end{tikzcd}
\end{equation}
and any level refinement~$\pi:X_{V'}\to X_V$ with fiber-summation~$\pi_!$ satisfies
\begin{equation}\label{eq:tracepush}
 t^{\mathrm a}_V\pi_!=t^{\mathrm a}_{V'}\,,\qquad t^{\mathrm p}_V\pi_!=t^{\mathrm p}_{V'}
\end{equation}
in~$\mathrm D(A[G_\circ/V'])$ after inflation.
\end{lem}
\begin{proof}
On each arithmetic component~$D_V=C_*(\Gamma_V;\mathcal B)$ with ordinary cochains~$\RG(\Gamma_V,A)$ and fundamental class~$z:A[d_0]\to D_V$, dualizing~$\RG(\Gamma_V,A)\otimes_A^{\mathbf L}A[d_0]\xto{1\otimes z}\RG(\Gamma_V,A)\otimes_A^{\mathbf L}D_V\xto{\cap}D_V$ with the cochain argument~$x$ kept first produces~$(x,y)\mapsto t^{\mathrm a}_V(x\smile y)$ by Koszul braiding across the first face. Moreover,~$L$-invariant local orientation makes the local cup-product adjoint invertible in~$\mathrm D(A[L])$, and~$\otimes$--$\RH$ adjunction gives~\eqref{eq:adjointidentity}. Because any~$C\in \mathrm D^{\le n}(A[J])$ satisfies
\begin{equation}\label{eq:equivarianttop}
 \Hom_{\mathrm D(A[J])}(C,A[-n])=\Hom_{A[J]}(H^nC,A)
\end{equation}
by truncation at~$n-1$, applying~\eqref{eq:equivarianttop} separately to~$\mathcal T(V')$ ($n=d_0$) and~$\mathcal N(V')$ ($n=D$) checks~\eqref{eq:tracepush} in top cohomology, where~$\pi_!$ lifts chains to all covering sheets on the arithmetic side and computes~$\cor_{V'}^V$ via~\eqref{eq:localpd} on the local side.
\end{proof}

We forget the~$L$-action on homogeneous classes~$\deg y=i$ and~$\deg x=d_0-i$ (with~$x$ first as in~\eqref{or:test}). Then the shift isomorphism~$\mathcal N(V)\otimes\mathcal N(V)[s]\to(\mathcal N(V)\otimes\mathcal N(V))[s]$ in~\eqref{eq:adjointidentity} introduces~$(-1)^{s|x|}$. In unshifted traces this gives
\begin{equation}\label{eq:adjointsign}
 t^{\mathrm p}_V(x\smile F_V y)=(-1)^{s(d_0-i)}
                 t^{\mathrm a}_V(a(V)x\smile y)\,.
\end{equation}

\phantomsection\label{def:sheets}
\begin{notation}[Summation on a finite set]\label{not:summation}
For any finite~$\Lambda$-set~$I$, summation~$\Sigma_I:A^I\to A$,~$u\mapsto\sum_{t\in I}u(t)$, is~$\Lambda$-equivariant. When~$I$ is the fiber of a cover, we call the elements of~$I$ sheets.
\end{notation}

\begin{prop}\label{prop:sheets}
The transpose~\eqref{eq:Jf} is independent of~$V$, commutes with coefficient reduction~$A_{Q'}\to A_h$ ($h\le Q'$), satisfies
\begin{equation}\label{eq:projection}
 J_\omega(\omega^*z\smile y)=z\smile J_\omega(y)
\end{equation}
for every even-degree~$z\in H^*_{\mathrm{cts}}(G_\circ,A)$, and for any finite~$\Lambda$-set~$I$, any~$y\in H^i(\Lambda,A^I\otimes\mathcal B^\vee)$ with Shapiro components~$y_t$ at~$\Lambda_t$, and open subgroups~$G_{\circ,t}\subset G_\circ$ containing~$\omega(\Lambda_t)$ with~$\omega_t=\omega|_{\Lambda_t}:\Lambda_t\to G_{\circ,t}$ and induced orientations, satisfies
\begin{equation}\label{eq:sheets}
 J_\omega(\Sigma_I y)=
   \sum_{[t]\in\Lambda\backslash I}\cor_{G_{\circ,t}}^{G_\circ} J_{\omega_t}(y_t)\,.
\end{equation}
\end{prop}
\begin{proof}
For~$V'\subset V$, inflating the top row into~$\mathrm D(A[G_\circ/V'])$ yields the commutative diagram
\begin{equation}\label{eq:refinement}
\begin{tikzcd}[column sep=2.1em,row sep=large]
 \mathcal T(V)\arrow[r,"\sim"]\arrow[d,"\pi^*"']&
 \mathcal C(V)^\vee[-d_0]\arrow[r]\arrow[d,"(\pi_!)^\vee"]&
 \mathcal N(V)^\vee[-d_0]\arrow[r,"\sim"]\arrow[d,"(\pi_!)^\vee"]&
 \mathcal N(V)[s]\arrow[d,"\pi^*"]\\
 \mathcal T(V')\arrow[r,"\sim"']&
 \mathcal C(V')^\vee[-d_0]\arrow[r]&
 \mathcal N(V')^\vee[-d_0]\arrow[r,"\sim"']&
 \mathcal N(V')[s]\,,
\end{tikzcd}
\end{equation}
whose middle square dualizes~$a(V)\pi_!=\pi_!a(V')$ and whose outer squares follow from~$\pi_!(x\smile\pi^*y)=(\pi_!x)\smile y$ and~\eqref{eq:tracepush} (summing over all~$[V/V':\omega(\Gamma_V)V'/V']$ orbits of size~$[\Gamma_V:\Gamma_{V'}]$ above each arithmetic component). Taking derived invariants sends constants to constants via~$\pi^*$, which proves~$V$-independence.

We fix~$V$ and set~$A'=A_h$ for~$h\le Q'$. In the three underlying bar complexes of~\eqref{eq:transpose}, each term~$M$ satisfies~$M[p^i]=p^{Q'-i}M$ by lifting function values, using a set section for locally constant functions. Lifts of a basis modulo~$p$ generate by nilpotence of~$p$. Given a nonzero relation, let~$i$ be the minimum valuation of its coefficients, and divide the coefficients by~$p^i$. The remaining combination would belong to~$M[p^i]\subset pM$, contradicting independence modulo~$p$. Termwise reduction therefore gives the bar models over~$A'$.

Each complex~$C$ is bounded below with bounded finite-dimensional cohomology modulo~$p$, by Shapiro's lemma and local duality for~$\mathcal N(V)$, finite cellular quotients for~$\mathcal C(V)$, and the following argument for~$\mathcal T(V)$. Since~$V$ is normal in~$G_\circ$, every point of~$X_V$ has stabilizer~$\Gamma_V$ in~$\Lambda$, so Shapiro's lemma reduces~$\mathcal T(V)$ to copies of~$\RG(\Gamma_V,\mathcal B^\vee)$. Let~$R_\bullet$ be the finite free resolution of~$\Z$ over~$\Z[\Gamma_V]$ given by a finite cellular model as in Hypothesis~\ref{hyp:small}(1). The bar resolution is chain homotopy equivalent to~$R_\bullet$, and termwise reduction preserves this equivalence. In this model, the cap product~\eqref{eq:arithpd} is a quasi-isomorphism from~$\Hom_{\Gamma_V}(R_\bullet,A)[d_0]$ to~$R_\bullet\otimes_{\Gamma_V}\mathcal B$. Both complexes are bounded with free~$A$-terms, so the cone is bounded, projective, and exact, hence contractible. Applying~$\Hom_A(-,A)$, which turns~$R_\bullet\otimes_{\Gamma_V}\mathcal B$ into~$\Hom_{\Gamma_V}(R_\bullet,\mathcal B^\vee)$, and then reducing termwise modulo~$p$ identifies~$\RG(\Gamma_V,\mathcal B^\vee)/p$ up to homotopy with the finite complex~$\Hom_A(\Hom_{\Gamma_V}(R_\bullet,A),A)[-d_0]/p$. Starting at the bottom, we lift preimages of a basis of~$\im\bar d^i$ and use their differentials among the basis elements in degree~$i+1$. Since~$d^2=0$, subtracting combinations of the preimages from the complement splits off an identity pair, and each degree meets only two successive splittings. What remains has zero differential modulo~$p$ and hence finite free terms of ranks~$\dim_k H^i(C/pC)$, vanishing outside a bounded range. This proves that ordinary reduction computes derived reduction.

The canonical map induced by evaluation
\[
 A'\otimes_A^{\mathbf L}\RH_A(C,A)\longrightarrow
 \RH_{A'}(A'\otimes_A^{\mathbf L}C,A')
\]
is~$L$-equivariant. It is an isomorphism after forgetting~$L$ by the finite free calculation, hence also in~$\mathrm D(A'[L])$. Restriction and cup products commute with reduction of values. For~$C=\mathcal N(V)$ or~$\mathcal T(V)$, with top degree~$n$, truncation gives~$H^n(A'\otimes_A^{\mathbf L}C)=A'\otimes_A H^n(C)$, so the reduced orientations identify the traces by~\eqref{eq:equivarianttop}. Uniqueness in~\eqref{eq:adjointidentity} now identifies the reduced transpose with~$F_{V,A'}$. Restricting scalars in the resulting reduction square and applying derived~$L$-invariants gives the required compatibility for~$J_\omega$.

For~\eqref{eq:projection}, we choose~$V$ small enough that an even-degree continuous cocycle representing~$z$ factors through~$L=G_\circ/V$. Precomposing with~$A\to A[j]$ ($j$ even, so~$(-1)^{js}=1$) commutes with~$F_V$ and pulls back on~$\operatorname{graph}(\bar\omega_\Lambda)$ and~$\operatorname{graph}(\bar\omega_{G_\circ})$ to~$\omega^*z\smile-$ and~$z\smile-$, respectively. Finally, we replace~$X_V$ on the arithmetic side by~$X_V\times I$, with~$L$ acting only on~$X_V$, stabilizer~$\Gamma_V\cap\Lambda_t$, and transferred fundamental classes summing via~\eqref{eq:equivarianttop} to~$t^{\mathrm a}_V\circ\Sigma_I$. This replacement pairs the front-face pullbacks of the cochain argument, which are constant along the sheets, against~$\Sigma_I y$ while decomposing over~$\Lambda$-orbits~$[t]$ into the sum of transposes for~$\Lambda_t\to G_\circ$. Choosing~$V\subset\bigcap G_{\circ,t}$ coinduces~$\Lambda_t\to G_\circ$ across~$G_{\circ,t}$-orbits~$G_{\circ,t} gV/V$ from~$F_{V,\omega_t}$ and sums orbit traces into~$\cor_{G_{\circ,t}}^{G_\circ} J_{\omega_t}(y_t)$ on~$L$-invariants, which proves~\eqref{eq:sheets}.
\end{proof}

Let~$\omega=1\times g:D_0\times H_0\to D_0\times M$ be a homomorphism as in~\eqref{eq:Jf}, with~$D_0$ finite acting trivially on~$\mathcal B^\vee$ and on orientations. If~$D_0$ is a product of cyclic groups whose orders annihilate~$A$, then for~$(H,E)=(H_0,\mathcal B^\vee)$ or~$(M,A)$, the tensor product of cyclic resolutions gives~$H^q(D_0\times H,E)\cong\bigoplus_{j\ge0}H^j(D_0,A)\otimes_A H^{q-j}(H,E)$, with continuous cohomology for~$M$. We call~$j$ the~$D_0$-degree.

\begin{lem}\label{lem:adjfinite}
For~$\omega=1\times g:D_0\times H_0\to D_0\times M$ with~$D_0$ finite acting trivially on~$\mathcal B^\vee$ and on orientations,~$J_\omega$ carries inflations from~$H_0$ to inflations from~$M$; if~$D_0$ is a product of cyclic groups whose orders annihilate~$A$,~$J_\omega$ preserves the~$D_0$-degree with sign~$(-1)^{sj}$ in~$D_0$-degree~$j$ when~$D_0$ is written first.
\end{lem}
\begin{proof}
We take the level~$1\times V$. In the extra coordinate the functions~$A^{D_0}$ carry commuting left and right regular actions. For the left action they are coinduced from the trivial subgroup, so inclusion of constants identifies their derived invariants with~$A[0]$, equivariantly for the remaining right action. Evaluation at~$1$ identifies the small subgroups, restrictions and oriented traces with those for~$g$. Thus~$F_{1\times V}$ is~$F_{V,g}$ with trivial right~$D_0$-action. Taking the remaining derived invariants in~\eqref{eq:Jf} now applies~$\RG(D_0,-)$ to the transpose for~$g$, and this operation preserves inflations.

For the degree assertion, we use the tensor product of cyclic resolutions. If sheets are permuted, we first apply~$\Sigma_I$ in~\eqref{eq:sheets}. On trivial coefficients the differentials alternate between zero and multiplication by the corresponding group order, hence vanish under the stated hypothesis. Moving~$[s]$ past degree~$j$ of the first factor gives~$(-1)^{sj}$.
\end{proof}

\begin{lem}\label{lem:adjproduct}
Suppose that each~$\omega_i$ and the product~$\prod_i\omega_i$, with the product coefficients and orientations, satisfy Hypothesis~\ref{hyp:small}. Over~$k$, we have
\begin{equation}\label{eq:boxtimes}
 J_{\prod\omega_i}(\boxtimes y_i)=\pm\boxtimes J_{\omega_i}(y_i)\,.
\end{equation}
\end{lem}
\begin{proof}
Product levels~$V=\prod V_i$ are cofinal. At these levels, the product orientation means that the fundamental class for~$\prod_i\omega_i$ is the exterior product of the fundamental classes for the~$\omega_i$. K\"unneth equivalences hold at these levels on finite cellular arithmetic models and on continuous local cochains, and~\eqref{eq:equivarianttop} at~$d_0=\sum d_{0,i}$ and~$D=\sum D_i$ identifies the exterior products of traces with the product traces. Hence both sides satisfy~\eqref{eq:adjointidentity} up to the graded Koszul shift sign, and taking~$L$-invariants gives~\eqref{eq:boxtimes}.
\end{proof}

\subsection{The projective group}\label{sec:projective}

\begin{notation}[Projective image and frames]\label{not:projective}
Let~$\PP G_\mu$ be the image of~$G_\mu$ in~$\PGL_m(\mathcal K)$. For~$p=2$, Part~IV encounters matrix actions whose compositions hold only modulo scalars, requiring a lift of~$j_{*,m}$ to~$\PP G_\mu$. For a subspace~$W$, let~$T_W$ be its set of frames, and choose a reference frame~$t_W\in T_W$.
\end{notation}

\begin{prop}\label{prop:projective}
In Setup~\ref{hyp:auxiliary} with frames~\eqref{eq:ideals} and the group~$\Lambda$ of Section~\ref{sec:ideals}, the class~$j_{*,m}$ of Definition~\ref{def:jstar} lifts along~$q:G_\mu\onto\PP G_\mu$ to a class
\begin{equation}\label{eq:projective}
 \mathfrak j^{\PP}_{\mathcal K,m}\in H^{d'}_{\mathrm{cts}}(\PP G_\mu,A)\,,
 \qquad q^*\mathfrak j^{\PP}_{\mathcal K,m}=j_{*,m}\,.
\end{equation}
\end{prop}
\begin{proof}
Whenever a finite central subgroup~$C\subset\Lambda$ maps isomorphically onto a central subgroup~$C\subset G_\circ$ and the spaces, coefficients, and orientations descend to~$\bar\omega:\bar\Lambda\to\bar G_\circ$, choosing~$V\subset G_\circ$ with~$V\cap C=1$ makes~$V\xto{\sim}\bar V$,~$\Gamma_V\xto{\sim}\bar\omega^{-1}(\bar V)$, and~$\Lambda\backslash L=\bar\Lambda\backslash\bar L$. Pulling functions back along~$L\to\bar L$ and inflating cochains therefore identifies the summands given by Shapiro's lemma one-to-one, matches traces via~\eqref{eq:equivarianttop}, and commutes with~$F_V$ by~\eqref{eq:adjointidentity}. On invariants this yields
\begin{equation}\label{eq:central}
 J_\omega(\infla\bar y)=\infla J_{\bar\omega}(\bar y)\,.
\end{equation}
We apply the preceding argument to~$C=\{\diag(c,\ldots,c):c\in\mu\}\subset\Lambda$. This subgroup acts trivially on buildings, symmetric spaces, rational flags, and the determinant frame of every~$n$-dimensional subspace~$W$, since~$M_{*,s}(c^n)=nM_{*,s}(c)=0$. We pull back each local cochain at~$s\in S_*$, including~$\mathcal Y_{f_*}$ at~$w_*$, to the discrete augmented chain complex of framed flags. We do this before empty-flag specialization at~$S_0$ and before precomposition with~$W_*$ at~$w_*$, and we form the tensor product~$L_{\mathrm{fl}}$ across~$S_*$. The Solomon--Tits theorem~\cite[Theorem 2]{Q73} extends to framed flags. We split the free module as~$A[T_W]=A[t_W]\oplus\ker(\mathrm{aug}:A[T_W]\to A)$ as~$A$-modules. For a flag with step dimensions~$0=b_0<b_1<\cdots<b_a<b_{a+1}=m$, the steps using the augmentation ideal form a join of subquotient flag complexes of homology degree~$\sum_{i=0}^a(b_{i+1}-b_i-1)=l-a$ shifted by~$a$. Hence~$L_{\mathrm{fl}}$ has free homology concentrated in degree~$q_0=l|S_*|$, and~$\mathcal C_\lf=\Hom_A(B_{S_*},A)$ starts in degree~$-q_0$. In cohomological degrees,~$L_{\mathrm{fl}}$ is thus a free~$A$-module placed in degree~$-q_0$ up to quasi-isomorphism. It follows that~$\mathcal E=\RH_A(L_{\mathrm{fl}},\mathcal C_\lf)\in \mathrm D^{\ge0}$. Since only group degree zero contributes in total degree zero, we obtain
\[
 H^0(\bar\Lambda,\mathcal E)=(H^0\mathcal E)^{\bar\Lambda}
  =(H^0\mathcal E)^\Lambda=H^0(\Lambda,\mathcal E)\,.
\]
We descend the class by this equality. At~$w_*$, we then precompose with~$W_*$ with the frames~\eqref{eq:ideals}, as in~\eqref{eq:input}, so that rational flags remain in the source. At each~$s\in S_0$, we insert the empty flag. This gives~$\bar Y_*$ with~$\infla\bar Y_*=Y_*$. Finally, any scalar~$c\,1_m\in G_\mu$ has~$c^m\in\mu$ and~$p$-part in~$\mu$, so~$\ker(G_\mu/C\to\PP G_\mu)$ has order prime to~$p$. Since this order is invertible in~$A$, inflation~$H^*_{\mathrm{cts}}(\PP G_\mu,A)\to H^*_{\mathrm{cts}}(G_\mu/C,A)$ along~$G_\mu/C\to\PP G_\mu$ is an isomorphism, and~\eqref{eq:central} supplies~$\mathfrak j^{\PP}_{\mathcal K,m}$.
\end{proof}

\begin{lem}\label{lem:descentchamber}
Whenever a central subgroup acts trivially on frames and on~$\buildings_s$, the class obtained from~$\mathcal Y_M$ of Proposition~\ref{prop:chamber} by inserting the empty flag is inflated from the central quotient.
\end{lem}
\begin{proof}
Retaining framed flags at~$s$ alone gives~$H_*(L_{\mathrm{fl}})$ concentrated in degree~$l$ and~$\mathcal C_\lf$ in degrees~$\ge-l$, so~$\RH_A(L_{\mathrm{fl}},\mathcal C_\lf)\in \mathrm D^{\ge0}$ has~$H^0$ equal to invariant~$H^0$-classes descending to the quotient, where subsequent insertion of the empty flag inflates back to the original class.
\end{proof}

%% file: lichtenbaum/sections/localization.tex
\section{Fixed points and the relative fundamental class}\label{sec:localization}

We require an equivariant fixed-point formula in two settings, once to compute a global scalar and once to compute a morphism on local group cochains, and we keep the morphism~$a$ of Theorem~\ref{thm:fixed} variable throughout. Unlike the classical mod-$p$ Borel--Quillen localization theorem~\cite[Theorem 2.9]{AD}, our fundamental class is relative at infinity, carries compactly supported cellular cochains at open finite places, and retains a residual finite group action whose trace normalization before localization must be preserved.

\subsection{The group action and the fixed components}\label{sec:locsetup}

\begin{setup}[The group action]\label{hyp:loc}
Set~$A=A_t$, let~$M$ be the~$d$-dimensional Borel--Serre partial compactification at infinity for a totally imaginary field, and let~$\buildings$ be a finite product of affine buildings at finite places. Suppose a discrete group~$\Lambda$ acts properly and cocompactly on~$M\times\buildings$ (allowing a finite kernel) via rational projective transformations on~$M$ lifting independently at each complex place to~$\Lambda\to\GL_m(\C)$ and via type-preserving automorphisms on~$\buildings$, fitting into an exact sequence
\begin{equation*}
 1\longrightarrow\Gamma\longrightarrow\Lambda\longrightarrow\Phi
         \longrightarrow1\,,
\end{equation*}
with~$\Gamma$ torsion-free,~$\Phi$ finite, and~$\blkB\subset\Phi$ a central elementary abelian~$p$-subgroup (for our arithmetic groups, properness and cocompactness follow from~\cite[Lemma 6.8 and Proposition 6.10]{BS2} and Lemma~\ref{lem:arithpd} after barycentric subdivision of product cells).

Let~$\mathcal I$ be the set of homomorphic sections~$\lambda:\blkB\to\Lambda$ lifting~$\blkB\subset\Phi$ (on which~$\Lambda$ acts by conjugation since~$\blkB$ is central in~$\Phi$), set~$X=\Gamma\backslash(M\times\buildings)$, and set
\begin{align*}
 \Lambda_\lambda&=C_\Lambda(\lambda(\blkB))\,,&
 \Gamma_\lambda&=\Gamma\cap\Lambda_\lambda\,,&
 \Phi_\lambda&=\Lambda_\lambda/\Gamma_\lambda\,,\\
 N_\lambda&=M^{\lambda(\blkB)}\,,&
 Y_\lambda&=\buildings^{\lambda(\blkB)}\,,&
 k_\lambda&=d-\dim N_\lambda\,,
\end{align*}
where~$Y_\lambda$ (also in Section~\ref{sec:tests}) denotes the fixed building subcomplex. We write~$M^\circ$ for the interior of~$M$ and set~$N_\lambda^\circ=N_\lambda\cap M^\circ$. We denote by~$\locclass$ the even-degree Euler class (top Chern class reduced to~$A$)
\begin{equation}\label{eq:locelt}
 \locclass=e\big(\C[\Phi]\ominus\C[\Phi/\blkB]\big)\in
 H^{2(|\Phi|-|\Phi/\blkB|)}(\Phi,A)\,.
\end{equation}
\end{setup}

\begin{lem}\label{lem:labels}
The~$\blkB$-fixed locus decomposes into finitely many connected components
\begin{equation}\label{eq:components}
 X^\blkB=\coprod_{[\lambda]\in\Gamma\backslash\mathcal I}
      Z_\lambda\,,\qquad
 Z_\lambda=\Gamma_\lambda\backslash(N_\lambda\times Y_\lambda)\,,
\end{equation}
and the stabilizer of~$Z_\lambda$ in~$\Phi$ is~$\Phi_\lambda$.
\end{lem}
\begin{proof}
At any upstairs representative~$z$ of a point in~$X^\blkB$, freeness of~$\Gamma$ uniquely adjusts any lift of~$b\in\blkB$ to fix~$z$. The adjusted lifts form a homomorphism~$\lambda\in\mathcal I$ that conjugates by~$\gamma$ when~$z$ moves to~$\gamma z$ and stays locally constant across~$\lambda(\blkB)$-invariant evenly covered sheets. In particular, lifts with the same~$\lambda$ over one downstairs point differ by~$\Gamma_\lambda$. Conversely, every~$\lambda(\blkB)$ fixes points in~$M^\circ$ and in~$\buildings$ by nonpositive curvature, with~$Y_\lambda$ and~$N_\lambda^\circ$ convex and every boundary fixed point connected to~$N_\lambda^\circ$ along its~$\lambda(\blkB)$-fixed split corner factor~\cite[\S4.1]{Jan}, so~$N_\lambda$ is connected. Compactness of~$X^\blkB$ makes the clopen partition~\eqref{eq:components} finite, and lifts preserving~$[\lambda]\in\Gamma\backslash\mathcal I$ adjust by~$\Gamma$-conjugation into~$\Lambda_\lambda$. Hence the stabilizer of~$Z_\lambda$ in~$\Phi$ is~$\Phi_\lambda$.
\end{proof}

\begin{notation}[Complexes on fixed components]\label{not:shifts}
We set~$L(T)=C_*(T,\partial T;A)$ and~$B_U=C_c^\bullet(U,A)$. Set
\begin{align*}
 D_X^0 &= L(M)\otimes B_\buildings\,,\\
 D_W^0 &= \bigoplus_{\lambda\in\mathcal I} L(N_\lambda)\otimes B_\buildings\,,&
 D_Z^0 &= \bigoplus_{\lambda\in\mathcal I} L(N_\lambda)\otimes B_{Y_\lambda}\,,
\end{align*}
denote their derived~$\Gamma$-coinvariants in~$\mathrm D(A[\Phi])$ by~$D_X,D_W,D_Z$, let~$\langle k\rangle$ denote the componentwise shift~$[k_\lambda]$, let~$i:D_W^0\to D_X^0$ sum the inclusions~$L(N_\lambda)\to L(M)$, and let~$j:D_W^0\to D_Z^0$ restrict building cochains. Inverting~$\locclass$ of~\eqref{eq:locelt} defines localized degree-$q$ morphisms over any group~$J\to\Phi$ by
\begin{equation}\label{eq:locmor}
 \varinjlim_{\ell\ge0}\Hom_{\mathrm D(A[J])}\big(C,D[q+\ell\deg\locclass]\big)\,,
\end{equation}
where a morphism becomes invertible whenever some~$\locclass^\ell$ annihilates its cone.
\end{notation}

\begin{lem}\label{lem:coinvloc}
Derived~$\Gamma$-coinvariants carry the localization~\eqref{eq:locmor} over~$\Lambda$ to that over~$\Phi$ compatibly with~$\locclass$.
\end{lem}
\begin{proof}
View~$A[\Phi]$ as an~$(A[\Phi],A[\Lambda])$-bimodule via the quotient map on the right. Resolve it by $R=A[\Phi]\otimes_A C_*(E\Lambda,A)$, with left multiplication on the first factor and diagonal right action $(b\otimes e)g=b\bar g\otimes g^{-1}e$, where~$\bar g$ is the image of~$g\in\Lambda$ in~$\Phi$. The augmentation is a quasi-isomorphism, and~$R$ is bounded above and termwise free as a right~$A[\Lambda]$-module. Hence~$R\otimes_{A[\Lambda]}C$ computes derived $\Gamma$-coinvariants for any complex~$C$. For a bounded-above complex~$V$ of free~$A[\Phi]$-modules inflated to~$\Lambda$, the natural isomorphism
\[
 R\otimes_{A[\Lambda]}(C\otimes_A V)
 \cong (R\otimes_{A[\Lambda]}C)\otimes_A V
\]
sends~$(b\otimes e)\otimes(c\otimes v)$ to $((b\otimes e)\otimes c)\otimes bv$ for~$b\in\Phi$. It is~$\Phi$-equivariant for the diagonal action on the right. Applying this identification to a free resolution of~$A$ over $A[\Phi]$ and a chain map representing~$\locclass$ shows that derived coinvariants preserve the transition maps in~\eqref{eq:locmor}.
\end{proof}

\begin{lem}\label{lem:nerve}
For~$\Lambda'\subset\Lambda$ and~$D\in \mathrm D(A[\Lambda'])$, if~$\locclass^\ell\id_D$ vanishes on every finite subgroup of~$\Lambda'$, then~$\locclass^{\ell n_\Lambda}\id_D=0$ in~$\mathrm D(A[\Lambda'])$ for an integer~$n_\Lambda$ depending only on~$\Lambda\curvearrowright M\times\buildings$; in particular, any~$\Lambda'$-direct sum indexed by ordered pairs of distinct lifts in~$\mathcal I$ vanishes after inverting~$\locclass$.
\end{lem}
\begin{proof}
Covering~$M\times\buildings$ by~$\Lambda$-translates (indexed by~$\Lambda$) of finitely many relatively compact opens produces a locally finite bounded-multiplicity nerve~$\mathcal N$ whose partition-of-unity map splits~$C_*(\mathcal N,A)\to A$ in~$\mathrm D(A[\Lambda])$ via contractibility of~$M\times\buildings$. On the barycentric subdivision of~$\mathcal N$, every simplex stabilizer~$J\subset\Lambda'$ is finite and contributes the skeletal layer~$A[\Lambda'/J]\otimes_A D\cong\Ind_J^{\Lambda'}\res_J D$, annihilated by~$\locclass^\ell$. Inducting up~$1+\dim\mathcal N$ skeletal triangles gives~$n_\Lambda=1+\dim\mathcal N$. Finally, any finite~$J\subset\Lambda'$ injects into~$\Phi$ with image~$\bar J$. If~$\blkB\not\subset\bar J$, then~$\C[\Phi]\ominus\C[\Phi/\blkB]$ contains a trivial~$J$-line ($[\Phi:\bar J]>[\Phi:\blkB\bar J]$), so~$\locclass|_J=0$. If~$\blkB\subset\bar J$, then~$J$ contains a unique central lift~$\lambda(\blkB)$, which fixes no~$\lambda'\ne\lambda$ (otherwise~$\lambda(b)\lambda'(b)^{-1}\in\Gamma[p]=1$ for all~$b\in\blkB$, where~$\Gamma[p]$ is the~$p$-torsion of the torsion-free group~$\Gamma$), so stabilizers of distinct pairs~$(\lambda,\lambda')$ miss~$\lambda(\blkB)$ and are killed by~$\locclass$.
\end{proof}

\begin{corollary}\label{cor:cellnerve}
Let~$\Lambda'\subset\Lambda$ act cellularly on a locally finite cell complex~$\mathscr X$ of dimension~$<r$, fixing pointwise every cell it stabilizes, with~$\Lambda'$-invariant subcomplex~$\mathscr X_0\subset\mathscr X$. If~$s\in H^{\mathrm{even}}(\Phi,A)$ satisfies~$s|_{J_\sigma}=0$ for every finite~$J\subset\Lambda'$ and every cell~$\sigma$ of~$\mathscr X\sm\mathscr X_0$, then on every finite~$J\subset\Lambda'$,~$s^r$ annihilates~$\ker\big(C_c^\bullet(\mathscr X,A)\to C_c^\bullet(\mathscr X_0,A)\big)$,~$C_*(\mathscr X,\mathscr X_0;A)$, and~$C_*^{\lf}(\mathscr X,\mathscr X_0;A)=\coker\big(C_*^{\lf}(\mathscr X_0;A)\to C_*^{\lf}(\mathscr X;A)\big)$. The dual of the kernel in the first assertion is the relative locally finite chain complex in the third, so the first annihilation statement implies the third. When~$s=\locclass$,~$C_c^\bullet(\mathscr X,A)\to C_c^\bullet(\mathscr X_0,A)$,~$C_*(\mathscr X_0;A)\to C_*(\mathscr X;A)$, and~$C_*^{\lf}(\mathscr X_0;A)\to C_*^{\lf}(\mathscr X;A)$ become isomorphisms in~$\mathrm D(A[\Lambda'])$ after inverting~$\locclass$.
\end{corollary}
\begin{proof}
Extension by zero makes~$C_c^\bullet(\mathscr X,A)\to C_c^\bullet(\mathscr X_0,A)$ degreewise surjective (and dualizing over the self-injective ring~$A$ with contragredient action identifies its dual with~$C_*^{\lf}(\mathscr X_0;A)\into C_*^{\lf}(\mathscr X;A)$ and its kernel's dual with~$C_*^{\lf}(\mathscr X,\mathscr X_0;A)$). Filtering by cell dimension produces at most~$r$ graded layers induced on~$J$ from~$J_\sigma$ ($\sigma\subset\mathscr X\sm\mathscr X_0$), each killed by~$s$, so~$s^r$ annihilates all three relative complexes on~$J$ and Lemma~\ref{lem:nerve} supplies a uniform power of~$\locclass$ over~$\Lambda'$ when~$s=\locclass$.
\end{proof}

\subsection{The normal Euler class on all rational faces}

Let~$M_P$ denote the closed Borel--Serre face of~$P\in\mathrm{Par}^+$ ($M_G=M$), let~$\mathcal L(C)$ denote the cone of $\operatorname{hocolim}_{P\ne G}C_P\to C_G$ (modeled on strings~$P_0<\cdots<P_a<G$ with coefficient~$C_{P_0}$), set~$N_{\lambda,P}=N_\lambda\cap M_P$, and call~$P$ \emph{stable} if~$\lambda(\blkB)$ preserves~$P$.

\begin{lem}\label{lem:fixedfaces}
The intersection~$N_{\lambda,P}$ is empty when~$P$ is unstable and contractible when~$P$ is stable; on every stable face~$M_P$, the normal space to~$N_{\lambda,P}$ inside~$M_P$ maps isomorphically onto the ambient normal space to~$N_\lambda$ in~$M$, and the face resolution of~$L(N_\lambda)$ is identified with the augmented chain complex of~$\lambda(\blkB)$-stable rational flags.
\end{lem}
\begin{proof}
Because rational projective transformations map~$M_P$ to~$M_{gPg^{-1}}$ preserving step dimensions~\cite[Proposition 7.6]{BS}, any fixed point in~$M_P$ has a~$\lambda(\blkB)$-stable deepest face refining~$P$, forcing~$N_{\lambda,P}=\varnothing$ when~$P$ is unstable. For stable~$P$, we use the corner~$\overline A_P\times e(P)$ with inverse simple root coordinates~\cite[\S4.1]{Jan}, where~$e(P)$ is the Borel--Serre boundary component of~$P$ and~$\overline A_P$ is the closed orthant in these coordinates. The moduli of the determinants of the diagonal blocks act by positive multipliers on the split coordinates, hence trivially on restriction to the finite group. Thus
\[
 N_\lambda^\circ=\overline A_P^\circ\times e(P)^{\lambda(\blkB)}\,,
 \qquad N_\lambda\cap e(P)=e(P)^{\lambda(\blkB)}\,.
\]
The fixed set in the symmetric space is geodesically convex, and it is nonempty by the Cartan fixed-point theorem. Contracting the open orthant to a point shows that the fixed open face is contractible. Averaging a local chart~$x$ around~$z\in N_\lambda$ over~$g\in\lambda(\blkB)$ via~$\bar x(y)=|\lambda(\blkB)|^{-1}\sum_g(dg_z)^{-1}x(gy)$ produces~$\lambda(\blkB)$-equivariant product corner coordinates with~$d\bar x_z=\id$ in which all orthant boundary coordinates lie tangent to~$N_\lambda$ and all directions normal to~$N_\lambda$ lie tangent to every incident face~$M_P$. Hence each stable~$N_{\lambda,P}$ is a contractible manifold with corners (by inward collar flow) whose normal space in~$M_P$ maps isomorphically onto that of~$N_\lambda$ in~$M$, and collared face gluing identifies~$L(N_\lambda)$ with augmented chains on~$\lambda(\blkB)$-stable flags.
\end{proof}

\begin{notation}[Eigenspaces at infinity]\label{not:eigenspaces}
We fix an ordering of the characters of~$\blkB$ and one complex embedding in each conjugate pair, and we denote the~$\chi$-eigenspace of~$\lambda(\blkB)$ at that complex place by~$V_\chi$.
\end{notation}

\begin{lem}\label{lem:normalorient}
For each~$\lambda\in\mathcal I$, the normal bundle of~$N_\lambda$ in~$M$ has even real rank~$k_\lambda$, and identifying the normal space at any interior fixed point (at each chosen complex place) with the underlying real vector space of the upper off-diagonal blocks
\begin{equation}\label{eq:offdiag}
 \bigoplus_{\chi<\psi}\Hom_{\C}(V_\psi,V_\chi)
\end{equation}
equips the normal bundle over~$N_\lambda$ with an orientation invariant under~$\Lambda$-transport between fixed components.
\end{lem}
\begin{proof}
In inverse Hermitian metric coordinates~$H=(gg^*)^{-1}$ from~\eqref{eq:simplex}, tangent vectors~$H^{-1}\dot H$ transform by conjugation, and at~$H=1$ the differential of~$g\mapsto(gg^*)^{-1}$ is multiplication by~$-2$ on Hermitian directions ($-2$ preserving complex orientation on each complex line). At an interior fixed point, trace-zero~$H$-self-adjoint endomorphisms have opposite off-diagonal blocks adjoint to one another. At such a point, the kernel of projection to the off-diagonal blocks is the block-diagonal tangent space of the fixed locus~$N_\lambda$; projection therefore induces a real-linear isomorphism from the normal space onto~\eqref{eq:offdiag} (intertwining any commuting finite stabilizer with the complex representation~\eqref{eq:offdiag}). Because~$\blkB$ is central in~$\Phi$,~$\Lambda$-conjugation carries~$V_\chi$ complex-linearly to the~$\chi$-eigenspace of the conjugated lift, preserving the complex orientation of~\eqref{eq:offdiag}, and this orientation extends uniquely over~$\partial N_\lambda$ via the product corner charts.
\end{proof}

Following~\eqref{or:fixed} and~\eqref{eq:homsgn}, we orient~$N_\lambda$ by
\begin{equation}\label{eq:fixedor}
 \mathrm{or}(N_\lambda)=\tau_{k_\lambda}\,\mathrm{or}_0(N_\lambda)\,,\qquad
 \mathrm{or}(\mathrm{normal})\,\mathrm{or}_0(N_\lambda)=\mathrm{or}(M)\,,
\end{equation}
which differs from~$\mathrm{or}_0(N_\lambda)$ by the transport-invariant sign~$(-1)^{k_\lambda/2}$ (additive across successive even codimensions~$k_1,k_2$ since~$(-1)^{k_1k_2}=1$).

\begin{prop}\label{prop:support}
There exist classes~$E_\lambda\in H^{k_\lambda}(\Lambda_\lambda,A)$ and a~$\Lambda$-equivariant morphism~$R_X:D_X^0\to D_Z^0\langle k\rangle$ defined prior to localization with the following properties. On~$\Lambda_\lambda$, the class~$E_\lambda$ equals the mod-$p^t$ top Chern class of the sum over complex places of~\eqref{eq:offdiag} oriented as in Lemma~\ref{lem:normalorient}, and on finite subgroups it equals the normal Euler class. The morphisms~$i$,~$j$, and~$(E_\lambda\cap-)_\lambda$ become isomorphisms after inverting~$\locclass$ with
\begin{equation}\label{eq:ri}
 R_X i=(E_\lambda\cap-)_\lambda j\,,
\end{equation}
and on positive fundamental classes after derived~$\Gamma$-coinvariants one already has prior to localization
\begin{equation}\label{eq:rb}
 R_X b_X=b_Z\,,\qquad b_X:A[d]\to D_X\,,\quad b_Z:A[d]\to D_Z\langle k\rangle\,,
\end{equation}
where~$b_Z$ assigns one positive fundamental class to each component of~\eqref{eq:components}.
\end{prop}
\begin{proof}
\proofstep{1}{The normal bundle and its Euler class} For fixed~$\lambda$, set~$T_{\lambda,P}=C_*(M_P,M_P\sm N_{\lambda,P};A)$ (zero for unstable~$P$). Excision and contractibility of stable~$N_{\lambda,P}$ together with Lemma~\ref{lem:fixedfaces} give, for stable $P$, the following compatible isomorphisms in the derived category of the stable face diagram (with~$t_\lambda$ constructed below)
\begin{equation}\label{eq:disk}
 T_{\lambda,P}\longrightarrow T_{\lambda,G}
              \xrightarrow[\sim]{\tau_{k_\lambda}t_\lambda} A[k_\lambda]\,.
\end{equation}
Let~$T'$ be the truncation of~$T_{\lambda,G}$ with~$\ker d^{-k_\lambda}$ in degree~$-k_\lambda$, unchanged below and zero above. Concentration in degree~$-k_\lambda$ gives the equivariant roof
\[
 T_{\lambda,G}\xleftarrow{\sim}T'\xto{\sim}H^{-k_\lambda}(T_{\lambda,G})[k_\lambda]\cong A[k_\lambda]
\]
representing~$t_\lambda$, with the last identification sending a positive normal disk to~$1$. Using this roof throughout the stable diagram identifies~$\mathcal L(T_{\lambda,-})\cong L(N_\lambda)[k_\lambda]$ in~$\mathrm D(A[\Lambda_\lambda])$. Define~$E_\lambda$ on~$\Lambda_\lambda$ by the composite
\begin{equation}\label{eq:normal}
 A\xleftarrow{\sim} C_*(N_\lambda;A)\longrightarrow C_*(M;A)
                \longrightarrow T_{\lambda,G}
                 \xrightarrow[\sim]{\tau_{k_\lambda}t_\lambda} A[k_\lambda]\,.
\end{equation}
Let~$W$ denote the sum over complex places of~\eqref{eq:offdiag}. Recursive Schur-complement Cholesky factorization in determinant-one adapted bases decomposes every determinant-one positive Hermitian matrix smoothly and uniquely as~$H=C^*DC$ with~$D$ positive block-diagonal and~$C$ block upper unitriangular. Under~$g\in\Lambda_\lambda$, the factors transform by~$C\mapsto gCg^{-1}$ and~$D\mapsto|\det g|^{2/m}(g^{-1})^*Dg^{-1}$. Since~$\lambda(\blkB)$ fixes~$D$, acts without nonzero invariants on~$C-1\in W$, and has~$H^{-1}\dot H$ matching~$\dot C_{\chi\psi}$ at~$C=1$, the map~$C-1$ provides an oriented~$\Lambda_\lambda$-equivariant normal trivialization.

\proofstep{2}{The relative orientation in the interior} The factorization~$H=C^*DC$ induces a~$\Lambda_\lambda$-pair isomorphism~$(M^\circ,M^\circ\sm N_\lambda^\circ)\cong N_\lambda^\circ\times(W,W\sm\{0\})$ whose inclusion into~$(M,M\sm N_\lambda)$ and projection to~$(W,W\sm\{0\})$ are~$\Lambda_\lambda$-equivariant quasi-isomorphisms identifying the first three maps of~\eqref{eq:normal} with the zero section of~$W$. On~$C_*(E\Lambda_\lambda;A)\otimes C_*(W,W\sm\{0\};A)$, fiber restriction in degree~$k_\lambda$ identifies~$\tau_{k_\lambda}t_\lambda$ via~\eqref{eq:homsgn} with the internal-$\Hom$ Thom class of~$W$, which pulls back along~$0\in W$ to~$E_\lambda=c_{k_\lambda/2}(W)$ (restricting on any finite~$J\subset\Lambda_\lambda$ at a~$J\lambda(\blkB)$-fixed point in~$N_\lambda^\circ$ to the normal Euler class). We consider the following square of equivariant face diagrams.
\begin{equation}\label{eq:selfdiagram}
\begin{tikzcd}[column sep=large,row sep=large]
 (C_*(N_{\lambda,P};A))_P\arrow[r]\arrow[d,"\sim"']&
 (T_{\lambda,P})_P\arrow[d,"\sim"]\\
 \underline{C_*(N_\lambda;A)}\arrow[r]&\underline{T_{\lambda,G}}
\end{tikzcd}
\end{equation}
Underlining denotes the constant diagram on stable faces extended by zero elsewhere. Forgetting a step preserves stability. Both paths include a simplex into~$M$ and take its relative class, compatibly with transport and face inclusions. The vertical maps are objectwise quasi-isomorphisms by Lemma~\ref{lem:fixedfaces} and~\eqref{eq:disk}. Augmenting the lower left corner and using the signed truncation on the right gives~\eqref{eq:normal}. Applying~$\mathcal L$ tensors this morphism with the augmented chains of the stable flags and shows in~$\mathrm D(A[\Lambda_\lambda])$ that
\begin{equation}\label{eq:self}
 L(N_\lambda)\to L(M)\to\mathcal L(T_{\lambda,-})
            \xto{\sim}L(N_\lambda)[k_\lambda]
\end{equation}
is multiplication by~$E_\lambda$.

\proofstep{3}{Restriction to all supports} Define~$R_X$ at the initial face~$P$ of a flag string ($P=G$ at~$\varnothing$) by
\begin{equation}\label{eq:allsupports}
 u\otimes f\longmapsto
   \sum_{\lambda\in\mathcal I} [u]_{T_{\lambda,P}}\otimes f|_{Y_\lambda}
\end{equation}
followed by~\eqref{eq:disk}. Because any nonzero summand requires~$\lambda(\blkB)$ to map the compact set~$\operatorname{supp}(u)\times\operatorname{supp}(f)$ to a translate meeting itself, properness allows only finitely many~$\lambda\in\mathcal I$ to contribute, and~$R_X$ lands in the direct sum~$D_Z^0\langle k\rangle$ equivariantly. In~$R_Xi$, diagonal terms~$(\lambda,\lambda)$ evaluate~\eqref{eq:self} composed with~$j$, and off-diagonal terms~$(\lambda,\lambda')$ factor through a sum over distinct pairs of lifts and vanish after inverting~$\locclass$ by Lemma~\ref{lem:nerve}. Hence~\eqref{eq:ri} holds.

\proofstep{4}{The three inverses} On any finite~$J\subset\Lambda$, either the image~$\bar J$ of~$J$ in~$\Phi$ does not contain~$\blkB$ (where~$\locclass|_J=0$) or~$J$ contains a unique~$\lambda(\blkB)$: all summands~$\lambda'\ne\lambda$ are induced from stabilizers missing~$\lambda(\blkB)$ (killed by~$\locclass$). On~$\lambda$ itself, we filter the cokernel of stable-flag inclusion in~$i$ by flag length, since~$\lambda(\blkB)$-invariant flags are fixed step by step, and we filter~$\ker(B_\buildings\to B_{Y_\lambda})$ in~$j$ by cell dimension, using Corollary~\ref{cor:cellnerve}. Both are then killed by fixed powers of~$\locclass$ independent of~$J$, so Lemma~\ref{lem:nerve} makes~$i$ and~$j$ invertible. Similarly, on any finite~$J\subset\Lambda_\lambda$ with~$\blkB\subset\bar J$, the normal~$J$-representation has dimension~$\le d$ and zero~$\lambda(\blkB)$-invariants, so it embeds as a summand of~$d$ copies of~$(\C[\Phi]\ominus\C[\Phi/\blkB])|_J$. Thus~$c_J E_\lambda|_J=\locclass^d|_J$ for a complementary Euler class~$c_J$. Hence~$\locclass^{2d}$ kills~$\cone(E_\lambda)|_J$, and Lemma~\ref{lem:nerve} makes~$E_\lambda$ invertible over~$\Lambda_\lambda$.

\proofstep{5}{Stabilizers on the quotient} We filter~\eqref{eq:allsupports} after~$\Gamma$-coinvariants by cellular cochain degree~$i_0$ as in Proposition~\ref{prop:sew}. Terms with~$i_0>0$ then vanish in homological degrees~$\ge d$ on both sides, since~$(d-k_\lambda)+k_\lambda=d$. Hence degree-$d$ homology injects into vertex terms, and~\eqref{eq:rb} in~$\mathrm D(A[\Phi])$ reduces by~$\mathrm D^{\ge-d}$-truncation to checking~$\Phi$-invariant vertex families. At any fixed vertex~$\sigma\in Y_\lambda$ with stabilizers~$\Gamma_\sigma$ and~$\Gamma_{\lambda,\sigma}$, Lemma~\ref{lem:labels} and compactness force~$\Gamma_{\lambda,\sigma}\backslash N_\lambda\into\Gamma_\sigma\backslash M$ to be a closed embedding. Collapsing modulo~$\Gamma_{\lambda,\sigma}$ the lifts corresponding under Shapiro's lemma identifies~\eqref{eq:allsupports} near~$\Gamma_{\lambda,\sigma}\backslash N_\lambda$ with relative projection onto a single sheet with coefficient~$1$.

\proofstep{6}{The multiplicity of each component} On~$\Gamma_{\lambda,\sigma}\backslash M$, we choose a partition of unity in product corner charts near~$\Gamma_{\lambda,\sigma}\backslash N_\lambda$. For a normal vector~$v$ at~$z$, we extend its coordinate representative in each chart to a constant vector field in the directions normal to~$N_\lambda$. We weight these fields by the partition at~$z$, using cutoffs equal to~$1$ near the corresponding supports. The sum is tangent to every incident face and has normal component~$v$ at~$z$. Its time-$1$ flow from~$z$ has derivative the identity on normal quotients along the zero section. By the inverse function theorem and compactness, this flow gives a face-preserving tubular neighborhood. On its lifted intersections~$\mathscr U_P\subset M_P$, excision and the Alexander--Whitney diagonal give the factorization
\begin{equation*}
 C_*(\mathscr U_P,\mathscr U_P\sm N_{\lambda,P})
   \longrightarrow T_{\lambda,G}\otimes C_*(N_{\lambda,P})
   \xto{t_\lambda\otimes\id} C_*(N_{\lambda,P})[k_\lambda]\,.
\end{equation*}
We follow the two components of the diagonal by the relative quotient and the projection along the normal fibers, respectively. A simplex in the complement contributes zero to the first factor. Augmenting the second factor afterwards recovers~$t_\lambda$ by the counit identity. The projections are restrictions of one face-preserving tubular projection at the given vertex. They commute with face inclusions, as do the relative quotients and the diagonal. This compatibility gives the comparison on the face resolution in the derived category. Over any interior covering chart, writing the local fundamental class with the positive normal~$k_\lambda$-disk first sends the disk factor under~$t_\lambda$ to~$1$ and leaves~$\mathrm{or}_0(N_\lambda)$, so restoring~$\tau_{k_\lambda}$ matches~$\mathrm{or}(N_\lambda)$ in~\eqref{eq:fixedor} and establishes~\eqref{eq:rb} prior to localization.
\end{proof}

\subsection{The fixed-point formula}\label{sec:fixedformula}

\begin{notation}[Pairing and restriction]\label{not:pairing}
Given~$a:\mathcal U\to\RG(\Gamma,A)$ and~$y:D_X\to A[q]$ in~$\mathrm D(A[\Phi])$, define~$\langle y,a\rangle_X:\mathcal U\otimes_A A[d]\xto{a\otimes b_X}\RG(\Gamma,A)\otimes_A^{\mathbf L}D_X\xto{\cap}D_X\xto{y}A[q]$ (viewed by adjunction as~$\mathcal U\to A[q-d]$ with~$A[d]$ kept on the right, evaluating the cochain from~$a$ on the front face). Let~$a_\lambda$ denote the restriction of~$a$ to~$\Phi_\lambda$ pulled back to~$\Gamma_\lambda$, let~$r_\lambda y:L(N_\lambda)\otimes B_\buildings\to A[q]$ over~$\Lambda_\lambda$ denote the restriction of~$y$ to~$N_\lambda$, and let~$j_\lambda:\Hom(L(N_\lambda)\otimes B_{Y_\lambda},A[q-k_\lambda])\to\Hom(L(N_\lambda)\otimes B_\buildings,A[q-k_\lambda])$ precompose with~$1\otimes\res_{Y_\lambda}$ in~\eqref{eq:locmor} over~$\Lambda_\lambda$.
\end{notation}

\begin{theorem}[Fixed-point formula]\label{thm:fixed}
Let $\Lambda$ act properly and cocompactly on $M\times\buildings$, where $M$ is the $d$-dimensional Borel--Serre space for a totally imaginary field and $\buildings$ is a finite product of buildings (via rational projective transformations lifting at each complex place to~$\GL_m(\C)$ on~$M$, and type-preserving automorphisms on~$\buildings$), with torsion-free normal subgroup~$\Gamma\triangleleft\Lambda$, finite quotient~$\Phi=\Lambda/\Gamma$, and central elementary abelian~$p$-subgroup~$\blkB\subset\Phi$. Set~$A=A_t$, and let~$a:\mathcal U\to\RG(\Gamma,A)$ and~$y:D_X\to A[q]$ be morphisms in~$\mathrm D(A[\Phi])$. After inverting~$\locclass$ of~\eqref{eq:locelt}, there exist unique relative classes~$y_\lambda$ of degree~$q-k_\lambda$ ($k_\lambda=\operatorname{codim}_M N_\lambda$) on the fixed components~$Z_\lambda$ of~\eqref{eq:components} satisfying
\begin{equation}\label{eq:fixedinput}
 E_\lambda\, j_\lambda y_\lambda=r_\lambda y\,,
\end{equation}
and the localized pairings~$\mathcal U\to A[q-d]$ satisfy
\begin{equation}\label{eq:fixedformula}
 \langle y,a\rangle_X
   =\sum_{[\lambda]\in\Lambda\backslash\mathcal I}
               \cor_{\Phi_\lambda}^{\Phi}
                        \langle y_\lambda,a_\lambda\rangle_{Z_\lambda}\,.
\end{equation}
\end{theorem}
\begin{proof}
Invertibility of~$j_\lambda$ and~$E_\lambda$ over~$\Lambda_\lambda$ in Proposition~\ref{prop:support} gives existence and uniqueness of~$y_\lambda$ in~\eqref{eq:fixedinput}, and Lemma~\ref{lem:coinvloc} passes~$\locclass^{-1}$ across derived~$\Gamma$-coinvariants. We set~$D_\lambda=C_*(\Gamma_\lambda;L(N_\lambda)\otimes B_{Y_\lambda})$ and denote~$(E_\lambda\cap-)_\lambda$ by~$e_Z:D_Z\to D_Z\langle k\rangle$. Transporting~$e\otimes c$ at~$\gamma\lambda$ to~$[\gamma^{-1}e\otimes\gamma^{-1}c]$ at~$\lambda$ on~$\mathscr E=C_*(E\Lambda,A)$ yields, by Shapiro's lemma, the~$\Phi$-equivariant decomposition
\begin{equation}\label{eq:shapcomponents}
 D_Z\langle k\rangle\cong
 \bigoplus_{[\lambda]\in\Lambda\backslash\mathcal I}
        \Ind_{\Phi_\lambda}^{\Phi} D_\lambda[k_\lambda]\,.
\end{equation}
Let~$y_Z:D_Z\langle k\rangle\to A[q]$ correspond by Frobenius reciprocity to~$(y_\lambda)$. Then~\eqref{eq:fixedinput} and~\eqref{eq:ri} give
\begin{equation}\label{eq:cancelEuler}
 yi=y_Z e_Z j\,,\qquad R_Xi=e_Z j\,,\qquad y=y_Z R_X
\end{equation}
after inverting~$i$ in~\eqref{eq:locmor}. Together with~\eqref{eq:rb}, these identities fit into~$D_W\xto{i}D_X\xto{R_X}D_Z\langle k\rangle$ over~$D_Z\xto{e_Z}D_Z\langle k\rangle$, and~$b_Z=R_Xb_X$ holds prior to localization. We represent~$a$ on a~$K$-flat semi-free~$A[\Phi]$-resolution~$\mathcal V\xto{\sim}\mathcal U$ mapped into~$\Hom_{A[\Gamma]}(\mathscr E,A)$. Then the cap-product actions~$c_X:\mathcal U\otimes_A^{\mathbf L}D_X\to D_X$ and~$c_Z$ via~$a_\lambda$ commute naturally with~$R_X$ on~$\mathcal V\otimes\mathscr E\otimes C\xto{1\otimes\Delta\otimes1}\mathcal V\otimes\mathscr E\otimes\mathscr E\otimes C\xto{\mathrm{ev}_a\otimes1\otimes1}\mathscr E\otimes C$ for~$C=D_X^0$ or~$D_Z^0$, where~$\Delta$ is a diagonal approximation of~$\mathscr E$ and~$\mathrm{ev}_a(v\otimes e)=a(v)(e)$. The even shifts~$k_\lambda$ introduce no sign, so
\begin{equation}\label{eq:linearcap}
 R_Xc_X=c_Z(1\otimes R_X)\,.
\end{equation}
Combining~\eqref{eq:cancelEuler},~\eqref{eq:linearcap}, and~\eqref{eq:rb} yields~$y c_X(1\otimes b_X)=y_Z c_Z(1\otimes b_Z)$. On each~$[\lambda]$-summand of~\eqref{eq:shapcomponents}, the right-hand side composes the coinduction unit~$v\mapsto\sum_{g\Phi_\lambda}g\otimes g^{-1}v$,~$\Ind_{\Phi_\lambda}^\Phi\langle y_\lambda,a_\lambda\rangle_{Z_\lambda}$, and summation~$g\otimes v\mapsto gv$. The composite is~$\cor_{\Phi_\lambda}^\Phi\langle y_\lambda,a_\lambda\rangle_{Z_\lambda}$, and~\eqref{eq:fixedformula} follows.
\end{proof}

\begin{lem}\label{lem:auxchains}
Tensoring building restriction on a fixed component with bounded complexes of free~$A$-modules carrying~$\Lambda_\lambda$-actions makes the unique solution of~\eqref{eq:fixedinput} natural under precomposition with any equivariant morphism~$C'\to C$. In particular, one may restrict an auxiliary flag complex to~$\lambda(\blkB)$-stable flags, solve~\eqref{eq:fixedinput} there, and insert~$\varnothing$ afterward. One may also keep a permutation module~$A^I$ of sheets intact until applying~$\Sigma_I$ of~\eqref{eq:sheets}.
\end{lem}
\begin{proof}
Cone annihilators of~$E_\lambda\circ j$ remain annihilators after tensoring with bounded free complexes~$C$, so~$1_C\otimes(E_\lambda\circ j)$ stays invertible after inverting~$\locclass$ and commutes with~$v:C'\to C$. Hence~$y_C\circ v$ solves the pulled-back equation, and uniqueness gives~$y_{C'}=y_C\circ v$. Applying this successively to stable-flag inclusion and to insertion of the empty flag, whose composite is the original insertion of the empty flag, gives the claim.
\end{proof}

Now suppose~$\Phi=\prod_{i=1}^{n_\Phi} C_{p^{a_i}}$ with~$\blkB=\Phi[p]$ and~$t\le\min_i a_i$, and let~$x_i\in H^2(\Phi,A_t)$ be the first Chern class of an order-$p^{a_i}$ character of the~$i$-th factor.

\begin{lem}\label{lem:splitloc}
As a graded~$A_t[x_1,\ldots,x_{n_\Phi}]$-module,~$H^*(\Phi,A_t)$ is free with basis indexed by~$\{0,1\}^{n_\Phi}$, and multiplication by any product of linear forms in~$x_1,\ldots,x_{n_\Phi}$ each having at least one~$A_t^\times$-coefficient is split injective in every degree; in particular, multiplication by~$\locclass$ is split injective and
\begin{equation}\label{eq:injectloc}
 A_t\into H^*(\Phi,A_t)[\locclass^{-1}]\,.
\end{equation}
\end{lem}
\begin{proof}
We apply~$\Hom_{A_t[\Phi]}(-,A_t)$ with trivial coefficients to the tensor product of the periodic cyclic resolutions. As in the proof of Lemma~\ref{lem:adjfinite}, the differentials vanish since~$p^{a_i}A_t=0$ for each~$i$. The two-step shift of the~$i$-th resolution represents its periodicity generator. The connecting isomorphism~$H^1(C_{p^{a_i}},\R/\Z)\cong H^2(C_{p^{a_i}},\Z)$ of~$0\to\Z\to\R\to\R/\Z\to0$ sends a faithful character to a generator, whose reduction to~$A_t$ is~$x_i$ on that factor, so the periodicity generator agrees with~$x_i$ up to a unit. Thus the cup action of this generator shifts the index of that factor by two. Hence~$H^*(\Phi,A_t)$ is a free~$A_t[x_1,\ldots,x_{n_\Phi}]$-module on the generators of multidegrees in~$\{0,1\}^{n_\Phi}$. Any linear form with a unit coefficient on~$x_i$ extends to a polynomial change of variables on~$A_t[x_1,\ldots,x_{n_\Phi}]$ shifting monomial bases injectively with an~$A_t$-linear left inverse. Since~$\locclass$ is a product of character forms nontrivial on~$\blkB$, each having at least one unit coefficient, composing left inverses proves split injectivity and~\eqref{eq:injectloc}.
\end{proof}

%% file: lichtenbaum/sections/contraction.tex
\section{Transfer from the unipotent radical}\label{sec:contraction}

Above~$p$, a single~$\mathcal K$-representation generally admits several invariant~$\OO_{\mathcal K}$-lattices. To isolate the contribution of the local class~\eqref{eq:jstar} to a fixed-point calculation there, we express the sum of transfers over all invariant lattices inducing fixed graded lattices as the cup product of a block-parabolic class with fiber integration over the upper unipotent radical. This expression is valid for an arbitrary cohomology class; afterwards we evaluate that fiber integral on~$j_{*,m}$ by a second localization.

\subsection{Invariant lattices}

\begin{setup}[Block groups]\label{hyp:blocks}
With~$F',\mathcal K,\mu$ as in~\eqref{eq:Gmu}, fix coefficients~$A=A_b$ for any~$1\le b\le\min(a',Q')$ (including~$b$ of~\eqref{eq:b}, taking continuous cohomology on compact~$p$-adic groups throughout). Given an ordered partition~$\mathbf n=(n_1,\ldots,n_\nu)$ of~$m$ with the strict upper block unipotent algebraic group~$\mathbf N$, set
\begin{align}
 \blkN&=\mathbf N(\OO_{\mathcal K})\,,&
 \blkM&=\left\{(g_i)\in\prod_i\GL_{n_i}(\OO_{\mathcal K}):\prod_i\det g_i=1\right\}\,,\nonumber\\
 \blkD&=\mu^\nu\,,\qquad \blkB=\blkD[p]\,,&
 \blkP&=\blkD\times \blkM\,,\qquad \blkC=\blkN\rtimes \blkP\,,\label{eq:unigroups}\\
 c&=r'\left(\sum_i n_i^2-1\right)\,,&
 h&=2r'\sum_{i<j}n_i n_j\,,\qquad c+h=d'\,,\nonumber
\end{align}
letting~$\iota:\blkP\to G_\mu$ multiply block scalars by block matrices, letting~$\blkP$ act on~$\blkN$ by conjugation via~$\iota$, and setting~$\varphi:\blkC\to G_\mu$,~$\varphi(n,y)=n\iota(y)$,~$\pi:\blkC\to\blkP$,~$\pi(n,y)=y$, and~$\iota_\blkC:\blkP\to\blkC$,~$\iota_\blkC(y)=(1,y)$. For any subgroup~$\blkB_0\subset\blkB$ separating the~$\nu$ blocks (the~$\nu$ scalar projections being pairwise distinct on~$\blkB_0$), set
\begin{equation}\label{eq:fixedcoset}
 Z_{\blkB_0}=(\blkN\backslash\mathbf N(\mathcal K))^{\blkB_0}\,,\qquad Z=Z_{\blkB}\,.
\end{equation}
\end{setup}

\begin{lem}\label{lem:cosetrep}
The set~$Z_{\blkB_0}$ is finite, parametrizes~$\blkB_0$-stable~$\OO_{\mathcal K}$-lattices in~$\mathcal K^m$ inducing the standard lattices on the graded blocks, and admits representatives~$u_z\in\mathbf N(\OO_{F'}[1/p])$.
\end{lem}
\begin{proof}
Each coset~$z=\blkN u_z$ determines the lattice~$u_z^{-1}\OO_{\mathcal K}^m$ with standard graded lattices, and any two upper unitriangular basis lifts~$u^{-1},u^{-1}n$ ($n\in\blkN$) satisfy~$\blkN(n^{-1}u)=\blkN u$, with~$\blkP$ acting by~$y\cdot(\blkN u)=\blkN y(u)$. We use left~$\blkN$-operations in increasing block distance~$j-i$ to normalize the entries of~$u_z$ into a fixed set of representatives for~$\mathcal K/\OO_{\mathcal K}$. Comparing~$(i,j)$-blocks of~$u_z=n_\delta\,\delta(u_z)$ ($n_\delta\in\blkN$,~$\delta\in\blkB_0$) gives
\[
 (1-\delta_i/\delta_j)(u_z)_{ij}
  =(n_\delta)_{ij}+\sum_{i<k<j}(n_\delta)_{ik}
                                      (\delta_k/\delta_j)(u_z)_{kj}\,,
\]
where we now reduce each entry modulo $\OO_{\mathcal K}$. In this reduction the term $(n_\delta)_{ij}$ disappears, and for $i<k<j$ the blocks $(n_\delta)_{ik}$ are determined by the previously fixed entries of $n_\delta=u_z\delta(u_z)^{-1}$. Choosing $\delta$ with $\delta_i\ne\delta_j$, we confine each new entry to a translate of the finite kernel of $1-\delta_i/\delta_j$ on $\mathcal K/\OO_{\mathcal K}$, and induction on $j-i$ proves finiteness. Since each coset~$\blkN u_z$ is open and~$\OO_{F'}[1/p]$ is dense in~$\mathcal K$ ($\mathfrak p\mid p$ being unique), we may choose~$u_z\in\mathbf N(\OO_{F'}[1/p])$.
\end{proof}

\begin{notation}[The sum over lattices]\label{not:transfersum}
For each~$z\in Z_{\blkB_0}$, we fix a representative~$u_z\in\mathbf N(\OO_{F'}[1/p])$ as in Lemma~\ref{lem:cosetrep}. We set~$\blkP_z=\operatorname{Stab}_\blkP(z)$ (an open subgroup since~$\blkN\subset\mathbf N(\mathcal K)$ is open) and define
\begin{align}
 \iota_{\blkC,z}(y)&=(u_z\,y(u_z^{-1}),y)\in \blkC\quad(y\in \blkP_z)\,,&
 \alpha_z(y)&=\varphi(\iota_{\blkC,z}(y))=u_z\iota(y)u_z^{-1}\,,\nonumber\\
 W_{\blkB_0}(x)&=\sum_{[z]\in \blkP\backslash Z_{\blkB_0}}\cor_{\blkP_z}^\blkP \iota_{\blkC,z}^*x
                      \quad(x\in H^q(\blkC,A))\,,\label{eq:Wlattice}
\end{align}
where replacing~$u_z$ by~$nu_z$ ($n\in\blkN$) conjugates~$\iota_{\blkC,z}$ by~$(n,1)$. We write~$W_\blkB$ for~\eqref{eq:Wlattice} at~$\blkB_0=\blkB$.
\end{notation}

\begin{lem}\label{lem:centralcor}
Let~$P$ be a profinite group,~$H\subset P$ an open subgroup, and~$C\subset P$ a central cyclic subgroup of order~$p^a$ such that~$C[p]\not\subset H$. For trivial coefficients~$A_b$ with~$1\le b\le a$,~$\cor_H^P:H^*(H,A_b)\to H^*(P,A_b)$ vanishes in every degree.
\end{lem}
\begin{proof}
Because every nontrivial subgroup of~$C$ contains~$C[p]$, we have~$H\cap C=1$, and~$HC=H\times C$ is open in~$P$. Let~$\wt v$ be the pullback of~$v\in H^*(H,A_b)$ along~$H\times C\to H$. Then~$\cor_H^{HC}v=\wt v\smile\cor_H^{HC}1=p^a\wt v=0$, since~$p^a=0$ in~$A_b$ ($b\le a$). Hence~$\cor_H^P v=\cor_{HC}^P\cor_H^{HC}v=0$.
\end{proof}

\begin{lem}\label{lem:separating}
For every separating subgroup~$\blkB_0\subset\blkB$ and every~$x\in H^q(\blkC,A)$,
\begin{equation}\label{eq:indB}
 W_{\blkB_0}(x)=W_\blkB(x)\,.
\end{equation}
\end{lem}
\begin{proof}
For any~$z\in Z_{\blkB_0}\sm Z$, choosing~$\beta\in\blkB\sm\blkP_z$ and~$\delta\in\blkD$ with~$\delta^{p^{a'-1}}=\beta$ produces a central subgroup~$C=\langle\delta\rangle\subset\blkP$ of order~$p^{a'}$ ($b\le a'$) with~$C[p]\not\subset\blkP_z$, so Lemma~\ref{lem:centralcor} kills~$\cor_{\blkP_z}^\blkP \iota_{\blkC,z}^*x$ and leaves only~$Z$-orbits.
\end{proof}

\subsection{The orientation and the integral}

\begin{notation}[Euler class of the upper blocks]\label{not:upper}
We orient the upper-block Lie algebra at infinity by its complex structure at one chosen embedding~$\sigma$ per conjugate pair, fix a faithful character~$\chi:\mu\into\C^\times$ satisfying~$\chi(\zeta^{p^{a'-1}})=\exp(2\pi\sqrt{-1}/p)$, set~$x_i=c_1(\chi\circ\pr_i)$ on~$\blkD$, and write~$\sigma|_\mu=\chi^{k_\sigma}$ ($k_\sigma\in\Z_p^\times$), so that the real Euler class~$\upperEuler\in H^h(\blkD,A)$ is
\begin{equation}\label{eq:eulerd}
 \upperEuler=\prod_{\sigma}\prod_{i<j}
          (k_\sigma(x_i-x_j))^{n_i n_j}\,.
\end{equation}
\end{notation}
For the ordering in Lemma~\ref{lem:normalorient}, put $\chi_i=(\chi\circ\pr_i)|_{\blkB}$. Whenever~$i<j$, place every nontrivial power of~$\chi_i$ before every nontrivial power of~$\chi_j$, and complete this to a total order on the characters of~$\blkB$. At each chosen embedding~$\sigma$, the character of block~$i$ is~$\chi_i^{k_\sigma}$ with~$p\nmid k_\sigma$. Thus~\eqref{eq:offdiag} selects precisely the upper off-diagonal blocks in~\eqref{eq:eulerd} at every such embedding.

\begin{lem}\label{lem:unior}
Set~$\Gamma_\blkN=\mathbf N(\OO_{F'})$ and~$Y=\Gamma_\blkN\backslash\mathbf N(F'\otimes_\Q\R)$. Then restriction induces a~$\blkD$-equivariant ring isomorphism~$H^*(\blkN,A)\cong H^*(Y,A)$; in particular,~$H^{>h}(\blkN,A)=0$,~$H^h(\blkN,A)\cong A$ carries trivial~$\blkP$-action.
\end{lem}
\begin{proof}
Successive entry reduction modulo~$\OO_{F'}$ in increasing block distance makes~$Y$ a compact nilmanifold with contractible universal cover, and filtering from greatest block distance downward peels off central additive layers where~$\OO_{F'}\otimes\Z_p=\OO_{\mathcal K}$ identifies free abelian and free pro-$p$ exterior cohomologies on~$E_2$. Induction then gives~$H^*(\blkN,A)\xto{\sim}H^*(Y,A)$. On the~$(i,j)$-block~$\Z_p$-lattice,~$y=(g_i)\in\blkM$ acts with determinant~$N_{\mathcal K/\Q_p}((\det g_i)^{n_j}(\det g_j)^{-n_i})\equiv1\pmod{p^{a'}}$, because local reciprocity fixes~$\mu_{p^{a'}}\subset\mathcal K$, and similarly for~$\blkD$. Hence~$\blkP$ acts trivially on~$H^h(\blkN,A)\cong A$ ($b\le a'$) and derived~$\blkP$-invariants on~$\RG(\blkN,A)\to A[-h]$ define~\eqref{eq:integrate} below.
\end{proof}

By Lemma~\ref{lem:unior}, top truncation induces
\begin{equation}\label{eq:integrate}
 \int_\blkN:H^q(\blkC,A)\longrightarrow H^{q-h}(\blkP,A)\,.
\end{equation}

We use the tensor product of the cyclic resolutions of $\blkD=\mu^\nu$. After $\Hom_{A[\blkD]}(-,A)$ is applied, the differentials vanish as in the proof of Lemma~\ref{lem:adjfinite}, since $p^{a'}A_b=0$. Tensoring the resulting complex with $C^\bullet_{\mathrm{cts}}(\blkM,A)$ gives
\begin{equation}\label{eq:Ddegree}
 H^q(\blkP,A)=\bigoplus_{i\ge0}H^i(\blkD,A)\otimes_A H^{q-i}(\blkM,A)\,,
\end{equation}
and by the split injectivity in Lemma~\ref{lem:splitloc} applied to~$\Phi=\blkD$ ($a_i=a'$, with~$A_b$ in place of~$A_t$), multiplication by~$\upperEuler$ in~\eqref{eq:eulerd} is split injective in every degree on~$H^*(\blkD,A)$.
\begin{notation}[The~$\blkD$-degree]\label{not:degrees}
By the~$\blkD$-degree we mean the~$H^*(\blkD,A)$-degree in~\eqref{eq:Ddegree}. For a class~$x$ in~\eqref{eq:Ddegree}, we write~$[x]_{\deg\blkD\ge h}$ and~$[x]_{\deg\blkD=h}$ for its projections onto the summands with~$i\ge h$ and with~$i=h$, respectively.
\end{notation}

\subsection{Contraction and transfer}

Iterating a contracting conjugation on~$\blkN$ followed by corestriction projects onto the top row~$H^h(\blkN,A)$ and expresses~$W_\blkB(x)$ as the cup product of a class~$E_\blkN$ (restricting on~$\blkD$ to~$\upperEuler$) with the fiber integral~$\int_\blkN x$.

\begin{lem}\label{lem:hscor}
Let a profinite group~$P$ act continuously on a profinite group~$U$, let~$U_0\subset U$ be a~$P$-stable open subgroup, and let~$A$ be a finite discrete trivial module.
\begin{enumerate}[label=(\arabic*)]
\item Corestriction from~$U_0\rtimes P$ to~$U\rtimes P$ induces~$H^i(P,\cor_{U_0}^U)$ on the second page~$E_2^{i,j}=H^i(P,H^j(U_0,A))\to H^i(P,H^j(U,A))$ of the Hochschild--Serre spectral sequence.
\item For a morphism of filtered complexes inducing convergent first-quadrant spectral sequences, if the induced map on~$E_2^{i,q-i}$ is zero, then the induced map on abutment cohomology carries~$F^i H^q_{\mathrm{source}}$ into~$F^{i+1}H^q_{\mathrm{target}}$.
\end{enumerate}
\end{lem}
\begin{proof}
Let~$U/U_0$ be the finite left-coset space. We use the~$P$-equivariant cochain roof~$C^\bullet(U_0,A)\xleftarrow{\sim}C^\bullet(U,A^{U/U_0})\xto{\Sigma}C^\bullet(U,A)$, in which the left arrow evaluates at the~$P$-fixed identity coset and~$\Sigma$ sums over~$U/U_0$. Applying continuous~$P$-cochains on~$EU\times EP$ identifies this roof with Shapiro's isomorphism and~$\cor_{U_0\rtimes P}^{U\rtimes P}$, because~$(U\rtimes P)/(U_0\rtimes P)=U/U_0$ as~$(U\rtimes P)$-sets. This proves~(1). Claim~(2) holds because~$E_\infty^{i,q-i}=F^i H^q/F^{i+1}H^q$ is a subquotient of~$E_2^{i,q-i}$.
\end{proof}

\begin{prop}\label{prop:contraction}
There exists~$E_\blkN\in H^h(\blkP,A)$ such that every~$x\in H^q(\blkC,A)$ satisfies
\begin{equation}\label{eq:contraction}
 W_\blkB(x)= E_\blkN\smile\int_\blkN x\,,\qquad E_\blkN|_\blkD=\upperEuler\,;
\end{equation}
in particular, if~$\int_\blkN x=1\otimes v$ with~$v\in H^{q-h}(\blkM,A)$, then
\begin{equation}\label{eq:high}
 [W_\blkB(x)]_{\deg \blkD\ge h}=\upperEuler\otimes v\,.
\end{equation}
\end{prop}
\begin{proof}
For~$h=0$, we take~$E_\blkN=1$. We now assume~$h>0$ and let~$\eta$ denote conjugation by the block-diagonal matrix with~$i$-th block~$p^{\nu-i}1_{n_i}$ (multiplying~$(i,j)$-entries by~$p^{j-i}$ and commuting with~$\blkP$, extended as~$\id_\blkP$). We set~$\blkN_t=\eta^t\blkN$,~$\blkC_t=\blkN_t\rtimes\blkP$,~$T=\cor_{\blkC_1}^\blkC\circ(\eta^{-1}:\blkC_1\to\blkC)^*$ (so~$T^t=\cor_{\blkC_t}^\blkC\circ(\eta^{-t})^*$), and~$T_\blkN=\cor_{\blkN_1}^\blkN\circ(\eta^{-1}:\blkN_1\to\blkN)^*$. Because~$\Gamma_\blkN$ is dense in~$\blkN$ with~$\Gamma_\blkN\cap\blkN_t=\eta^t\Gamma_\blkN$, Lemma~\ref{lem:unior} identifies~$T_\blkN^t$ with orientation-preserving self-cover transfer on~$Y$, satisfying~$\int_Y(T_\blkN^t x)\smile w=\int_Y x\smile(\eta^t)^*w$. We take~$w=1$ for~$\deg x=h$, and for~$\deg x=i<h$ we note that, for each of the finitely many classes~$w\in H^{h-i}(\blkN,A)$,~$\eta^t\blkN$ eventually enters a neighborhood of the identity on which a normalized continuous cocycle representing~$w$ vanishes. Poincar\'e duality on~$Y$ and self-injectivity of~$A$ then give
\begin{equation}\label{eq:transferdegrees}
 T_\blkN|_{H^h(\blkN,A)}=1\,,\qquad
 T_\blkN^t|_{H^i(\blkN,A)}=0\quad(i<h,\ t\gg0)\,.
\end{equation}

In~$E_2^{i,j}=H^i(\blkP,H^j(\blkN,A))\Rightarrow H^{i+j}(\blkC,A)$, Lemma~\ref{lem:hscor}(1) identifies~$T$ on~$E_2^{i,j}$ with~$H^i(\blkP,T_\blkN)$, which fixes row~$j=h$ and is uniformly nilpotent on rows~$j<h$ by~\eqref{eq:transferdegrees}. Hence outgoing differentials~$d_r$ from~$j=h$ satisfy~$d_r x=d_r T^a x=T^a d_r x=0$ ($a\gg0$), and we obtain~$0\to K^q\to H^q(\blkC,A)\xto{\int_\blkN}H^{q-h}(\blkP,A)\to0$ with at most $h$ lower rows contributing to $K^q$. We choose $a$ so that $T^a$ kills all these rows on $E_2$. Then $T^a$ kills the corresponding graded pieces on $E_\infty$, hence moves the filtration of $K^q$ at least one step by Lemma~\ref{lem:hscor}(2), and therefore $T^{ah}K^q=0$. If $\mathbf u_0$ lifts $1\in H^0(\blkP,A)$, then $(T-1)\mathbf u_0\in K^h$, so $\mathbf u=T^{ah}\mathbf u_0$ is fixed and independent of the lift. The class $\mathbf u$ is the unique fixed lift, and~$H^*(\blkP,A)$-linearity of~$T$ ($\pi\eta=\pi$) gives
\begin{equation}\label{eq:Tpower}
 T^t x=\mathbf u\smile\pi^*\int_\blkN x\qquad(t\gg0)\,.
\end{equation}
On double cosets~$\blkC_t\backslash\blkC/\iota_\blkC(\blkP)\cong(\blkN\backslash\eta^{-t}\blkN)/\blkP=Z_t/\blkP$, writing~$z=\blkN\eta^{-t}n_z$ ($n_z\in\blkN$) for~$z\in Z_t$ gives~$n_z\iota_\blkC(g)n_z^{-1}\in\blkC_t\Leftrightarrow g\in\blkP_z$ with~$\eta^{-t}(n_z\iota_\blkC(g)n_z^{-1})=\iota_{\blkC,z}(g)$, where~$\iota_{\blkC,z}$ is formed with the representative~$\eta^{-t}n_z$ of~$z$ (another representative conjugates~$\iota_{\blkC,z}$ by an element of~$\blkC$, as noted after~\eqref{eq:Wlattice}, and leaves~$\iota_{\blkC,z}^*x$ unchanged). Mackey's formula therefore gives~$\iota_\blkC^*T^t x=\sum_{[z]\in\blkP\backslash Z_t}\cor_{\blkP_z}^\blkP \iota_{\blkC,z}^*x$. For~$t$ large enough that~$Z\subset Z_t$, every~$z\in Z_t\sm Z$ misses some~$\beta=\delta^{p^{a'-1}}\in\blkB$ ($\delta\in\blkD$) and has~$\cor_{\blkP_z}^\blkP \iota_{\blkC,z}^*x=0$ by Lemma~\ref{lem:centralcor}. Hence~$\iota_\blkC^*T^t x=W_\blkB(x)$, which is the first identity of~\eqref{eq:contraction} with~$E_\blkN=\iota_\blkC^*\mathbf u$.

Finally, restricting~$T$ to~$\blkN\rtimes\blkD$ (one double coset since~$\blkP\subset\blkC_t$) characterizes~$\mathbf u|_{\blkN\rtimes\blkD}$ under~$H^*(\blkN\rtimes\blkD,A)\cong H^*_\blkD(Y,A)$ as the unique class fixed by~$T$ with fiber integral~$1$. Because the~$\blkD$-equivariant Thom class of~$o=\Gamma_\blkN\cdot1\in Y$ supported on a small evenly covered~$\blkD$-invariant disk has integral~$1$ and is fixed by self-cover summation on the unique~$o$-sheet, it equals~$\mathbf u|_{\blkN\rtimes\blkD}$. It pulls back along~$\iota_\blkC|_\blkD$ to the Euler class~\eqref{eq:eulerd} of the tangent space of~$Y$ at~$o$. Therefore~$E_\blkN|_\blkD=\upperEuler$, and~\eqref{eq:high} follows.
\end{proof}

Let~$\blkN_{\mathrm{in}}\subset\blkM$ denote the product of strict upper unipotent subgroups inside the diagonal blocks (dimension~$h'$), set~$\blkN_{\mathrm{tot}}=\blkN\rtimes\blkN_{\mathrm{in}}$ (dimension~$h+h'$), and let~$\blkT_m\subset\blkM$ denote the determinant-one diagonal units. We record iterated integration.

\begin{lem}\label{lem:instages}
Pulling back to~$\blkN_{\mathrm{tot}}\rtimes \blkT_m$ (with trivial~$\blkD$-coordinate), one has
\begin{equation}\label{eq:iterate}
 \int_{\blkN_{\mathrm{tot}}}=\int_{\blkN_{\mathrm{in}}}\circ\int_\blkN\,.
\end{equation}
\end{lem}
\begin{proof}
Pullback along~$\blkN_{\mathrm{in}}\rtimes \blkT_m\into\blkP$ keeps fiber~$\blkN$ and commutes with inner top truncation~\eqref{eq:integrate}. Filter~$\blkN_{\mathrm{in}}$ by superdiagonal distance within the blocks, as in the proof of Lemma~\ref{lem:unior}. The successive central quotients are products of copies of the additive group~$\OO_{\mathcal K}$, hence are free abelian pro-$p$ groups of total $\Z_p$-rank~$h'$. A quotient of rank~$d$ has $p$-cohomological dimension~$d$ by the Koszul resolution over its completed group algebra. Successive Hochschild--Serre spectral sequences therefore give~$\operatorname{cd}_p(\blkN_{\mathrm{in}})\le h'$. Since~$H^{>h}(\blkN,A)=0$, the only possible term in total degree~$h+h'$ is~$H^{h'}(\blkN_{\mathrm{in}},H^h(\blkN,A))$, and no differential enters or leaves it. Every root space has even real dimension~$2r'$ on the real nilmanifolds of Lemma~\ref{lem:unior}, so the iterated and total orientations match, and~\eqref{eq:iterate} follows.
\end{proof}

%% file: lichtenbaum/sections/transverse.tex
\section{Restriction to a block flag}\label{sec:transverse}

Retaining the notation of~\eqref{eq:unigroups}, we next prepare to show that~$\int_\blkN\varphi^*j_{*,m}$ has~$\blkD$-degree zero and to compute its~$\blkM$-component by introducing the class~$\varkappa_t$ of~\eqref{eq:nut} for the inclusion of the block-flag stabilizer into shrinking open subgroups approaching the parabolic. On the subgroups~$R_z\subset\blkD\cap\blkP_z$ of Proposition~\ref{prop:thom},~$\varkappa_t$ restricts to the same Euler class~$\upperEuler$ of~\eqref{eq:eulerd}, matching the normal Euler class at infinity.

\subsection{Open subgroups approaching a parabolic}

\begin{notation}[Congruence subgroups]\label{not:level}
We fix~$q>m+1$ large enough that~$U=\blkM\cap(1+p^q\operatorname{Mat}_m(\OO_{\mathcal K}))$ fixes~$Z$ pointwise, set~$\blkC_U=\blkN\rtimes U\subset G^1$, and for~$t\ge q$ define
\begin{equation}\label{eq:delta}
 \begin{split}
 \blkN^-_t&=\mathbf N^-(\OO_{\mathcal K})\cap(1+p^t\operatorname{Mat}_m(\OO_{\mathcal K}))\,,
      \qquad G_t=\blkN^-_t \blkC_U\,,\\
 \Phi&=\blkP/(1\times U)\,,\qquad
 \Delta_t=\{(g,\bar y)\in G_\mu\times\Phi:g\in G_t\iota(y)\}\,,
 \end{split}
\end{equation}
where~$\mathbf N^-$ is the opposite block unipotent radical (oriented at infinity as the real trace-pairing dual of~$\mathbf N$) and~$\blkD$ (hence~$\blkB$) embeds into~$\Phi$.
\end{notation}

\begin{lem}\label{lem:chart}
Each~$G_t$ is a torsion-free open pro-$p$ subgroup of~$G^1$ normalized by~$\iota(\blkP)$; moreover,~$(n,y)\mapsto(\varphi(n,y),\bar y)$ embeds~$\blkC$ into~$\Delta_t$ with
\begin{equation}\label{eq:cosetsdelta}
\begin{gathered}
 \bigcap_{t\ge q}\Delta_t=\blkC\,,\qquad
 \blkN_t^-\xto{\ \sim\ } G_t/\blkC_U
      \xto{\ \sim\ }\Delta_t/\blkC\,,\\
 n_-\longmapsto n_- \blkC_U\longmapsto(n_-,1)\blkC\,,
\end{gathered}
\end{equation}
the last two maps being homeomorphisms onto the space of flags congruent to the standard block flag modulo~$p^t$.
\end{lem}
\begin{proof}
Block Gaussian elimination identifies~$G_t$ uniquely with~$\blkN_t^-\times\blkC_U$, namely determinant-one matrices upper block triangular modulo~$p^t$ whose diagonal blocks are~$\equiv 1\pmod{p^q}$, an open~$\iota(\blkP)$-normalized pro-$p$ subgroup (unipotent modulo~$\mathfrak p$, with elementary abelian~$p$-groups as successive congruence quotients). Because~$g-1$ is strictly upper block triangular modulo~$p^q$ for~$g\in G_t$,~$(g-1)^m\in p^q\operatorname{Mat}_m(\OO_{\mathcal K})$ forces every eigenvalue~$\zeta$ of~$g$ to satisfy~$v_p(\zeta-1)\ge q/m>1=v_p(p)$ (excluding all nontrivial roots of unity), so semisimplicity of finite-order matrices makes~$G_t$ torsion-free. If~$(\varphi(n,y),\bar y)=(1,1)$, then~$y\in1\times U$, and~$n\iota(y)=1$ implies~$n=1$ and~$y=1$ by the block decomposition. Both~$\Delta_t$ and~$\blkC$ map onto~$\Phi$, with kernels~$G_t$ and~$\blkC_U$, respectively. Thus~$\Delta_t/\blkC=G_t/\blkC_U$ as compact Hausdorff spaces, and~$\bigcap_{t\ge q}G_t=\blkC_U$ gives~$\bigcap_{t\ge q}\Delta_t=\blkC$. Upper-block elimination on flag bases congruent to the standard basis modulo~$p^t$ selects unique representatives in~$\blkN_t^-$.
\end{proof}

In~\eqref{eq:delta},~$\Delta_t,\blkC,\blkP$ are extensions of~$\Phi$ by kernels~$G_t,\blkC_U,U$ of~$p$-adic dimensions~$2d',2c+h,2c$, respectively.

\subsection{Orientations on the three kernels}\label{sec:orientations}

\begin{notation}[Continuous cochains]\label{not:groupcochains}
For~$J\in\{G_t,\blkC_U,U\}$, we set~$\mathcal C_J=\RG_{\mathrm{cts}}(J,A)$ in~$\mathrm D(A[\Phi])$ (computed via homogeneous cochains on the extension).
\end{notation}
Before verifying~$\Phi$-invariance of top orientation on~$\blkC_U$ at precision~$A_b$, we record exterior lifting from~$k$ to~$A_{h_1}$ ($h_1\ge1$).

\begin{lem}\label{lem:extlift}
Let~$V$ be a profinite group such that~$H^*_{\mathrm{cts}}(V,k)$ is exterior on~$\bar c_1,\ldots,\bar c_{d_V}\in H^1_{\mathrm{cts}}(V,k)$. Suppose that each~$\bar c_i$ lifts to~$c_i\in H^1_{\mathrm{cts}}(V,A_{h_1})$ ($h_1\ge1$), and, when~$p=2$, that each~$c_i$ is represented by a continuous~$A_{h_1}$-valued~$1$-cocycle lifting to a continuous~$A_{h_1+1}$-valued~$1$-cocycle. Then~$H^*_{\mathrm{cts}}(V,A_{h_1})$ is the exterior~$A_{h_1}$-algebra on~$c_1,\ldots,c_{d_V}$, freely spanned over~$A_{h_1}$ by strictly increasing cup products.
\end{lem}
\begin{proof}
Ordered cup products of~$c_1,\ldots,c_{d_V}$ lift the~$k$-basis in every degree across~$A_i$ ($1\le i\le h_1$), making reduction~$H^*_{\mathrm{cts}}(V,A_i)\onto H^*_{\mathrm{cts}}(V,k)$ surjective and killing all connecting maps in~$0\to A_{i-1}\xto{p}A_i\to k\to0$. Induction on~$i$ shows that these~$\binom{d_V}{n}$ products generate~$H^n_{\mathrm{cts}}(V,A_{h_1})$ of~$\Z_p$-length~$h_1\binom{d_V}{n}$, hence form a free~$A_{h_1}$-basis. Moreover,~$c_i\smile c_j=-c_j\smile c_i$ by graded commutativity, and~$c_i^2=0$ by~$2c_i^2=0$ ($p$ odd) or Lemma~\ref{lem:binomcob} on a point ($p=2$).
\end{proof}

\begin{lem}\label{lem:kernelpd}
For each~$J\in\{G_t,\blkC_U,U\}$,~$\mathcal C_J$ is perfect over~$A$ with top cohomology~$H^{\dim J}_{\mathrm{cts}}(J,A)\cong A$ carrying trivial~$\Phi$-action, and cup product composed with top trace induces a~$\Phi$-equivariant perfect duality compatible with transfer such that the trace on~$\blkC_U$ equals~$\int_\blkN$ followed by the trace on~$U$.
\end{lem}
\begin{proof}
Because~$G_t$ and its closed analytic subgroups~$\blkC_U,U$ are torsion-free pro-$p$ groups (Lemma~\ref{lem:chart}), each has finite cohomological dimension~\cite[Corollaire~(1)]{Ser65} and satisfies Lazard duality in~$d_J=\dim J$~\cite[V, Th\'eor\`eme 2.5.8]{Laz}. Choosing a deep lattice~$p^j L$ in logarithm coordinates, invariant under the extension, makes~$V=\exp(p^j L)\triangleleft J$ uniform with~$p^{-j}\log$ additive modulo~$p^{b+1}$, so~\cite[V, Proposition 2.5.7.1]{Laz},~\cite[Theorem 5.1.5]{SW}, and Lemma~\ref{lem:extlift} identify~$H^*_{\mathrm{cts}}(V,A)$ with $\bigwedge_A^\bullet\Hom_{\Z_p}(p^jL,A)$. Here $p^{-j}\log$ identifies the degree-one coordinates with $L^\vee\otimes_{\Z_p}A$, using $(p^jL)^\vee=p^{-j}L^\vee$ inside the rational dual. Applying right-exact~$H^{d_J}(J,-)$ to the augmentation presentation~$\bigoplus(A^{J/V})\to A^{J/V}\to A\to0$ gives
\begin{equation}\label{eq:toptr}
 H^{d_J}(V,A)_{J/V}\xto{\ \cor\ } H^{d_J}(J,A)
  \quad\text{isomorphically.}
\end{equation}
The action on the top exterior power of $(p^jL)^\vee$ is by $(\det\operatorname{Ad})^{-1}$. The determinant on the full trace-zero algebra and on the trace-zero block diagonal is one. For the parabolic, it remains to include the inverse of the product of upper-block norms of Lemma~\ref{lem:unior}, which are all $1\bmod p^{a'}$ and hence $1$ in $A_b$ ($b\le a'$). Thus top cohomology descends to~$A$ with trivial~$\Phi$-action, and splitting contractible mod-$p$ pairs as in Proposition~\ref{prop:sheets} proves perfectness and perfect duality over~$A$.

We order tangent coordinates as~$(\mathbf N,\text{trace-zero Levi},\mathbf N^-)$ as in~\eqref{or:local}, orienting~$\mathbf N$ via Lemma~\ref{lem:unior} and~$\mathbf N^-$ dual to~$\mathbf N$ under the real extension of~$(y,x)\mapsto\Tr_{F'/\Q}\Tr(yx)$. We then choose positive~$\Z$-bases of the upper and lower lattices over~$\OO_{F'}$, whose completions give the ordered coordinates over~$\Z_p$. We first compare traces for an index-$p$ inclusion of groups deep enough that both systems of logarithm coordinates are additive modulo $p^{b+1}$. We use compatible oriented bases $(v_1,\ldots,v_{d_J})$ and $(pv_1,v_2,\ldots,v_{d_J})$ and, for $g=\exp(v_1)$, the coset representatives $1,g,\ldots,g^{p-1}$. If $\xi'_1$ is the first dual coordinate on the smaller group, the degree-one transfer evaluated at~$g$ has only one nonzero term, coming from the representative~$g^{p-1}$, so $(\cor\xi'_1)(g)=\xi'_1(g^p)=1$. The remaining coordinates restrict unchanged, and cupping with their product removes the other components of $\cor\xi'_1$ by alternation. Hence the projection formula identifies the two normalized top products. Between a lattice and its multiple by~$p$, we rescale one basis vector at a time, starting deep enough that the same additivity holds for all the intermediate lattices. Hence the normalized traces are compatible. Finally, in~$E_2^{2c,h}=H^{2c}(U,H^h(\blkN,A))\xto{\sim}H^{2c+h}(\blkC_U,A)$ (braiding sign~$(-1)^{2ch}=1$), enlarging fiber and base in turn identifies~$\Tr_{\blkC_U}$ with~$\Tr_U\circ\int_\blkN$.
\end{proof}

\subsection{The class~$\varkappa_t$}

\begin{notation}[Restriction and its transpose]\label{not:dualrestriction}
Let~$\rho_t:\mathcal C_{G_t}\to\mathcal C_{\blkC_U}$ denote the restriction,~$\pi^*:\mathcal C_U\to\mathcal C_{\blkC_U}$ the inflation, and~$\rho_{t,!}$ (or~$(-)^\dagger$) the transpose under Lemma~\ref{lem:kernelpd} in~$\mathrm D(A[\Phi])$. We define
\begin{equation}\label{eq:nut}
 \varkappa_t=\rho_{t,!}(1)\in
 \Hom_{\mathrm D(A[\Phi])}(A,\mathcal C_{G_t}[h])
               =H^h(\Delta_t,A)\,.
\end{equation}
\end{notation}

\begin{lem}\label{lem:nut}
For all sufficiently large~$t$, there exists~$\wt\pi_t:\mathcal C_U\to\mathcal C_{G_t}$ in~$\mathrm D(A[\Phi])$ satisfying~$\rho_t \wt\pi_t=\pi^*$, and any such~$\wt\pi_t$ satisfies
\begin{align}
   \left(\int_\blkN\rho_t\right)^\dagger
     &=\rho_{t,!}\pi^*=\varkappa_t\smile \wt\pi_t\,,\label{eq:nutrans}\\
   \varkappa_t&=\cor_{\Delta_T}^{\Delta_t}\varkappa_T\qquad(T\ge t)\,.\label{eq:nucor}
\end{align}
\end{lem}
\begin{proof}
We compute the kernel cochains as invariants in homogeneous continuous cochains on~$\Delta_q$, using the continuous flag-chart sections of~\eqref{eq:cosetsdelta}. Every cochain has open stabilizer by compactness. If a cochain is fixed by~$\blkC_U$, it is fixed by some~$G_t$, since these compact groups decrease to~$\blkC_U$. Thus~$\mathcal C_{\blkC_U}=\varinjlim_t\mathcal C_{G_t}$ termwise. By Lemma~\ref{lem:kernelpd}, $\mathcal C_U$ has bounded finite cohomology, so we take a bounded-above resolution~$P^\bullet$ by finitely generated free~$A[\Phi]$-modules. In degree~$n$ of~$\Hom_{A[\Phi]}(P^\bullet,\mathcal C_{G_t})$ only~$P^i$ with~$-n\le i\le\sup P^\bullet$ occur. The finite products commute with the colimit, so~$\pi^*$ lifts to~$\wt\pi_t$ for all sufficiently large~$t$. The map~$\int_\blkN:\mathcal C_{\blkC_U}\to\mathcal C_U[-h]$ satisfies~$\Tr_U((\int_\blkN x)\smile v)=\Tr_{\blkC_U}(x\smile\pi^*v)$ by Lemma~\ref{lem:kernelpd}, and~$\Tr_{G_t}(w\smile\rho_{t,!}(\rho_t(x)\smile y))=\Tr_{\blkC_U}(\rho_t(w\smile x)\smile y)$ gives the projection formula for~$\rho_{t,!}$ ($h$ even). Setting~$y=1$ therefore yields~$(\int_\blkN\rho_t)^\dagger=\rho_{t,!}\pi^*=\rho_{t,!}\rho_t \wt\pi_t=\varkappa_t\smile \wt\pi_t$. Finally, factoring~$\rho_t$ through~$G_T$ on~$A^{\Delta_t/\Delta_T}|_{G_t}=A^{G_t/G_T}$ gives~\eqref{eq:nucor} on derived~$\Phi$-invariants.
\end{proof}

For~$z\in Z$, we set
\begin{equation}\label{eq:alphahat}
 \widehat\alpha_z:\blkP_z\longrightarrow \blkC\subset\Delta_t\,,\qquad
               y\longmapsto(\alpha_z(y),\bar y)\,.
\end{equation}

\begin{lem}\label{lem:oneflag}
For any homomorphic section~$\gamma:\blkB\to\Delta_t$, one of the following holds. Either~$\gamma(\blkB)$ fixes no flag in~$\Delta_t/\blkC$, and then~$(\Delta_t/\Delta_T)^{\gamma(\blkB)}=\varnothing$ for~$T\gg t$, or~$\gamma(\blkB)$ fixes a unique flag, and then~$\gamma$ is~$G_t$-conjugate to the restriction to~$\blkB$ of~$\widehat\alpha_z$ in~\eqref{eq:alphahat} for a unique~$z\in Z$ and~$C_{\Delta_t}(\widehat\alpha_z(\blkB))\subset\blkC$.
\end{lem}
\begin{proof}
Compactness of~$\{g\in\Delta_t:g^{-1}\gamma(\blkB)g\subset\Delta_T\}$ together with~$\bigcap_{T\ge t}\Delta_T=\blkC$ from~\eqref{eq:cosetsdelta} rules out~$\Delta_t/\Delta_T$-fixed points for~$T\gg t$ when~$(\Delta_t/\blkC)^{\gamma(\blkB)}=\varnothing$. When a fixed flag exists, conjugating by its~$\blkN_t^-$-representative moves~$\gamma(\blkB)$ into~$\blkC$, where the $i$-th diagonal block of~$\gamma(\delta)$ divided by~$\delta_i$ is a torsion element at principal level~$q$, hence trivial. The coordinate characters of~$\blkB$ are pairwise distinct. By semisimplicity over~$\mathcal K$, the simultaneous character spaces project isomorphically onto the corresponding graded blocks. Lifting the block bases along these isomorphisms gives a unique~$u\in\mathbf N(\mathcal K)$ conjugating the diagonal action to~$\gamma$, with~$\blkN u\in Z$. For any other fixed flag in the chart, the same diagonal calculation gives the same ordered graded characters. The $j$-th step of this flag is therefore the sum of the first $j$ simultaneous character spaces. Hence the flag is unique, and~$C_{\Delta_t}(\widehat\alpha_z(\blkB))\subset\blkC$. Finally,~$\blkN$ moves~$u$ to~$u_z$, and the stabilizer~$\blkC_U=\blkN\rtimes U$ of the standard flag in~$G_t$ fixes~$Z$. Hence~$z$ is unique.
\end{proof}

Decomposing~$G_t$ along the~$u_z$-conjugate of~$\mathbf N^-$ and comparing~$\varkappa_t$ with an equivariant Thom class on the associated nilmanifold now identifies~$\widehat\alpha_z^*\varkappa_t|_{R_z}$.

\begin{prop}\label{prop:thom}
There exists~$t_0\ge q$ such that for all~$t\ge t_0$, every~$z\in Z$, and every subgroup~$R_z\subset\blkD\cap\blkP_z$,
\begin{equation}\label{eq:nue}
 \widehat\alpha_z^*\varkappa_t|_{R_z}=\upperEuler|_{R_z}\,.
\end{equation}
\end{prop}
\begin{proof}
\proofstep{1}{Coordinates on the opposite radical} Since~$Z$ is finite (Lemma~\ref{lem:cosetrep}), the thresholds~$k_0$ and~$t_0$ chosen below may be taken uniformly across~$z\in Z$. We fix~$u_z\in\mathbf N(\OO_{F'}[1/p])$, let~$\mathfrak n^-(D)$ denote the strictly lower block matrices over~$D$ and~$\pr_-$ the lower-block projection, and set~$\mathfrak h_z(D)=\operatorname{Ad}(u_z)\mathfrak n^-(D)$ and
\begin{equation*}
 \mathfrak h_z=\operatorname{Ad}(u_z)\mathfrak n^-(F')\,,\quad
 L_z=(\pr_-|_{\mathfrak h_z})^{-1}\mathfrak n^-(\OO_{F'})\,,\quad
 L_{z,p}=L_z\otimes\Z_p\,,\qquad H_{z,t}=1+p^t L_{z,p}\,.
\end{equation*}
Because~$\pr_-\operatorname{Ad}(u_z)|_{\mathfrak n^-}$ is unitriangular in block-distance order,~$\pr_-$ maps~$L_z$ and~$L_{z,p}$ isomorphically onto~$\mathfrak n^-(\OO_{F'})$ and~$\mathfrak n^-(\OO_{\mathcal K})$, respectively. Moreover,~$\operatorname{Ad}(\alpha_z(R_z))$ preserves~$\mathfrak h_z$ and~$L_z$ (integrally away from~$p$ via~$u_z$ and integrally at~$p$ modulo upper blocks). We choose~$k_0\ge0$ so that~$L_z L_z\subset p^{-k_0}L_z$ and~$p^{k_0}L_{z,p}\subset\operatorname{Mat}_m(\OO_{\mathcal K})$. Then, for~$t>k_0$ with~$p^t L_{z,p}\subset p^q\operatorname{Mat}_m(\OO_{\mathcal K})$, every~$g\in\blkN_t^-$ admits a unique~$\mathbf x\in L_{z,p}$ solving~$\pr_-(g^{-1}\mathbf x)=-p^{-t}\pr_-(g^{-1})\in\mathfrak n^-(\OO_{\mathcal K})$ (since~$\mathbf x\mapsto \pr_-(g^{-1}\mathbf x)\equiv \pr_-(\mathbf x)\pmod{p^{t-k_0}}$ is an isomorphism of free~$\Z_p$-lattices). This choice of~$\mathbf x$ places~$g^{-1}(1+p^t \mathbf x)$ in~$\blkC_U$ and establishes the homeomorphic factorization
\begin{equation}\label{eq:transverse}
 H_{z,t}\times \blkC_U\xto{\sim}G_t\,,\qquad
 H_{z,t}=(1+\mathfrak h_z(\mathcal K))\cap G_t\,.
\end{equation}

\proofstep{2}{The restrictions at successive levels} We embed~$R_z$ via~$\widehat\alpha_z$ and set~$w_t=\varkappa_t|_{H_{z,t}\rtimes R_z}$. Then~\eqref{eq:transverse} leaves a single double coset against~$\Delta_T$ ($T\ge t$) with intersection~$H_{z,T}\rtimes R_z$, so~\eqref{eq:nucor} and Mackey's formula give the first identity in
\begin{equation}\label{eq:point}
 w_t=\cor_{H_{z,T}\rtimes R_z}^{H_{z,t}\rtimes R_z}w_T\,,
        \qquad \int_{H_{z,t}}w_t=1\,.
\end{equation}
For the second, we set~$V'=G_t\cap(1+p^{t-k_0}\operatorname{Mat}_m(\OO_{\mathcal K}))\supset H_{z,t}$ and~$\blkC'=V'\cap\blkC_U$. Because~$G_t=V'\blkC_U$ gives a single double coset in~$\blkC_U\backslash G_t/V'$, testing~$\varkappa_t$ against~$\cor_{V'}^{G_t}y$ ($y\in H^{2c+h}(V',A)$) gives
\begin{equation}\label{eq:volumeopposite}
 \Tr_{V'}(y\smile\res\varkappa_t)
 =\Tr_{\blkC_U}\res_{\blkC_U}\cor_{V'}^{G_t}y
 =\Tr_{\blkC'}\res_{\blkC'}y\,.
\end{equation}
We take~$t$ large enough that~$2(t-k_0)-1\ge t+b+1$. Then entrywise logarithm expansion makes~$\log V'=p^{t-k_0}\mathfrak c\oplus p^t\mathfrak n^-(\OO_{\mathcal K})=\log\blkC'\oplus p^t L_{z,p}$ ($\mathfrak c$ the integral upper-block trace-zero lattice) additive modulo~$p^{b+1}$ in lattice coordinates, with exterior cohomology as in Lemma~\ref{lem:kernelpd}. We take dual coordinates $\eta_1,\ldots,\eta_{2c+h}$ on the first summand and $\theta_1,\ldots,\theta_h$ on the second, and we test with $y=\eta_1\smile\cdots\smile\eta_{2c+h}$. Only the coefficient of $\theta_1\smile\cdots\smile\theta_h$ survives on the left of~\eqref{eq:volumeopposite}, since every other term repeats an $\eta_i$, and restriction to $H_{z,t}$ extracts the same coefficient. The change of complement is unitriangular under $\pr_-$, and the lower lattice changes by $p^{k_0}$ in each of $h$ coordinates, hence by index $p^{k_0h}$ in all. The index-$p$ computation of Lemma~\ref{lem:kernelpd} identifies the normalized traces at each step. Since the right-hand side is $1$, this coefficient equals~$1$, and we obtain $\int_{H_{z,t}}w_t=1$.

\proofstep{3}{Uniqueness of the compatible family} In~$E_2^{i,j}=H^i(R_z,H^j(H_{z,t},A))\Rightarrow H^{i+j}(H_{z,t}\rtimes R_z,A)$, normalized continuous cocycles in positive degree~$h-j>0$ vanish on~$H_{z,T}^{h-j}$ for~$T\gg t$, dualizing to~$\cor_{H_{z,T}}^{H_{z,t}}|_{H^j}=0$ for all~$j<h$. Let~$F_t^\bullet$ denote the filtration of~$H^h(H_{z,t}\rtimes R_z,A)$ from this spectral sequence, write~$\cor_{t',t}=\cor_{H_{z,t'}\rtimes R_z}^{H_{z,t}\rtimes R_z}$ for~$t'\ge t$, and let~$(w'_t)$ be another family satisfying~\eqref{eq:point}. Equal integrals place~$w_t-w'_t$ in~$F_t^1$, so~$w_t-w'_t=0$ when~$h=0$. In general, choosing levels~$t=T_0<T_1<\cdots<T_h$ via Lemma~\ref{lem:hscor}(2) so that~$\cor_{T_{i+1},T_i}(F_{T_{i+1}}^a)\subset F_{T_i}^{a+1}$ ($1\le a\le h$) forces~$w_t-w'_t=\cor_{T_h,T_0}(w_{T_h}-w'_{T_h})\in F_t^{h+1}=0$.

\proofstep{4}{The Thom class of the identity point} We refine the saturated intersections~$L_z\cap\mathfrak h_z^a$ into rank-one steps, choosing the central fiber first in each extension. For large~$t$, multiplication by~$p^tL_z$ on either side increases the power filtration, and reducing the resulting triangular coordinates successively modulo~$\Z$ shows that
\[
 Y_{z,t}=(1+p^t L_z)\backslash
                    (1+\mathfrak h_z(F'\otimes_\Q\R))
\]
is compact with contractible universal cover. The comparison from continuous to discrete cohomology is an isomorphism on each central quotient~$\Z\subset\Z_p$ with coefficients~$A$, and induction on central extensions gives the comparison for the full lattice. Restriction is~$R_z$-equivariant, so comparison of the spectral sequences for~$R_z$ gives~$H^*(H_{z,t}\rtimes R_z,A)\xto{\sim}H^*_{R_z}(Y_{z,t},A)$.

We orient the adapted basis by the lower dual orientation through~$\pr_-$. The term of degree~$a\ge2$ in~$p^{-t}\log(1+p^t x)$ for~$x\in L_z$ has lattice valuation at least~$(a-1)(t-k_0)-v_p(a)\ge b$ for~$t$ sufficiently large. Hence the first logarithmic coordinate takes value one on the positive generator of the central circle, and the others descend to the quotient. Integrating the ordered top product with fiber first and iterating gives one, starting with the unit in dimension zero. The internal Hom conversion on both sides has factor~$\tau_h$ by~\eqref{eq:homsgn}. Finally, the dense lattice intersects~$H_{z,T}$ in~$1+p^T L_z$ for~$T\ge t$, which identifies the coset sums for transfer. Because the~$R_z$-equivariant Thom class of the identity coset in~$Y_{z,t}$ (supported on an evenly covered~$R_z$-invariant disk) has integral~$1$ and is preserved by covering-sheet summation, uniqueness in~\eqref{eq:point} identifies it with~$w_t$. Pulling back along the identity section evaluates the Euler class of~$\mathfrak h_z(F'\otimes_\Q\R)$. The map~$\operatorname{Ad}(u_z^{-1})$ ($\det \pr_-\operatorname{Ad}(u_z)=1$), trace-pairing duality, and a positive definite invariant inner product identify this Euler class in value and sign with~$\upperEuler|_{R_z}$, which proves~\eqref{eq:nue}.
\end{proof}

%% file: lichtenbaum/sections/transfer.tex
\section{Integration of the arithmetic pushforward}\label{sec:transfer}

By Proposition~\ref{prop:thom}, the class~$\varkappa_t$ of~\eqref{eq:nut} supplies the Euler factor in the sum~$W_\blkB$ of~\eqref{eq:Wlattice}. With this class, we now transfer~$j_{*,m}$ across the block-flag stabilizer and identify the class remaining on~$\blkM$ after fiber integration over~$\blkN$. We apply~\eqref{eq:Wlattice} to~$x=\varphi^*j_{*,m}$, where~$\iota_{\blkC,z}^*x=\alpha_z^*j_{*,m}$.

\begin{theorem}[Sum over the fixed lattices]\label{thm:sum}
Fix an ordered partition~$\mathbf n$ of~$m$ with the groups and dimensions of~\eqref{eq:unigroups}, and reduce~$j_{*,m}$ of~\eqref{eq:jstar} to~$A=A_b$ with~$1\le b\le\min(a',Q')$. There is a unique class~$v_{\mathbf n}\in H^c(\blkM,A)$ satisfying
\begin{equation}\label{eq:integral}
 \int_\blkN\varphi^* j_{*,m}=1\otimes v_{\mathbf n}
\end{equation}
in~\eqref{eq:Ddegree}; moreover, every separating subgroup~$\blkB_0\subset\blkB$ satisfies
\begin{align}
 W_{\blkB_0}(\varphi^*j_{*,m})&=W_\blkB(\varphi^*j_{*,m})\,,\nonumber\\
 [W_\blkB(\varphi^*j_{*,m})]_{\deg \blkD\ge h}
 &=\upperEuler\otimes v_{\mathbf n}\,.\label{eq:highest}
\end{align}
\end{theorem}

To prove Theorem~\ref{thm:sum}, we first express~$\int_\blkN\varphi^*j_{*,m}$ as an arithmetic trace to which Theorem~\ref{thm:fixed} applies. In this trace, the fixed flag at~$\mathfrak p$ isolates the lifts~$\lambda$ for which the image of~$\lambda(\blkB)$ in~$\Delta_t$ fixes a flag in~$\Delta_t/\blkC$ (Lemma~\ref{lem:surviving}). Transferring their contributions to the finite group~$\blkD$ before canceling~$\upperEuler$ recovers an equivariant relative class from its values on top cycles, and the \hyperlink{pf:sum}{proof of the theorem} inserts the empty flags into that class to deduce~\eqref{eq:integral}--\eqref{eq:highest} from the resulting bound on the~$\blkD$-degree.

\subsection{A trace for the integral}

We begin with two lattice-lifting lemmas over Dedekind domains that also enter our covering-degree calculations.

\begin{lem}\label{lem:simred}
For any Dedekind domain~$T$, projective~$T$-lattice~$P$ of positive rank, and powers~$\mathfrak a_1,\ldots,\mathfrak a_g$ of distinct nonzero prime ideals of~$T$, reduction induces a surjection
\[
 \SL(P)\longrightarrow\prod_{i=1}^g\SL(P/\mathfrak a_iP)\,,
\]
where~$\SL$ denotes automorphisms acting as the identity on~$\det_T P$.
\end{lem}
\begin{proof}
The case of rank~$1$ is trivial, so we assume~$\rank_T P\ge2$. Over each local quotient~$T/\mathfrak a_i$, the elementary matrices~$E_{jk}(a)$ ($j\ne k$) generate the special linear group. For this, we use that every unimodular column has a unit entry. On any two coordinates, written as the first two, the products
\[
 w(u)=E_{12}(u)E_{21}(-u^{-1})E_{12}(u)
 =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix},
 \qquad w(u)w(-1)=\diag(u,u^{-1})
\]
give a signed interchange at~$u=1$ and a determinant-one rescaling for any unit~$u$, respectively. We can thus move a unit pivot to the first position and normalize it to~$1$. Multiplication by elementary matrices on the left and right clears the rest of its column and row, and induction on the rank finishes the reduction. We decompose~$P=\bigoplus_j J_j$ into invertible ideals. Then Chinese remainder approximation in~$\Hom_T(J_j,J_k)=J_k J_j^{-1}$ lifts each off-diagonal elementary map at~$\mathfrak a_i$ to one that vanishes modulo~$\mathfrak a_{i'}$ ($i'\ne i$), and multiplying the resulting determinant-one automorphisms proves surjectivity.
\end{proof}

\begin{lem}\label{lem:colengthindex}
Let~$T$ be a Dedekind domain with finite residue fields, and let~$M'\subset M$ be projective~$T$-lattices of rank~$i\ge1$ in a common vector space such that~$M'_{\mathfrak q}=M_{\mathfrak q}$ at every nonzero prime~$\mathfrak q\notin\Sigma$ for a finite set~$\Sigma$ of distinct nonzero primes of~$T$, and~$M_{\mathfrak l}/M'_{\mathfrak l}\cong T_{\mathfrak l}/\mathfrak l T_{\mathfrak l}$ for every~$\mathfrak l\in\Sigma$. Let~$\mathfrak u\notin\Sigma$ be a nonzero prime ideal of~$T$ (so~$M'/\mathfrak u M'=M/\mathfrak u M$), fix any subgroup~$\mathcal R\subset\SL(M/\mathfrak u M)$, and set~$G(M)=\{g\in\SL(M):\bar g_{\mathfrak u}\in\mathcal R\}$,~$G(M')=\{g\in\SL(M'):\bar g_{\mathfrak u}\in\mathcal R\}$, and~$J=G(M)\cap G(M')$. Then
\begin{equation*}
 [G(M):J]=[G(M'):J]=\prod_{\mathfrak l\in\Sigma}\bigl(1+N\mathfrak l+\cdots+(N\mathfrak l)^{i-1}\bigr)\,,
\end{equation*}
where~$N\mathfrak l=|T/\mathfrak l|$ (the factor for~$i=1$ being~$1$).
\end{lem}
\begin{proof}
The case~$i=1$ is trivial, so we assume~$i\ge2$. At each~$\mathfrak l\in\Sigma$,~$M'_{\mathfrak l}/\mathfrak l M_{\mathfrak l}\subset M_{\mathfrak l}/\mathfrak l M_{\mathfrak l}=M/\mathfrak l M$ is a hyperplane uniquely determining~$M'_{\mathfrak l}$, and~$\mathfrak l M_{\mathfrak l}/\mathfrak l M'_{\mathfrak l}\subset M'_{\mathfrak l}/\mathfrak l M'_{\mathfrak l}=M'/\mathfrak l M'$ is a line uniquely determining~$\mathfrak l M_{\mathfrak l}$ and hence~$M_{\mathfrak l}$. Thus~$J$ consists in~$G(M)$ of automorphisms preserving these hyperplanes across~$\Sigma$, and in~$G(M')$ of those preserving these lines across~$\Sigma$. By Lemma~\ref{lem:simred} applied to~$M$ and~$M'$ at~$\Sigma\cup\{\mathfrak u\}$, both~$G(M)$ and~$G(M')$ surject onto~$\prod_{\mathfrak l\in\Sigma}\SL_i(T/\mathfrak l)$, whose transitive actions on hyperplanes and lines in dimension~$i$ give both indices as~$\prod_{\mathfrak l\in\Sigma}(1+N\mathfrak l+\cdots+(N\mathfrak l)^{i-1})$.
\end{proof}

Set~$S_0=S_*\sm\{w_*\}$ and~$\buildings=\prod_{s\in S_*}\buildings_s$. Because~$\diag(\zeta_0,1,\ldots,1)\in\Lambda$ ($\zeta_0\in\mu$) realizes every determinant in~$\mu$ and Lemma~\ref{lem:simred} on~$(\OO')^m$ at~$(\mathfrak p^j,u')$ realizes arbitrary~$\SL_m$-congruences at~$\mathfrak p$ with identity reduction at~$u'$,~$\rho_{\mathfrak p}:\Lambda\to G_\mu$ has dense image. We take~$t$ as in Section~\ref{sec:transverse}. Then density makes
\begin{equation*}
 \wt\Lambda=\Lambda\times_{G_\mu}\Delta_t\,,\qquad
 \Gamma_t=\rho_{\mathfrak p}^{-1}(G_t)\,,\qquad \wt\Lambda/\Gamma_t=\Phi
\end{equation*}
an extension satisfying the hypotheses of Section~\ref{sec:localization}, with~$A=A_b$ in place of~$A_t$, on~$M_\infty\times\buildings$ with~$\Gamma_t$ torsion-free and~$\blkB$ central in~$\Phi$. We set~$X=\Gamma_t\backslash(M_\infty\times\buildings)$ and let~$a_t:\mathcal C_{G_t}\to\RG(\Gamma_t,A)$ denote the restriction.

\begin{lem}\label{lem:traceintegral}
Under trace duality~$H^c(\blkP,A)=\Hom_{\mathrm D(A[\Phi])}(\mathcal C_U,A[-c])$ on~$U$, the class~$X_\blkN=\int_\blkN\varphi^*j_{*,m}$ is represented via the right adjunction of Section~\ref{sec:fixedformula} (with~$\wt\pi_t$ from Lemma~\ref{lem:nut} and~$\varkappa_t$ pulled back to~$\wt\Lambda$) by
\begin{equation}\label{eq:pairintegral}
 \langle \varkappa_t Y_*,a_t \wt\pi_t\rangle_X\,.
\end{equation}
\end{lem}
\begin{proof}
We choose $V\subset G_t$ open and normal in $G_\mu$, embedded by $v\mapsto(v,1)$ in $\Delta_t$. Density gives the diagram
\[
\begin{tikzcd}
 1\arrow[r]& \rho_{\mathfrak p}^{-1}V\arrow[r]\arrow[d,equal]&
 \wt\Lambda\arrow[r]\arrow[d]&\Delta_t/V\arrow[r]\arrow[d]&1\\
 1\arrow[r]& \rho_{\mathfrak p}^{-1}V\arrow[r]&\Lambda\arrow[r]&G_\mu/V\arrow[r]&1 .
\end{tikzcd}
\]
For the local diagram, the kernels are $V$ and the middle groups are $\Delta_t,G_\mu$. In each diagram, we restrict the group arguments along the middle arrow and pull functions back along the right arrow. Under the Shapiro isomorphism given by evaluation at the identity, the resulting comparison is the identity on cochains of the common kernel. The orientations agree there; hence so do the traces by~\eqref{eq:equivarianttop} and the transposes by~\eqref{eq:adjointidentity}.

We pass from $(V,\rho_{\mathfrak p}^{-1}V)$ to $(G_t,\Gamma_t)$ by \eqref{eq:refinement} and Lemma~\ref{lem:kernelpd}. The outer arrows pull back constants, so the coefficient is one. Under $\mathcal C_{G_t}[2d']\cong\mathcal C_{G_t}^\vee$ the pullback of $j_{*,m}$ is therefore represented by $\langle Y_*,a_t\rangle_X:\mathcal C_{G_t}\to A[-d']$. Passing to~$1\to U\to\blkP\to\Phi\to1$ ($\dim U=2c$, shift~$c-2c=-c$) and transposing~$\int_\blkN\rho_t$ onto the cochain argument via~\eqref{eq:nutrans} precomposes with~$\mathcal C_U\xto{\wt\pi_t}\mathcal C_{G_t}\xto{\varkappa_t\smile-}\mathcal C_{G_t}[h]$. Moving the even-degree class~$\varkappa_t|_{\wt\Lambda}$ across the cochain argument onto~$Y_*$ then yields~\eqref{eq:pairintegral} into~$A[h-d']=A[-c]$.
\end{proof}

\begin{lem}\label{lem:surviving}
For any section~$\lambda:\blkB\to\wt\Lambda$ projecting to~$\gamma:\blkB\to\Delta_t$, if~$\gamma(\blkB)$ fixes no flag in~$\Delta_t/\blkC$, then~$\lambda$ contributes zero to~\eqref{eq:pairintegral} after inverting~$\locclass$. Otherwise, after conjugating the fixed flag to the standard one, the restriction of~$a_t \wt\pi_t$ to~$C_{\wt\Lambda}(\lambda(\blkB))$ equals the pullback along the composite~$C_{\wt\Lambda}(\lambda(\blkB))\to\blkC\xto{\pi}\blkP$.
\end{lem}
\begin{proof}
When~$(\Delta_t/\blkC)^{\gamma(\blkB)}=\varnothing$, Lemma~\ref{lem:oneflag} supplies~$T\gg t$ with~$(\Delta_t/\Delta_T)^{\gamma(\blkB)}=\varnothing$, so~\eqref{eq:nucor} factors~$\varkappa_t$ through~$A^{\Delta_t/\Delta_T}$. On every finite subgroup of~$C_{\wt\Lambda}(\lambda(\blkB))$, either the~$\Phi$-image misses~$\blkB$ or every~$\Delta_t/\Delta_T$-stabilizer misses~$\lambda(\blkB)$, so~$\locclass$ annihilates~$A^{\Delta_t/\Delta_T}$ on all finite subgroups. By Lemma~\ref{lem:nerve}, it therefore annihilates~$A^{\Delta_t/\Delta_T}$ after localization on~$C_{\wt\Lambda}(\lambda(\blkB))$, which kills~$\varkappa_t$ and the solution of~\eqref{eq:fixedinput}. Otherwise, conjugating~$\gamma$ by~$g_\lambda\in G_t$ to~$\widehat\alpha_z|_\blkB$ of~\eqref{eq:alphahat} places~$C_{\Delta_t}(\widehat\alpha_z(\blkB))$ inside~$\blkC$. The element~$g_\lambda$ is local. We therefore do not conjugate the arithmetic centralizer itself. Let~$p_0:C_{\wt\Lambda}(\lambda(\blkB))\to\Delta_t$ be the projection and set~$p_1=g_\lambda p_0g_\lambda^{-1}$, which lands in~$\blkC$. On~$G_t$-invariant homogeneous continuous cochains, pullback along~$p_1$ equals pullback along~$x\mapsto g_\lambda^{-1}p_1(x)=p_0(x)g_\lambda^{-1}$. The prism for right translation by~$g_\lambda^{-1}$ is a homotopy from this pullback to pullback along~$p_0$, and it commutes with the left actions. Hence it descends to invariants, and~$\rho_t \wt\pi_t=\pi^*$ applied through~$p_1$ identifies~$a_t \wt\pi_t$ equivariantly with pullback along~$C_{\wt\Lambda}(\lambda(\blkB))\to\blkC\to\blkP$.
\end{proof}

\subsection{The arithmetic components}\label{sec:resframes}

\begin{notation}[Projective lattices and frames]\label{not:projectives}
Let~$\mathcal P=(\mathcal P_1,\ldots,\mathcal P_\nu,\vartheta)$ run over representatives of tuples of projective~$\OO'$-modules of ranks~$n_i$ equipped with a trivialization~$\vartheta:\det_{\OO'}(\bigoplus_i\mathcal P_i)\xto{\sim}\OO'$ (classified by~$(\Cl(\OO'))^{\nu-1}$ with~$\sum[\det\mathcal P_i]=0$, fixing~$\vartheta$-compatible~$\OO_{\mathcal K}$-bases at~$\mathfrak p$), and set
\begin{equation*}
 H_{\mathcal P}=\mathrm S\prod_i\Aut_{\OO'}(\mathcal P_i)\,,\qquad
 \omega_{\mathcal P}:H_{\mathcal P}\into \blkM\,,\qquad
 L_{\mathcal P}=\blkD\times H_{\mathcal P}\,,\quad b_{\mathcal P}=1\times \omega_{\mathcal P}\,,
\end{equation*}
where~$\mathrm S$ imposes total determinant~$1$. As before,~$P_*^1=P_*\cap\SL_m(k_{u'})$. We choose~$d_\delta\in P_*$ with~$\det d_\delta=\det\bar\delta$ for each~$\delta\in\blkD$, and define
\begin{equation}\label{eq:frset}
 \mathcal F_{\mathcal P}= P_*^1\backslash
 \left\{x:\bigoplus_i\mathcal P_i/u'\mathcal P_i\xto{\sim} k_{u'}^m\
    \middle|\ \det x=\bar\vartheta,\ x\bar{\blkB} x^{-1}\subset P_* \right\}\,,
 \qquad I_{\mathcal P}=Z\times\mathcal F_{\mathcal P}\,,
\end{equation}
with~$L_{\mathcal P}$ acting on~$Z$ through~$b_{\mathcal P}$ and on~$\mathcal F_{\mathcal P}$ by
\begin{equation}\label{eq:fraction}
 (\delta,g)[x]=[d_\delta x(\bar\delta\,\bar g)^{-1}]\,.
\end{equation}
\end{notation}

\begin{lem}\label{lem:frameaction}
Formula~\eqref{eq:fraction} defines an~$L_{\mathcal P}$-action fixing~$I_{\mathcal P}$ pointwise under~$\blkB$, and every~$\mathcal P$ satisfies~$|\mathcal F_{\mathcal P}|\equiv[\SL_m(k_{u'}):P_*^1]\not\equiv0\pmod p$.
\end{lem}
\begin{proof}
Normality of~$P_*^1\triangleleft P_*$, determinant cancellation~$\det d_\delta=\det\bar\delta$, and~$d_\delta d_{\delta'}\equiv d_{\delta\delta'}\pmod{P_*^1}$ make~\eqref{eq:fraction} define an~$L_{\mathcal P}$-action on the~$P_*^1$-orbits of all isomorphisms~$x$ in~\eqref{eq:frset} with~$\det x=\bar\vartheta$. These isomorphisms form an~$\SL_m(k_{u'})$-torsor, so the set of these orbits has size~$[\SL_m(k_{u'}):P_*^1]$, which is prime to~$p$. The~$\blkB$-fixed part of this set of orbits is~$\mathcal F_{\mathcal P}$, cut out by~$[d_\beta x\bar\beta^{-1}]=[x]\Leftrightarrow x\bar\beta x^{-1}\in P_*$ ($\beta\in\blkB$). Hence~$|\mathcal F_{\mathcal P}|\equiv[\SL_m(k_{u'}):P_*^1]\pmod p$.
\end{proof}

For each~$\mathcal P$ and~$i=(z,[x])\in I_{\mathcal P}$, modifying~$\bigoplus_j\mathcal P_j$ only at~$\mathfrak p$ to~$u_z^{-1}\OO_{\mathcal K}^m$ produces an~$\OO'$-lattice~$\mathcal L_z$ of trivial determinant class ($\det u_z=1$) and graded blocks~$\mathcal P_j$. We choose an initial trivialization $\sigma^0:\mathcal L_z\xto{\sim}(\OO')^m$ of determinant $\vartheta$ and set $e_{\mathcal K}=v_{\mathcal K}(p)$, where $v_{\mathcal K}$ is the normalized valuation of~$\mathcal K$. By Lemma~\ref{lem:simred}, we choose $b_i^0\in\SL_m(\OO')$ congruent to $u_z (\sigma^0_{\mathfrak p})^{-1}$ modulo $\mathfrak p^{e_{\mathcal K}t}$ and to $x(\bar\sigma^0)^{-1}$ modulo $u'$; both prescribed matrices have determinant one in the chosen bases. For $\sigma_i=b_i^0\sigma^0$ we get $\bar\sigma_i=x$ and $\gamma_i=u_z \sigma_{i,\mathfrak p}^{-1}\equiv 1\bmod p^t\OO_{\mathcal K}$, so $\gamma_i\in G_t$ by block elimination and $t\ge q$. This defines a lift~$\lambda_i(\beta)=(\sigma_i\beta \sigma_i^{-1},\bar\beta)$ conjugated at~$\mathfrak p$ by~$\gamma_i$ to~$\widehat\alpha_z|_\blkB$.

\begin{lem}\label{lem:lifts}
Consider the groupoid whose objects are the~$\blkB$-lifts~$\lambda$ for which the image of~$\lambda(\blkB)$ in~$\Delta_t$ fixes a flag in~$\Delta_t/\blkC$, and whose arrows are the~$\wt\Lambda$-conjugacies over~$\Phi$. This groupoid is equivalent to~$\coprod_{\mathcal P}(L_{\mathcal P}\ltimes I_{\mathcal P})$, with~$a_t \wt\pi_t$ on each point stabilizer~$(L_{\mathcal P})_i$ given by pullback along~$b_{\mathcal P}|_{(L_{\mathcal P})_i}$.
\end{lem}
\begin{proof}
With~$\mathcal L_z$,~$\sigma_i$,~$\gamma_i$ and~$\lambda_i$ as above, if~$(\delta,g)i=i'$ with~$y=b_{\mathcal P}(\delta,g)$ and~$u_{z'}=n\iota(y)u_z\iota(y)^{-1}$ ($n\in\blkN$), then~$\gamma_{i'}(\sigma_{i'}\delta g \sigma_i^{-1})_{\mathfrak p}\gamma_i^{-1}=u_{z'}\iota(y)u_z^{-1}=n\iota(y)$ and~\eqref{eq:fraction} places~$x'(\bar\delta\bar g)x^{-1}\in P_*$. Hence~$(\delta,g)$ is sent functorially to~$(\sigma_{i'}\delta g \sigma_i^{-1},\bar y)\in\wt\Lambda$. Conversely, let~$(\eta,\bar y)$ be an arrow from~$\lambda_i$ to~$\lambda_{i'}$. After conjugation by~$\gamma_i$ and~$\gamma_{i'}$, the arrow carries the unique fixed flag of the source to that of the target. Both flags are standard by~\eqref{eq:alphahat}, so Lemma~\ref{lem:oneflag} gives
\[
 (\gamma_{i'}\eta_{\mathfrak p}\gamma_i^{-1},\bar y)
       \in\blkC\subset\Delta_t\,.
\]
By Lemma~\ref{lem:chart}, this pair has the form $(n\iota(y),\bar y)$ for a unique~$(n,y)\in\blkN\rtimes\blkP$. The map~$\sigma_{i'}^{-1}\eta \sigma_i$ intertwines the~$\blkB$-characters and is therefore block diagonal. Its local matrix is $u_{z'}^{-1}n\iota(y)u_z$, whose diagonal blocks are those of~$\iota(y)$. Hence this matrix equals~$\iota(y)$, and~$z'=yz$. Away from~$\mathfrak p$ this map identifies the block lattices because~$\eta$ is integral there with integral inverse. At~$\mathfrak p$ the same holds because~$\iota(y)$ is blockwise integral with integral inverse. The determinant of the resulting isomorphism is~$\det\delta$ in the chosen trivializations, so removing~$\delta$ identifies the representatives~$\mathcal P=\mathcal P'$. Writing~$y=(\delta,y_M)$, we recover $g=\delta^{-1}\sigma_{i'}^{-1}\eta \sigma_i\in H_{\mathcal P}$ uniquely, since~$y_M$ has total determinant~$1$. Thus~$b_{\mathcal P}(\delta,g)=y$, and reduction at~$u'$ gives~\eqref{eq:fraction}. Finally, let~$\lambda$ be any object of the groupoid, and let~$\lambda_\Lambda:\blkB\to\Lambda$ be its first coordinate. Let~$g_\lambda\in G_t$ conjugate the image of~$\lambda$ in~$\Delta_t$ to~$\widehat\alpha_z|_\blkB$ as in the proof of Lemma~\ref{lem:surviving}. By~\eqref{eq:alphahat}, this means
\[
 g_\lambda\,\lambda_\Lambda(\beta)_{\mathfrak p}\,g_\lambda^{-1}=u_z\iota(\beta)u_z^{-1}\qquad(\beta\in\blkB)\,.
\]
Since~$\mu_p\subset F'$, the space~$F'^m$ is the direct sum of the eigenspaces~$V_j^\lambda$ ($1\le j\le\nu$) on which~$\lambda_\Lambda(\beta)$ acts by the~$j$-th block scalar of~$\beta$. By the display,~$u_z^{-1}g_\lambda$ maps~$V_j^\lambda\otimes_{F'}\mathcal K$ onto the~$j$-th block~$\mathcal K^{n_j}$. Let~$\mathcal P_j^\lambda\subset V_j^\lambda$ be the~$\OO'$-lattice with completion~$(V_j^\lambda\otimes_{F'}F'_{\mathfrak q})\cap(\OO'_{\mathfrak q})^m$ at each prime~$\mathfrak q\ne\mathfrak p$ of~$\OO'$ and completion~$g_\lambda^{-1}u_z\OO_{\mathcal K}^{n_j}$ at~$\mathfrak p$. The eigenprojectors of~$\lambda_\Lambda(\blkB)$ have denominator~$|\blkB|$, so they are integral at every~$\mathfrak q\ne\mathfrak p$, because~$\mathfrak p$ is the only prime of~$\OO'$ above~$p$. Hence~$\bigoplus_j\mathcal P_j^\lambda$ agrees with~$(\OO')^m$ away from~$\mathfrak p$ and equals~$g_\lambda^{-1}u_z\OO_{\mathcal K}^m$ at~$\mathfrak p$. Since~$\det g_\lambda=\det u_z=1$, both lattices have the same determinant lattice, and the standard volume of~$(\OO')^m$ gives a trivialization~$\vartheta^\lambda$ of~$\det_{\OO'}(\bigoplus_j\mathcal P_j^\lambda)$. Hence the classes of the~$\mathcal P_j^\lambda$ are those of a representative~$\mathcal P$ of Notation~\ref{not:projectives}. We choose~$\OO'$-isomorphisms~$\mathcal P_j\to\mathcal P_j^\lambda$. Their direct sum~$f$ satisfies~$\vartheta^\lambda\circ\det f=\eps\vartheta$ for some~$\eps\in\OO'^\times$. We compose the isomorphism for~$j=1$ with an automorphism of~$\mathcal P_1$ of determinant~$\eps^{-1}$, which exists because~$\mathcal P_1$ has a free direct summand of rank one or is itself of rank one. Then~$\eps=1$. Let~$g_0$ be the resulting rational map. In the~$\vartheta$-compatible bases at~$\mathfrak p$ and the standard bases, we have~$\det g_0=1$. The matrix~$m_0=u_z^{-1}g_\lambda g_{0,\mathfrak p}$ is block diagonal, maps each block~$\OO_{\mathcal K}^{n_j}$ onto itself, and has determinant~$1$. Hence~$m_0\in\blkM$ and~$g_\lambda g_{0,\mathfrak p}=u_z m_0$. At~$u'$, the map~$g_0$ is an isomorphism of lattices onto~$(\OO'_{u'})^m$, so its reduction~$\bar g_0$ has~$\det\bar g_0=\bar\vartheta$. For~$\beta\in\blkB$, the matrix~$\bar g_0\bar\beta\bar g_0^{-1}$ is the reduction of~$\lambda_\Lambda(\beta)\in\Lambda$, so it lies in~$P_*$. Thus~$[\bar g_0]\in\mathcal F_{\mathcal P}$. Set~$z_1=m_0^{-1}z$,~$i_1=(z_1,[\bar g_0])$ and~$\eta=g_0\sigma_{i_1}^{-1}$. Since~$m_0z_1=z$, we have~$u_zm_0u_{z_1}^{-1}=nm_0$ for some~$n\in\blkN$. Hence
\[
 \eta_{\mathfrak p}=g_\lambda^{-1}n m_0\gamma_{i_1}\in G_t m_0
\]
because~$\blkN\subset G_t$ and~$m_0$ normalizes~$G_t$. Away from~$\mathfrak p$ the map~$\eta$ preserves the standard lattice, and~$\det\eta=1$ and~$\bar\eta_{u'}\in P_*^1$. Thus~$(\eta,\overline{(1,m_0)})\in\wt\Lambda$. It conjugates~$\lambda_{i_1}$ to~$\lambda$ since~$g_0$ intertwines the block characters and~$\overline{(1,m_0)}$ centralizes~$\blkB$.
\end{proof}

\subsection{The~$\blkD$-degree before insertion of the empty flags}

We transport the action back along~$\sigma_i$ to standard coordinates. Let $\ell_s$ be the residue characteristic at $s\in S_*$. Since $\ell_s\ne p$ and $|\blkB|=p^\nu$, the character projectors for $\blkB$ are integral at $s$, so fixed lattice chains split into blocks. Apartments of block-adapted bases lie in $\buildings^\blkB$, have full dimension $l$ at $s$, and are fixed pointwise by $\blkD$. Block scalars preserve the frames since $M_{*,s}(\mu)=0$.
\begin{notation}[Fixed flags]\label{not:fixedflags}
Let~$\mathcal A_{F'}^\blkB$ denote the~$\blkB$-invariant rational flags,~$\mathcal A_s^{\blkB,\mathrm{fr}}$ ($s\in S_0$) the~$\blkB$-invariant framed flags with all marks retained as a discrete set,~$\mathscr S(-)$ the augmented chains, and~$\mathrm{ins}$ the precomposition with insertion of the empty flag across~$S_0$. We define
\begin{align}
 L^{\mathrm{rel}}
   &=\mathscr S(\mathcal A_{F'}^\blkB)\otimes\bigotimes_{s\in S_0}\mathscr S(\mathcal A_s^{\blkB,\mathrm{fr}})\,,
       & n&=l(1+|S_0|)\,,\nonumber\\
 \mathcal E
   &=\RH_A(L^{\mathrm{rel}}, C_*^{\lf}(\buildings^\blkB,A))\,.\label{eq:fixedcoeff}
\end{align}
\end{notation}

\begin{lem}\label{lem:fixedtop}
One has~$\mathcal E\in \mathrm D^{\ge0}$, and evaluation on top cycles and top chambers defines an injection
\begin{equation}\label{eq:eps}
 \mathrm{ev}:H^0(H_{\mathcal P},\mathcal E)\into
           \Hom_A(H_n(L^{\mathrm{rel}}),C_n^{\lf}(\buildings^\blkB,A))\,.
\end{equation}
\end{lem}
\begin{proof}
In any~$\blkB$-decomposed space~$V$ of dimension~$>1$, fixing a line~$a$ in one block contracts the subposet~$\{0<W<V:W+a<V\}$ via~$W\subset W+a\supset a$, leaving mutually incomparable~$\blkB$-invariant hyperplanes missing~$a$ whose lower intervals shift up by~$1$. Induction on~$\dim V$ then shows that~$\mathscr S(\mathcal A_{F'}^\blkB)$ has free homology concentrated in degree~$l$. Let~$0=V_0<\cdots<V_{k_{\mathrm{fl}}+1}=V$ be the flag whose~$k_{\mathrm{fl}}$ interior steps carry augmentation ideals. For each subspace~$W$, splitting the free module~$A[T_W]$ on its frames as~$A[t_W]\oplus\ker(\mathrm{aug})$ for a reference frame~$t_W$, as in Proposition~\ref{prop:projective}, gives the same concentration in degree~$l$ for each~$\mathscr S(\mathcal A_s^{\blkB,\mathrm{fr}})$ via joins of subquotients of degree~$k_{\mathrm{fl}}+\sum_{j=1}^{k_{\mathrm{fl}}+1}(\dim(V_j/V_{j-1})-1)=l$. Thus~$L^{\mathrm{rel}}$ is equivariantly quasi-isomorphic to~$H_n(L^{\mathrm{rel}})[n]$ free over~$A$, and~$C_*^{\lf}(\buildings^\blkB,A)$ sits in degrees~$\ge-n$. Hence~$\mathcal E\in \mathrm D^{\ge0}$, and~$H^0(H_{\mathcal P},\mathcal E)=(H^0\mathcal E)^{H_{\mathcal P}}$ injects via~\eqref{eq:eps}.
\end{proof}

Let~$Y_{\mathrm{fl}}$ denote the morphism of~\eqref{eq:input} before insertion of the empty flags, and let~$r_i Y_{\mathrm{fl}}$ denote the~$\sigma_i$-transported restriction of~$Y_{\mathrm{fl}}$ to~$L^{\mathrm{rel}}$ taking values in~$C_*^{\lf}(\buildings,A)$ (defining~$\mathcal E'_i$ with chain inclusion~$j_i:\mathcal E\to\mathcal E'_i$). Reading~$r_i Y_{\mathrm{fl}}$ on~$H_n(L^{\mathrm{rel}})$ and fixed top chambers of~$\buildings^\blkB$ defines an~$A$-linear map~$\mathcal V_z:H_n(L^{\mathrm{rel}})\to C_n^{\lf}(\buildings^\blkB,A)$.

\begin{lem}\label{lem:frameeval}
For fixed~$z\in Z$, the evaluation map~$\mathcal V_z$ of~$r_i Y_{\mathrm{fl}}$ on top cycles and fixed top chambers is independent of~$[x]$ in~$i=(z,[x])$ and of the adjusted trivialization~$\sigma_i$. It is constant on~$\blkD$-orbits in~$I_{\mathcal P}$.
\end{lem}
\begin{proof}
Any two determinant-$\vartheta$ trivializations~$\sigma_i,\sigma_{i'}$ of~$\mathcal L_z$ differ by~$\sigma_{i'}\sigma_i^{-1}\in\SL_m(\OO')$. This matrix alters the isomorphisms~$\iota_W$ of Section~\ref{sec:ideals} only by units~$\eps\in\OO'^\times$, for which~$f_*(\eps)=0$ by~\eqref{eq:speciallog}, and it acts equivariantly on framed flags and buildings at~$S_0$. Hence all evaluations on top cycles and fixed top chambers are unchanged. More generally, suppose $(\delta,1)i=i'$ with $\delta\in\blkD$, $i=(z,[x])$, and $i'=(z',[x'])$. Transport by $\sigma_{i'}\delta \sigma_i^{-1}$ in Lemma~\ref{lem:lifts} gives $\mathcal V_{z'}=\delta_*\mathcal V_z\delta_*^{-1}$ in the chosen coordinates. Each block scalar preserves split flags and fixes split lattice chains because it is a unit, and it multiplies their determinant frames by elements of~$\mu$, where $M_{*,s}(\mu)=0$. Thus $\mathcal V_{z'}=\mathcal V_z$.
\end{proof}

We fix~$\mathcal P$ and set~$L=L_{\mathcal P}$,~$I=I_{\mathcal P}$, and~$L_i=\operatorname{Stab}_L(i)$; let~$e_i\in H^h(L_i,A)$ denote the normal Euler class at infinity, and let~$\varkappa_i\in H^h(L_i,A)$ denote the pullback of~$\varkappa_t$.

\begin{lem}\label{lem:clearcomponents}
There exist an exponent~$\ell_0\ge0$ and, with~$a_0=\ell_0\deg\locclass$, classes~$R_{\mathcal P}\in H^{a_0}(L,A^I\otimes\mathcal E)$ and~$R_i\in H^{a_0}(L_i,\mathcal E)$ corresponding under Shapiro's lemma such that, for~$\locclass_0=\locclass^{\ell_0}\in H^{a_0}(\Phi,A)$ (inflated to~$\blkP$) and~$\locclass_{0,\blkD}=\locclass_0|_\blkD$, we have in ordinary cohomology
\begin{align}
 e_i j_i R_i&=b_{\mathcal P}^* \locclass_0\cdot\varkappa_i r_iY_{\mathrm{fl}}\,,
                  \label{eq:clearedinput}\\
 \locclass_0 X_\blkN &=\sum_{\mathcal P} J_{b_{\mathcal P}}
                          (\mathrm{ins}\,\Sigma_I R_{\mathcal P})\,.\label{eq:clearedtrace}
\end{align}
\end{lem}
\begin{proof}
Applying Lemma~\ref{lem:auxchains} on each component~$i\in I$ with the~$S_0$-framed flag chains retained solves~$e_i j_i R_i^{\loc}=\varkappa_i r_i Y_{\mathrm{fl}}$ in localized degree~$0$ ($\deg\varkappa_i=\deg e_i=h$). Then~$L_i$-equivariant insertion of the empty flags gives~$e_i j_i(\mathrm{ins} R_i^{\loc})=\varkappa_i r_i Y_*$. Retaining flags prior to~$\mathrm{ins}$ preserves the degree bound of Lemma~\ref{lem:fixedtop}. We set~$\Gamma_{\mathcal P}=\ker(L\to\Phi)$,~$\Gamma_i=\Gamma_{\mathcal P}\cap L_i$,~$\Psi_i=\im(L_i\to\Phi)$, and~$b_i=b_{\mathcal P}|_{L_i}$. These fit into the extension morphism
\begin{equation}\label{eq:componentextension}
\begin{tikzcd}[column sep=large,row sep=large]
 1\arrow[r]& \Gamma_i\arrow[r]\arrow[d,"b_i"']&
 L_i\arrow[r]\arrow[d,"b_i"]& \Psi_i\arrow[r]\arrow[d,hook]&1\\
 1\arrow[r]& U\arrow[r]& \blkP\arrow[r]& \Phi\arrow[r]&1\,,
\end{tikzcd}
\end{equation}
identifying~$(\Gamma_i,\Psi_i)$ via Lemma~\ref{lem:lifts} with~$(\Gamma_{t,\lambda_i},\Phi_{\lambda_i})$, where~$\Gamma_{t,\lambda_i}$ denotes the group~$\Gamma_\lambda$ of Section~\ref{sec:locsetup} for~$(\Lambda,\Gamma,\lambda)=(\wt\Lambda,\Gamma_t,\lambda_i)$. Let $\mathscr X$ denote the common model of $N_{\lambda_i}\times\buildings^\blkB$ after transport by $\sigma_i^{-1}$, oriented by~\eqref{eq:fixedor} ($\dim U=2c$,~$d'-h=c$,~$d'\equiv c\pmod2$). By~\eqref{eq:components} and~\eqref{eq:componentextension}, each~$\Gamma_i$ acts properly on~$\mathscr X$ with compact quotient. Since~$[\Gamma_{\mathcal P}:\Gamma_i]<\infty$, the same holds for~$\Gamma_{\mathcal P}$. The map~$b_{\mathcal P}$ embeds~$\Gamma_{\mathcal P}$ into the torsion-free group~$U$, and~$\Gamma_{\mathcal P}$ preserves the ordered blocks and hence the orientation~\eqref{eq:fixedor}. The cellular argument of Lemma~\ref{lem:arithpd} therefore gives duality on~$\mathscr X$ for~$\Gamma_{\mathcal P}$ and for all its finite-index subgroups, with fundamental classes related by transfer. This yields Hypothesis~\ref{hyp:small} for~$b_{\mathcal P}$ and for each~$b_i$. Via~\eqref{eq:adjointidentity}, this duality identifies~$\cor_{\Psi_i}^\Phi$ of the component pairing of Theorem~\ref{thm:fixed} with $J_{b_i}$. Under the identification
\[
 \coprod_{[i]\in L\backslash I} L_i\backslash(\mathscr X\times\Phi)
 \xto{\sim} L\backslash(\mathscr X\times\Phi\times I),\qquad
 [v,\tau]\longmapsto[v,\tau,i],
\]
summing over the orbits transposes sheet pullback to $\Sigma_I$ by~\eqref{eq:sheets}. So far we have proved the trace identity after localization.

We choose representatives $R_i^{(0)}$ at a common stage $w_0$ of~\eqref{eq:locmor}. The differences in~\eqref{eq:clearedinput} at this stage vanish in the colimit, and since there are finitely many of them, a common further power $\locclass^{w_1}$ kills them, each time pulled back by $b_i$. We assemble the new representatives using the inverse Shapiro isomorphism and sum the sheets. By Lemma~\ref{lem:traceintegral}, the difference in~\eqref{eq:clearedtrace} then also vanishes in the colimit, and we choose $w_2$ killing it. By~\eqref{eq:projection}, multiplication by these even-degree classes commutes with insertion, the orbit transfers, and the adjoint. Thus
\[
 R_i=(b_i^*\locclass)^{w_1+w_2}R_i^{(0)},\qquad
 \ell_0=w_0+w_1+w_2
\]
give both identities at one stage of ordinary cohomology.
\end{proof}

Moving~\eqref{eq:clearedinput} from~$L_i$ to the finite group~$\blkD$ now permits canceling~$\upperEuler$ and isolating the top~$\blkD$-degree. For~$i=(z,[x])$, we set~$\blkD_i=\operatorname{Stab}_\blkD(i)$ ($\blkB\subset\blkD_i\subset\blkD\cap\blkP_z$).

The map~\eqref{eq:eps} is defined only in degree zero and on~$\mathcal E$. We now extend it to a morphism of coefficient complexes. Set~$\mathcal H_{\mathrm{top}}=\Hom_A(H_n(L^{\mathrm{rel}}),C_n^{\lf}(\buildings^\blkB,A))$. Since~$L^{\mathrm{rel}}$ vanishes in degrees~$>n$, the inclusion of top cycles is a chain map~$H_n(L^{\mathrm{rel}})[n]\to L^{\mathrm{rel}}$. Both~$\buildings$ and~$\buildings^\blkB$ have dimension~$n$. Hence the maps from~$C_*^{\lf}(\buildings,A)$ and from~$C_*^{\lf}(\buildings^\blkB,A)$ to~$C_n^{\lf}(\buildings^\blkB,A)[n]$ that keep the coefficients of the fixed top chambers in degree~$n$ and vanish in the other degrees are chain maps. Precomposing with the first chain map and postcomposing with the second, we obtain chain maps
\begin{equation}\label{eq:evchain}
 \mathrm{ev}:\mathcal E\longrightarrow\mathcal H_{\mathrm{top}}[0]\,,\qquad
 \mathrm{ev}'_i:\mathcal E'_i\longrightarrow\mathcal H_{\mathrm{top}}[0]\,,\qquad
 \mathrm{ev}'_i\circ j_i=\mathrm{ev}\,.
\end{equation}
On~$H^0(H_{\mathcal P},\mathcal E)$, the map~$\mathrm{ev}$ is~\eqref{eq:eps}, and~$\mathrm{ev}'_i(r_iY_{\mathrm{fl}})=\mathcal V_z$ by the definition of~$\mathcal V_z$. The group~$\blkD$ fixes~$\buildings^\blkB$ pointwise, and it acts trivially on~$H_n(L^{\mathrm{rel}})$, since block scalars preserve split flags and their frames. Thus~$\blkD$ acts trivially on~$\mathcal H_{\mathrm{top}}$, the map~$\mathrm{ev}$ is~$\blkD$-equivariant, and~$\mathrm{ev}'_i$ is~$\blkD_i$-equivariant. As equivariant maps of coefficients, both maps act on group cohomology in every degree and commute with cup products by classes in~$H^*(\blkD,A)$. Moreover,~$\mathrm{ev}$ commutes with~$\cor_{\blkD_i}^\blkD$. Since~$\mathcal H_{\mathrm{top}}[0]$ is concentrated in degree~$0$, the map~$\mathrm{ev}$ annihilates~$H^j(\blkD,A)\otimes H^{a-j}(\mathcal E)$ for~$j<a$ on~$H^a(\blkD,\mathcal E)$ when~$\blkD$ acts trivially on~$\mathcal E$.

\begin{lem}\label{lem:scalardegree}
In Lemma~\ref{lem:clearcomponents},~$\Sigma_I R_{\mathcal P}$ has~$\blkD$-degree~$\le a_0$, and its degree-$a_0$ component equals~$\locclass_{0,\blkD}\otimes V_{\mathcal P}$ for the unique class~$V_{\mathcal P}\in H^0(H_{\mathcal P},\mathcal E)$ satisfying
\[
 \mathrm{ev}(V_{\mathcal P})
  =|\mathcal F_{\mathcal P}|\sum_{z\in Z}\mathcal V_z\,.
\]
\end{lem}
\begin{proof}
Because~$e_i|_{\blkD_i}=\upperEuler|_{\blkD_i}=\varkappa_i|_{\blkD_i}$ by the character ordering following~\eqref{eq:eulerd}, Lemma~\ref{lem:normalorient}, and Proposition~\ref{prop:thom}, restricting~\eqref{eq:clearedinput} to~$\blkD_i$ and applying~$\mathrm{ev}'_i$ of~\eqref{eq:evchain} gives $(\res_{\blkD_i}\upperEuler)\mathrm{ev}(\res_{\blkD_i}R_i)=\res_{\blkD_i}(\locclass_{0,\blkD}\upperEuler)\mathcal V_z$ in~$H^{a_0+h}(\blkD_i,\mathcal H_{\mathrm{top}})$, since~$\mathrm{ev}'_i\circ j_i=\mathrm{ev}$. Decomposing~$I$ into~$\blkD$-orbits gives
\begin{equation}\label{eq:orbittransfer}
 \res_\blkD(\Sigma_I R_{\mathcal P})
    =\sum_{[i]\in \blkD\backslash I}\cor_{\blkD_i}^\blkD\res_{\blkD_i}^{L_i}R_i\,,
\end{equation}
and the compatibility of~$\mathrm{ev}$ with~$\cor_{\blkD_i}^\blkD$ and cup products, together with the projection formula for the constant class~$\mathcal V_z\in H^0(\blkD,\mathcal H_{\mathrm{top}})$, gives~$\upperEuler\mathrm{ev}(\cor_{\blkD_i}^\blkD\res_{\blkD_i}^{L_i}R_i)=\cor_{\blkD_i}^\blkD(\res_{\blkD_i}(\locclass_{0,\blkD}\upperEuler)\mathcal V_z)=[\blkD:\blkD_i]\locclass_{0,\blkD}\upperEuler\mathcal V_z$. Since~$\mathcal V_z$ is constant on~$\blkD$-orbits and independent of~$[x]$ by Lemma~\ref{lem:frameeval}, summing over~$I=Z\times\mathcal F_{\mathcal P}$ yields
\begin{equation}\label{eq:aftertransfer}
 \upperEuler\,\mathrm{ev}\big((\Sigma_I R_{\mathcal P})|_\blkD\big)
                =\locclass_{0,\blkD} \upperEuler\,|\mathcal F_{\mathcal P}|\sum_{z\in Z}\mathcal V_z\,.
\end{equation}
On restriction to $\blkD$, the regular representation of $\Phi$ is a sum of copies of the regular representation of $\blkD$, and deleting the $\blkB$-invariants retains only the characters nontrivial on $\blkB=\blkD[p]$. The corresponding linear forms each have a unit coefficient, as do the factors of $\upperEuler$, so Lemma~\ref{lem:splitloc} allows cancellation of $\upperEuler$ entry by entry in~\eqref{eq:aftertransfer} over $\blkD$. For one block, $\upperEuler=1$.

After $\Sigma_I$ the coefficients have trivial $\blkD$-action. By~\eqref{eq:Ddegree} and $\mathcal E\in \mathrm D^{\ge0}$ from Lemma~\ref{lem:fixedtop}, the~$\blkD$-degree is at most $a_0$, and the part $R^{[a_0]}=[\Sigma_I R_{\mathcal P}]_{\deg\blkD=a_0}$ has second factor $H^0(H_{\mathcal P},\mathcal E)=(H^0\mathcal E)^{H_{\mathcal P}}$, on which restriction is inclusion. The map~$\mathrm{ev}$ of~\eqref{eq:evchain} annihilates the parts of~$\blkD$-degree~$<a_0$, so~$\mathrm{ev}((\Sigma_I R_{\mathcal P})|_\blkD)=(1\otimes\mathrm{ev})R^{[a_0]}$. Consequently,
\[
 (1\otimes\mathrm{ev})R^{[a_0]}
 =\locclass_{0,\blkD}\otimes
   \left(|\mathcal F_{\mathcal P}|\sum_{z\in Z}\mathcal V_z\right).
\]
We choose $\ell_\blkD:H^{a_0}(\blkD,A)\to A$ sending $\locclass_{0,\blkD}$ to $1$ by split injectivity in degree zero. Applying it on the left factor gives $V_{\mathcal P}=(\ell_\blkD\otimes1)R^{[a_0]}$ with the stated evaluation. Since $H^{a_0}(\blkD,A)$ is free by the cyclic resolutions, tensoring~\eqref{eq:eps} with it preserves injectivity. Thus $R^{[a_0]}=\locclass_{0,\blkD}\otimes V_{\mathcal P}$, and $V_{\mathcal P}$ is independent of the choice.
\end{proof}

\begin{proof}[\proofanchor{pf:sum}Proof of Theorem~\ref{thm:sum}]
We define
\begin{equation}\label{eq:vblocks}
 v_{\mathbf n}=\sum_{\mathcal P} J_{\omega_{\mathcal P}}
                                 (\mathrm{ins} V_{\mathcal P})\,.
\end{equation}
We combine Lemmas~\ref{lem:traceintegral},~\ref{lem:lifts},~\ref{lem:clearcomponents}, and~\ref{lem:scalardegree} with the~$\blkD$-equivariant insertion~$\mathrm{ins}$ of the empty flags. Applying in addition Lemma~\ref{lem:adjfinite} to~$b_{\mathcal P}=1\times \omega_{\mathcal P}$ ($p^{a'}A=0$,~$a_0$ even), we find that the right-hand side of~\eqref{eq:clearedtrace} has~$\blkD$-degree~$\le a_0$ with degree-$a_0$ component~$\locclass_{0,\blkD}\otimes v_{\mathbf n}$. If~$d_{\max}$ is the highest nonzero~$\blkD$-degree of~$X_\blkN$, the part in degree~$a_0+d_{\max}$ on the left is the product of~$\locclass_{0,\blkD}$ and the degree-$d_{\max}$ part alone. Multiplication by~$\locclass_{0,\blkD}$ has an~$A$-linear left inverse by Lemma~\ref{lem:splitloc}, hence remains injective after tensoring with~$H^*(\blkM,A)$. The bound on the right forces~$d_{\max}=0$ whenever~$X_\blkN\ne0$. Comparing degree~$a_0$ by the same injection gives~$X_\blkN=1\otimes v_{\mathbf n}$, which is~\eqref{eq:integral}. Lemma~\ref{lem:separating} gives~$W_{\blkB_0}(\varphi^*j_{*,m})=W_\blkB(\varphi^*j_{*,m})$, and Proposition~\ref{prop:contraction} gives~$W_\blkB(\varphi^*j_{*,m})=E_\blkN\smile(1\otimes v_{\mathbf n})$. The~$\blkD$-degree of this class is at most~$h$, and its degree-$h$ component equals~$E_\blkN|_\blkD\otimes v_{\mathbf n}=\upperEuler\otimes v_{\mathbf n}$. Hence~\eqref{eq:highest} holds.
\end{proof}

\begin{example}\label{ex:stabilizer}
Canceling~$\upperEuler$ on~$\blkD_i$ prior to~$\cor_{\blkD_i}^\blkD$ fails already for two lines when~$2\le a'=b\le Q'$. We take standard line lattices, the identity isomorphism in~\eqref{eq:frset}, and~$u_z=1+(\zeta_p-1)^{-1}E_{12}$ on~$\blkD=\mu^2$. Then~$(\delta_1,\delta_2)$ fixes~$\blkN u_z$ precisely when~$\delta_1/\delta_2\in\mu_p$, so~$[\blkD:\blkD_i]=p^{a'-1}$. Hence~$\res_{\blkD_i}(x_1-x_2)$, and with it~$\res_{\blkD_i}\upperEuler$, is killed by~$p\ne0$ in~$A_b$. On the other hand,~$\cor_{\blkD_i}^\blkD\res_{\blkD_i}\upperEuler=p^{a'-1}\upperEuler\ne0$ by the unit~$x_1^{r'}$-coefficient in~\eqref{eq:eulerd}.
\end{example}

%% file: lichtenbaum/sections/blocks.tex
\section{The full flag and blocks of size prime to~$p$}\label{sec:blocks}

\begin{notation}[The diagonal torus]\label{not:torus}
Let~$\theta=\bigwedge^{r'}\Pi_{\mathcal K}^*$ be the cup product reduced to~$A_b$ of the additive pro-$p$ unit characters~$\Pi_{\mathcal K}^*$ of~\eqref{eq:J} on~$\OO_{\mathcal K}^\times$. We parametrize the determinant-one diagonal torus~$\blkT_m$ by its first~$m-1$ entries and set
\begin{equation}\label{eq:theta}
 \theta^{\boxtimes}_m=\theta^{\boxtimes(m-1)}\in H^{r'(m-1)}(\blkT_m,A_b)\,,
               \qquad \theta^{\boxtimes}_1=1\,.
\end{equation}
\end{notation}
In this section we prove
\begin{equation}\label{eq:alllines}
 v_{(1,\ldots,1)}\unit\theta^{\boxtimes}_m\qquad
            (1\le b\le\min(a',Q'))\,,
\end{equation}
whose unit scalar arises after summing over all~$\mathfrak p$-lattices the contributions at~$w_*$, in which the determinant frames~\eqref{eq:ideals} are shifted, and then we extend this calculation to blocks of size prime to~$p$.

\subsection{Summing lattices with prescribed graded quotients}

\begin{notation}[Lattices in a direct sum]\label{not:blocklattices}
Set~$q_{\mathcal K}=|\OO_{\mathcal K}/\varpi_{\mathcal K}|$, where~$\varpi_{\mathcal K}$ is a uniformizer ($v_{\mathcal K}(\varpi_{\mathcal K})=1$). Given~$V=\bigoplus_{i=1}^\nu V_i$ ($\dim_{\mathcal K}V_i=n_i$) with~$\OO_{\mathcal K}$-lattices~$P_i\subset V_i$,~$P=\bigoplus_i P_i$,~$V_{\le i}=\bigoplus_{j\le i}V_j$, and~$t\ge1$, consider~$\OO_{\mathcal K}$-lattices~$L\subset V$ satisfying
\begin{equation}\label{eq:grlat}
 \pr_i(L\cap V_{\le i})=P_i\,,\qquad
               \varpi_{\mathcal K}^t\pr_i L\subset L\qquad(1\le i\le\nu)\,,
\end{equation}
which force~$\varpi_{\mathcal K}^t P\subset L\subset\varpi_{\mathcal K}^{-t}P$ and, at~$t=v_{\mathcal K}(\zeta_p-1)$ (where~$\zeta_p$ on block~$i$ acts as~$1+(\zeta_p-1)\pr_i$), recover~$Z$ of~\eqref{eq:fixedcoset}. Interleaving full internal flags of the~$V_i$ according to a word~$\sigma$ of block indices~$1,\ldots,\nu$ (preserving internal orders), we form~$(F_k)_{0\le k\le m}$ and define~$r_k(L)\in\Z$ ($r_0=r_m=0$) by~$\det(L\cap F_k)=\varpi_{\mathcal K}^{r_k(L)}\det(P\cap F_k)$.
\end{notation}

\begin{lem}\label{lem:reverse}
Set~$d_i=\sum_{j=i}^\nu n_j$. Then the Laurent polynomial sum over lattices~$L$ satisfying~\eqref{eq:grlat} satisfies coefficientwise
\begin{equation}\label{eq:reverse}
 \sum_L\prod_{k=1}^{m-1}X_k^{r_k(L)}
 \equiv
 \begin{cases}
   \prod_{i=2}^\nu(1-X_{d_i})&
    \text{if }\sigma=(\nu^{n_\nu},\ldots,1^{n_1})\,,\\
   0 &\text{otherwise}
 \end{cases}
                         \pmod {q_{\mathcal K}}\,.
\end{equation}
\end{lem}
\begin{proof}
The case~$\nu=1$ is trivial. We assume~$\nu>1$, set~$V'=V_{>1}$ of dimension~$d_2$, and project~$L$ onto~$L'\subset V'$ satisfying~\eqref{eq:grlat} on blocks~$2,\ldots,\nu$. Lifts~$L$ above~$L'$ correspond bijectively via~$L=\{(y,z)\in V_1\oplus L':y\bmod P_1=x(\bar z)\}$ to~$x\in\Hom_{\OO_{\mathcal K}}(C,E)$, where~$C=L'/\big(\varpi_{\mathcal K}^t\bigoplus_{i>1}\pr_i L'\big)$ and~$E=\varpi_{\mathcal K}^{-t}P_1/P_1$. We decompose~$F_k=U_j\oplus U'_u$ ($\dim U_j=j$,~$\dim U'_u=u$), let~$E_j\subset E$ come from~$U_j$, and let~$C_u\subset C$ be the image of~$L'\cap U'_u$. Then we have~$0\to P_1\cap U_j\to L\cap F_k\to\{z\in L'\cap U'_u:x(\bar z)\in E_j\}\to0$, and hence
\begin{equation}\label{eq:rlength}
 r_k(L)=r^{V'}_u(L')+\len_{\OO_{\mathcal K}}\im(C_u\xto{x} E\to E/E_j)\,.
\end{equation}
Let~$i_0$ be the block of the last direction of~$V'$ in~$\sigma$, and let~$\pi:V'\to V'/U'_{d_2-1}$ be the projection. Then~$U'_{d_2-1}$ contains~$V_i$ for~$i>1$ with~$i\ne i_0$, so~$\pi$ kills these blocks and~$\pi(\pr_{i_0}z)=\pi(z)$ for~$z\in L'$. Since~$\ker(\pi|_{L'})=L'\cap U'_{d_2-1}$, we obtain
\[
 C/C_{d_2-1}\cong\pi(L')/\varpi_{\mathcal K}^t\pi(L')\cong\OO_{\mathcal K}/\varpi_{\mathcal K}^t\,,
\]
because~$\pi(L')$ is a lattice in a line. Since~$\varpi_{\mathcal K}^t C=0$ and this quotient is free over~$\OO_{\mathcal K}/\varpi_{\mathcal K}^t$, we can choose a splitting~$C=C_{d_2-1}\oplus(\OO_{\mathcal K}/\varpi_{\mathcal K}^t)$. Then~$x$ is specified by~$x_0:C_{d_2-1}\to E$ together with a final column~$v\in E$. If any direction of~$V_1$ precedes the last direction of~$V'$ ($j\ge1$ when~$u=d_2$), translating~$v$ by~$E_1$ leaves~\eqref{eq:rlength} invariant across orbits of size~$q_{\mathcal K}^t$. Hence the sum vanishes modulo~$q_{\mathcal K}$ unless~$\sigma$ ends in~$1^{n_1}$. In that order, translating~$v$ by~$\im x_0$ likewise cancels every~$x_0\ne0$. When~$x_0=0$, cyclic submodules~$\OO_{\mathcal K}\cdot v\subset E$ of length~$a\ge2$ have~$q_{\mathcal K}^a-q_{\mathcal K}^{a-1}\equiv0\pmod{q_{\mathcal K}}$ generators. Among the~$q_{\mathcal K}^{j-1}$ lines of~$E[\varpi_{\mathcal K}]$ first entering~$E_j$, each having~$q_{\mathcal K}-1$ generators, only the lines first entering~$E_1$, with~$q_{\mathcal K}-1\equiv-1\pmod{q_{\mathcal K}}$ generators, and~$v=0$ survive modulo~$q_{\mathcal K}$. For~$0\ne v\in E_1[\varpi_{\mathcal K}]$ and~$x_0=0$, the length term in~\eqref{eq:rlength} equals~$1$ when~$(u,j)=(d_2,0)$ and~$0$ otherwise. They contribute~$1-X_{d_2}$ above~$L'$, and induction proves~\eqref{eq:reverse}.
\end{proof}

\subsection{From an intersection ideal to its value under~$f_*$}

Translating the~$\mathfrak p$-intersection valuations~$r_k(L)$ into shifts of the values of~$f_*$ on the determinant frames~\eqref{eq:ideals} at~$w_*$ now isolates the reverse block order modulo~$p$.

\begin{lem}\label{lem:frameincrement}
At the full height~$Q''$,~$(b_{12})=\mathfrak i_{\mathbf c_1}\mathfrak i_{\mathbf c_2}\mathfrak i_{\mathbf c_1+\mathbf c_2}^{-1}$ satisfies~$f_*(b_{12})=0$, and every~$r\in\Z$ satisfies
\begin{equation}\label{eq:carry}
 (\lambda)=\mathfrak p^r \mathfrak i_{\mathbf c} \mathfrak i_{\mathbf c+r[\mathfrak p]}^{-1}
                \quad\Longrightarrow\quad f_*(\lambda)=-r\,.
\end{equation}
\end{lem}
\begin{proof}
Raising the first ideal identity to~$n_{\cl}$ gives~$b_{12}^{n_{\cl}}=\eps h_{\mathbf c_1}h_{\mathbf c_2}/h_{\mathbf c_1+\mathbf c_2}$ ($\eps\in\OO'^\times$), so~\eqref{eq:ideals},~\eqref{eq:speciallog}, and~$p\nmid n_{\cl}$ force~$f_*(b_{12})=0$ in~$A_{Q''}$. We choose $a$ with $(a)=\mathfrak p^{n_{\cl}}$ over $\OO'$. Then $a\in \OO'[1/p]^\times$, so $f_*(a)=-n_{\cl}$ by~\eqref{eq:speciallog}. Raising the second identity to~$n_{\cl}$ gives~$\lambda^{n_{\cl}}=\eps' a^r h_{\mathbf c}/h_{\mathbf c+r[\mathfrak p]}$ ($\eps'\in\OO'^\times$), whence~$n_{\cl}f_*(\lambda)=-rn_{\cl}$ and~$f_*(\lambda)=-r$ in~$A_{Q''}$.
\end{proof}

\begin{lem}\label{lem:cutdiff}
In the mod-$p$ sum over~$Z$ of the chamber coefficients of the framed evaluation at~$w_*$, only the reverse block order~$(\nu^{n_\nu},\ldots,1^{n_1})$ survives, with the difference~$[0]-[-1]$ of label shifts inserted at every proper nonzero step that is a sum of blocks.
\end{lem}
\begin{proof}
Modifying at~$\mathfrak p$ the lattice of the~$k$-th step~$W_k$ scales~$\mathfrak i_{\mathbf c} v$ to~$\mathfrak p^{r_k(L)}\mathfrak i_{\mathbf c} v$. The modification multiplies the~\eqref{eq:ideals}-frame at~$w_*$ by~$\lambda$ of~\eqref{eq:carry} with~$r=r_k(L)$ and shifts the value~$f_*(v/e_{W_k})$ by~$f_*(\lambda v/e_{W_k})-f_*(v/e_{W_k})=f_*(\lambda)=-r_k(L)$, where~$e_{W_k}$ is the determinant generator~$e_W$ of Proposition~\ref{prop:chamber} for~$W=W_k$. All other places remain unchanged. Mapping~$X^r$ linearly to the chamber value at label shifts~$-r_k$ and reducing~\eqref{eq:reverse} modulo~$p\mid q_{\mathcal K}$ annihilates every word except~$(\nu^{n_\nu},\ldots,1^{n_1})$. For this word, each~$1-X_{d_i}$ evaluates to~$[0]-[-1]$ at the step of dimension~$d_i$ and Lemma~\ref{lem:frameincrement} ($f_*(b_{12})=0$,~$f_*(-1)=0$) leaves pure internal marks on steps inside each block.
\end{proof}

\begin{notation}[The buildings~$\buildings_{i,s}$]\label{not:decomposition}
We set~$\mathfrak t_s=\R^\nu/\R\one$ and write~$\mathbb S(\mathfrak t_s)$ for its sphere. Denoting the affine building of block~$i$ at~$s\in S_*$ by~$\buildings_{i,s}$, we record the spherical and affine fixed-space decompositions.
\end{notation}

\begin{lem}\label{lem:subdiv}
The~$\blkB$-invariant flag complex subdivides the join of~$\mathbb S(\mathfrak t_s)$ with the internal block flag complexes, and for each~$s\in S_*$ the fixed building~$\buildings_s^\blkB$ subdivides
\begin{equation}\label{eq:splitbuilding}
 \mathfrak t_s\times\prod_{i=1}^\nu\buildings_{i,s}\,,
 \qquad \mathfrak t_s=\R^\nu/\R\one\,,
\end{equation}
with~$\mathfrak t_s$-coordinates determined by chosen volume forms on the blocks.
\end{lem}
\begin{proof}
We assign real weights modulo constants and positive scaling to~$\blkB$-split subspace flags. To such a weighting we attach the minimum weight on each block~$V_i$, which gives a point of~$\mathfrak t_s$, and the weights on~$V_i$ minus this minimum, which give a point of the cone over the internal flag complex of~$V_i$. We cut~$\mathbb S(\mathfrak t_s)$ by the order of the block coordinates. On an open simplex of the invariant flag complex, the total order of all weights is fixed. This order fixes the order of the block minima and the internal flag of each block, so the open simplex lies in a single open simplex of the join of~$\mathbb S(\mathfrak t_s)$ and the internal flag complexes. On this open simplex, the block minima and the internal weights are linear in the weights, and the weights are their sums. Hence the invariant flag complex subdivides the join. Block means in place of block minima do not give a subdivision. For blocks of sizes~$(2,1)$ with bases~$e_1,e_2$ and~$f$, take the chamber with order~$e_1,f,e_2$ and weights~$a>b>c$. Then the difference of the two block means is~$(a+c)/2-b$, which takes both signs on the open chamber. On each open cone of the internal flag complex of~$V_i$, the minimum of the mean-zero internal weights is a linear function of these weights, and the block minimum is the block mean plus this function. This change of coordinates is unitriangular, so orientations may still be computed with block means and mean-zero internal weights, as in Lemma~\ref{lem:wordorientation}. Likewise, because~$p\nmid Ns$ makes~$\blkB$-projectors integral at~$s\in S_*$, fixed lattice chains split blockwise, and separating block-mean valuation coordinates (well defined once volume forms on the blocks are fixed) from mean-zero internal coordinates gives~\eqref{eq:splitbuilding}.
\end{proof}

Here and in Section~\ref{sec:tests} we keep the complex-place and finite-place orderings of Section~\ref{sec:cycles} and order blocks by their~$\blkB$-characters. We place the normal directions of~\eqref{eq:offdiag} first and multiply the resulting fixed-locus orientation by~$\tau_h$ as in~\eqref{eq:fixedor}. We orient~$\mathfrak t_s$ by its first~$\nu-1$ coordinate images (and~$\mathbb S(\mathfrak t_s)$ as ball boundary) ahead of internal blocks~$1,\ldots,\nu$, and we write~$[\mathfrak t_s]_{\lf}$ for the resulting locally finite fundamental class of~$\mathfrak t_s$, and we parametrize product-one units as in~\eqref{or:units} by their first~$\nu-1$ coordinates in a shared ordered basis.

\begin{lem}\label{lem:wordorientation}
Modulo~$p$, summing fixed top-cycle evaluations at~$w_*$ over~$Z$ produces the product of the internal relative chamber classes with the orientation correspondence from~$\mathbb S(\mathfrak t_{w_*})$ to~$[\mathfrak t_{w_*}]_{\lf}$, up to a sign depending only on dimensions and fixed orderings.
\end{lem}
\begin{proof}
On each block~$V_i$, we take as volume form the determinant frame of~\eqref{eq:ideals} for~$W=V_i$. We choose residue-line bases on a fixed chamber whose blockwise products have the same values under~$f_*$ as these volume forms (with~$f_*(\varpi)=0$ for a uniformizer~$\varpi$ at~$w_*$). Unit factors make this possible because~$f_*$ is surjective on the local units at~$w_*$ (Setup~\ref{hyp:log}). By Lemma~\ref{lem:frameincrement}, the labels at whole-block unions before the modification at~$\mathfrak p$ are then zero. Lemma~\ref{lem:cutdiff} isolates~$(\nu^{n_\nu},\ldots,1^{n_1})$ with the differences~$[0]-[-1]$ at these unions for Lemma~\ref{lem:blockdiff}. (i)~An apartment chamber ordered by a block-basis permutation~$\gamma$ has edge increments whose determinant has sign~$\operatorname{sgn}(\gamma)$, which cancels~$\operatorname{sgn}(\gamma^{-1})$ in~\eqref{eq:blockdiff}. (ii)~On the sphere of the full apartment, we replace the first~$m-1$ ordered coordinate rays by their successive sums, a triangular change of determinant one. Reversing the blocks of letters gives the sign $(-1)^{\sum_{i<j}n_i n_j}$. To pass to the join, we write each block as its line of constant weights followed by its mean-zero space of dimension $a_i=n_i-1$. In interchanging blocks $i,j$, the two lines contribute $-1$, the internal spaces contribute $(-1)^{a_i a_j}$, and the two mixed interchanges contribute $(-1)^{a_i+a_j}$, while the common diagonal is fixed. Thus on the sphere~$\mathbb S(\mathfrak t_{w_*})$ alone the reversal sign is $(-1)^{\binom{\nu}{2}}$, with the radial direction first. For~$\nu=1$ the factor~$\mathfrak t_{w_*}$ contributes sign~$1$. Each open cone occurs once in the subdivision. (iii)~Rotating each projected internal chain to block type~$0$ via powers of~$\varpi$ (with~$f_*(\varpi)=0$) cancels flag and chamber rotation signs as in Lemma~\ref{lem:shiftchamber}, leaving the product of internal relative chambers with~$\mathbb S(\mathfrak t_{w_*})\to[\mathfrak t_{w_*}]_{\lf}$ up to dimension-determined signs.
\end{proof}

\begin{lem}\label{lem:lineorientation}
When all~$n_i=1$, each individual lattice~$z\in Z$ already defines an apartment cycle over~$A_b$, and summing over~$Z$ and ideal tuples with multiplicity~$|\mathcal F_{\mathcal P}|$ yields a unit of~$A_b^\times$.
\end{lem}
\begin{proof}
Across all~$|D'|^{m-1}$ tuples~$\mathcal P$ of projective modules of rank one and all isomorphisms~$x$ in~\eqref{eq:frset}, ordered eigenline identifications act complex-linearly on normal spaces, translate diagonal logarithms and affine apartments, and fix labeled spherical coordinates without permuting eigenspace labels. At any wall of the apartment at~$w_*$, scaling one of the two lines by order-$p^b$ residue roots in~$\ker f_*$ from~\eqref{eq:auxdepth} fixes both coordinate lines and frame labels while acting freely on the remaining~$Nw_*-1$ refinements. Hence each~$z\in Z$ is an apartment cycle over~$A_b$. Modulo~$p$, Lemma~\ref{lem:wordorientation} evaluates~$\sum_{z\in Z}$ to~$\pm1$, and multiplying by~$|\mathcal F_{\mathcal P}|$ across~$|D'|^{m-1}$ tuples gives
\begin{equation}\label{eq:unitsum}
 \pm[\SL_m(k_{u'}):P_*^1]\,|D'|^{m-1}\ne0
                            \quad\text{in }k\,,
\end{equation}
hence a unit in~$A_b^\times$.
\end{proof}

\subsection{The contribution from the places of~$S_0$}\label{sec:othermarks}

Assuming~$p\nmid n_i$ for all~$i$, let~$T$ act at~$s\in S_0$ by block scalars~$(x_i)$ with~$\prod_i x_i^{n_i}=1$, let~$G_{\mathrm{int}}$ be the product of internal~$\SL_{n_i}$-groups, and set
\begin{equation}\label{eq:etas}
 \eta_j=\sum_{i\le j} n_i M_{*,s}(x_i)\,,\qquad
       \eta_0=\eta_\nu=0\,,
\end{equation}
which lift to~$\Z$-valued homomorphisms on discrete unit groups because~$M_{*,s}$ kills torsion.

\begin{lem}\label{lem:centremark}
Let~$s\in S_0$ with~$p\nmid n_i$ for all~$i$, and suppose that~$\eta_1,\ldots,\eta_{\nu-1}$ lift to~$\Z$ on~$T$. Let~$L_s^\circ$ be the~$T\times G_{\mathrm{int}}$-stable subcomplex of~$\mathscr S(\mathcal A_s^{\blkB,\mathrm{fr}})$ joining arbitrary labels in~$A_{Q''}$ of the steps~$V_{\le j}$ ($1\le j<\nu$) with the internal framed flags~$V_{<i}\oplus W$ ($0\subsetneq W\subsetneq V_i$), and let~$Y_s^\circ$ be the restriction of the split chamber to~$L_s^\circ$.
\begin{enumerate}[label=(\arabic*)]
\item Before insertion of the empty flag,~$Y_s^\circ$ is a~$T\times G_{\mathrm{int}}$-equivariant relative map of degree~$0$ from~$L_s^\circ$ to~$C_*^{\lf}(\eqref{eq:splitbuilding},A_b)$. It is determined by its values on the top cycles of~$L_s^\circ$ and the top chambers of~\eqref{eq:splitbuilding}, and these values are the fixed chamber values of the split chamber.
\item After insertion of the empty flag,~$Y_s^\circ$ equals under~$T\times G_{\mathrm{int}}$, up to the fixed orientation sign,
\begin{equation}\label{eq:centremark}
 [\mathfrak t_s]_{\lf}\,(\bar\eta_1\smile\cdots\smile\bar\eta_{\nu-1})
                   \ \boxtimes\ \bigboxtimes_{i=1}^\nu Y_{M_{*,s},s}^{(n_i)}
\end{equation}
in total degree~$0$ with~$C_*^{\lf}(\eqref{eq:splitbuilding},A_b)$-coefficients ($\bar\eta_j=\eta_j\bmod p^b$,~$Y^{(1)}=1$).
\end{enumerate}
\end{lem}
\begin{proof}
At any inter-block wall of~\eqref{eq:splitbuilding}, scaling one block by order-$p^b$ residue roots in~$\ker M_{*,s}$ from~\eqref{eq:auxdepth} kills the~$Ns-1$ nonsplit refinements over~$A_b$, so fixed chamber values define an equivariant cycle on~\eqref{eq:splitbuilding}. We factor insertion of the empty flag through~$L_s^\circ$. On~$L_s^\circ$,~$T$ translates the label of~$V_{\le j}$ by~$\eta_j$ and an~$a$-dimensional internal step in block~$i$ by
\begin{equation}\label{eq:etaint}
 \eta_{i-1}+a(\eta_i-\eta_{i-1})/n_i
\end{equation}
by~\eqref{eq:etas}. To realize arbitrary translations, we work first with the full group of local determinant-one block units. For $i<\nu$ we take $x_i=y_i^{n_\nu}$ and $x_\nu=\prod_{i<\nu}y_i^{-n_i}$. The differences $\eta_i-\eta_{i-1}=n_i n_\nu M_{*,s}(y_i)$ for $i<\nu$ may then be specified independently by surjectivity on units, and the internal shifts are determined by~\eqref{eq:etaint}. On the target the equivariant quasi-isomorphism
\[
 C_*^{\lf}\Big(\prod_i\buildings_{i,s},A_b\Big)[\nu-1]
 \xto{[\mathfrak t_s]_{\lf}\,\boxtimes-}
 C_*^{\lf}\Big(\mathfrak t_s\times\prod_i\buildings_{i,s},A_b\Big)
\]
removes the action by translations, by duality with integration of compactly supported cochains on $\mathfrak t_s$. The source join has free homology only in degree $(\nu-1)+\sum_i(n_i-1)=l$. By Lemma~\ref{lem:fixedtop}, the degree-zero relative map~$Y_s^\circ$ from the source join is determined on top cycles and top chambers, and it is equivariant for all the label translations just constructed. This proves~(1).

Let the generator $t_j$ of $D_0=\Z^{\nu-1}$ translate the label of~$V_{\le j}$ by $-1$, with the accompanying shifts~\eqref{eq:etaint}. We use the tensor product of the interval resolutions with $\partial e_j=(t_j-1)v_j$ and $\Delta e_j=v_j\otimes e_j+e_j\otimes t_jv_j$, and we precompose with the internal empty flags, which are equivariant and commute with the insertion of the steps~$V_{\le j}$. The internal inputs and the reduced target now have trivial $D_0$-action. Lifting $1$ to $[0]$ in the group algebra $A_b[A_{Q''}]$ of the labels at~$V_{\le j}$ represents the extension at~$V_{\le j}$ by $[-1]-[0]$ on $t_j$ and zero on the other generators. The product of these classes on the back face requires interval degree $\nu-1$, so only $\bigotimes_j(v_j\otimes e_j)$ contributes. At the identity vertex one may evaluate first on internal top cycles and then insert their empty flags. We rotate internal chains to type zero using the uniformizer~$\varpi$ with~$M_{*,s}(\varpi)=0$ as in Lemma~\ref{lem:shiftchamber} and apply Lemma~\ref{lem:blockdiff}.

Finally, we pull back along $T\to D_0$ with coordinates $-\wt\eta_j$, for integral lifts $\wt\eta_j$. At each step~$V_{\le j}$, this sign cancels that of $[-1]-[0]=-([0]-[-1])$. We thus obtain~\eqref{eq:centremark}, with the empty product equal to $1$ if $\nu=1$. This proves~(2).
\end{proof}

We apply the next lemma in two regimes. In the case~$\mathbf n=(1,\ldots,1)$, we take~$A=A_b$ and~$H^\circ=H_{\mathcal P}=(\OO'^\times)^{m-1}$. In the block calculation ($p\nmid n_i$ for all~$i$), we take~$A=k$, set~$\mathcal U=\OO'^\times\cap(1+\mathfrak p\OO_{\mathcal K})$, and let~$H^\circ\subset H_{\mathcal P}$ be the image of
\begin{equation}\label{eq:Hcirc}
 \mathcal U^{\nu-1}\times\prod_{i=1}^\nu\SL(\mathcal P_i)\longrightarrow H_{\mathcal P}\,,\qquad
 (y,g)\longmapsto\left((y_i^{n_\nu}g_i)_{i<\nu},\left(\prod_{i<\nu}y_i^{n_i}\right)^{-1}g_\nu\right)\,.
\end{equation}

\begin{lem}\label{lem:blockinsert}
In either the case~$\mathbf n=(1,\ldots,1)$ with~$(A,H^\circ)=(A_b,H_{\mathcal P})$ or the block regime~$(A,H^\circ)=(k,\im\eqref{eq:Hcirc})$ with~$p\nmid n_i$, let~$L_s^\circ$ be as in Lemma~\ref{lem:centremark}, let~$\mathscr S(\mathcal A_{F'}^\blkB)\xto{\iota_\varnothing}L^\circ=\mathscr S(\mathcal A_{F'}^\blkB)\otimes\bigotimes_{s\in S_0}L_s^\circ\xto{\iota^\circ}L^{\mathrm{rel}}$ insert empty flags and include subcomplexes, let~$Y_s^\circ$ be the relative map of Lemma~\ref{lem:centremark}~(1) at~$s\in S_0$, before insertion of the empty flag, and let~$W_{\mathcal P}$ at~$w_*$ sum over~$Z$ with multiplicity~$|\mathcal F_{\mathcal P}|$. On~$H^\circ$, in~$H^0(H^\circ,\RH_A(L^\circ,C_*^{\lf}(\buildings^\blkB,A)))$ with the product order of~\eqref{eq:input}, one has
\[
 (\iota^\circ)^* V_{\mathcal P}=
 W_{\mathcal P}\boxtimes\bigboxtimes_{s\in S_0}Y_s^\circ\,.
\]
Precomposition with~$\iota_\varnothing$ gives~$\mathrm{ins}\,V_{\mathcal P}=\iota_\varnothing^*(\iota^\circ)^*V_{\mathcal P}$ in~$H^0(H^\circ,\RH_A(\mathscr S(\mathcal A_{F'}^\blkB),C_*^{\lf}(\buildings^\blkB,A)))$.
\end{lem}
\begin{proof}
Because~$L^\circ$ has free homology concentrated in degree~$n=l(1+|S_0|)$ generated by products of placewise top cycles, replacing~$L^{\mathrm{rel}}$ by~$L^\circ$ on~$H^\circ$ in~\eqref{eq:eps} detects degree-$0$ classes on products of top cycles and top cells. Lemma~\ref{lem:centremark}~(1) supplies at~$s\in S_0$ the~$H^\circ$-equivariant relative maps~$Y_s^\circ$ on~$L_s^\circ$, determined by their values on top cycles and top chambers, and Lemma~\ref{lem:lineorientation} (for~$A_b$ on lines) or Lemma~\ref{lem:wordorientation} (for~$k$ on blocks) makes~$W_{\mathcal P}$ an~$H^\circ$-equivariant cycle at~$w_*$. Since~$z\in Z$ enters only at~$w_*$ via~\eqref{eq:carry}, summing over~$Z$ with multiplicity~$|\mathcal F_{\mathcal P}|$ factors onto~$W_{\mathcal P}$ and gives~$(\iota^\circ)^*V_{\mathcal P}$, and precomposition with~$\iota^\circ\iota_\varnothing$ gives~$\mathrm{ins} V_{\mathcal P}$.
\end{proof}

\subsection{Pushforward of a unit lattice}

Let~$U_0$ be a free abelian group of rank~$n_0$,~$H_0$ a free~$\Z_p$-module of rank~$m_0$ (both oriented),~$L_0,M_0$ finite abelian groups, and~$\omega:L_0\times U_0\to M_0\times H_0$,~$\omega(t,x)=(\iota(t)+a(x),g(x))$ with~$\iota$ injective (so~$\ker \omega$ injects into~$U_0$ and is torsion-free).

\begin{lem}\label{lem:abelian}
For~$0\le i\le n_0$,~$q=n_0-i$, and~$y\in H^i(U_0,A)$ inflated to~$L_0\times U_0$, the transpose~$J_\omega(y)$ (with arithmetic dimension~$n_0$) is inflated from~$H^{m_0-q}_{\mathrm{cts}}(H_0,A)$ (zero if~$q>m_0$) and equals~$(-1)^{(m_0-n_0)(n_0-i)}[M_0:\iota L_0]\,g_!(y)$, where we use the dual volume convention~$\langle z,y\cap[U_0]\rangle=\int_{U_0}z\smile y$ and its counterpart on~$H_0$, and define~$g_!$ by
\begin{equation}\label{eq:abelian}
 (g_!y)\cap[H_0]=
   (\bigwedge\nolimits_A^{n_0-i}g)(y\cap[U_0])\,.
\end{equation}
Here~$\bigwedge_A^{n_0-i}g$ is the exterior power over~$A$ of~$g\otimes A:U_0\otimes_\Z A\to H_0\otimes_{\Z_p}A$.
\end{lem}
\begin{proof}
We first take~$\omega=g$. For an open subgroup~$V\subset H_0$, we set~$D=H_0/V$, and for~$X=U_0,H_0$ we let~$\psi:X\to D$ be induced by~$g$ or the identity, respectively. We compute~$C_X=\RG(X,A^D)$ by the Koszul resolution for a basis of~$X$, over the completed group algebra for~$H_0$. Each term and its $A$-dual are finite sums of regular modules for the right action of~$D$, so~$\RG(D,C_X)$ and~$\RG(D,C_X^\vee)$ are computed by termwise invariants. The constant inclusion~$i_0$ and the dualized summation~$\Sigma^\vee$ identify these with~$\RG(X,A)$ and its dual.

In a Smith basis~$(x_j)$ for~$\ker\psi\subset X$ with subgroup generators~$x_j^{k_j}$, we orient~$\ker\psi$ by transfer from~$X$. Restriction on the top Koszul term multiplies by~$\prod_j(1+x_j+\cdots+x_j^{k_j-1})$. A point mass goes to the characteristic function of its orbit. Evaluation at the chosen point in Shapiro's isomorphism gives~$1$, which is the sum of the original point mass. Thus~$\Sigma$ induces the sum of the normalized component traces by~\eqref{eq:equivarianttop}. Using~$\Sigma(i_0(u)v)=u\Sigma(v)$ in~\eqref{eq:adjointidentity} and unshifting as in~\eqref{eq:adjointsign} gives
\[
 \int_{H_0}z\smile J_g(y)
 =(-1)^{(m_0-n_0)q}\int_{U_0}g^*z\smile y
 =(-1)^{(m_0-n_0)q}
   \langle z,(\bigwedge\nolimits_A^q g)(y\cap[U_0])\rangle
\]
for~$z\in\bigwedge^q H_0^\vee$. This identity determines~$J_g(y)$ by exterior duality, with zero target when~$q>m_0$.

For general~$\omega$, the image of~$(t,x)\mapsto(\iota(t)+a(x),x)$ in~$M_0\times U_0$ is the kernel of~$(t',x)\mapsto t'-a(x)\bmod\iota L_0$. The class~$y$ extends over this product by the second projection. Summing the sheets of this subgroup in~\eqref{eq:sheets} therefore multiplies the extended class by~$[M_0:\iota L_0]$. Applying Lemma~\ref{lem:adjfinite} to~$1\times g$ proves the formula.
\end{proof}

Set~$k_0=\nu-1$, and let~$\mathcal B_i$ be the arithmetic chain coefficient of~\eqref{eq:arithpd} for block~$i$ ($\mathcal B_i=A$ when~$n_i=1$).

\begin{lem}\label{lem:blockshift}
After inserting empty flags at~$S_0$, there is an equivariant quasi-isomorphism
\begin{equation}\label{eq:blockshift}
 \mathscr S(\mathcal A_{F'}^\blkB)\otimes B_{\buildings^\blkB}
       \cong A[-k_0|S_0|]\otimes\bigotimes_{i=1}^\nu\mathcal B_i\,.
\end{equation}
At any small product level with arithmetic kernel~$U\times\prod_i\Gamma_i$, where~$U\subset(\OO'^\times)^{k_0}$ is torsion-free of finite index, the exterior product of the~$U$-torus fundamental class and the~$\Gamma_i$-fundamental classes agrees up to an~$A^\times$-unit with the geometric fixed-component fundamental class. When all~$n_i=1$, this unit is independent of~$\mathcal P$.
\end{lem}
\begin{proof}
In Lemma~\ref{lem:subdiv},~$\mathscr S(\mathbb S(\mathfrak t_{w_*}))\simeq A[k_0]$, and compactly supported integration on each of the~$1+|S_0|$ factors~$\mathfrak t_s$ contributes~$A[-k_0]$ invariantly under block basis translations. Intersecting apartment subdivisions and filtering by cell dimension yields~\eqref{eq:blockshift} of total shift~$k_0-(1+|S_0|)k_0=-k_0|S_0|$. Since~$\rank U=k_0(r'+|S_0|)$ satisfies~$k_0(r'+|S_0|)-k_0|S_0|+\sum_i r'(n_i^2-1)=c$, finite cellular K\"unneth duality shows that both the product class and the geometric class of~\eqref{eq:arithpd} generate~$H^{-c}\cong A$, differing by a unit preserved across sheets. When all $n_i=1$, we use the ordered rational eigenlines of Lemma~\ref{lem:lineorientation} to identify the actions of the same group $(\OO'^\times)^{m-1}$ for all $\mathcal P$, and we pass to a common torsion-free subgroup $U$ of finite index. Changing line bases translates the logarithmic and affine coordinates, fixes the order on the sphere, and acts complex-linearly on the normal directions. Thus both integration on the factors~$\mathfrak t_s$ and the geometric fundamental class correspond. The ratio is independent of $\mathcal P$, since transfer to a common deeper level carries both fundamental classes to their respective lifts.
\end{proof}

\begin{prop}\label{prop:alllines}
With~$\Pi_{\mathcal K}^*$ from~\eqref{eq:J} and~$1\le b\le\min(a',Q')$, the class~$v_{(1,\ldots,1)}$ of Theorem~\ref{thm:sum} on~$\blkT_m$ satisfies~\eqref{eq:alllines}:
\[
 v_{(1,\ldots,1)}\unit
 \left(\bigwedge\nolimits^{r'}\Pi_{\mathcal K}^*\right)^{\boxtimes(m-1)}
      \quad\text{in } H^{r'(m-1)}(\blkT_m,A_b)\,.
\]
\end{prop}
\begin{proof}
For~$n_i=1$, we have~$H_{\mathcal P}=(\OO'^\times)^{m-1}$. Combining Lemma~\ref{lem:blockinsert} over~$A_b$, the unit scalar~\eqref{eq:unitsum} at~$w_*$, and unitriangular conversion from partial sums of~$M_{*,s}$ in Lemma~\ref{lem:centremark} to single-coordinate alternating products across~$s\in S_0$ cancels the shift~$-(m-1)|S_0|$ in~\eqref{eq:blockshift}. Set~$U_*=(\OO'^\times/\mu(F'))\otimes\Z_p$, and let~$g_*:U_*\to\mathscr C_{\mathcal K}$ be the localization ($\mu(F')\{p\}\xto{\sim}\mu$). Then Lemma~\ref{lem:abelian} produces in each coordinate a class~$\theta'\in H^{r'}_{\mathrm{cts}}(\OO_{\mathcal K}^\times,A_b)$ satisfying up to a unit
\begin{equation}\label{eq:contract}
 \theta'\cap[\mathscr C_{\mathcal K}]=
 (\bigwedge\nolimits^{r'}g_*)\left(
       \left(\smile_{s\in S_0} M_{*,s}\right)\cap [U_*]\right)\,.
\end{equation}
The splitting of~\eqref{eq:auxvals} over~$\Z_p$ identifies~$U_*/p^b=\ker(M_{*,w_*}:E^\sharp/p^b\to A_b)$. On this kernel,~\eqref{eq:auxbasis} restricts to~$(\alpha_{C_*},M_{*,S_0})$, where~$M_{*,S_0}$ is split surjective onto~$A_b^{S_0}$ with free rank-$r'$ kernel~$K_{*,j}\bmod p^b$ for every weight~$j$ under consideration, since~$b\le\min(a',Q')$ and the mark rows agree up to placewise units in Kummer coordinates. Hence capping~$[U_*]$ with~$\smile_{s\in S_0}M_{*,s}$ leaves a unit multiple of the top wedge of~$K_{*,j}\bmod p^b$. Since~$g_*$ maps~$K_{*,j}\bmod p^b$ isomorphically onto~$J_b(\mathcal K)/P_b$ by~\eqref{eq:twoL}--\eqref{eq:J} with quotient coordinates~$\Pi_{\mathcal K}^*$, the dual volume pairing gives~$\theta'\unit\theta$ uniformly across~$\mathcal P$, and~\eqref{eq:vblocks} yields~\eqref{eq:alllines}.
\end{proof}

%% file: lichtenbaum/sections/center.tex
\subsection{Changing a projective block lattice}\label{sec:change}

We now treat blocks of rank~$n\ge1$ prime to an odd prime~$p$ over~$k$, used for the final block of~\eqref{eq:residual} and the two blocks of Theorem~\ref{thm:first}. Given a rank-$n$ projective~$\OO'$-lattice~$\mathcal P$, fix an~$\OO_{\mathcal K}$-basis at~$\mathfrak p$, a Sylow~$p$-subgroup~$\mathcal R\subset\SL(\mathcal P/u'\mathcal P)$, and a nonzero vector of~$\det_{\OO'}\mathcal P\otimes_{\OO'}F'_s$ at each~$s\in S_0$ (these places are inverted in~$\OO'$), and set~$\Lambda(\mathcal P,\mathcal R)=\{g\in\SL(\mathcal P):\bar g_{u'}\in\mathcal R\}$. We push forward to~$G_n^1=\SL_n(\OO_{\mathcal K})$ (oriented as in Section~\ref{sec:orientations}) the class~$\mathcal Y_{f_*}$ at~$w_*$, with the frames of~\eqref{eq:ideals}, paired with the classes~$\mathcal Y_{M_{*,s}}$ at~$s\in S_0$.

\begin{lem}\label{lem:change}
For~$p$ odd and~$p\nmid n$, the class on~$G_n^1$ obtained by Definition~\ref{def:jstar} from~$\Lambda(\mathcal P,\mathcal R)$ equals~$\mathfrak j_{\mathcal K,n}$ (taken to be~$1$ when~$n=1$), independently of~$\mathcal P$,~$\mathcal R$, and the local basis at~$\mathfrak p$.
\end{lem}
\begin{proof}
The case~$n=1$ is trivial. We assume~$n\ge2$, and we let~$(\mathcal P',\mathcal R')$ be a second choice with~$\det\mathcal P=\mathfrak i_{\mathbf c_{\mathcal P}}e$ and~$\det\mathcal P'=\mathfrak i_{\mathbf c_{\mathcal P'}}e'$. We first choose by weak approximation a rational isomorphism~$\gamma_0$ satisfying:~(i)~$\gamma_0$ conjugates~$\mathcal R$ to~$\mathcal R'$ at~$u'$ and is~$\equiv 1\pmod{\mathfrak p}$ in the given~$\mathfrak p$-bases; and~(ii)~$(\det\gamma_0)e=\lambda_0 e'$ with~$f_*(\lambda_0)=0$ at~$w_*$, and~$\det\gamma_0$ is a principal unit with respect to the vectors of~$\det_{\OO'}\mathcal P\otimes_{\OO'}F'_s$ and~$\det_{\OO'}\mathcal P'\otimes_{\OO'}F'_s$ fixed at~$s\in S_0$. Let~$\mathfrak a$ be the fractional~$\OO_{F'}$-ideal extending to~$\det(\gamma_0\mathcal P)(\det\mathcal P')^{-1}$ over~$\OO'$ and trivial on~$S_*$ (and at~$\mathfrak p,u'$ by~(i)). We choose a prime~$\mathfrak l\notin S_*\cup\{\mathfrak p,u'\}$ in the ray class of~$\mathfrak a$ modulo a deep modulus~$\mathfrak m$ on~$S_*\cup\{\mathfrak p,u'\}$ so that~$\mathfrak l=(a)\mathfrak a$ with~$a\equiv1\pmod{\mathfrak m}$. Let $\gamma_1$ be the rational map obtained from $\gamma_0$ by multiplying one column by $a$ in rational bases, so that $\gamma_1$ has determinant $a\det\gamma_0$. At the prescribed places the modulus is deep enough to preserve (i) and (ii), and the new determinant ideal over $\OO'$ is $(a)\mathfrak a=\mathfrak l$. We choose local maps that have this determinant, are lattice isomorphisms away from $\mathfrak l$, and have one uniformizer and $n-1$ unit elementary divisors there. We include in the finite set of places the prescribed places, $\mathfrak l$, and all places~$\mathfrak q$ where the rational bases fail to be integral lattice bases or $\gamma_1$ fails to induce an $\OO'_{\mathfrak q}$-linear isomorphism $\mathcal P_{\mathfrak q}\to\mathcal P'_{\mathfrak q}$. The local corrections lie in $\SL_n$. We factor them into elementary matrices, padding by identities at the other places, and approximate their entries simultaneously by elements integral outside this set using the Chinese remainder theorem on fractional ideals. The required conditions are open on the determinant fiber, and the corrections are integral with integral inverses elsewhere. This construction gives $\gamma$ satisfying (i) and (ii), with $\gamma\mathcal P\subset\mathcal P'$ of colength one at $\mathfrak l$ and equal lattices elsewhere over $\OO'$.

Because~$(\det\gamma)e=\lambda e'$ gives~$\mathfrak l=(\lambda)\mathfrak i_{\mathbf c_{\mathcal P}}\mathfrak i_{\mathbf c_{\mathcal P'}}^{-1}$ over~$\OO'$ with~$f_*(\lambda)=0$, any rational subspace~$W$ has~$[\mathcal P'\cap\gamma W:\gamma(\mathcal P\cap W)]=\mathfrak l^\delta$ ($\delta\in\{0,1\}$), and Lemma~\ref{lem:frameincrement} shows that for every~$\mathbf c_W\in D'$, every generator of~$\mathfrak l^\delta \mathfrak i_{\mathbf c_W}\mathfrak i_{\mathbf c_W+\delta[\mathfrak l]}^{-1}$ has~$f_*$-mark~$0$. Hence~$\gamma$ preserves all rational step frames at~$w_*$ and principal-unit volume marks at~$S_0$, and it transports the classes~$\mathcal Y_M$ of Proposition~\ref{prop:chamber} by Lemma~\ref{lem:shiftchamber}. Set~$\Lambda_0=\gamma\Lambda(\mathcal P,\mathcal R)\gamma^{-1}\cap\Lambda(\mathcal P',\mathcal R')$. Our construction gives~$(\gamma\mathcal P)_{\mathfrak q}=\mathcal P'_{\mathfrak q}$ for~$\mathfrak q\ne\mathfrak l$ and~$\mathcal P'_{\mathfrak l}/(\gamma\mathcal P)_{\mathfrak l}\cong \OO'_{\mathfrak l}/\mathfrak l \OO'_{\mathfrak l}$, and condition~(i) identifies~$\mathcal R$ with~$\mathcal R'$ at~$u'$. Therefore Lemma~\ref{lem:colengthindex} with~$i=n$ and~$\Sigma=\{\mathfrak l\}$ gives~$[\gamma\Lambda(\mathcal P,\mathcal R)\gamma^{-1}:\Lambda_0]=[\Lambda(\mathcal P',\mathcal R'):\Lambda_0]=1+N\mathfrak l+\cdots+(N\mathfrak l)^{n-1}\equiv n\not\equiv0\pmod p$ ($\mu_p\subset F'$). Dividing~$\gamma_{\mathfrak p}$ by the principal-unit~$n$-th root of~$\det\gamma_{\mathfrak p}$ ($p\nmid n$) makes~$\mathfrak p$-conjugation inner in~$G_n^1$, and~$\GL_n(\C)$ is connected at infinity, so~\eqref{eq:sheets} multiplies both classes by~$n\in k^\times$. Hence the class does not depend on the choices. Finally, we restrict from~$G_\mu$ to~$G_n^1$ the class of Definition~\ref{def:jstar} attached to the standard lattice~$(\OO')^n$. Since~$\det\Lambda=\mu$, the double coset space~$G_n^1\backslash G_\mu/\rho_{\mathfrak p}(\Lambda)$ is a single point, with stabilizer~$\Lambda((\OO')^n,P_*^1)$, and this restriction yields~$\mathfrak j_{\mathcal K,n}$.
\end{proof}

\subsection{The class~$v_{\mathbf n}$ for two partitions}\label{sec:center}

For odd~$p$,~$1<e_0\mid p-1$, and~$0<m_1<e_0$, consider the partitions~$(m_1,e_0-m_1)$ and~$(1^{m_0},m_1)$ with~$m_0>0$ divisible by~$e_0$ (all block sizes prime to~$p$), set~$L_{\mathcal K}=\OO_{\mathcal K}^\times$, and define
\begin{equation}\label{eq:splitphi}
 \begin{split}
 \psi:L_{\mathcal K}^{\nu-1}\times\prod_{i=1}^\nu G_{n_i}^1&\longrightarrow \blkM\,,\\
 (y,g)&\longmapsto
   \left((y_i^{n_\nu}g_i)_{i<\nu},
               \left(\prod_{i<\nu}y_i^{n_i}\right)^{-1}g_\nu\right)\,.
 \end{split}
\end{equation}

By Proposition~\ref{prop:alllines}, we can write~$v_{(1^q)}=\xi_q\theta^{\boxtimes}_q$ ($\xi_q\in k^\times$,~$\xi_1=1$).

\begin{prop}\label{prop:beta}
For~$p$ odd,~$1<e_0\mid p-1$,~$0<m_1<e_0$, and~$\mathbf n=(m_1,e_0-m_1)$ or~$\mathbf n=(1^{m_0},m_1)$ ($e_0\mid m_0>0$), the pullback along~\eqref{eq:splitphi} over~$k$ satisfies
\begin{equation}\label{eq:centralfactor}
 \psi^*v_{\mathbf n}\unit
   \theta^{\boxtimes(\nu-1)}
                 \boxtimes\bigboxtimes_{i=1}^\nu\mathfrak j_{\mathcal K,n_i}\,.
\end{equation}
\end{prop}
\begin{proof}
Set~$L_{\mathcal K}^1=1+\mathfrak p\OO_{\mathcal K}$,~$\blkM^1=\{g\in\blkM:\det g_i\in L_{\mathcal K}^1\text{ for all }i\}$ (of index prime to~$p$ in~$\blkM$), and~$D_i=n_i n_\nu\in\Z_p^\times$ ($i<\nu$). Then~$y_i\mapsto y_i^{D_i}$ is invertible on~$L_{\mathcal K}^1$, so~\eqref{eq:splitphi} restricts to an isomorphism~$\psi:(L_{\mathcal K}^1)^{\nu-1}\times\prod_i G_{n_i}^1\xto{\sim}\blkM^1$. Restricting each~$\mathcal P$-summand of~\eqref{eq:vblocks} to~$\blkM^1$ decomposes sheets over~$\blkM^1\backslash\blkM/\omega_{\mathcal P}(H_{\mathcal P})$ with arithmetic stabilizer~$H_{\mathrm{pr}}=\omega_{\mathcal P}^{-1}(\blkM^1)$. Here~$\mathcal U=\OO'^\times\cap L_{\mathcal K}^1$ has rank~$r'+|S_0|$ and torsion~$\mu$, on which~$D_i$-th powers are bijective, and the subgroup~$H^\circ=\im\eqref{eq:Hcirc}$ of~$H_{\mathrm{pr}}$ has prime-to-$p$ index~$[H_{\mathrm{pr}}:H^\circ]=\prod_{i<\nu}D_i^{r'+|S_0|}\in k^\times$. We apply Lemmas~\ref{lem:blockinsert},~\ref{lem:centremark}, and~\ref{lem:blockshift} on~$H^\circ$ over~$k$. At a sufficiently small product level the arithmetic kernel is~$U\times\prod_i\Gamma_i$ as in Lemma~\ref{lem:blockshift}. For the unit factor we use the translation action of~$U$ on~$U\otimes_\Z\R$, and for each block we use the Borel--Serre space and buildings of Lemma~\ref{lem:arithpd}. On the product, every finite-index subgroup of the arithmetic kernel has finitely many cell orbits, and its cell stabilizers act freely with compact quotient on the product of the Euclidean and Borel--Serre factors. Thus the cellular proof of Lemma~\ref{lem:arithpd} gives cap duality with the transferred product fundamental class, whether or not the subgroup splits as a product. The shift in~\eqref{eq:blockshift} changes the duality degree by~$-k_0|S_0|$. We apply Lemma~\ref{lem:adjproduct}~\eqref{eq:boxtimes} to the product in~\eqref{eq:Hcirc}. For each block we pass to the inverse image of a Sylow~$p$-subgroup modulo~$u'$ and apply Lemma~\ref{lem:change}. The representatives of the double cosets above lie in~$\prod_i\GL_{n_i}(\OO_{\mathcal K})$, and conjugation by them need not be inner in~$\prod_iG^1_{n_i}$. On each block, this conjugation is a change of the local basis at~$\mathfrak p$, so the independence of the local basis in Lemma~\ref{lem:change} gives~$\mathfrak j_{\mathcal K,n_i}$ for every representative. On the factor~$(L_{\mathcal K}^1)^{\nu-1}$, which~$\psi$ sends to block scalars, the conjugation is trivial. Together these give
\begin{equation}\label{eq:unknownbeta}
 \psi^*v_{\mathbf n}=\beta\boxtimes\bigboxtimes_{i=1}^\nu\mathfrak j_{\mathcal K,n_i}
\end{equation}
for some~$\beta\in H^{r'(\nu-1)}_{\mathrm{cts}}(L_{\mathcal K}^{\nu-1},k)$ (extended from~$(L_{\mathcal K}^1)^{\nu-1}$ via Teichm\"uller projection~$x\mapsto x/[\bar x]$, since~$[L_{\mathcal K}:L_{\mathcal K}^1]$ is prime to~$p$). The units arising from the prime-to-$p$ indices are absorbed into~$\beta$.

Let~$\psi_{\blkT}$ be the map~\eqref{eq:splitphi} on the internal tori~$\blkT_{n_i}$, and set~$\blkD=1$ in~\eqref{eq:integral}. Integrating~\eqref{eq:unknownbeta} over~$\prod_i\blkN_i$, where~$\blkN_i\subset G_{n_i}^1$ is the upper unitriangular subgroup ($\psi$ acting as~$\id$ on~$\prod_i\blkN_i$) and comparing via Lemma~\ref{lem:instages}~\eqref{eq:iterate}, we obtain
\begin{equation}\label{eq:readbeta}
 \xi_m\,\psi_{\blkT}^*\theta^{\boxtimes}_m
  =\pm\Big(\prod_{i=1}^\nu \xi_{n_i}\Big)
     \beta\boxtimes\bigboxtimes_{i=1}^\nu\theta^{\boxtimes}_{n_i}\,.
\end{equation}
Replacing the last row of each of the first~$\nu-1$ blocks in every defining character of~$\theta$ by the block row sum extracts~$D_i$ times the central row and leaves the internal identity matrix. Hence~$\psi_{\blkT}^*\theta^{\boxtimes}_m=\pm(\prod_{i<\nu}D_i)^{r'}\theta^{\boxtimes(\nu-1)}\boxtimes\bigboxtimes_i\theta^{\boxtimes}_{n_i}$. Pulling~\eqref{eq:readbeta} back along~$\id_{L_{\mathcal K}^{\nu-1}}$ and~$\Z_p^{r'}$-embeddings into~$L_{\mathcal K}^1$ dual mod~$p$ to~$\Pi_{\mathcal K}^*$ in the first~$n_i-1$ diagonal entries of each block~$i$ integrates every~$\theta^{\boxtimes}_{n_i}$ to~$1$ and yields~$\beta\unit\theta^{\boxtimes(\nu-1)}$.
\end{proof}

%% file: lichtenbaum/sections/tests.tex
\section{Local comparison via determinants of valuations}\label{sec:tests}

Having constructed~$\mathfrak j_{\mathcal K,m}$ and computed the part of highest~$\blkD$-degree of its transfer, we now compare~$\mathfrak j_{\mathcal K,m}$ with a product of local Chern classes on~$G^1=\SL_m(\OO_{\mathcal K})$. We use two arithmetic evaluation functionals whose values on Chern products are linked by exchanging the rows~$T_{j,s}$ for the rows~$F_{j,s}$ at the places~$s\in C_*$, where~$T_{j,s}$ and~$F_{j,s}$ are the classes~$T_j$ and~$F_j^M$ of~\eqref{eq:kills} at~$s$ with~$M=M_{*,s}$.

\subsection{The two evaluation functionals}\label{sec:measurements}

\begin{defn}[The two evaluations]\label{def:evaluations}
Retaining~$\mathcal K,F',S_*,C_*,S',w_*,u',w'$ from Section~\ref{sec:planes} (with residue characteristic at~$u'$ exceeding~$m[F':\Q]+1$) and coefficients~$A_{Q'}$, let a superscript~$u'$ denote the kernel of reduction at~$u'$, and set
\begin{equation*}
 \Gamma_*=\SL_m(\OO')^{u'}\,,\qquad
 \Gamma_0=\SL_m(\OO_0)^{u'}\,,\qquad \OO_0=\OO_{F',S'\cup\{w'\}}\,.
\end{equation*}
We define two functionals as follows. For any~$x\in H^{d'}_{\mathrm{cts}}(G^1,A_{Q'})$, we pull~$x$ back at~$\mathfrak p$ (placed first in unshifted cup products) and pair it on the single-orbit relative fundamental class of Section~\ref{sec:cycles}:
\begin{itemize}
 \item $T_*(x)$ on~$\Gamma_*$ against~$Y_*$ of~\eqref{eq:input} (framed rational flag at~$w_*$, the classes~$Y_{M_{*,s},s}$ at~$s\in S_0=S_*\sm\{w_*\}$);
 \item $R_0(x)$ on~$\Gamma_0$ against the pairing~\eqref{eq:pairsector} on rational flags at~$w'$ ($v_p(Nw'-1)=a'$) and the classes~$Y_{M_{*,s},s}$ at~$s\in S'$.
\end{itemize}
\end{defn}

\begin{notation}[Exterior algebra and Chern maps]\label{not:exterior}
We form the graded exterior algebra
\begin{equation}\label{eq:EK}
 \mathcal E_{\mathcal K}=\bigwedge\nolimits_{\Z_p}\left(\bigoplus_{j=2}^m
                      X_{\mathcal K,j}^\vee[-(2j-1)]\right)\,,\qquad E=\mathcal E_{\mathcal K}^{d'}\,,
\end{equation}
of top degree~$2d'$ ($\rank_{\Z_p}X_{\mathcal K,j}=2r'$), fix a top generator~$\Omega\in\mathcal E_{\mathcal K}^{2d'}$, and define
\begin{equation}\label{eq:Wm}
 \mathcal Z\mathcal Z'=\langle \mathcal Z,\mathcal Z'\rangle\Omega\,,\qquad
 \Pi^{\wedge}_m=\prod_{j=2}^m\bigwedge\nolimits^{r'}\Pi_{\mathcal K,j}\in E\,.
\end{equation}
We fix once and for all~$\Theta_j(\mathcal K)$-lifts as in~\eqref{eq:localext} of a homogeneous basis extending the rows of~$\Pi_{\mathcal K,j}$. Mapping ordered basis monomials to continuous integral Chern products on~$G_\mu$ restricted to~$G^1$ defines a~$\Z_p$-linear map~$\wt\ord_{\mathcal K}:\mathcal E_{\mathcal K}\to H^*_{\mathrm{cts}}(G^1,\Z_p)$ whose projection~$\ord_{\mathcal K}$ modulo torsion is a lift-independent algebra homomorphism. Below, we abbreviate~$T_*(\wt\ord_{\mathcal K} \mathcal Z)=T_*(\mathrm{red}_{Q'}(\wt\ord_{\mathcal K} \mathcal Z))$ and~$R_0(\wt\ord_{\mathcal K} \mathcal Z)=R_0(\mathrm{red}_{Q'}(\wt\ord_{\mathcal K} \mathcal Z))$, where~$\mathrm{red}_{Q'}$ is reduction of coefficients modulo~$p^{Q'}$.
\end{notation}

\begin{notation}[Auxiliary Euler factors]\label{not:auxfactors}
We order the rows~$T_{j,s}$ ($s\in C_*$,~$2\le j\le m$) first by~$s\in C_*$ and then by~$j$, with~$r'$ rows per weight. Let~$u_{Q'}$ be the scalar~\eqref{eq:fieldtrace} of~$P_{S_*,Q'}$ evaluated on these rows against~$Y_{M_{*,s},s}$ at all~$s\in S_*$; by Lemma~\ref{lem:markedcut}, it agrees with evaluation on~$\Gamma_*$ against~$Y_*$. We set
\begin{equation}\label{eq:AK}
 \begin{split}
  \expo_{\mathcal K}&=\sum_{i=1}^l(a'+v_p(i))\,,\qquad
                  e_{w'}=\prod_{i=1}^l(1-(Nw')^i)\,,\\
  \phi'&=v_p\Phi_m(Nw')\,.
 \end{split}
\end{equation}
\end{notation}

\begin{prop}\label{prop:tests}
Assume~$Q'>\max(v_p(m!),\phi')$. Then~$u_{Q'}\in A_{Q'}^\times$, and there exist units~$b_*,b_0\in A_{Q'}^\times$ (with~$b_*$ independent of~$\mathcal Z$) such that
\begin{align}
 T_*(\wt\ord_{\mathcal K} \mathcal Z)&\equiv b_*\langle \mathcal Z,\Pi^{\wedge}_m\rangle\pmod{p^{Q'-v_p(m!)}}
 &&(\mathcal Z\in E)\,,\label{eq:test1}\\
 R_0(\wt\ord_{\mathcal K} \Pi^{\wedge}_m)&\equiv b_0 e_{w'}\pmod{p^{Q'-\phi'}}\,,\label{eq:test2}\\
 R_0(\mathfrak j_{\mathcal K,m})&\in A_{Q'}^\times\,.\label{eq:test3}
\end{align}
\end{prop}

Two mod-$p$ fixed-point calculations supply the unit assertions: for~$u_{Q'}$ we sum relative chambers against the fixed rows~$T_{j,s}$, and for~$R_0(\mathfrak j_{\mathcal K,m})$ we sum the local classes against a fixed chamber, isolating a nonzero unit determinant in both cases. In the \hyperlink{pf:tests}{proof of the proposition}, we return to precision~$p^{Q'}$: alternation on~$K_{*,j}$ yields~\eqref{eq:test1}, and telescoping exchanges of the rows~$T_{j,s}$ for the rows~$F_{j,s}$ across~$C_*$ followed by the Euler factor~$e_{w'}$ yields~\eqref{eq:test2}.

\subsection{The diagonal calculation modulo \texorpdfstring{$p$}{p}}

Reducing coefficients to~$k$ while retaining frames of height~$Q''$, we set~$U=(\OO^\times)^{u'}$ and~$\Gamma=\SL_m(\OO)^{u'}$ for~$\OO\in\{\OO',\OO_0\}$, let~$\blkB=(\mu_p)^m$ act diagonally on~$\Lambda_\blkB=\Gamma\rtimes\blkB$, and set~$f_{\OO}=[k_{u'}^\times:\im(\OO^\times)]$ and~$n_{\OO}=|\Cl(\OO)|^l f_{\OO}^l$.

\begin{lem}\label{lem:testframes}
For~$\OO\in\{\OO',\OO_0\}$,~$p\nmid n_{\OO}$,~$U\otimes\Z_p\xto{\sim}(\OO^\times/\mu(F'))\otimes\Z_p$, and the~$\blkB$-fixed components group into~$n_{\OO}$ choices of ideal classes of the eigenlines and trivializations modulo~$u'$, over each of which the component groupoid is~$(\blkB\times U^l)\ltimes Z$ (with~$Z$ from~\eqref{eq:fixedcoset} for lines and~$\blkB$ acting trivially on~$Z$). Over each of these choices, the~$\mathfrak p$-modifications~$u_z^{-1}\OO_{\mathcal K}^m$ ($z\in Z$) admit determinant-compatible trivializations~$c_z$ lifting the chosen trivialization modulo~$u'$, and the arrows of the component groupoid are the intertwiners
\begin{equation}\label{eq:framearrow}
 c_{z'}\delta g c_z^{-1}\,,
 \qquad \delta\in \blkB\,,\qquad g\in U^l\,,\quad
 g_m=(\textstyle\prod_{i=1}^l g_i)^{-1}\,.
\end{equation}
\end{lem}
\begin{proof}
All valuation, mark, and~$G_\mu$-inputs extend to~$\Lambda_\blkB$ with~$\Hom_{k[\blkB]}(k,k)=k$ computing the scalar trace in Theorem~\ref{thm:fixed}. A lift of~$\blkB$ acts on~$\OO^m$ by matrices reducing to the prescribed diagonal matrices at~$u'$. Character idempotents are integral away from~$p$, so their ranks are read at~$u'$, where the coordinate characters are distinct, each of multiplicity one. Hence we obtain the ordered eigenlines, and any intertwiner of trivializations modulo~$u'$ is diagonal. The product of the graded determinant ideals is trivial, so the first~$l$ ideal classes determine the last. The diagonal determinant-one trivializations modulo~$u'$, taken up to~$(\im \OO^\times)^l$, number
\begin{equation}\label{eq:framecount}
 [k_{u'}^\times:\im(\OO^\times)]^l=f_{\OO}^l\,.
\end{equation}
Because~$\mu\into k_{u'}^\times$ exhausts~$k_{u'}^\times\{p\}$ of order~$p^{a'}$ by~\eqref{eq:auxwu},~$p\nmid f_{\OO}$ and~$p\nmid[\OO^\times:\mu(F')U]$. Hence~$U\otimes\Z_p\xto{\sim}(\OO^\times/\mu(F'))\otimes\Z_p$, and~$n_{\OO}\in k^\times$ by~\eqref{eq:classaux} and Corollary~\ref{cor:auxclose}. Over each of the~$n_{\OO}$ choices,~$\mathfrak p$-modifications~$u_z^{-1}\OO_{\mathcal K}^m$ ($z\in Z$) admit determinant-compatible trivializations~$c_z$ lifting the chosen trivialization modulo~$u'$ by Lemma~\ref{lem:simred}. An intertwiner in the eigenline coordinates is diagonal, and after division by its prescribed~$\delta$, it preserves the graded ideals and reduces to~$1$ at~$u'$. Thus the intertwiners are~\eqref{eq:framearrow}, identifying the component groupoid with~$(\blkB\times U^l)\ltimes Z$.
\end{proof}

Let~$x_i\in H^2(\blkB,k)$ be the first Chern class of the~$i$-th diagonal character via~$\chi$ of~\eqref{eq:eulerd}.

\begin{lem}\label{lem:jacobian}
On~$(\blkB\times U^l)\ltimes Z$ over~$\OO'$, the ordered cup product of the rows~$T_{j,s}$ ($s\in C_*$,~$2\le j\le m$) is pulled back from~$\blkB\times U^l$ and equals a~$k^\times$-multiple of the~$\blkB$-inflated normal Euler class times~$\prod_{s\in C_*}\bigwedge_{i=1}^l\alpha_s(g_i)$; for both~$\OO'$ and~$\OO_0$, the normal Euler class is inflated from~$\blkB$.
\end{lem}
\begin{proof}
The matrix~$\delta g$ has determinant~$\det\delta\in\mu_p$ and need not lie in~$\SL_m$. On~$\Lambda_\blkB$, we therefore form the rows of Notation~\ref{not:chrows} by the same construction for the standard~$\GL_m$-representation~$(\gamma,\delta)\mapsto\gamma\delta$. They restrict to the original rows on~$\Gamma$, and the determinant lies in~$\mu_p$, which every valuation and mark used here kills. Conjugation by~$c_z$ in~\eqref{eq:framearrow} identifies the representation at~$s\in C_*$ with the pullback of~$\delta g$. We write~$\delta_i=\zeta_p^{\upsilon_i}$ with~$0\le\upsilon_i<p$ and~$\zeta_p=\zeta^{p^{a'-1}}$, choose~$\zeta_{p^2}$ with~$\zeta_{p^2}^p=\zeta_p$, and lift~$\delta_i$ to~$\zeta_{p^2}^{\upsilon_i}$. On the free abelian group~$U$, we choose~$p$-th roots on a basis and extend them multiplicatively. With the Tate coordinate~$\mu_p\cong k$ given by~$\zeta_p\mapsto1$ and the bidegrees of the proof of~\eqref{eq:chernmove}, the pure group term~$(\upsilon,\upsilon')\mapsto(\upsilon+\upsilon'-[\upsilon+\upsilon']_p)/p\bmod p$ (where~$[\,\cdot\,]_p$ denotes the residue in~$\{0,\ldots,p-1\}$ modulo~$p$) in the Kummer boundary represents~$x_i$, and the valuation of the mixed term is~$\alpha_s(g_i)$, since roots of unity have zero valuation. We expand the Whitney product with all~$m$ variables independent, since the characters of~$\delta$ satisfy no product-one condition. Up to the slant sign~$\epsilon_{j,s}$, the terms with one mixed factor give~$\sum_{i=1}^m(\partial_i e_j)(x)\alpha_s(g_i)$, where~$e_j$ is the~$j$-th elementary symmetric polynomial in~$x_1,\ldots,x_m$ as in Section~\ref{sec:ordinary}. Since~$\prod_i g_i=1$, we have~$\alpha_s(g_m)=-\sum_{i<m}\alpha_s(g_i)$. Thus
\begin{equation}\label{eq:jacobian}
 T_{j,s}=\epsilon_{j,s}\sum_{i=1}^l
           (\partial_i-\partial_m)e_j(x)\,\alpha_s(g_i)\,.
\end{equation}
Subtracting column~$m$ of~$(\partial_i e_j)$ ($1\le j\le m$) from columns~$1,\ldots,l$ turns row~$1$ into~$(0,\ldots,0,1)$ and shows that~$\det\big((\partial_i-\partial_m)e_j\big)_{2\le j\le m}=(-1)^l\prod_{i<i'}(x_i-x_{i'})$. Since~$\alpha_s(g_i)$ factors through the free group~$U$ ($\alpha_s(g_i)^2=0$), multiplying across~$s\in C_*$ and~$j$ gives
\begin{equation}\label{eq:valproduct}
 \epsilon_{\mathrm{val}}\,\prod_{i<i'}(x_i-x_{i'})^{r'}
            \prod_{s\in C_*}\ \bigwedge_{i=1}^l\alpha_s(g_i)\,,
 \qquad \epsilon_{\mathrm{val}}=(-1)^{lr'}\prod_{s,j}\epsilon_{j,s}\,,
\end{equation}
whose polynomial factor equals~$\epsilon_{\mathrm{val}}\kappa_\infty^{-1}$ ($\kappa_\infty=\prod_\sigma k_\sigma^{\binom{m}{2}}$, with~$k_\sigma$ as in~\eqref{eq:eulerd}) times~$\upperEuler|_\blkB$. On~$\blkB\times U^l$, every~$U^l$-character phase in Proposition~\ref{prop:support} lifts to~$\R$ with~$c_1=0$. Hence the full normal Euler class is inflated from~$\blkB$.
\end{proof}

\subsection{The degree contributing to the two traces}

\begin{notation}[Groups for the two evaluations]\label{not:testgroups}
Set~$h=d'-r'l$,~$L=\blkB\times U^l$,~$e_\blkB=\upperEuler|_\blkB\in H^h(\blkB,k)$, and~$t_0=|S_0|$ for~$u_{Q'}$ or~$t_0=|S'|$ for~$R_0(\mathfrak j_{\mathcal K,m})$. We retain the rational flag at~$w_*$ or~$w'$ and full framed flags at the~$t_0$ remaining primes in~$Y_{\mathrm{fl}}$, with fixed-building chain inclusion~$j_{\fix}$ and insertion~$\mathrm{ins}$ of the empty flags, and we take a class~$x$ of degree~$d'$ in the role of~$a$ in Theorem~\ref{thm:fixed}.
\end{notation}

\begin{lem}\label{lem:testdegree}
Let~$\locclass_1=\locclass^{\ell_1}$ be a power of degree~$a_0$ clearing~$j_{\fix}^{-1}$. Then the chamber factor in~$\sum_{z\in Z}$ before insertion of the empty flags has~$\blkB$-degree~$\le a_0$. Whenever the factor~$x$ after the projection formula has~$\blkB$-degree~$\le h$, only the~$(a_0,h)$-bidegree parts contribute, with an orientation sign~$\epsilon_{\OO}$ common to all~$n_{\OO}$ choices of ideal classes and trivializations modulo~$u'$.
\end{lem}
\begin{proof}
Applying Lemma~\ref{lem:fixedtop} for~$n_i=1$ places the Hom complex before insertion of the empty flags in~$\mathrm D^{\ge0}$ detected on degree-$l(1+t_0)$ top cycles and fixed top chambers. The locally finite chain assertion of Corollary~\ref{cor:cellnerve} on~$\blkB$ followed by the finite-dimensional torus resolution of~$U^l$ supplies~$\check R_Z$ of degree~$a_0$ solving~$j_{\fix}\check R_Z=\locclass_1 Y_{\mathrm{fl}}$ (pulled back from~$L$ when~$Y_{\mathrm{fl}}$ is~$Z$-constant). Both~$x$ and~$\mathrm{ins} \check R_Z$ are over~$A^Z$. By~\eqref{eq:fixedinput}--\eqref{eq:fixedformula},~\eqref{eq:sheets}, and Lemma~\ref{lem:splitloc},~$\tau=u_{Q'}\bmod p$ or~$R_0(\mathfrak j_{\mathcal K,m})\bmod p$ satisfies in~$H^{h+a_0}(\blkB,k)$
\begin{equation}\label{eq:twosums}
 \locclass_1e_\blkB\,\tau=\sum_{\text{classes, trivializations}}
 \Tr^{\blkB}_{U^l}\!\left(\Sigma_Z(x\smile\mathrm{ins} \check R_Z)\right)\,,
\end{equation}
where~$\Sigma_Z(x\smile\mathrm{ins} \check R_Z)$ factors by the projection formula as~$x\smile\mathrm{ins}(\Sigma_Z \check R_Z)$ for~$u_{Q'}\bmod p$ ($x$ coming from~$L$) and as~$(\Sigma_Z x)\smile\mathrm{ins} \check R_Z$ for~$R_0(\mathfrak j_{\mathcal K,m})\bmod p$ ($\check R_Z$ coming from~$L$). In both cases the chamber factor prior to~$\mathrm{ins}$ has~$\blkB$-degree~$\le a_0$ with degree-$a_0$ part equal to~$\locclass_1$ times the top-cycle values of~$\Sigma_Z Y_{\mathrm{fl}}$ or~$Y_{\mathrm{fl}}$. On the fixed component with manifold~$N_\lambda$ and building~$Y_\lambda$ (as in Setup~\ref{hyp:loc}), put~$\mathscr T=\Hom_k(C_*(N_\lambda,\partial N_\lambda;k),C_*^{\lf}(Y_\lambda,k))$. Here~$\Tr^{\blkB}_{U^l}:H^{c+i}(L,\mathscr T)\to H^i(\blkB,k)$, with~$c=r'l$, applies derived~$\blkB$-invariants to the top trace~$\RG(U^l,\mathscr T)\to k[-c]$ of~$U^l$; this is the same construction as in Section~\ref{sec:top}, for~$G=L$,~$J=U^l$,~$D=\blkB$ and~$A=k$. Since~$\blkB$ fixes~$Z$ pointwise, every~$D_z$ in~\eqref{eq:twotransfers} equals~$\blkB$. Hence the transfers inside each orbit are already part of~$\Sigma_Z$, and no orbit size enters. The map~$\mathrm{ins}$ shifts ordinary degree by~$lt_0$. Indeed, the empty flags have degree zero, and in~\eqref{eq:blockshift} with~$k_0=l$ the sphere contributes~$[l]$ and each of the~$1+t_0$ factors~$\mathfrak t_s$ contributes~$[-l]$. Since~$\rank U^l=l(r'+t_0)$, nonvanishing under~$\Tr^{\blkB}_{U^l}$ forces total~$\blkB$-degree at least
\begin{equation}\label{eq:testdegree}
 d'+a_0+lt_0-l(r'+t_0)=h+a_0\,,
\end{equation}
so only bidegree~$(a_0,h)$ remains when the factor~$x$ has~$\blkB$-degree~$\le h$. We fix one basis of $U$ for each $\OO$ and order its copies by the coordinates of $U^l$. Changing a line basis in~\eqref{eq:framearrow} multiplies the upper normal coordinates by nonzero complex scalars, translates the logarithmic and affine coordinates, and fixes the labeled spherical apartment. These operations preserve the chosen orientations. At a finite-index stabilizer the fundamental chain is the sum of all lifts of the oriented chain below, with coefficient one on each lift. Thus~\eqref{eq:twosums} uses a common sign $\epsilon_{\OO}$ for all $n_{\OO}$ choices.
\end{proof}

\begin{lem}\label{lem:testunit}
Modulo~$p$,~$u_{Q'}$ is a~$k^\times$-multiple of~$\det_{E'(S_*)/p}(\alpha_{C_*},M_{*,S_0})^l\ne0$.
\end{lem}
\begin{proof}
We combine Lemma~\ref{lem:jacobian}~\eqref{eq:valproduct} ($\blkB$-degree~$h$), Lemma~\ref{lem:testdegree},~\eqref{eq:reverse}--\eqref{eq:carry} at~$w_*$ ($d_U=r'+|S_0|$), and Lemma~\ref{lem:centremark}(2) for the empty flags at~$S_0$. With all~$n_i=1$, the rows~$\eta_j$ of~\eqref{eq:etas} pass to the coordinates~$M_{*,s}(g_i)$ by a unitriangular change of basis. Regrouping~$(\alpha_{C_*},M_{*,S_0})(g_i)$ by coordinates~$1\le i\le l$ introduces~$(-1)^{\binom{l}{2}\binom{d_U}{2}}$ from~\eqref{or:tests} and evaluates~\eqref{eq:twosums} to~$\locclass_1e_\blkB\,n_{\OO'}\epsilon_{\OO'}(-1)^{\binom{l}{2}\binom{d_U}{2}}\det_{E'(S_*)/p}(\alpha_{C_*},M_{*,S_0})^l$ times the scalar in~$k^\times$ by which the polynomial factor of~\eqref{eq:valproduct} differs from~$e_\blkB$. Canceling~$\locclass_1e_\blkB$ via Lemma~\ref{lem:splitloc} gives
\begin{equation}\label{eq:testunit}
 u_{Q'}\bmod p\ \unit\
  \left[\det_{E'(S_*)/p}
    \begin{pmatrix}\alpha_{C_*}\\ M_{*,S_0}\end{pmatrix}\right]^l
                                     \ne0
\end{equation}
by restriction of~\eqref{eq:smallbasis} to the kernel of~$M_{*,w_*}=-v_{\mathfrak p}$. The determinant is nonzero for the following reason. By~\eqref{eq:auxvals},~$v_{\mathfrak p}$ on~$E^\sharp$ is split surjective with kernel~$E'(S_*)$. Hence the inverse of~\eqref{eq:smallbasis} on vectors with zero~$M_{*,w_*}$-coordinate identifies~$E'(S_*)/p$ with the full target of the remaining rows, including~$\alpha_{w_*}$.
\end{proof}

\begin{lem}\label{lem:pushunit}
Modulo~$p$,~$R_0(\mathfrak j_{\mathcal K,m})$ is a~$k^\times$-multiple of~$\det_{E'(S'\cup\{w'\})/p}(\loc_{\mathfrak p}\bmod J_1,M_{*,S'})^l\ne0$.
\end{lem}
\begin{proof}
Over~$\OO_0$ ($t_0=|S'|$), the pairing~\eqref{eq:pairsector} at~$w'$ maps the spherical apartment to the affine apartment fundamental cycle (Lemmas~\ref{lem:sectors} and~\ref{lem:aptvalue}) independently of~$z\in Z$. Conjugating~\eqref{eq:framearrow} by~$u_z c_{z,\mathfrak p}^{-1}\in G^1$ pulls~$W_\blkB(\varphi^*j_{*,m})$ back along~$\blkB\times U^l\to\blkD\times \blkT_m$,~$(\delta,g)\mapsto(\delta,g_{\mathfrak p})$. By Lemma~\ref{lem:sumrestriction} for this map and~$Z_1=Z$, the pullback of the sum over~$Z$ is the sum over~$Z$ of the pulled back components, and each~$z\in Z$ occurs once, also when an orbit splits on restriction. Here~\eqref{eq:highest} and Proposition~\ref{prop:alllines} bound the~$\blkB$-degree by~$h$, with degree-$h$ component~$e_\blkB\otimes \xi_m\theta^{\boxtimes}_m|_{U^l}$ ($\xi_m\in k^\times$, since~$\res_{\mu_p}^\mu c_1(\chi)=c_1(\chi|_{\mu_p})$ but~$\Hom(\mu,k)|_{\mu_p}=0$ when~$a'>1$). As in Lemma~\ref{lem:testunit}, Lemma~\ref{lem:centremark}(2) gives the empty-flag rows at~$S'$. Regrouping~$M_{*,S'}(g_i)$ behind~$(\Pi_{\mathcal K}^*\circ\loc_{\mathfrak p})(g_i)$ (with~$\binom{l}{2}(r't_0+\binom{t_0}{2})$ swaps by~\eqref{or:tests}) and canceling~$\locclass_1e_\blkB$ in~\eqref{eq:twosums} via Lemma~\ref{lem:splitloc} gives
\begin{equation}\label{eq:Runit}
 R_0(\mathfrak j_{\mathcal K,m})\bmod p\ \unit\
    \left[\det_{E'(S'\cup\{w'\})/p}
      \begin{pmatrix}\loc_{\mathfrak p}\bmod J_1\\ M_{*,S'}\end{pmatrix}
                     \right]^l\ne0
\end{equation}
by~\eqref{eq:auxunit}.
\end{proof}

\subsection{Exchange of a row and a chamber}

\begin{proof}[\proofanchor{pf:tests}Proof of Proposition~\ref{prop:tests}]
Equations~\eqref{eq:testunit} and~\eqref{eq:Runit} show that~$u_{Q'}$ and~$R_0(\mathfrak j_{\mathcal K,m})$ reduce to nonzero elements of~$k$, hence lie in~$A_{Q'}^\times$, proving~\eqref{eq:test3}.

At precision~$p^{Q'}$, Lemma~\ref{lem:Yaux} factors local Chern rows at~$\mathfrak p$ on~$Y'_{j,Q'}$ through~$\ell'_j$ (eliminating~\eqref{eq:localext}-lift ambiguity), so~\eqref{eq:markedcut} computes~$T_*(\wt\ord_{\mathcal K} \mathcal Z)$ with the classes~$Y_{M_{*,s},s}$ at all~$s\in S_*$. As in the proof of Lemma~\ref{lem:restrictrows}, we reduce after evaluation. Any scalar in~$A_{Q'}$ killed by~$m!$ vanishes modulo~$p^{Q'-v_p(m!)}$, and the same holds for a scalar killed by~$2$ since~$m\ge2$. By~\eqref{eq:kills} at~$Y^{l+1}$,~$m!$ annihilates every product containing~$M_{*,s}$, and odd-degree squares are~$2$-torsion ($2\mid m!$). Since, in addition,~\eqref{eq:auxbasis} expresses rows modulo~$K_{*,j}=\ker M_*$ in terms of~$M_{*,s}$,~$T_*(\wt\ord_{\mathcal K} \mathcal Z)\bmod p^{Q'-v_p(m!)}$ factors through top exterior products of~$K_{*,j}^\vee$ ($\rank K_{*,j}=r'$,~$\sum_{j=2}^m r'(2j-1)=d'$). We choose dual bases of~$L_{*,j}$ (for~$\alpha_{C_*}$ via~$\ell'_j$) and~$L_{0,j}$ (for~$\Pi_{\mathcal K,j}$) as in~\eqref{eq:twoL}. Then both~$T_*(\wt\ord_{\mathcal K} \mathcal Z)$ and~$\mathcal Z\wedge \Pi^{\wedge}_m$ extract the same~$L_{*,j}$-minors up to~$u_{Q'}$, row-reordering signs, and fixed basis-change determinants relative to~$\Omega$. Hence~\eqref{eq:test1} holds with~$b_*\in A_{Q'}^\times$ independent of~$\mathcal Z$.

For~\eqref{eq:test2}, telescoping~$XT_{j,s}\mapsto -YF_{j,s}$ ($2\le j\le m$) at a single~$s\in C_*$ via~\eqref{eq:kills} gives~$m!X^l(\smile_j T_{j,s})\mathscr Y_s(X,Y)=(-1)^l m!Y^l(\smile_j F_{j,s})\mathscr Y_s(X,Y)$, whose~$X^l Y^l$-coefficient reads
\begin{equation}\label{eq:exchange}
 m!\left(\smile_{j=2}^m T_{j,s}\right)Y_{M_{*,s},s}
  =(-1)^l m!\left(\smile_{j=2}^m F_{j,s}\right)\mathbf v_{0,s}\,,
\end{equation}
where~$\mathbf v_{0,s}=\mathscr Y_s(1,0)$ is the sum of all type-zero vertices at~$s$.
Telescoping~\eqref{eq:exchange} across~$s\in C_*$ replaces all rows~$T_{j,s}$ ($s\in C_*$) by~$M_{*,C_*}$ and chambers at~$C_*$ by~$\mathbf v_{0,s}$, where~$X^{l+1}$ in~\eqref{eq:kills} kills~$\alpha_{C_*}$ and~$Y_{M_{*,s},s}$ at~$S'$ kills~$M_{*,S'}$. On~$K_{0,j}=\ker(\alpha_{C_*},M_{*,S'})$,~$M_{*,C_*}$ agrees with~$\Pi_{\mathcal K,j}\ell'_j$ modulo~$(\alpha_{C_*},M_{*,S'})$ by~\eqref{eq:auxbasis}. Hence replacing~$M_{*,C_*}$ by~$\wt\ord_{\mathcal K} \Pi^{\wedge}_m$ inside the same~$m!$-telescope and restoring vertex stabilizers across~$C_*$ via~\eqref{eq:closecell} identifies the~$S'$-pairing on~$\wt\ord_{\mathcal K} \Pi^{\wedge}_m$ with a unit multiple of~$u_{Q'}$ modulo~$p^{Q'-v_p(m!)}$. Applying~\eqref{eq:eulercap} at~$w'$ (as in Corollary~\ref{cor:prelocal} for~$F',S',w'$ using integral rows directly) shows that~$R_0(\wt\ord_{\mathcal K} \Pi^{\wedge}_m)-e_{w'}\cdot(\text{the }S'\text{-pairing})$ is killed by~$p^{\phi'}$ in~$A_{Q'}$. Since~$v_p(Nw'-1)=a'$ ($a'\ge2$ when~$p=2$), we have~$v_p(e_{w'})=\sum_{i=1}^l(a'+v_p(i))=\expo_{\mathcal K}$, and~$\expo_{\mathcal K}-v_p(m!)=la'-v_p(m)\ge0$. Hence multiplying by~$e_{w'}$ annihilates the~$p^{Q'-v_p(m!)}$-exchange error in~$A_{Q'}$, and~\eqref{eq:test2} follows.
\end{proof}

\subsection{The index for the auxiliary field}

Equation~\eqref{eq:testunit} already yields the formula~$v_p(I_m)=H_m$ (Definition~\ref{def:indices}) for~$F'$ itself once~$S_*$ is enlarged by a set~$S_1$ that is given by Proposition~\ref{prop:selection} and ensures~\eqref{eq:indep}.

\begin{corollary}\label{cor:auxindex}
For the auxiliary field~$F'$ of Section~\ref{sec:auxprimes} in rank~$m\ge2$ with~$a'\ge\max(11,2m)$ and first principal congruence level at~$u'$ in~\eqref{eq:closed}, one has
\[
 v_p(I_m(F'))=H_m(F')=
     \sum_{j=2}^m\len H^2(\Spec\OO_{F'}[1/p],\Z_p(j))\,.
\]
\end{corollary}
\begin{proof}
Over~$F'$,~$\Gamma_{F'}=1+p^{a'}\Z_p$ ($\epsilon=0$) and the unique prime~$\mathfrak p\mid p$ has matching global and local dual invariants, so~$W_j=B_j$ and~$u'$ satisfies~\eqref{eq:rootlength} by~\eqref{eq:auxwu}. We choose~$Q>H_m(F')$ and~$Q'$ satisfying~\eqref{eq:ordinarydepth} (with~$Q_1=Q'$) and the hypothesis of Proposition~\ref{prop:tests}. We also choose auxiliary primes satisfying~\eqref{eq:deep}--\eqref{eq:height} at~$Q'$ and a disjoint set~$S_1$ via Proposition~\ref{prop:selection} avoiding~$u',w'$. We set~$T=S_1\sqcup S_*$, so that~$D_{j,T}=D_{j,S_1}=B_j$ and~$d_T=H_m(F')$. Because~$\Lambda_{j,T}\onto\Z_p^{S_*}$ splits with kernel~$\Lambda_{j,S_1}$ (canceling residue boundaries at~$S_1$),~\eqref{eq:imageseq} gives the exact sequence~$0\to V^{S_1}_{j,1}\to V^T_{j,1}\xto{\alpha_{S_*}}k^{S_*}\to0$. Any~$I\subset T$ meeting~$S_1$ achieves rank~$\ge|I\cap S_1|+1+|I\cap S_*|=|I|+1$. For~$\varnothing\ne I\subset S_*$, we restrict to~$V^{S_*}_{j,1}=Y'_{j,1}$ (Lemma~\ref{lem:Yaux}). If~$I$ meets~$S'\sqcup B_*$, then~$M_{*,s}\ne0$ on~$E'(S')/p\subset\ker\alpha_{S_*}$ by~\eqref{eq:smallE}. Here the inclusion holds because, by the proof of Lemma~\ref{lem:auxprimes}, every valuation of an~$S'$-unit at~$S'$ is divisible by~$p$, and its valuations at~$S_*\sm S'$ vanish. If~$I=\{w_*\}$, then~$\alpha_{w_*}$ and~$M_{*,w_*}$ are independent by~\eqref{eq:smallbasis}. Hence~\eqref{eq:rankI} holds, and with it~\eqref{eq:indep}. With~\eqref{eq:indep} now verified for~$T$, the argument in the proof of Corollary~\ref{cor:ordinary} gives $P_T^{\ord}=\eta_T\mathcal L_T$ and~$p^{d_T}\eta_T\unit I_m(F')\pmod{p^Q}$. Evaluating the first identity at the rows~$\alpha_{C_*}$ with the classes~$Y_{M_{*,s},s}$ at~$s\in S_*$ and~$\mathbf v_{0,s}$ at~$s\in S_1$ gives~$u_{Q'}\bmod p^Q\in A_Q^\times$ on the left by~\eqref{eq:closecell}, \eqref{eq:fieldtrace}, and~\eqref{eq:testunit}. Thus~$\eta_T$ is a unit. Since~$Q>d_T$, the second congruence gives $v_p(I_m(F'))=d_T=H_m(F')$.
\end{proof}

%% file: lichtenbaum/sections/comparison.tex
\section{Comparison in the torsion-free quotient}\label{sec:comparison}

The local class~$\mathfrak j_{\mathcal K,m}$ is constructed with finite coefficients~$A_{Q'}$, but the integral Chern rows are not assumed in advance to generate~$H^*_{\mathrm{cts}}(\SL_m(\OO_{\mathcal K}),\Z_p)_{\tf}\otimes\Q_p$. Factoring finite functionals through the torsion-free quotient and bounding indecomposables via a congruence-subgroup Bockstein allows the two evaluations of Proposition~\ref{prop:tests} to compare~$\ord_{\mathcal K}\Pi^{\wedge}_m$ with~$\mathfrak j_{\mathcal K,m}$.

\subsection{Linear functionals and the torsion-free quotient}

\begin{notation}[Torsion-free quotients]\label{not:free}
For any profinite group~$G$ whose continuous~$\Z_p$-cohomology is finitely generated in every degree, set~$P^q=H^q_{\mathrm{cts}}(G,\Z_p)_{\tf}$ and~$P^q_h=P^q/p^h P^q$, and choose~$\varsigma_0,\varsigma_1\ge0$ such that~$p^{\varsigma_0}$ and~$p^{\varsigma_1}$ annihilate~$H^{d'}_{\mathrm{cts}}(G,\Z_p)_{\tor}$ and~$H^{d'+1}_{\mathrm{cts}}(G,\Z_p)_{\tor}$, respectively.
\end{notation}

\begin{lem}\label{lem:measure}
For~$N\ge h+\max(\varsigma_0,\varsigma_1)$, there is a canonical surjection
\begin{equation}\label{eq:freeimage}
 H^{d'}_{\mathrm{cts}}(G,A_N)\onto P^{d'}_h\,,\qquad z\longmapsto z[h]\,,
\end{equation}
through which the mod-$p^h$ reduction of every~$A_N$-linear functional~$H^{d'}_{\mathrm{cts}}(G,A_N)\to A_N$ factors.
\end{lem}
\begin{proof}
Set~$H^i_{\Z_p}=H^i_{\mathrm{cts}}(G,\Z_p)$ and~$H^i_a=H^i_{\mathrm{cts}}(G,A_a)$ at~$i=d'$. Then Lemma~\ref{lem:coeffchange}(1) from~$N$ to~$N-\varsigma_1$ yields
\begin{equation}\label{eq:liftwindow}
\begin{tikzcd}[column sep=1.8em,row sep=large]
 0\arrow[r]& H^i_{\Z_p}/p^N\arrow[r]\arrow[d,"\mathrm{red}"']&
 H^i_N\arrow[r,"\partial_N"]\arrow[d,"\mathrm{red}"]&
 H^{i+1}_{\Z_p}[p^N]\arrow[r]\arrow[d,"p^{\varsigma_1}"]&0\\
 0\arrow[r]& H^i_{\Z_p}/p^{N-\varsigma_1}\arrow[r]& H^i_{N-\varsigma_1}
 \arrow[r,"\partial_{N-\varsigma_1}"']&H^{i+1}_{\Z_p}[p^{N-\varsigma_1}]\arrow[r]&0\,,
\end{tikzcd}
\end{equation}
where the right vertical map vanishes since~$p^{\varsigma_1}H^{i+1}_{\Z_p}[p^N]=0$; thus~$z\bmod p^{N-\varsigma_1}$ lifts uniquely modulo~$p^{N-\varsigma_1}$ to~$H^{d'}_{\Z_p}$, whose image in~$P^{d'}_h$ defines~$z[h]$ surjectively. At level~$N$, we bound the images of three kinds of elements under any~$A_N$-linear functional. First,~$z$ differs from the reduction of its integral lift by an element coming from~$A_{\varsigma_1}\into A_N$; this element is killed by~$p^{\varsigma_1}$, so it maps into~$p^{N-\varsigma_1}A_N\subset p^h A_N$. Second, reduced integral torsion is killed by~$p^{\varsigma_0}$, so it maps into~$A_N[p^{\varsigma_0}]=p^{N-\varsigma_0}A_N\subset p^h A_N$. Third,~$p^h$-multiples of free lifts map into~$p^h A_N$. These three bounds give the factorization.
\end{proof}

\subsection{An identity for a middle degree pairing}

\begin{notation}[Decomposable classes]\label{not:decomposable}
We take~$P=\bigoplus_q P^q$ for~$G^1=\SL_m(\OO_{\mathcal K})$ with~$\ord_{\mathcal K}:\mathcal E_{\mathcal K}\to P$ from Section~\ref{sec:tests}, let~$V_0$ be the graded generating~$\Z_p$-module of~\eqref{eq:EK}, let~$\mathrm{Dec}^q(C)$ denote the span of decomposable products of positive-degree elements in a connected graded algebra~$C$, and let~$(-)_{\Q_p}$ denote~$(-)\otimes_{\Z_p}\Q_p$.
\end{notation}

\begin{lem}\label{lem:pairind}
Assume that for every~$1\le q\le d'$, injectivity of~$V_{0,\Q_p}\to P_{\Q_p}/\mathrm{Dec}(P_{\Q_p})$ in all positive degrees~$<q$ implies
\begin{equation}\label{eq:indecomp}
 \dim_{\Q_p} (P_{\Q_p}^q/\mathrm{Dec}^q(P_{\Q_p}))\le\rank_{\Z_p} V_0^q\,.
\end{equation}
Given~$B\in\Hom_{\Z_p}(P^{2d'},\Z_p)$ and~$z\in P^{d'}$, let~$D_z\in E$ be the unique element satisfying
\begin{equation}\label{eq:Dz}
 \langle \mathcal Z,D_z\rangle=B(\ord_{\mathcal K}\mathcal Z\cdot z)\qquad(\mathcal Z\in E)\,.
\end{equation}
Then every~$\lambda_P\in\Hom_{\Z_p}(P^{d'},\Z_p)$ satisfies
\begin{equation}\label{eq:cross}
 \lambda_P(z)\,\ord_{\mathcal K} D_z=\lambda_P(\ord_{\mathcal K} D_z)\,z\quad\text{in }P^{d'}\,;
\end{equation}
moreover, if~$\ord_{\mathcal K} D_z\ne0$, then for each~$1\le q\le d'$ we have~$V_{0,\Q_p}^q\xto{\sim}P_{\Q_p}^q/\mathrm{Dec}^q(P_{\Q_p})$ and~$\ord_{\mathcal K,\Q_p}$ is surjective in degree~$q$, with~$\ord_{\mathcal K} D_z=B(\ord_{\mathcal K}\Omega)z$.
\end{lem}
\begin{proof}
Because~$P^{d'}$ is torsion-free, we may work over~$\Q_p$. As long as~$V_{0,\Q_p}$ injects into indecomposables,~\eqref{eq:indecomp} makes the map an isomorphism and makes~$\ord_{\mathcal K,\Q_p}$ surjective by degree induction; if injectivity holds through degree~$d'$, writing~$z=\ord_{\mathcal K}\mathcal Z'$ over~$\Q_p$ gives~$D_z=B(\ord_{\mathcal K}\Omega)\mathcal Z'$ and hence~$\ord_{\mathcal K} D_z=B(\ord_{\mathcal K}\Omega)z$ and~\eqref{eq:cross}. Otherwise, at the first degree~$q\le d'$ where injectivity fails, some nonzero~$v\in V_{0,\Q_p}^q$ ($q$ odd) satisfies~$\ord_{\mathcal K} v=\ord_{\mathcal K} \mathcal Z_{\mathrm{dec}}$ for a sum~$\mathcal Z_{\mathrm{dec}}$ of lower-degree generator products. We choose a homogeneous basis containing~$v$ and let~$E'$ be the exterior algebra on the remaining generators. Since~$\mathcal Z_{\mathrm{dec}}\in E'$ is odd, the substitution~$v\mapsto\xi=v-\mathcal Z_{\mathrm{dec}}$ fixing~$E'$ is an algebra automorphism, with inverse given by~$v\mapsto v+\mathcal Z_{\mathrm{dec}}$. Now~$\ord_{\mathcal K}\xi=0$, so for all~$\mathcal Z\in\mathcal E_{\mathcal K,\Q_p}^{d'-q}$ we have
\[
 \mathcal Z\xi D_z=B(\ord_{\mathcal K}\mathcal Z\cdot \ord_{\mathcal K}\xi\cdot z)\Omega=0.
\]
The perfect pairing in complementary degrees gives~$\xi D_z=0$. In~$E'\oplus\xi E'$, this equality means~$D_z\in\xi E'$, whence~$\ord_{\mathcal K} D_z=0$ and both sides of~\eqref{eq:cross} vanish.
\end{proof}

\subsection{A congruence subgroup and its Bockstein}

To establish the conditional bound~\eqref{eq:indecomp} together with finite generation of~$H^*_{\mathrm{cts}}(G^1,\Z_p)$, set~$\mathfrak g=\mathfrak{sl}_m(\OO_{\mathcal K})$,~$L=\bigwedge_{\Z_p}\mathfrak g^\vee$ with Chevalley--Eilenberg differential~$\partial\lambda(X,Y)=-\lambda([X,Y])$,~$s=t+1$ ($t\ge1$), and~$U_i=G^1\cap(1+p^{s+i}\operatorname{Mat}_m(\OO_{\mathcal K}))$ with~$U=U_0$.

\begin{lem}\label{lem:bock}
For the Bockstein~$\beta_t$ of~$0\to A_t\xto{p^t}A_{2t}\to A_t\to0$, there is a differential graded algebra isomorphism
\begin{equation}\label{eq:bock}
 (H^\bullet_{\mathrm{cts}}(U,A_t),\beta_t)
        \cong(L/p^t L,p\partial)\,,
\end{equation}
and~$H^q_{\mathrm{cts}}(U,\Z_p)$ and~$H^q_{\mathrm{cts}}(G^1,\Z_p)$ are finitely generated in every degree~$q$.
\end{lem}
\begin{proof}
We write~$g=1+p^s X_g\in U$ and~$\pi X=X-\Tr(X)E_{mm}$. Then~$\det g=1$ forces~$\Tr(X_g)\equiv0\pmod{p^s}$, so~$X_{gg'}=X_g+X_{g'}+p^s X_g X_{g'}$ makes~$x_\lambda(g)=\lambda(\pi X_g)$ additive modulo~$p^s$ and identifies~$U_i/U_{i+1}\xto{\sim}\mathfrak g/p\mathfrak g$ via~$g\mapsto\pi((g-1)/p^{s+i})\bmod p$ (surjective by correcting row~$m$ by~$\det^{-1}$). Since~$s=t+1\ge2$,~$p$-th powers induce~$\id:U_i/U_{i+1}\to U_{i+1}/U_{i+2}$ and~$[U,U_i]\subset U_{i+s}$, making~$U$ uniform. The same quotients and power maps make~$U$ equi-$p$-valued. Hence~$H^*_{\mathrm{cts}}(U,k)$ is exterior on~$H^1_{\mathrm{cts}}(U,k)$~\cite[V, Proposition 2.5.7.1]{Laz}, \cite[Theorem 5.1.5]{SW}. Since the~$x_\lambda$ lift these classes, Lemma~\ref{lem:extlift} identifies~$H^\bullet_{\mathrm{cts}}(U,A_t)\cong L/p^t L$ as graded~$A_t$-algebras. Lifting~$x_\lambda$ by the same formula to~$A_{2t}$ gives the coboundary~$-p^s\lambda(\pi(X_g X_{g'}))$ and the Bockstein~$b(X,Y)=-p\lambda(\pi(XY))$, whose exterior antisymmetrization~$b_{ij}-b_{ji}$ on~$x_i\smile x_j$ ($i<j$) equals~$-p\lambda([X,Y])=p\partial\lambda(X,Y)$, proving~\eqref{eq:bock}. Finally, finiteness of~$H^q_{\mathrm{cts}}(U,A_h)$ implies finiteness of~$H^q_{\mathrm{cts}}(G^1,A_h)$,~$\varprojlim^1=0$, and finite mod-$p$ quotients of~$H^q_{\mathrm{cts}}(G^1,\Z_p)=\varprojlim_h H^q_{\mathrm{cts}}(G^1,A_h)$, giving finite~$\Z_p$-generation by the topological Nakayama lemma.
\end{proof}

\begin{notation}[Lie algebra cohomology]\label{not:lieranks}
We set~$C^q=\ker\partial^q$ and~$B^q=(\im\partial^{q-1})_{\mathrm{sat}}\subset L^q$; then the~$B^q$ form an ideal in~$C^\bullet$, and~$\mathcal H^q=C^q/B^q$ is free over~$\Z_p$. Set~$b_q^{\mathfrak g}=\rank\mathcal H^q$,~$r_q=\rank B^q$, and~$b_q(H)=\rank_{\Z_p}H^q_{\mathrm{cts}}(H,\Z_p)$ ($H=G^1,U$).
\end{notation}

\begin{prop}\label{prop:indecomp}
For~$P^q=H^q_{\mathrm{cts}}(\SL_m(\OO_{\mathcal K}),\Z_p)_{\tf}$,~$V_0$ from~\eqref{eq:EK}, and~$1\le q\le d'$, if~$\ord_{\mathcal K,\Q_p}$ maps~$V_{0,\Q_p}$ injectively into~$P_{\Q_p}/\mathrm{Dec}(P_{\Q_p})$ in positive degrees~$<q$, then~$\dim_{\Q_p}(P^q_{\Q_p}/\mathrm{Dec}^q(P_{\Q_p}))\le\rank_{\Z_p}V_0^q$, verifying~\eqref{eq:indecomp}.
\end{prop}
\begin{proof}
We choose~$c\ge0$ bounding~$v_p$ of all nonzero Smith invariant factors of~$p\partial$, choose~$u_0\ge1$ so that every positive-rank multiplication~$\bigoplus_{i=1}^{q-1}\mathcal H^i\otimes_{\Z_p}\mathcal H^{q-i}\to\mathcal H^q$ admits a full-rank minor nonvanishing modulo~$p^{u_0}$, and apply Lemma~\ref{lem:bock} at~$t=c+u_0$. Let~$Z_t^q,T_t^q\subset L^q/p^t$ be the images of~$H^q_{\mathrm{cts}}(U,\Z_p)$ and its torsion, respectively ($a_q$ counting nonzero cyclic torsion summands). Then surjectivity of~$H^{q-1}_{\mathrm{cts}}(U,A_t)\onto H^{q-1}_{\mathrm{cts}}(U,k)$ and Lemma~\ref{lem:coeffchange}(1) give~$H^q_{\mathrm{cts}}(U,\Z_p)[p]=p^{t-1}H^q_{\mathrm{cts}}(U,\Z_p)[p^t]$ ($q>0$), ruling out cyclic summands of length~$0<t_1<t$; hence~$0\to H^q_{\mathrm{cts}}(U,\Z_p)/p^t\to L^q/p^t\to H^{q+1}_{\mathrm{cts}}(U,\Z_p)[p^t]\to0$ is a split sequence of free~$A_t$-modules splitting~$T_t^q\subset Z_t^q\subset L^q/p^t$. The Bockstein is the reduction of the integral connecting map for multiplication by~$p^t$. Thus~$\im\beta_t\subset T_t^q$ and~$Z_t^q\subset\ker\beta_t$. In Smith coordinates for~$p\partial^{q-1}$ we have~$p^c B_t^q\subset\im\beta_t$, where subscripts on~$B^q,C^q$ denote images modulo the indicated power of~$p$. Projection onto a free complement of~$T_t^q$ sends~$B_t^q$ into the subgroup killed by~$p^c$, hence into~$p^{t-c}$ times that complement. In Smith coordinates for~$p\partial^q$, a vector killed modulo~$p^t$ has every coordinate outside the kernel divisible by~$p^{t-c}$. Reducing to~$u_0=t-c$ gives
\begin{equation}\label{eq:sandwich}
 B_{u_0}^q\subset T_{u_0}^q\subset Z_{u_0}^q\subset C_{u_0}^q\,.
\end{equation}

Rational injectivity of restriction~$G^1\to U$ gives
\begin{equation}\label{eq:ranks}
 \begin{split}
   r_q+b_q^{\mathfrak g}+r_{q+1}&=\rank L^q=a_q+b_q(U)+a_{q+1}\,,\\
                  a_q&\ge r_q\,,\qquad b_q(G^1)\le b_q(U)\le b_q^{\mathfrak g}\,.
 \end{split}
\end{equation}
Assume inductively that~$b_i(G^1)=b_i^{\mathfrak g}$ for all~$i<q$ (both equal~$1$ at~$i=0$). This assumption forces~$b_i(U)=b_i^{\mathfrak g}$ and~$(a_i-r_i)+(a_{i+1}-r_{i+1})=0$ for~$i<q$, and hence~$a_i=r_i$ for~$i\le q$. Comparing~$A_{u_0}$-lengths in~\eqref{eq:sandwich} then gives~$T_{u_0}^i=B_{u_0}^i$ ($i\le q$) and~$Z_{u_0}^i=C_{u_0}^i$ ($i<q$), so~$H^i_{\mathrm{cts}}(U,\Z_p)_{\tf}/p^{u_0}\cong Z_{u_0}^i/T_{u_0}^i\into\mathcal H^i/p^{u_0}$ is an isomorphism for~$i<q$ and injective at~$i=q$, preserving products of degree~$\le q$. Lifting the inverse maps ($i<q$) and the forward injection ($i=q$) to~$\Z_p$ preserves the nonvanishing mod-$p^{u_0}$ full-rank minor of~$\mathrm{Dec}^q(\mathcal H)$, and~$b_i(G^1)=b_i(U)$ ($i<q$) lifts rational~$U$-products to~$G^1$-products, yielding
\begin{equation}\label{eq:rankproducts}
 \rank \mathrm{Dec}^q(P)\ge\rank \mathrm{Dec}^q(\mathcal H)\,.
\end{equation}
We choose an abstract embedding~$\Q_p\into\C$. The complex computing~$\mathcal H_{\Q_p}$ then becomes the Chevalley--Eilenberg complex of~$\mathfrak{sl}_m(\C)^{2r'}$, and we average over~$\SU(m)^{2r'}$, acting separately on the factors. Cartan's identity~$\mathcal L_X=\partial\iota_X+\iota_X\partial$ and connectedness give the identity on cohomology after averaging. Invariant forms are closed, since~$2\partial=\sum_a e^a\wedge\mathcal L_{e_a}$ for dual bases, so their algebra maps onto cohomology. On each factor, complexifying the infinitesimal action gives invariance under conjugation by~$\GL_m(\C)$. The trace pairing identifies matrices with their duals, and any invariant form on trace-zero matrices extends by pullback along~$X\mapsto X-\tfrac{\Tr(X)}m\,1_m$. Hence~\cite[Theorem 1.3]{Itoh} gives generators~$\Tr(X^{2j-1})$ for~$2\le j\le m$ on each factor, the linear trace restricting to zero, and the invariant algebra of the product is the graded tensor product of these algebras. Thus in every degree~$q$ we have~$b_q^{\mathfrak g}\le\rank_{\Z_p}\mathcal E_{\mathcal K}^q$ and
\[
 \rank_{\Z_p} V_0^q\ge b_q^{\mathfrak g}-\rank \mathrm{Dec}^q(\mathcal H).
\]
In the induction step,~\eqref{eq:ranks} and~\eqref{eq:rankproducts} bound this difference from below by~$b_q(G^1)-\rank \mathrm{Dec}^q(P)$. If the generators also inject into indecomposables in degree~$q$, equality holds throughout, forcing~$b_q(G^1)=b_q^{\mathfrak g}$ and continuing the induction.
\end{proof}

\subsection{The degrees of the common cover}\label{sec:coverdegrees}

\begin{notation}[Level and trace]\label{not:tracesubgroup}
We recall the group~$P_*^1=P_*\cap\SL_m(k_{u'})$ from Section~\ref{sec:ideals}; it is a Sylow~$p$-subgroup of~$\SL_m(k_{u'})$ of valuation~$c_u=v_p|P_*^1|=\sum_{j=2}^m v_p((Nu')^j-1)=la'+v_p(m!)$ since~$a'\ge2$ when~$p=2$. We fix a deep uniform principal congruence subgroup~$V\subset G^1$ normal in~$G_\mu$ with~$c_V=v_p[G^1:V]\ge c_u$, chosen before the precisions of Theorem~\ref{thm:local} are fixed, and take~$B\in\Hom_{\Z_p}(P^{2d'},\Z_p)$ in~\eqref{eq:Dz} to be~$\Tr_V\circ\res_V$ from~\eqref{eq:localpd}. We write~$\int_V=\Tr_V$.
\end{notation}

\begin{lem}\label{lem:covers}
Set~$\Gamma_V=\rho_{\mathfrak p}^{-1}V\subset\Lambda$ and~$\Gamma_{*,V}=\Gamma_*\cap\Gamma_V$. Then localization at~$\mathfrak p$ and reduction at~$u'$ induce~$\Gamma_*/\Gamma_{*,V}\cong G^1/V$ and~$\Gamma_V/\Gamma_{*,V}\cong P_*^1$, and~$\Lambda$ surjects onto~$G_\mu/V$.
\end{lem}
\begin{proof}
For~$V$ of congruence depth~$\mathfrak p^j$, Lemma~\ref{lem:simred} on~$(\OO')^m$ at~$(\mathfrak p^j,u')$ gives a surjection~$\SL_m(\OO')\onto\SL_m(\OO_{\mathcal K}/\mathfrak p^j)\times\SL_m(k_{u'})=(G^1/V)\times\SL_m(k_{u'})$. Setting the second factor to~$1$ gives~$\Gamma_*/\Gamma_{*,V}\cong G^1/V$. Setting the first to~$1$ and the second in~$P_*^1$ gives~$\Gamma_V/\Gamma_{*,V}\cong P_*^1$, since~$\det\Gamma_V=1$ via~$\mathfrak p$. Finally,~$\diag(\zeta_0,1,\ldots,1)\in\Lambda$ ($\zeta_0\in\mu$) supplies all determinants in~$G_\mu/V$.
\end{proof}

\begin{lem}\label{lem:covertrace}
Every~$x\in H^{d'}_{\mathrm{cts}}(G^1,A_{Q'})$ satisfies in~$A_{Q'}$
\begin{equation}\label{eq:coverdegrees}
 |P_*^1|\int_V\res_V(x\smile\mathfrak j_{\mathcal K,m})
  =(-1)^{d'}[G^1:V]\,T_*(x)\,.
\end{equation}
\end{lem}
\begin{proof}
Lemma~\ref{lem:covers} gives a single~$\Lambda$-orbit on~$G_\mu/V$ with stabilizer~$\Gamma_V$ at~$1$, so~\eqref{eq:adjointsign} ($s=D-d_0=d'$,~$d_0=d'$,~$i=0$) gives~$\int_V\res_V(x\smile\mathfrak j_{\mathcal K,m})=(-1)^{d'}\Tr_{\Gamma_V}((\rho_{\mathfrak p}|_{\Gamma_V})^*\res_V x\smile Y_*)$. Here~$\Tr_{\Gamma_V}$ denotes the single component of the fundamental-class evaluation in~\eqref{eq:adjointsign} (Lemma~\ref{lem:adjointbefore}), given by evaluation on the relative fundamental class for~$\Gamma_V$. Passing to the common finite-index subgroup~$\Gamma_{*,V}\subset\Gamma_V,\Gamma_*$ gives~$[\Gamma_V:\Gamma_{*,V}]\Tr_{\Gamma_V}((\rho_{\mathfrak p}|_{\Gamma_V})^*\res_V x\smile Y_*)=[\Gamma_*:\Gamma_{*,V}]T_*(x)$ with~$[\Gamma_V:\Gamma_{*,V}]=|P_*^1|$ and~$[\Gamma_*:\Gamma_{*,V}]=[G^1:V]$, yielding~\eqref{eq:coverdegrees}.
\end{proof}

\begin{theorem}[Local comparison]\label{thm:local}
Let~$P^q=H^q_{\mathrm{cts}}(G^1,\Z_p)_{\tf}$,~$d'=r'(m^2-1)$, and~$\ord_{\mathcal K}\Pi^{\wedge}_m\in P^{d'}$ from~\eqref{eq:Wm}, with~$\expo_{\mathcal K},\phi'$ from~\eqref{eq:AK},~$\varsigma_0,\varsigma_1$ from Notation~\ref{not:free}, and~$V,c_V,c_u$ from Section~\ref{sec:coverdegrees}. Given~$b\ge1$ (which may exceed~$a'$), set~$Q_0=\expo_{\mathcal K}+b$ and choose auxiliary data for Definition~\ref{def:jstar} satisfying
\begin{equation}\label{eq:Nprime}
 Q'\ge Q_0+\max\{c_V,c_V-c_u+\varsigma_1,\varsigma_0,\phi'\}\,.
\end{equation}
Then there exists a unit~$u_{\mathcal K}\in A_b^\times$ such that
\begin{equation}\label{eq:localcomparison}
 \ord_{\mathcal K}\Pi^{\wedge}_m=p^{\expo_{\mathcal K}}u_{\mathcal K}\,\mathfrak j_{\mathcal K,m}[b]
               \quad\text{in }P^{d'}_{\expo_{\mathcal K}+b}\,,
\end{equation}
where~$p^{\expo_{\mathcal K}}:P^{d'}_b\into P^{d'}_{\expo_{\mathcal K}+b}$ is coefficient inclusion.
\end{theorem}
\begin{proof}
We lift~$\mathfrak j_{\mathcal K,m}\bmod p^{Q'-\varsigma_1}$ via~\eqref{eq:liftwindow} to an integral class and denote its image in~$P^{d'}$ by~$z$. Evaluating~\eqref{eq:coverdegrees} on~$x=\wt\ord_{\mathcal K}\mathcal Z$ ($\mathcal Z\in E$) with~$Q'-\varsigma_1+c_u\ge Q_0+c_V$,~$Q'-v_p(m!)+c_V\ge Q_0+c_V$ ($c_V\ge c_u\ge v_p(m!)$), and~$Q'\ge Q_0+c_V$ equates both sides modulo~$p^{Q_0+c_V}$ via~\eqref{eq:test1} and~\eqref{eq:Dz} to give
\begin{equation}\label{eq:liftD}
 |P_*^1|D_z\equiv (-1)^{d'}[G^1:V]\,b_* \Pi^{\wedge}_m\pmod {p^{Q_0+c_V}}\,.
\end{equation}
Since~$Q'\ge Q_0+\max(\varsigma_0,\varsigma_1)$, Lemma~\ref{lem:measure} factors~$R_0\bmod p^{Q_0}$ through~$P^{d'}_{Q_0}$, and we lift the factored functional to~$\lambda_P\in\Hom_{\Z_p}(P^{d'},\Z_p)$. Multiplying~\eqref{eq:cross}, which is valid by Proposition~\ref{prop:indecomp}, by~$|P_*^1|$ and substituting~\eqref{eq:liftD} yields~$[G^1:V]b_*(\lambda_P(z)\ord_{\mathcal K}\Pi^{\wedge}_m-\lambda_P(\ord_{\mathcal K}\Pi^{\wedge}_m)z)\equiv0\pmod{p^{Q_0+c_V}}$. Since~$P^{d'}$ is~$\Z_p$-free and~$v_p([G^1:V]b_*)=c_V$, dividing by~$p^{c_V}$ gives~$R_0(\mathfrak j_{\mathcal K,m})\ord_{\mathcal K}\Pi^{\wedge}_m=R_0(\wt\ord_{\mathcal K} \Pi^{\wedge}_m)\mathfrak j_{\mathcal K,m}[Q_0]$ in~$P^{d'}_{Q_0}$. By~\eqref{eq:test3}, we have~$R_0(\mathfrak j_{\mathcal K,m})\in A_{Q'}^\times$, and by~\eqref{eq:test2},~$R_0(\wt\ord_{\mathcal K} \Pi^{\wedge}_m)\equiv b_0 e_{w'}\pmod{p^{Q'-\phi'}}$ has valuation~$\expo_{\mathcal K}<Q_0\le Q'-\phi'$. Therefore setting~$u_{\mathcal K}=p^{-\expo_{\mathcal K}}R_0(\wt\ord_{\mathcal K} \Pi^{\wedge}_m)/\allowbreak R_0(\mathfrak j_{\mathcal K,m})\bmod p^b\in A_b^\times$ establishes~\eqref{eq:localcomparison}.
\end{proof}

\begin{corollary}\label{cor:toptrace}
The rational Chern map~$\ord_{\mathcal K,\Q_p}:\mathcal E_{\mathcal K,\Q_p}\to P_{\Q_p}$ is an algebra isomorphism, and for any~$\Z_p$-generator~$\Omega\in\mathcal E_{\mathcal K}^{2d'}$ one has
\[
 v_p\left(\int_V\res_V \ord_{\mathcal K}\Omega\right)=c_V-c_u+\expo_{\mathcal K}\,,
 \qquad
 v_p\left(\frac{1}{[G^1:V]}\int_V\res_V \ord_{\mathcal K}\Omega\right)=-v_p(m)\,.
\]
\end{corollary}
\begin{proof}
Applying~$\lambda_P\circ \ord_{\mathcal K}:E\to\Z_p$ to~\eqref{eq:liftD} produces valuation~$c_V+\expo_{\mathcal K}<Q_0+c_V$ on the right by~\eqref{eq:test2}, forcing~$\ord_{\mathcal K} D_z\ne0$. By Lemma~\ref{lem:pairind},~$\ord_{\mathcal K} D_z=B(\ord_{\mathcal K}\Omega)z$, so~$\ord_{\mathcal K}\Omega\ne0$. The nonvanishing of~$\ord_{\mathcal K}\Omega$ gives injectivity of~$\ord_{\mathcal K,\Q_p}$ in all degrees by the Poincar\'e pairing into~$\Omega$. In
each degree~$q$, this injection,~\eqref{eq:ranks} before the induction, and the
exterior-algebra bound in the proof of Proposition~\ref{prop:indecomp} give
\[
 \dim_{\Q_p}\mathcal E_{\mathcal K,\Q_p}^q
 \le b_q(G^1)\le b_q^{\mathfrak g}\le\dim_{\Q_p}\mathcal E_{\mathcal K,\Q_p}^q .
\]
Thus~$\ord_{\mathcal K,\Q_p}$ is an isomorphism in every degree. Reading~$c_u+v_p(B(\ord_{\mathcal K}\Omega))=c_V+\expo_{\mathcal K}$ ($\lambda_P(z)\in\Z_p^\times$) with~$\expo_{\mathcal K}-c_u=v_p((m-1)!)-v_p(m!)=-v_p(m)$ gives both valuation formulas. For~$V'\subset V$, the first valuation and~$c_V$ both increase by~$v_p[V:V']$, by~$\cor\res=[V:V']$ and~\eqref{eq:localpd}. The normalized valuation is therefore independent of~$V$.
\end{proof}

\begin{rem}
By local Tate duality as in~\eqref{eq:A},~$\expo_{\mathcal K}=\sum_{j=2}^m\len H^2(\mathcal K,\Z_p(j))$ enters the top trace together with the covering shift~$c_V-c_u$. For odd~$p$ and~$\mathcal K/\Q_p$ abelian of discriminant~$d_{\mathcal K}$, Benois and Nguyen Quang Do~\cite[Theorem 2.1]{BN} give, for their local Tamagawa numbers~$\mathrm{Tam}^0_{\mathcal K}(\Z(j))$,~$v_p(\prod_{j=2}^m\mathrm{Tam}^0_{\mathcal K}(\Z(j)))=\expo_{\mathcal K}-2r'\sum_{j=2}^m v_p((j-1)!)-\binom{m}{2}v_p(d_{\mathcal K})$; their invariant factor is~$|H^0(\mathcal K,(\Q_p/\Z_p)(1-j))|$.
\end{rem}

\subsection{Simultaneous substitution in the global trace}

Transporting~$\mathfrak j_{\mathcal K,m}$ across every~$v\mid p$ of~$F$ and substituting its mod-$p^b$ reduction directly into~\eqref{eq:fixedtrace} now links~$P_S^{\ord}$ to our fixed-point pairing.

\begin{defn}[The substituted pairing]\label{def:dagger}
For~$F$ in Setup~\ref{hyp:global}, let~$\mathfrak j_{v,m}$ be the transport of~$\mathfrak j_{\mathcal K,m}$ of Definition~\ref{def:jstar} along the chosen isomorphism~$F_v\cong\mathcal K$ ($v\mid p$), let~$b$ be as in~\eqref{eq:b} and~$\star$ as in Proposition~\ref{prop:mark}, and set in~\eqref{eq:fixedtrace}
\begin{equation}\label{eq:Pdagger}
 \begin{split}
 P^\dagger_S(x,y)&=\mathcal M_{S,b}
      \big((\mathfrak j_{v,m}\bmod p^b)_{v\mid p};x,y\big)\,,\\
 P_{m,S}&=P^\dagger_S(\star)\,,\qquad P_{1,S}=1\,,
 \end{split}
\end{equation}
where~$\mathfrak j_{v,m}\bmod p^b$ is ordinary coefficient reduction in group cohomology.
\end{defn}

\begin{notation}[Global precision and reduction]\label{not:globalheight}
With~$\varsigma_{0,v},\varsigma_{1,v}$ as in Notation~\ref{not:free} at each~$v\mid p$, we choose
\begin{equation}\label{eq:globalheight}
 \begin{split}
  Q&\ge H_m+\expo+b+1\,,\\
  Q_1&\ge Q+\max\{c_0,v_p(m!),\phi,\max_{v\mid p}(\varsigma_{0,v},\varsigma_{1,v})\}\,,
 \end{split}
\end{equation}
and set~$\mathcal H_v(N)=H^{d_v}_{\mathrm{cts}}(G_v^1,A_N)$ and~$P_v=H^{d_v}_{\mathrm{cts}}(G_v^1,\Z_p)_{\tf}$, distinguishing~$\mathcal H_v(b)\xleftarrow{\mathrm{red}_b}\mathcal H_v(N)\xto{z\mapsto z[b]}P_v/p^b P_v$ ($N\ge b+\max(\varsigma_{0,v},\varsigma_{1,v})$).
\end{notation}

\begin{lem}\label{lem:simultaneous}
Suppose~$J_v\in \mathcal H_v(N_v)$ with~$N_v\ge b+\max(\varsigma_{0,v},\varsigma_{1,v})$ and~$a_v^\circ\in H^{d_v}_{\mathrm{cts}}(G_v^1,\Z_p)$ projects to~$p^{\expo_v}u_v J_v[b]\in P_v/p^{\expo_v+b}P_v$ ($u_v\in A_b^\times$). For~$Q_1\ge\expo+b+\max_v(\varsigma_{0,v},\varsigma_{1,v})$ and multilinear maps~$\psi_h:\prod_{v\mid p}\mathcal H_v(h)\to A_h$ ($h=Q_1,b$) commuting with input reduction~$Q_1\to b$, one has
\begin{equation}\label{eq:simultaneous}
 \psi_{Q_1}((a_v^\circ\bmod p^{Q_1})_v)
     \equiv p^{\expo}\Big(\prod_{v\mid p} u_v\Big) \psi_b((J_v\bmod p^b)_v)
                       \pmod {p^{\expo+b}}\,.
\end{equation}
\end{lem}
\begin{proof}
Applying Lemma~\ref{lem:measure} variable by variable factors~$\psi_{Q_1}\bmod p^{\expo+b}$ through~$\prod_{v\mid p}P_v/p^{\expo+b}P_v$. We lift each~$J_v\bmod p^{N_v-\varsigma_{1,v}}$ via~\eqref{eq:liftwindow} to an integral class~$\wt y_v$, and we write~$y_v$ for the image of~$\wt y_v$ in~$P_v$. Since~$b\le N_v-\varsigma_{1,v}$, the reduction of~$\wt y_v$ modulo~$p^b$ agrees with~$J_v\bmod p^b$. We choose~$\wt u_v\in\Z_p^\times$ lifting~$u_v$. The image of~$a_v^\circ$ in~$P_v$ modulo~$p^{\expo+b}$ then has the form~$p^{\expo_v}\wt u_v y_v+p^{\expo_v+b}y'_v$. Every expansion term containing some~$y'_v$ is divisible by~$p^{\sum_v\expo_v+b}=p^{\expo+b}$, and factoring~$p^{\expo}\prod_v\wt u_v$ out of the remaining term evaluates~$\psi_{Q_1}$ modulo~$p^b$ on the integral lifts~$\wt y_v$, matching~$\psi_b((J_v\bmod p^b)_v)$. Since~$\prod_v\wt u_v\equiv\prod_v u_v\pmod{p^b}$, this gives~\eqref{eq:simultaneous}.
\end{proof}

\begin{prop}\label{prop:globalcomp}
Assume that~$Q'$ satisfies~\eqref{eq:Nprime} with~$b$ as in~\eqref{eq:b}. In~$A_{\expo+b}[x,y]$ and~$A_{H_m+b}[x,y]$, one has
\begin{align}
 p^{\expo} P^\dagger_S(x,y)&\unit e_w P_S^{\ord}(\Pi\ell;x,y)
                                    \pmod {p^{\expo+b}}\,,\label{eq:twoeval}\\
 p^{H_m}P^\dagger_S(x,y)&\unit I_m\,p^{\beta_S}D_S(x,y)
                                    \pmod {p^{H_m+b}}\,.\label{eq:twopoly}
\end{align}
\end{prop}
\begin{proof}
We apply Lemma~\ref{lem:simultaneous} with~$N_v=Q'$,~$J_v=\mathfrak j_{v,m}$,~$a_v^\circ=a_v^{\ord}$ (via Theorem~\ref{thm:local}), and~$\psi_h$ extracting each polynomial coefficient of~\eqref{eq:fixedtrace} (which caps against integral~$z_w$ and reduces~$\mathscr Y_s$ from~$Q_1$ to~$b$, commuting with reduction). Combining the resulting congruence~\eqref{eq:simultaneous} with Corollary~\ref{cor:prelocal} ($Q\ge\expo+b$) gives~\eqref{eq:twoeval}. Combining~\eqref{eq:twoeval} with~\eqref{eq:ord} via Proposition~\ref{prop:scalar}(1) yields~\eqref{eq:twopoly}.
\end{proof}

It remains to compute~$v_p(P_{m,S})$ and verify that it matches~$v_p\big(\prod_{j=2}^m B^{\fix}_{\chi_j,S}(\star)\big)=\nu_S<b$ from~\eqref{eq:nu} and~\eqref{eq:unitdet}.

%% file: lichtenbaum/sections/top.tex
\section{Top degree with local coefficients}\label{sec:top}

Two evaluations on the relative fundamental class remain in Part~IV. On each fixed component, we evaluate first on the top degree~$r_U$ of a free abelian unit group~$U$ and then take lower-rank traces, comparing their product with the trace of Lemma~\ref{lem:top} up to a common unit in~$A^\times$ ($A=A_b$). On a boundary face in Section~\ref{sec:first}, we test vanishing after integrating along an upper unipotent radical, requiring a top-degree bound with arbitrary finite~$A$-module coefficients across the radical cohomology filtration.

\subsection{Top-degree cohomology of a cellular action}

\begin{setup}[Chains for the top trace]\label{hyp:top}
Set~$A=A_b$. Let~$J$ be a discrete group acting cellularly on a connected finite-dimensional locally finite cell complex~$Y$ with finitely many cell orbits; after subdivision if needed, closed cells are balls fixed pointwise by their stabilizers. Suppose also that~$J$ acts orientation-preservingly on a contractible~$c$-dimensional oriented manifold with corners~$M$ such that every cell stabilizer~$J_\tau$ acts freely and properly on~$M$ with compact quotient. Let~$L$ be a bounded~$J$-complex of free~$A$-modules equivariantly quasi-isomorphic to~$C_*(M,\partial M;A)$, and set
\begin{equation*}
 B=C_c^\bullet(Y,A)\,,\qquad C=B^\vee=C_*^{\lf}(Y,A)\,,\qquad
 \mathscr T=\Hom_A(L,C)\,,
\end{equation*}
where~$(-)^\vee=\Hom_A(-,A)$, and~$E_J$ denotes~$J$-coinvariants.
\end{setup}

\begin{lem}\label{lem:top}
For every~$A[J]$-module~$E$ finite over~$A$, group hypercohomology satisfies
\begin{equation}\label{eq:tope}
 H^{>c}(J,\mathscr T\otimes_A E)=0\,,\qquad
 H^c(J,\mathscr T\otimes_A E)\cong E_J\,,
\end{equation}
recovering at~$E=A$ the trace determined by the positive fundamental class at each vertex, and for any finite-index subgroup~$J'\subset J$ inducing on top cohomology
\begin{equation}\label{eq:topmaps}
 \begin{split}
 \cor_{J'}^J:E_{J'}&\to E_J\,,\qquad [x]\longmapsto[x]\,,\\
 \res_{J'}^J:E_J&\to E_{J'}\,,\qquad [x]\longmapsto
                                 \sum_{g\in J'\backslash J}[gx]\,.
 \end{split}
\end{equation}
\end{lem}
\begin{proof}
We equip~$E^\vee$ with the contragredient~$J$-action. Self-injectivity of~$A=A_b$ makes~$E\xto{\sim}E^{\vee\vee}$ naturally and~$A^I\otimes_A E\xto{\sim}E^I$ for every index set~$I$, by comparing finite presentations. Since~$L\otimes_A B$ is bounded and termwise free, these isomorphisms identify~$\Hom_A(L\otimes B,A)\otimes_A E\cong\Hom_A(L\otimes B\otimes_A E^\vee,A)$ termwise, and on~$J$-bar chains prior to~$A$-dualization they yield
\begin{equation*}
 \RG(J,\mathscr T\otimes_A E)\cong
   C_*(J;L\otimes_A B\otimes_A E^\vee)^\vee\,,
\end{equation*}
where~$L$ and~$C_*(M,\partial M;A)$ are complexes that are termwise free over~$A$, bounded above, and compute derived tensor products, and there is a quasi-isomorphism~$L\simeq C_*(M,\partial M;A)$. We filter~$C_*(J;L\otimes B\otimes E^\vee)$ by cellular degree~$i$ in~$B$. Then Shapiro's lemma and free simplicial~$J_\tau$-orbits on~$(M,\partial M)$ identify the~$E^1$-contribution of an~$i$-cell~$\tau$ in total degree~$j$ with~$H_{j+i}(J_\tau\backslash(M,\partial M);E^\vee)\otimes\mathrm{or}(\tau)$, which vanishes for~$j+i>c$ and equals~$(E^\vee)^{J_\tau}\otimes\mathrm{or}(\tau)$ at~$j+i=c$ by relative Poincar\'e duality. Hence total homological degrees~$>c$ vanish and only vertices ($i=0$) contribute in degree~$c$. For a~$J$-equivariant family of vertex values~$\lambda_v\in(E^\vee)^{J_v}$, the differential~$d^1$ assigns to each oriented edge~$v\to w$ the difference~$\lambda_w-\lambda_v\in(E^\vee)^{J_{vw}}$, via finite-cover transfer of fundamental chains. For~$a\ge2$, the target of~$d^a$ from the vertex term in total degree~$c$ is a subquotient of the~$E^1$-term for~$a$-cells in total degree~$c-1$, which vanishes since~$c+a-1>c$. No differential enters a vertex term, since no cell has negative dimension. Connectedness of~$Y$ leaves~$H_c\cong(E^\vee)^J=(E_J)^\vee$, whose exact~$A$-dual gives~\eqref{eq:tope} and dualizes restriction and cover-projection on parallel sections to~\eqref{eq:topmaps}.
\end{proof}

\begin{notation}[Top trace and degree]\label{not:trace}
We write~$\Tr_J$ for the trace of Lemma~\ref{lem:top} at~$E=A$.

Let~$D$ be a finite product of cyclic~$p$-groups whose individual orders annihilate~$A$. For a bounded-below complex~$E$ of~$A[J]$-modules on which~$D$ acts trivially, we use the decomposition~$H^*(D\times J,E)\cong\bigoplus_{i\ge0}H^i(D,A)\otimes_A H^{*-i}(J,E)$. We call~$i$ the~$D$-degree, write~$[x]_{\deg D=i}$ and~$[x]_{\deg D\ge i}$ for the components of a class~$x$ of~$D$-degree~$i$ and~$\ge i$, and say that~$x$ has~$D$-degree~$\le i$ if its components of~$D$-degree greater than~$i$ vanish.
\end{notation}

\begin{lem}\label{lem:bidegreetop}
With~$J$,~$c$, and~$\mathscr T$ as in Lemma~\ref{lem:top} (so that~$H^{>c}(J,\mathscr T)=0$), let~$D$ be as above, acting trivially on~$\mathscr T$. Suppose that, for an integer~$\bar h\ge0$,~$W\in H^{c+\bar h}(D\times J,A)$ has~$D$-degree~$\le \bar h$ with~$[W]_{\deg D=\bar h}=e_D\otimes V_J$ for some~$e_D\in H^{\bar h}(D,A)$ and~$V_J\in H^c(J,A)$, and~$z_{\mathrm{ins}}\in H^q(D\times J,\mathscr T)$ has~$D$-degree~$\le q$ with~$[z_{\mathrm{ins}}]_{\deg D=q}=s_D\otimes z_1$ for some~$s_D\in H^q(D,A)$ and~$z_1\in H^0(J,\mathscr T)$, where~$q$ is even.
\begin{enumerate}[label=(\arabic*)]
\item Only bidegrees~$(\bar h,c)$ and~$(q,0)$ contribute to the cup product:
\begin{equation*}
 W\smile z_{\mathrm{ins}}=(e_D s_D)\otimes(V_J\smile z_1)
 \quad\text{in }H^{c+\bar h+q}(D\times J,\mathscr T)\,.
\end{equation*}
\item If~$e_\infty\in H^{\bar h}(D\times J,A)$ satisfies~$[e_\infty]_{\deg D=\bar h}=\epsilon_\infty e_D\otimes1$ with~$\epsilon_\infty\in A^\times$, then
\begin{equation*}
 W\smile z_{\mathrm{ins}}=e_\infty\smile\big(s_D\otimes\epsilon_\infty^{-1}V_J\smile z_1\big)\,.
\end{equation*}
\end{enumerate}
\end{lem}
\begin{proof}
Under~$H^*(D\times J,-)\cong\bigoplus_{i\ge0}H^i(D,A)\otimes_A H^{*-i}(J,-)$, pieces of~$W$ and~$z_{\mathrm{ins}}$ in~$D$-degrees~$i\le \bar h$ and~$j\le q$ carry~$J$-degrees~$c+\bar h-i$ and~$q-j$. Because~$H^{>c}(J,\mathscr T)=0$ by Lemma~\ref{lem:top}, nonvanishing requires~$(c+\bar h-i)+(q-j)\le c$ and hence~$(i,j)=(\bar h,q)$, where evenness of~$q$ commutes~$s_D$ past~$V_J$ to give~(1). Since~$V_J\smile z_1$ already has top~$J$-degree~$c$, every piece of~$e_\infty$ of~$D$-degree~$<\bar h$ has positive~$J$-degree and annihilates~$s_D\otimes(V_J\smile z_1)$, giving~(2).
\end{proof}

\begin{notation}[Trace with a finite quotient]\label{not:extendedtrace}
When~$1\to J\to G\to D\to1$ ($D$ finite) extends the~$J$-action orientation-preservingly to~$G$, set~$G_z=\operatorname{Stab}_G(z)$,~$J_z=G_z\cap J$, and~$D_z=\im(G_z\to D)$ for a finite~$G$-set~$Z$, and let~$\Tr_J^D:H^{c+i}(G,\mathscr T)\to H^i(D,A)$ (and~$\Tr_{J_z}^{D_z}$ on~$G_z$) apply derived~$D$-invariants to~$\Tr_J:\RG(J,\mathscr T)\to A[-c]$.
\end{notation}

\begin{lem}\label{lem:twotransfers}
For~$x\in H^{c+i}(G,\mathscr T\otimes_A A^Z)$ with Shapiro component~$x_z$ at~$z\in Z$, one has
\begin{equation}\label{eq:twotransfers}
 \Tr_J^D(\Sigma_Z x)=
   \sum_{[z]\in G\backslash Z}\cor_{D_z}^D \Tr_{J_z}^{D_z}(x_z)\,,
\end{equation}
compatibly with localization by any even-degree class inflated from~$D$.
\end{lem}
\begin{proof}
On each~$G$-orbit~$G/G_z$, decomposing~$J$-orbits over~$D/D_z$ (with identity fiber~$J/J_z$) yields in~$\mathrm D(A[D])$ the commutative diagram
\begin{equation}\label{eq:transferdiagram}
\begin{tikzcd}[column sep=1.7em,row sep=large]
 \RG(J,\mathscr T\otimes A^{Gz})\arrow[rr,"\sim"]\arrow[d,"\Sigma_{Gz}"']&&
 \operatorname{Coind}_{D_z}^D\RG(J_z,\mathscr T)
              \arrow[d,"\operatorname{Coind}\Tr_{J_z}"]\\
 \RG(J,\mathscr T)\arrow[r,"\Tr_J"']&
 A[-c] & A^{D/D_z}[-c]\arrow[l,"\Sigma"']
\end{tikzcd}
\end{equation}
The top arrow is the Shapiro isomorphism on the identity fiber~$J/J_z$, followed by translation to each fiber over~$\delta D_z$. Changing a lift of~$\delta$ by~$J$ uses~$J$-equivariance, and changing the representative by~$D_z$ gives the coinduction relation for~$G_z/J_z$.

By~\eqref{eq:tope} the source lies in degrees at most~$c$, so its maps to~$A[-c]$ are determined by~$H^c$. In~$(A^{Gz})_J$, we take one point mass per~$J$-orbit, whose class the left path sends to~$1$. On the identity fiber, summation is corestriction from~$J_z$, which sends the oriented generator to~$1$ by~\eqref{eq:topmaps}, and every translated fiber has the same sign since~$G$ preserves orientation. This proves the commutativity of~\eqref{eq:transferdiagram}. Taking derived~$D$-invariants makes the lower summation corestriction from~$D_z$, and summing over the~$G$-orbits gives~\eqref{eq:twotransfers}. The projection formula with classes of~$D$ gives compatibility with~\eqref{eq:locmor}.
\end{proof}

\subsection{Removing the Euclidean translation factor}

Suppose~$(J_i,M_i,Y_i,L_i,c_i)$ satisfy the hypotheses of Lemma~\ref{lem:top} with coefficient complexes~$\mathscr T_i=\Hom_A(L_i,C_*^{\lf}(Y_i,A))$,~$U$ is free abelian of rank~$r_U$ acting via a full translation lattice on~$\R^f$ (tiled translation-invariantly) and trivially elsewhere,~$A[k_0]$ is oriented, and (allowing an empty product)
\begin{equation}\label{eq:centerdata}
 \begin{split}
 J&=U\times\prod_i J_i\,,\qquad Y=\R^f\times\prod_i Y_i\,,\\
 L&\cong A[k_0]\otimes\bigotimes_i L_i\,,\qquad
                  c=r_U-f+k_0+\sum_i c_i\,.
 \end{split}
\end{equation}
The equality for~$Y$ is equivariant on the underlying spaces. We allow the product cell structure or a locally finite equivariant subdivision, and use a common such refinement when comparing two tilings.

\begin{lem}\label{lem:topproduct}
Under~\eqref{eq:centerdata}, formulas~\eqref{eq:tope} and~\eqref{eq:topmaps} hold for the product and compatible product subgroups. For trivial coefficients, the exterior product induces an isomorphism
\begin{equation}\label{eq:topproduct}
 H^{r_U}(U,A)\otimes_A\bigotimes_i H^{c_i}(J_i,\mathscr T_i)
                            \xto{\ \sim\ }H^c(J,\mathscr T)\,.
\end{equation}
\end{lem}
\begin{proof}
For a subdivision, we filter by the dimension of the old cells. Relative to the boundary of each old cell, the subdivision map induces the isomorphism on the orientation line, which is the only nonzero relative homology group. Since taking products over cells is exact, subdivision gives an equivariant quasi-isomorphism on locally finite chains. With these identifications, the exterior product with~$[\R^f]_{\lf}$ defines an equivariant quasi-isomorphism~$C_*^{\lf}(\prod_i Y_i,A)[f]\xto{\sim}C$ between bounded~$A$-flat complexes; they are~$A$-flat because~$\ker p^j=\im p^{b-j}$ holds coordinatewise on products of~$A$. Applying~$\Hom_A(L,-)$ then leaves an acyclic flat cone, which~$-\otimes_A E$ preserves, and shifts degree by~$f-k_0$. Modeling the remaining action on~$\prod_i Y_i$ via the manifold~$(U\otimes_\Z\R)\times\prod_i M_i$ of dimension~$r_U+\sum_i c_i$ (cell stabilizers acquiring~$U$ with compact torus factor~$(U\otimes_\Z\R)/U$) reduces~\eqref{eq:tope}--\eqref{eq:topmaps} to Lemma~\ref{lem:top} at~$c=(r_U+\sum_i c_i)-f+k_0$. On a tuple of vertices the exterior product of the torus and manifold fundamental classes has local degree one with the product orientation. Since these classes agree under the edge transfers, the dual exterior product in~\eqref{eq:topproduct} sends a generator to a generator of the free~$A$-line in~\eqref{eq:tope}.
\end{proof}

\begin{lem}\label{lem:ortraces}
Suppose that the trace of Lemma~\ref{lem:top} is also defined on~$J$. Then its ratio to the trace given by~\eqref{eq:topproduct} lies in~$A^\times$. If the central orientation is fixed, this ratio is invariant under replacing internal groups~$J_i$ by commensurable groups on the same spaces with transfer-compatible orientations.
\end{lem}
\begin{proof}
Both traces identify~$H^c(J,\mathscr T)\cong A$ and commute with~$\cor_{J'}^J=\id_A$ in~\eqref{eq:topmaps} from any common finite-index product subgroup~$J'$, so evaluating both sides on the corestriction of a top generator from~$J'$ gives the same~$A^\times$-ratio across commensurable internal groups.
\end{proof}

\subsection{The last term for a normal subgroup}

\begin{setup}[Integration along a normal subgroup]\label{hyp:integration}
Let~$N$ be a discrete group equipped with a~$J$-action and acting trivially on~$\mathscr T$, such that~$H_i(N,A)$ is finite free over~$A$ for all~$i$ and vanishes for~$i>d_N$, in either setting of Lemmas~\ref{lem:top} and~\ref{lem:topproduct}. Canonical top truncation~$C^\bullet(N,A)\to H^{d_N}(N,A)[-d_N]$ on~$N$-cochains induces maps~$\int_N$ on the cohomology of~$N\rtimes J$ that lower the degree by~$d_N$; for~$x\in H^i(N\rtimes J,A)$, we have~$\int_N x\in H^{i-d_N}(J,H^{d_N}(N,A))$. We use the edge map from the good truncation~$\tau_{\le d_N}C^\bullet(N,A)$, with the~$J$-cochain written first. In bidegree~$(j,d_N)$ it sends~$u\otimes v$ to~$u\otimes[v]$ for~$v\in Z^{d_N}(N,A)$, without an additional shift sign.
\end{setup}

\begin{lem}\label{lem:toprad}
The maps~$\int_N$ give isomorphisms
\begin{equation}\label{eq:toprad}
 H^{c+d_N}(N\rtimes J,\mathscr T)
   \xto{\ \int_N\ }H^c(J,\mathscr T\otimes_A H^{d_N}(N,A))
             \cong H^{d_N}(N,A)_J\,,
\end{equation}
and with~$J$-cochains ordered before~$N$-cochains, every~$x\in H^{c+d_N-a}(N\rtimes J,A)$ and~$\eta\in H^a(J,\mathscr T)$ ($a\in\Z$) satisfy
\begin{equation}\label{eq:radcup}
 \int_N(x\smile\infla\eta)=(-1)^{d_Na}(\int_Nx)\smile\eta\,.
\end{equation}
\end{lem}
\begin{proof}
Because~$H_i(N,A)$ is finite free over~$A$ in every degree, inductively splitting~$N$-coinvariant bar chains into contractible pairs and finite free homology modules shows that~$\mathscr T\otimes_A C^\bullet(N,A)\xto{\sim}C^\bullet(N,\mathscr T)$ in~$\mathrm D(A[J])$. We filter~$C^\bullet(N,A)$ by canonical truncations. Every layer~$H^i(N,A)[-i]$ ($i<d_N$) has~$\RG(J,\mathscr T\otimes_A H^i(N,A)[-i])$ supported in degrees~$\le c+i<c+d_N$ by~\eqref{eq:tope}, leaving~\eqref{eq:toprad} in degree~$c+d_N$. Braiding~$\infla\eta$ ($N$-degree~$0$, total degree~$a$) past the part of~$x$ in~$N$-degree~$d_N$, the only part retained by the truncation, contributes~$(-1)^{d_Na}$, which yields~\eqref{eq:radcup}.
\end{proof}

Equation~\eqref{eq:radcup} will let us detect face vanishing before pulling back to an arithmetic subgroup of the radical, retaining the~$J$-orientation action on~$H^{d_N}(N,A)$ throughout.

%% file: lichtenbaum/sections/rotations.tex
\section{Fixed points of cyclotomic multiplication}\label{sec:rotations}

We now evaluate~$P_{m,S}$ of~\eqref{eq:Pdagger} at the marks~$\star$: in the procyclic case, the regular representation of~$L=F(\mu_p)$ ($e=[L:F]$) produces, at every split place,~$e$ conjugate eigenlines whose unit-group determinant accounts for a full period of characters~$\chi_j$. In the independent-sign case ($p=2$,~$L=F(i)$), pairs of lines play the corresponding role in even rank~$m=2h$. In Sections~\ref{sec:rotations}--\ref{sec:first}, places of~$S$ are written~$x$, since~$s$ denotes a rank.

\subsection{The three formulas}

\begin{notation}[Unit determinants at the marks]\label{not:values}
Retaining the fields and primes of Section~\ref{sec:units}, we set
\begin{equation*}
 \OO=\OO_{F,S\cup\{w\}}\,,\qquad
 \Gamma=\SL_m(\OO)^u\,,\qquad A=A_b\,,
\end{equation*}
let~$E_F,E_L$ be the discrete~$u$- and~$\mathfrak u$-congruence unit groups of~$\OO,\OO_{L,S\cup\{w\}}$, and set~$B_\chi=B_{\chi,S}^{\fix}(\star)\in A$
as in~\eqref{eq:Bfix}. The trivial character is denoted by~$1$,
and its determinant by~$B_1$. When $\epsilon=1$, we set
$B_+=B_{\chi_+}=B_1$ and $B_-=B_{\chi_-}$.
\end{notation}
In~\eqref{eq:residual} below, where~$m=eh+s$ with~$h\ge1$ and~$0<s<e$, we evaluate~$P_{s,S}$ ($P_{1,S}=1$) at the same~$u,S,w,\star$ using~$\mathfrak j_{v,s}\bmod p^b$.

\Needspace{21\baselineskip}
\begin{theorem}[Cyclotomic blocks]\label{thm:rotation}
In each formula let~$m\ge2$ be the rank on the left and take the places of
Setup~\ref{hyp:global}, marks~$\star$ of Proposition~\ref{prop:mark}, and
precision~$b$ of~\eqref{eq:b} for that rank. For simultaneous use take common data
over the prescribed finite range of ranks, reducing coefficients to the indicated
precision. In the procyclic case, set~$e=[L:F]$. For~$m=eh$ in~\eqref{eq:regular}
and~$m=eh+s$ in~\eqref{eq:residual}, with~$h\ge1$ and products
over~$\chi:\Delta=\Gal(L/F)\to\Z_p^\times$, we have
\begin{align}
 P_{eh,S}&\unit B_1^{h-1}\prod_{\chi\ne1}B_\chi^h\,,\label{eq:regular}\\
 P_{eh+s,S}&\unit\left(\prod_\chi B_\chi\right)^h P_{s,S}
                                    \qquad(0<s<e)\,,\label{eq:residual}
\end{align}
and in the independent-sign case with~$m=2h$,
\begin{equation}\label{eq:even}
 P_{2h,S}\unit B_-^h B_+^{h-1}\qquad(h\ge1)\,.
\end{equation}
\end{theorem}

On each fixed component, we first hold fixed the graded ideals and their trivializations modulo~$u$ and sum over the~$p$-adic lattices above them via Theorem~\ref{thm:sum}. Opposing~$D$-degree bounds (for the group~$D$ of Setup~\ref{hyp:rotations}) from Theorem~\ref{thm:sum} and the arithmetic trace isolate the term of top~$D$-degree, which factors into a unit-group determinant times~$P_{s,S}$ with equal oriented values across all base components. The \hyperlink{pf:rotation}{proof of the theorem} evaluates the unit-group determinant via character diagonalization ($\epsilon=0$) or the discrete norm sequence ($\epsilon=1$).

\subsection{Actions on the arithmetic quotient}

We define an action by multiplication by roots of unity on the rational space and record its local linearizations across places.

\begin{setup}[The action of roots of unity]\label{hyp:rotations}
In~\eqref{eq:regular}--\eqref{eq:residual}, write~$m=eh+s$ ($0\le s<e$, including~$e=1$) and let~$D=(C_p)^h$ act on~$L^h\oplus F^s$ by primitive~$p$-th-root multiplication on each~$L$-summand and trivially on~$F^s$. In~\eqref{eq:even}, set~$e=2$,~$s=0$, take the root~$\zeta\in L$ of order~$2^n$ fixed in Section~\ref{sec:rayunits} (so~$\sigma\zeta=\zeta^{-1}$), and let~$D=(C_{2^{n-1}})^h$ act projectively on~$L^h$: generators~$1,\ldots,h-1$ multiply their respective~$L$-coordinates by~$\zeta^2$, and generator~$h$ multiplies every coordinate by~$\zeta$ (its~$2^{n-1}$-st power acting as~$-1$).
\end{setup}

\begin{notation}[The action on split components]\label{not:rotationaction}
We set~$\blkB=D[p]$, write the matrices~$\rho_\delta\in\GL_m(\OO_F)$ in the power basis of the root on each~$L$-factor (commuting products in the projective case), and form~$\Lambda=\Gamma\rtimes D$, which acts projectively at~$w$ and on rational flags. At every split place~$v$, including complex embeddings, we fix an~$L$-place above~$v$ as in Section~\ref{sec:units}. In that embedding we obtain a true linear representation~$\rho_v$ of~$D$, and hence the representation~$(\gamma,\delta)\mapsto\gamma\rho_v(\delta)$ of~$\Lambda$; in the projective case, we first multiply the~$h$-th generator by the scalar~$\zeta^{-1}$.
\end{notation}
In the projective case, let~$X_i$ be the first Chern class of the character of~$D$ sending the~$i$-th generator to the chosen complex image of~$\zeta^2$ and all other generators to~$1$. Then the linearized projective characters have first Chern classes
\begin{equation}\label{eq:evenchars}
 (X_i,-X_i-X_h)_{i<h}\,,\qquad (0,-X_h)
\end{equation}
(rescaling by a common odd unit if another complex image of~$\zeta$ is chosen). For~$v\mid p$, we write~$j_{*,v,m}$ for the transport to~$v$ of~$j_{*,m}$ in~\eqref{eq:jstar}.

\begin{lem}\label{lem:rotact}
Equipping~$\Lambda=\Gamma\rtimes D$ with Setup~\ref{hyp:rotations} (projective on rational flags and at~$w$, and linearized via~$\rho_v$ at split places) defines equivariant data~$a$ and~$y$ for Theorem~\ref{thm:fixed} whose pairing in~$H^0(D,A)=A$ equals~$P_{m,S}$; in the projective case, the~$2h$ characters of~\eqref{eq:evenchars} remain pairwise distinct on~$\blkB=D[2]$.
\end{lem}
\begin{proof}
On the two conjugate embeddings of each~$L$-coordinate, rescaling the~$h$-th generator by~$\zeta^{-1}$ shifts eigenvalues~$(\zeta,\zeta^{-1})$ to~$(1,\zeta^{-2})$ of order dividing~$2^{n-1}$ ($n-1\ge b$), producing~\eqref{eq:evenchars} whose mod-$2$ vectors~$(e_i,e_i+e_h)_{i<h}$ and~$(0,e_h)$ on~$\blkB=D[2]$ are pairwise distinct. Across places in the projective case:
\begin{center}
\small
\begin{tabular}{@{}p{.19\linewidth}p{.745\linewidth}@{}}
\toprule
Place & Action and coefficient \\
\midrule
Complex & Use~$\rho_v$ on~\eqref{eq:offdiag}; common scalars cancel in character ratios and on Hermitian forms modulo homothety.\\[2pt]
$v\mid p$ & Pull~$j_{*,v,m}$ back along integral~$\rho_v$ ($\det\in\mu$);~\eqref{eq:projective} identifies choices of~$L$-place via~$\PP G_\mu$.\\[2pt]
$x\in S$ & Scalars~$c\in\mu_{2^n}$ change the value of~$M_x$ on the determinant of a~$j$-plane by~$jM_x(c)=0$ ($v_2(Nx-1)\ge Q_2+Q_1$,~$Q_1\ge n$); Lemma~\ref{lem:descentchamber} descends~$\mathcal Y_{M_x}$ on framed flags and~$\buildings_x$.\\[2pt]
$w$, flags & Use the projective action directly on subspaces, lattice homothety classes, and~\eqref{eq:pairsector}.\\
\bottomrule
\end{tabular}
\end{center}
The procyclic action is already linear with~$M_x(\mu_p)=0$, and forgetting~$D$ in~$H^0(D,A)=A$ evaluates~$P_{m,S}$ on~$z_w$ by~\eqref{eq:Pdagger}.
\end{proof}

\subsection{Graded lattices and the number of components}

Lifts of~$\blkB$ to~$\Lambda$ correspond to families~$R_\beta=\gamma_\beta\rho_\beta$ ($\gamma_\beta\in\Gamma$) satisfying~$R_\beta R_{\beta'}R_{\beta\beta'}^{-1}=\rho_\beta\rho_{\beta'}\rho_{\beta\beta'}^{-1}$. \phantomsection\label{def:base}We order the associated graded modules at~$v\mid p$ by the~$e$ eigenlines of each~$L$-factor, followed by the residual block when~$s>0$. We call these graded modules, together with their trivializations modulo~$u$ and the total determinant trivialization, the base data of a lift. We call an isomorphism class of base data a base component; it leaves the lattice extension above the graded modules open.

\begin{lem}\label{lem:rotdata}
Every~$\blkB$-lift is rationally conjugate to Setup~\ref{hyp:rotations} (with matching projective multiplier). Its base data consist of~$h$ $\OO_{L,S\cup\{w\}}$-ideals with trivializations modulo~$\mathfrak u$ together with (when~$s>0$) a rank-$s$ projective~$\OO$-module~$P^\flat$ with a trivialization modulo~$u$ and a compatible total~$\OO$-determinant trivialization, having automorphism group
\begin{equation}\label{eq:Pi}
 \mathscr G=\begin{cases}
 \ker(E_L^h\xto{\prod N_{L/F}}E_F)&s=0\,,\\
 \{(\upsilon,g)\in E_L^h\times\GL(P^\flat)^u:(\prod_i N_{L/F}\upsilon_i)\det g=1\}
 &s>0\,.
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Symmetry of scalar multipliers makes the~$R_\beta$ commute. Once~$R_\beta$ is linearized over~$L$ to~$R_\beta^{\mathrm{lin}}$ (dividing the square-root-of-$-1$ generator by~$i$ in the projective case), the idempotents~$e_\chi=|\blkB|^{-1}\sum_{\beta\in\blkB}\chi(\beta)^{-1}R_\beta^{\mathrm{lin}}$ are integral away from~$p$ and match the prescribed mod-$u$ multiplicities, descending by Galois orbits back to~$L^h\oplus F^s$. In the projective case, the nontrivial automorphism~$\sigma$ of~$L$ over~$F$ fixes each~$R_\beta$ and sends~$i$ to~$-i$. Hence~$\sigma(R_\beta^{\mathrm{lin}})=\pm R_\beta^{\mathrm{lin}}$, with sign~$-1$ exactly when the~$h$-th coordinate of~$\beta$ is nontrivial. Since~$\chi(\beta)=\pm1$ is fixed by~$\sigma$, the map~$\sigma$ sends~$e_\chi$ to~$e_{\chi'}$, where the mod-$2$ vector of~$\chi'$ is that of~$\chi$ plus~$e_h$. The Galois orbits are therefore the pairs~$\{e_i,e_i+e_h\}$ ($i<h$) and~$\{0,e_h\}$ of~\eqref{eq:evenchars}. Modulo~$\Gamma$, a lift specifies a~$\blkB$-stable~$\OO$-lattice with determinant trivialization and trivialization modulo~$u$. Since unramified root differences are units, this lattice splits away from~$p$ over~$\OO_{L,S\cup\{w\}}^h\oplus \OO^s$, and at each~$v\mid p$ it is filtered along the~$eh$ ordered eigenlines plus~$P^\flat_v$. These pieces glue to~$h$ $\OO_{L,S\cup\{w\}}$-ideals with trivializations modulo~$\mathfrak u$ and, for~$s>0$, a rank-$s$ projective~$\OO$-module~$P^\flat$ with a trivialization modulo~$u$. The determinant-one automorphisms of these data preserving the trivialization form~\eqref{eq:Pi}; when~$s>0$, they surject onto~$E_L^h$ via rank-one summands of~$P^\flat$.
\end{proof}

We next count the base components before summing over the~$p$-adic lattices above each one.
\begin{notation}[Ray class numbers]\label{not:ray}
Let~$h_L,h_F$ be the~$\mathfrak u$- and~$u$-ray class numbers of~$\OO_{L,S\cup\{w\}}$ and~$\OO$.
\end{notation}

\begin{lem}\label{lem:mass}
The number of base components is
\begin{equation}\label{eq:mass}
 \begin{cases}
    (h_L^h/h_F)[E_F:N_{L/F}E_L]&s=0\,,\\
    h_L^h&s>0\,,
 \end{cases}
\end{equation}
both integers being prime to~$p$.
\end{lem}
\begin{proof}
Because the~$u$-ray class field of~$\OO$ splits completely at~$w$ and~$\Frob_w$ generates~$\Delta=\Gal(L/F)$, the two extensions are linearly disjoint over~$F$ and Chebotarev's theorem makes~$N_{L/F}$ surjective on ray classes. Rank-one~$\OO_{L,S\cup\{w\}}$-modules with a trivialization modulo~$\mathfrak u$ form the ray class group of size~$h_L$, with~$\det_{\OO}(I)=\det_{\OO}(\OO_{L,S\cup\{w\}})\otimes N_{L/F}I$. When~$s=0$, prescribing the total~$\OO$-ray class selects~$h_L^h/h_F$ ideal tuples, on each of which compatible~$\OO$-determinant trivializations mod~$N_{L/F}(E_L^h)$ form a~$E_F/N_{L/F}(E_L^h)$-torsor of size~$[E_F:N_{L/F}E_L]$. When~$s>0$, the~$h$ choices in~$\OO_{L,S\cup\{w\}}$ uniquely determine the class of the determinant with its trivialization modulo~$u$ and the isomorphism class of~$P^\flat$ (unit determinant adjustments on one ideal summand absorbing~$E_F$), giving~$h_L^h$. Finally,~$p\nmid|\Cl(\OO_{L,S\cup\{w\}})|$ by~\eqref{eq:classL}, and~$\OO_{L,S\cup\{w\}}^\times$ and~$\OO^\times$ exhaust~$k_{\mathfrak u}^\times\{p\}$ and~$k_u^\times\{p\}$ by Lemma~\ref{lem:regular}, giving~$p\nmid h_L,h_F$. For~$\upsilon\in E_F\subset E_L$ we
have~$N_{L/F}\upsilon=\upsilon^{[L:F]}$. Thus the finitely generated quotient~$E_F/N_{L/F}E_L$
is killed by~$[L:F]$. Its order is prime to~$p$ when~$\epsilon=0$, since~$[L:F]\mid
p-1$. When~$\epsilon=1$, it is killed by~$2$, so it vanishes by surjectivity of the
norm after~$2$-adic completion (Lemma~\ref{lem:regular}).
\end{proof}

\subsection{The finite set over one component}\label{sec:latticesoverbase}

\begin{notation}[Fixed lattices]\label{not:lattices}
We order the block sizes~$\mathbf n=(n_i)_{i=1}^\nu$ as~$eh$ lines followed by~$s$ (if~$s>0$), take the local groups~$\blkN_v,\blkM_v,\blkD_v,\blkP_v$ and maps~$\iota_v,\varphi_v$ of~\eqref{eq:unigroups} at~$v\mid p$, let~$v_{\mathbf n,v}$ be the transport of the class~$v_{\mathbf n}$ of~\eqref{eq:integral} to~$\blkM_v$. Choose determinant-compatible bases of the graded lattices at each~$v\mid p$, and let~$\psi_v\in\GL_m(F_v)$ be the matrix whose columns are these basis vectors in the ordered block decomposition. In these bases we define
\begin{equation}\label{eq:rhov}
 \psi_v^{\mathrm{gr}}:D\times\mathscr G\longrightarrow \blkP_v\,,
            \qquad(\delta,g)\longmapsto(\rho_v(\delta),g_v)\,.
\end{equation}
Because~$\blkB_0=\rho_v(\blkB)\subseteq\blkB_v=\blkD_v[p]$ separates the~$\nu$ blocks (by distinct~$C_p$-conjugates or~\eqref{eq:evenchars}), the lattices above a fixed base component are parametrized via~$\blkN_v u_{z_v}\mapsto\psi_v u_{z_v}^{-1}\OO_v^m$ by
\begin{equation}\label{eq:Zglobal}
 Z_v=(\blkN_v\backslash\mathbf N(F_v))^{\rho_v(\blkB)}\,,\qquad
 Z=\prod_{v\mid p}Z_v\,.
\end{equation}
\end{notation}
Here~$Z_v$ can exceed~$(\blkN_v\backslash\mathbf N(F_v))^{\blkB_v}$ when~$\rho_v(\blkB)\subsetneq\blkB_v$, but~$W_{\rho_v(\blkB)}=W_{\blkB_v}$ in Theorem~\ref{thm:sum} still holds after transfer. This already happens for~$p=3$,~$e=2$, and~$h=s=1$, where~$\diag(\zeta_p,\zeta_p^2,1)$ with~$\zeta_p$ of order~$3$ imposes fewer integrality relations on upper unitriangular cosets than~$\mu_3^3$.

\begin{lem}\label{lem:rotgroup}
The lifts and conjugacies over one base component form the action groupoid~$(D\times\mathscr G)\ltimes Z$. On this groupoid, both the morphism~$y$ of Theorem~\ref{thm:fixed} and the normal bundle pull back from~$D\times\mathscr G$, and the factors at~$v\mid p$ of the class~$a$ of Theorem~\ref{thm:fixed} are given by the induced actions on~$\psi_v u_{z_v}^{-1}\OO_v^m$.
\end{lem}
\begin{proof}
We choose trivializations~$c_z$ of each recovered lattice~$z\in Z$, compatible with the determinant trivialization and the trivializations modulo~$u$. Then arrows~$z\to\hat z=g\rho_\delta z$ have~$\Gamma$-coordinate
\begin{equation}\label{eq:arrowD}
 c_{\hat z}g\rho_\delta c_z^{-1}\rho_\delta^{-1}
\end{equation}
(scalar multipliers canceling on composition and~$\blkB$-intertwining uniquely recovering~$g\in\mathscr G$), identifying the component groupoid with~$(D\times\mathscr G)\ltimes Z$. At~$v\mid p$, the arrow with~$\Gamma$-coordinate~\eqref{eq:arrowD} acts through the representation of Notation~\ref{not:rotationaction}, that is, by~\eqref{eq:arrowD} multiplied on the right by~$\rho_v(\delta)$. In the~$\SL_m(\OO_v)$-changed bases~$c_z\psi_v u_{z_v}^{-1}$, this action is
\begin{equation*}
 (c_{\hat z}\psi_v u_{\hat z_v}^{-1})^{-1}
 \big(c_{\hat z}g\rho_\delta c_z^{-1}\rho_\delta^{-1}\big)\rho_v(\delta)
 (c_z\psi_v u_{z_v}^{-1})
 =u_{\hat z_v}\rho_v(\delta)g_v u_{z_v}^{-1}\,,
\end{equation*}
where~$\rho_v(\delta)$ on the right is written in the graded bases. Indeed,~$\rho_\delta^{-1}\rho_v(\delta)$ is~$1$ in the linear case and a scalar in the projective case, so the left side equals~$u_{\hat z_v}\psi_v^{-1}g\rho_v(\delta)\psi_v u_{z_v}^{-1}$. In the graded bases,~$g$ acts by~$g_v$, which preserves the blocks and hence commutes with the block scalars~$\rho_v(\delta)$. These changes of bases are compatible with composition. The factor~$\rho_v(\delta)$ on the left cannot be omitted. Let~$z$ be the standard lattice~$\OO^m$ in the power bases of Notation~\ref{not:rotationaction}, with~$c_z=1$, and take~$g=1$ and~$\delta$ with~$\rho_v(\delta)\ne1$. Since~$\rho_\delta$ preserves~$z$, we have~$\hat z=z$, and the~$\Gamma$-coordinate~\eqref{eq:arrowD} is~$1$. However,~$u_{\hat z_v}\rho_v(\delta)g_v u_{z_v}^{-1}=u_{z_v}\rho_v(\delta)u_{z_v}^{-1}\ne1$.
At~$x\in S$, we fix a reference point~$z_{\mathrm{ref}}\in Z$ in the component and set~$d_z=c_zc_{z_{\mathrm{ref}}}^{-1}$, so that~$\det d_z=1$ by the common determinant trivialization. For~$(\delta,g)\in D\times\mathscr G$ with linearized action~$g\rho_x(\delta)$ at~$x$ and~$\hat z=g\rho_\delta z$, we have
\[
 (c_{\hat z}\,g\rho_x(\delta)\,c_z^{-1})d_z
   =d_{\hat z}(c_{z_{\mathrm{ref}}}\,g\rho_x(\delta)\,c_{z_{\mathrm{ref}}}^{-1}).
\]
Since~$M_x(\det g\rho_x(\delta))=0$ by~\eqref{eq:Pi} and Lemma~\ref{lem:rotact}, the~$d_z$ give a natural isomorphism with the pullback of the reference representation, preserving the chamber class by Lemma~\ref{lem:shiftchamber}. At~$w$, we use Lemma~\ref{lem:transportsector} for the reference change of coordinates. The~$d_z$ preserve types, and at infinity they preserve the complex normal orientations.
\end{proof}

\subsection{Summation and the normal Euler class}

\begin{notation}[Dimensions of fixed components]\label{not:normal}
Let~$M_\infty^\blkB$ and~$Y$ be the~$\blkB$-fixed Borel--Serre space and the~$S\cup\{w\}$-building product. We set~$c_v=r_v(\sum_i n_i^2-1)$,~$\bar h_v=2r_v\sum_{i<j}n_i n_j$,~$c=\sum_{v\mid p}c_v$, and~$\bar h=\sum_{v\mid p}\bar h_v=d-c$. We denote the normal Euler class by~$e_\infty\in H^{\bar h}(D\times\mathscr G,A)$, and the product over~$v\mid p$ of the factors of the class~$a$ of Theorem~\ref{thm:fixed}, with~$A^Z$-coefficients, by~$a_Z$.
\end{notation}

\begin{lem}\label{lem:rotbase}
On~$M_\infty^\blkB\times Y$,~$\mathscr G$ satisfies Lemma~\ref{lem:top} with~$\dim M_\infty^\blkB=c$ and normal rank~$\bar h$, and for any solution~$y_{\mathrm{base}}$ of~\eqref{eq:fixedinput} on~$D\times\mathscr G$, the base component contributes to~\eqref{eq:fixedformula}
\begin{equation}\label{eq:baseprojection}
 \Tr_{\mathscr G}^D\!\left(\Sigma_Z(a_Z\smile y_{\mathrm{base}})\right)
  =\Tr_{\mathscr G}^D\!\left((\Sigma_Z a_Z)\smile y_{\mathrm{base}}\right)\,.
\end{equation}
\end{lem}
\begin{proof}
On the fixed spaces,~$D$ acts by unit scalars on the individual blocks. At infinity this holds on block Hermitian forms, and then on their closure by Lemma~\ref{lem:fixedfaces}. At~$x\in S$, the integral projectors split the lattice into the local blocks. At~$w$, we descend these projectors by Galois orbits as in Lemma~\ref{lem:rotdata}; each~$L$-line there carries a lattice over the unramified integer ring, preserved by the roots of unity, and the remaining~$F^s$-block, if present, is fixed. Thus~$D$ acts trivially on~$M_\infty^\blkB\times Y$.

For~$z\in Z$,~\eqref{eq:arrowD} with~$\delta=1$ and~$\hat z=z$ identifies~$J_z=\operatorname{Stab}_{\mathscr G}(z)$ with the centralizer of the corresponding lift in~$\Gamma$, which acts properly with compact quotient by~\eqref{eq:components}. Since~$Z$ is finite,~$J_z$ has finite index in~$\mathscr G$, so properness passes to~$\mathscr G$ and the quotient remains compact. Torsion in the~$u$-congruence kernel would have~$l_u$-power order, since this kernel embeds in a pro-$l_u$ group; a power of a nonidentity torsion element would then have order~$l_u$ in rank~$m$, which is impossible since~$(l_u-1)/[F:\Q]>m$. Thus the action on the product is free. Local finiteness gives finitely many cell orbits in~$Y$, and over the orbit of a cell barycenter, after subdivision to remove inversions, the fiber of the quotient is the compact quotient of~$M_\infty^\blkB$ by the cell stabilizer.

At each complex place, the fixed Hermitian forms with fixed determinant have dimension~$\sum_i n_i^2-1$,
and the off-diagonal blocks give the complementary complex normal directions;
these dimensions give~$c$ and~$\bar h$ and the orientations for
Lemma~\ref{lem:top}. For~$G_z=\operatorname{Stab}_{D\times\mathscr G}(z)$, we
restrict~$y_{\mathrm{base}}$ to~$G_z$ by Lemma~\ref{lem:rotgroup} and
apply Lemma~\ref{lem:twotransfers} with kernel~$\mathscr G$, hence with
$J_z=G_z\cap\mathscr G$ and with~$D_z$ the image of~$G_z$. Summing the
first factor against the common second factor gives
\eqref{eq:baseprojection}.
\end{proof}

We record a pullback formula for classes with permutation coefficients, used both here and in Section~\ref{sec:odd}.

\begin{lem}\label{lem:sumrestriction}
For any (continuous) group homomorphism~$\psi:J\to G$, finite~$G$-set~$Z_1$, and class~$a_{Z_1}$ with~$A^{Z_1}$-coefficients and Shapiro component~$a_z$ at~$z\in Z_1$, the component of~$\psi^*a_{Z_1}$ at~$tz$ ($t\in G$) is~$\psi_t^*a_z$ for~$\psi_t:J_{tz}\to G_z$,~$g\mapsto t^{-1}\psi(g)t$, giving
\[
 \psi^*\cor_{G_z}^{G}a_z
    =\sum_{t\in\psi(J)\backslash G/G_z}
                \cor_{J_{tz}}^J\psi_t^*a_z\,,
\]
and for finitely many maps~$\psi_i:J\to G_i$ with classes~$a_{Z_i}$ on~$Z_i$,
\[
 \Sigma_{\prod_i Z_i}\big(\smile_i\psi_i^*a_{Z_i}\big)
  =\smile_i\psi_i^*(\Sigma_{Z_i}a_{Z_i})\,.
\]
\end{lem}
\begin{proof}
Evaluating~$\psi^*a_{Z_1}$ at~$tz$ on~$J_{tz}$ reads~$a_{Z_1}$ at~$z$ on~$(t^{-1}\psi(g_k))_k$, which right-translation prism homotopy by~$t$ identifies with~$\psi_t^*a_z$; summing over~$G/G_z$ decomposes across~$\psi(J)\backslash G/G_z$ into~$\sum_t\cor_{J_{tz}}^J\psi_t^*a_z$, and~$\bigotimes_i A^{Z_i}\xto{\sim}A^{\prod_i Z_i}$ identifies~$\Sigma_{\prod_i Z_i}$ with~$\bigotimes_i\Sigma_{Z_i}$ compatibly with cup products.
\end{proof}

\begin{notation}[Euler class of the block characters]\label{not:blockeuler}
Let~$c_{1,i}\in H^2(D,A)$ be the first Chern classes of the ordered block characters of~$D$ at a chosen split embedding, and set
\begin{equation}\label{eq:eD}
 e_D=\prod_{i<j}(c_{1,i}-c_{1,j})^{r n_i n_j}\in H^{\bar h}(D,A)\,.
\end{equation}
\end{notation}

\begin{lem}\label{lem:rothigh}
Set~$W=\Sigma_Z a_Z$, and let~$\loc_v:\mathscr G\to\blkM_v$ be the second projection of~\eqref{eq:rhov}. Then~$W$ has~$D$-degree~$\le\bar h$, multiplication by~$e_D$ is split injective on~$H^*(D,A)$, and there exist units~$\epsilon_p,\epsilon_\infty\in A^\times$, independent of the base component, such that
\begin{align}
 [W]_{\deg D\ge\bar h}&=\epsilon_p e_D\otimes V_{\mathscr G}\,,&
 V_{\mathscr G}&=\smile_{v\mid p}\loc_v^*v_{\mathbf n,v}\in H^c(\mathscr G,A)\,,
 \label{eq:highW}\\
 {}[e_\infty]_{\deg D=\bar h}&=\epsilon_\infty e_D\otimes1\,.&&
 \label{eq:highEu}
\end{align}
\end{lem}
\begin{proof}
Applying Lemma~\ref{lem:sumrestriction} across~$v\mid p$ to~$\psi_v^{\mathrm{gr}}:D\times\mathscr G\to\blkP_v$ and the~$A^{Z_v}$-classes with components~$\alpha_{z_v}^*j_{*,v,m}$ gives
\begin{equation}\label{eq:totalW}
 W=\Sigma_Z a_Z=\smile_{v\mid p}(\psi_v^{\mathrm{gr}})^*
   W_{\rho_v(\blkB)}(\varphi_v^*j_{*,v,m})
                     \in H^d(D\times\mathscr G,A)\,.
\end{equation}
Because~$\psi_v^{\mathrm{gr}}$ respects the product decomposition~$D\times\mathscr G\to\blkP_v$, Theorem~\ref{thm:sum}~\eqref{eq:highest} bounds the~$D$-degree of the~$v$-factor by~$\bar h_v$ (even) with top term~$(\rho_v^*\upperEuler)\otimes\loc_v^*v_{\mathbf n,v}$. Proposition~\ref{prop:support}~\eqref{eq:offdiag} evaluates~$e_\infty|_D$ at infinity. Changing complex or~$p$-adic root embeddings rescales~$c_{1,i}-c_{1,j}$ by common units and fixed inversion signs across~$\sum_{v\mid p}r_v=r$, which yields~\eqref{eq:highW}--\eqref{eq:highEu}. Block separation on~$\blkB$ gives split injectivity of~$e_D$ by Lemma~\ref{lem:splitloc}.
\end{proof}

\subsection{Two degree bounds for the relative class}

\begin{notation}[Fixed parabolics and buildings]\label{not:fixedposet}
Let~$\locclass\in H^{\mathrm{even}}(D,A)$ be~\eqref{eq:locelt} for~$\blkB\subset D$, and let~$\mathrm{Par}_F^\blkB\subset\mathrm{Par}$ be the subposet of~$\blkB$-fixed elements of the poset~$\mathrm{Par}$ of Section~\ref{sec:cycles}.
We restrict sectors at~$w$ to starting chains in~$\buildings_w^\blkB$ via Lemma~\ref{lem:transportsector}. At each~$x\in S$, we retain the~$D$-fixed join~$\mathcal J_x$ of the labels of the steps~$V_{\le j}$ ($1\le j<\nu$) and the framed flags inside the last block from Lemma~\ref{lem:centremark}. We set
\begin{equation*}
 X'=\buildings_w^\blkB\times\prod_{x\in S}\buildings_x\,,\qquad
 Y=\buildings_w^\blkB\times\prod_{x\in S}\buildings_x^\blkB\,,\qquad
 \mathscr S_{\mathrm{rel}}=\mathscr S(\mathrm{Par}_F^\blkB)\otimes\bigotimes_{x\in S}\mathscr S(\mathcal J_x)\,,
\end{equation*}
and~$E_{Y'}=\RH_A(\mathscr S_{\mathrm{rel}},C_*^{\lf}(Y',A))$ for~$Y'=Y,X'$. Let~$z'\in H^0(D\times\mathscr G,E_{X'})$ be the input before insertion of the empty flags and~$j_{\fix}:E_Y\to E_{X'}$ the chain inclusion, and set~$k_0=h$ and~$d_{\mathrm{cen}}=\nu-1=eh$ if~$s>0$, and~$k_0=h-1$ and~$d_{\mathrm{cen}}=\nu-1=eh-1$ if~$s=0$.
\end{notation}

\begin{lem}\label{lem:rotbefore}
After inverting~$\locclass$, both~$e_\infty$ and~$(j_{\fix})_*$ are invertible, and there exist~$N\ge0$ ($q=\deg\locclass^N$) and~$\wt z\in H^q(D\times\mathscr G,E_Y)$ of~$D$-degree~$\le q$ satisfying
\begin{equation}\label{eq:relativeupper}
 (j_{\fix})_*\wt z=\locclass^N z'\,,\qquad
 [\wt z]_{\deg D\ge q}=\locclass^N\otimes z_0\,,
 \qquad z_0\in H^0(\mathscr G,E_Y)\,,
\end{equation}
with~$z_0$ uniquely determined by the evaluations of~$z'$ on top cycles and fixed top chambers.
\end{lem}
\begin{proof}
Every linear factor of~$e_D$ divides~$\locclass$ up to a unit, and positive-$\mathscr G$-degree terms of~$e_\infty$ are nilpotent ($\mathscr G$ having finite cohomological dimension on~$M_\infty^\blkB\times Y$), making~$e_\infty$ invertible after inverting~$\locclass$. Because~$\mathrm{Par}_F^\blkB$ subdivides the join of a~$(k_0-1)$-sphere (one height per~$L$-factor plus the last-block minimum, modulo translation, as in Lemma~\ref{lem:subdiv}) with last-block rational flags, Lemma~\ref{lem:fixedtop} concentrates the free homology of~$\mathscr S_{\mathrm{rel}}$ in degree
\begin{equation}\label{eq:equalY}
 k_0+\max(0,s-1)+(m-1)|S|=\dim Y=\dim X'\,.
\end{equation}
Every cell of~$X'\sm Y$ has~$D$-stabilizer~$D'\not\supset\blkB$ killed by a character factor of~$\locclass$, so filtering the coinduced product~$C_*^{\lf}(X',Y;A)$ by cell, flag, and~$\mathscr G$-degrees makes~$(j_{\fix})_*$ an isomorphism after inverting~$\locclass$ and supplies~$\wt z$ with~$(j_{\fix})_*\wt z=\locclass^N z'$. By~\eqref{eq:equalY},~$E_Y\in\mathrm D^{\ge0}$ bounds the~$D$-degree of~$\wt z$ by~$q$. Top-cycle evaluation at fixed top chambers ($\dim X'=\dim Y$ excluding higher boundaries) equates~$(1\otimes\mathrm{ev})[\wt z]_{\deg D=q}$ with~$\locclass^N\otimes\mathrm{ev}(z')$; applying a left inverse to~$\locclass^N$ from the split injectivity of Lemma~\ref{lem:splitloc} recovers~$z_0$ and proves~\eqref{eq:relativeupper}.
\end{proof}

Let~$\mathrm{ins}$ denote empty-flag insertion across~$S$ into~$\mathscr T=\RH_A(\mathscr S(\mathrm{Par}_F^\blkB),C_*^{\lf}(Y,A))$, and set~$y_{\mathrm{base}}=\mathrm{ins}(\wt z)/(\locclass^N e_\infty)$.

\begin{lem}\label{lem:rotvalue}
The class~$y_{\mathrm{base}}$ solves~\eqref{eq:fixedinput} on~$D\times\mathscr G$,~$W\smile y_{\mathrm{base}}$ is inflated from~$\mathscr G$, and the base component contributes to~$P_{m,S}$
\begin{equation}\label{eq:onecomponent}
 \frac{\epsilon_p}{\epsilon_\infty}
 \Tr_{\mathscr G}\big(V_{\mathscr G}\smile\mathrm{ins}(z_0)\big)\in A\,.
\end{equation}
\end{lem}
\begin{proof}
Composing~$(j_{\fix})_*\wt z=\locclass^N z'$ with~$\mathrm{ins}$ and~$\buildings_w^\blkB\into\buildings_w$ (Lemma~\ref{lem:transportsector}) verifies~$e_\infty j_{\fix}(y_{\mathrm{base}})=r_\lambda y$ on~$D\times\mathscr G$, where~$r_\lambda y$ is the restriction of the class~$y$ of~\eqref{eq:fixedinput} to the fixed locus, transported to the base component as in Lemma~\ref{lem:rotgroup}. Here the inclusion of~\eqref{eq:fixedinput} is the composite of the chain inclusion~$j_{\fix}$ of Notation~\ref{not:fixedposet}, taken after~$\mathrm{ins}$, with the map induced by~$\buildings_w^\blkB\into\buildings_w$. The equality~$\dim X'=\dim Y$ is used only for the first map, in Lemma~\ref{lem:rotbefore}. Because~$\mathrm{ins}$ preserves~$D$-degrees, applying Lemma~\ref{lem:bidegreetop}(2) with~$J=\mathscr G$,~$V_J=\epsilon_p V_{\mathscr G}$, with~$e_D$ and~$\epsilon_\infty$ as in~\eqref{eq:eD} and~\eqref{eq:highEu},~$z_{\mathrm{ins}}=\mathrm{ins}(\wt z)$,~$s_D=\locclass^N$, and~$z_1=\mathrm{ins}(z_0)$ via~\eqref{eq:highW}--\eqref{eq:highEu} and~\eqref{eq:relativeupper} yields in ordinary cohomology
\begin{equation}\label{eq:ordinaryW}
 W\smile\mathrm{ins}(\wt z)=
 e_\infty\smile\left(\locclass^N\otimes
 \frac{\epsilon_p}{\epsilon_\infty}V_{\mathscr G}\smile\mathrm{ins}(z_0)\right)\,,
\end{equation}
so dividing by~$\locclass^N e_\infty$ leaves~$1\otimes(\epsilon_p/\epsilon_\infty)(V_{\mathscr G}\smile\mathrm{ins}(z_0))$ and~$\Tr_{\mathscr G}^D$ in~\eqref{eq:baseprojection} evaluates~\eqref{eq:onecomponent}.
\end{proof}

%% file: lichtenbaum/sections/factors.tex
\subsection{Separating the units and the last block}\label{sec:separateunits}

\begin{notation}[The maps~$a_L$ and~$a_U$]\label{not:central}
When~$s=0$, we take~$U=\mathscr G$, omitting internal factors. For~$s>0$, we set~$U=E_L^h$,~$G_s=\SL(P^\flat)^u$, and pass to the finite-index subgroup
\begin{equation}\label{eq:Uc}
 U\times G_s\into\mathscr G\,,\qquad
 (\upsilon,g)\longmapsto\left((\upsilon_i^s)_i,\left(\prod_i N_{L/F}\upsilon_i\right)^{-1}g\right)\,.
\end{equation}
Let~$a_L:E_L\to A^{r+|S|}$ be given by the rows~$(\Pi^*,(M_x)_{x\in S})$ at the chosen~$L$-places above~$p$ and~$S$, and set~$a_F=a_L|_{E_F}$. On~$E_L/p^b E_L$, written additively, we define
\begin{equation*}
 a_L^\Delta:E_L/p^bE_L\longrightarrow\prod_{\delta\in\Delta}A^{r+|S|}\,,\qquad
 \bar\upsilon\longmapsto(a_L(\delta \upsilon))_{\delta\in\Delta}\,.
\end{equation*}
When~$s>0$, we set~$a_U=(a_L^\Delta)^{\times h}$ on~$(E_L/p^bE_L)^h$. When~$s=0$, we define~$a_U$ by precomposing~$(a_L^\Delta)^{\times h}$ with the natural map~$U/p^bU\to(E_L/p^bE_L)^h$ induced by~$U=\mathscr G\subset E_L^h$ and omitting the final copy of~$A^{r+|S|}$; on~$\mathscr G$ this copy equals the negative sum of the remaining~$eh-1$ copies, since~$\prod_i N_{L/F}\upsilon_i=1$.

For each rank~$i\ge0$, let~$y^{(i)}_w$ be the class corresponding to~$y_w$ of~\eqref{eq:pairsector} in rank~$i$ ($y^{(0)}_w=y^{(1)}_w=1$). Above~$p$, we set~$\theta_v=\bigwedge^{r_v}\Pi_v^*$.
\end{notation}

\begin{lem}\label{lem:rotseparate}
On a base component with~$P^\flat=\OO^s$, the scalar~\eqref{eq:onecomponent} equals an~$A^\times$-multiple of~$\det(a_U)P_{s,S}$ when~$s>0$, and of~$\det(a_U)$ when~$s=0$.
\end{lem}
\begin{proof}
Dirichlet's unit theorem gives~$\rank E_F=r+|S|$,~$\rank E_L=e(r+|S|)$, and~$\rank U=d_{\mathrm{cen}}(r+|S|)$, and for~$s>0$ the injection~\eqref{eq:Uc} has prime-to-$p$ index~$s^{d_{\mathrm{cen}}(r+|S|)}\in k^\times$ ($0<s<e\mid p-1$), multiplying the trace by a unit via~\eqref{eq:topmaps}. At~$w$, the field~$L\otimes_F F_w$ is unramified of degree~$e$ over~$F_w$, so the uniformizer~$\varpi_w$ of~$F_w$ is a uniformizer of each~$L$-factor. We restrict starting chains to~$\buildings_w^\blkB$ by Lemmas~\ref{lem:sectors} and~\ref{lem:transportsector}. We fix an~$\OO_{L\otimes_F F_w}$-basis of each~$L$-factor, an~$\OO_{F_w}$-basis of~$\OO_{L\otimes_F F_w}$, which gives~$e$ basis vectors in each~$L$-factor, and a decomposition of the last block into rational lines. For a flag of sums of these~$h+s$ summands, the map~\eqref{eq:sector} in the resulting adapted basis adds~$u_i$ to all~$e$ coordinates of each~$L$-factor contained in~$W_i$. On the fixed apartment we therefore use one coordinate for each~$L$-factor, equal to its~$e$ equal coordinates, and one coordinate for each line of the last block, modulo~$\R\one$. In the additive norm coordinates of Lemma~\ref{lem:sectors}, an element of~$(L\otimes_F F_w)^\times$ acting on one~$L$-factor translates its coordinate by the negative of its normalized valuation in~$L\otimes_F F_w$, and not by the negative of the valuation of its norm, which is~$e$ times larger. For a total order of the~$h+s$ summands, the sector directions are the indicator vectors of the proper initial sets. These vectors form a basis of~$\Z^{h+s}/\Z\one$, so the sector map is injective on each cone with determinant~$\pm1$. The closed cones of the~$(h+s)!$ total orders cover the fixed apartment and have pairwise disjoint interiors. As in Lemma~\ref{lem:aptvalue}, the signs of the orders cancel those of the alternating sum of the corresponding full flags, and starting chains of positive degree do not contribute. In the subdivision of a full flag, exactly one maximal chain of faces, obtained by deleting the smallest subspace successively, is sent by~$W_*$ to a nondegenerate flag, so~$W_*$ has degree one on these top cycles. Hence each such top cycle evaluates over~$\Z$ to the locally finite fundamental class of the fixed apartment with coefficient~$\pm1$. In particular, no multiple of~$e$ occurs, and for~$p=2$ and~$e=2$ no even multiple occurs. If~$s>0$, the linear isomorphism taking the~$h$ coordinates minus the mean of the last~$s$ coordinates and the last~$s$ coordinates minus their mean has topological degree~$\pm1$ on the real fixed apartment. It separates the factor~$\R^{k_0}$ ($k_0=h$) from the mean-zero last-block coordinates, on which Lemma~\ref{lem:aptvalue} in rank~$s$ gives~$y^{(s)}_w$. If~$s=0$, the~$h$ coordinates modulo~$\R\one$ already form~$\R^{k_0}$ ($k_0=h-1$). By the Solomon--Tits theorem, the apartments of rational line decompositions of the last block, joined with the sphere of heights, generate the top homology of the fixed flag complex. By Lemma~\ref{lem:rotbefore},~$z_0$ is determined by its evaluations on these top cycles, so the~$w$-factor of~$z_0$ is, up to sign,
\begin{equation}\label{eq:inertfactor}
 [\R^{k_0}]_{\lf}\boxtimes y^{(s)}_w\,.
\end{equation}
At each~$x\in S$, let~$t_1,\ldots,t_{eh}$ be the scalars by which~$U$ acts on the ordered lines at~$x$. We set~$\eta_j=\sum_{i\le j}M_x(t_i)$ for~$1\le j\le d_{\mathrm{cen}}$; when~$s>0$, an~$n_{\mathrm{pl}}$-plane in the last block then translates by~$(1-n_{\mathrm{pl}}/s)\eta_{d_{\mathrm{cen}}}$. The unitriangular change from~$\overline{M_x(t_i)}=\bar\eta_i-\bar\eta_{i-1}$ to~$\bar\eta_i$ ($1\le i\le d_{\mathrm{cen}}$,~$\bar\eta_0=0$) preserves the ordered exterior product. Hence applying Lemma~\ref{lem:centremark} and factoring out~$[\R^{d_{\mathrm{cen}}}]_{\lf}$ gives
\begin{equation}\label{eq:splitfactor}
 \left(\bigwedge_{j=1}^{d_{\mathrm{cen}}}\bar\eta_j\right)
            \boxtimes Y^{(s)}_{M_x,x}
\end{equation}
($Y^{(0)}_{M_x,x}=Y^{(1)}_{M_x,x}=1$). Above~$p$,~\eqref{eq:alllines} ($s=0$) and~\eqref{eq:centralfactor} ($s>0$, where the~$s$-th powers in~\eqref{eq:Uc} rescale~$M_x$ by~$s\in k^\times$) supply~$\prod_{v\mid p}\theta_v$ across the~$d_{\mathrm{cen}}$ unit coordinates paired with~$\mathfrak j_{v,s}$ on~$G_s$. Set~$d_{\mathrm{last}}=r(s^2-1)$ if~$s\ge1$ and~$d_{\mathrm{last}}=0$ if~$s=0$.

Lemma~\ref{lem:topproduct} requires~$U$ to act on~$\R^f$ through a full translation lattice. The valuations of~$E_L$ at the places of~$L$ above~$S\cup\{w\}$ form a subgroup of finite index in the integer lattice, since the class group of~$\OO_L$ and the residue field at~$\mathfrak u$ are finite. The translations by~$U$ are rational linear functions of these valuations, so their image is discrete. It is a full lattice once this linear map is surjective over~$\R$, and we check this place by place. If~$s>0$, the translation of the~$h$ coordinates at~$w$ is, up to a common sign, given by the matrix~$sI_h+e\one\one^{\top}$ applied to the valuations of the~$\upsilon_i$ in~$L\otimes_FF_w$, and this matrix has determinant~$s^{h-1}m\ne0$. At~$x\in S$, the same computation gives the matrix~$sI_{eh}+\one\one^{\top}$ in the valuations of the~$eh$ conjugates of the~$\upsilon_i$ at~$x$, of determinant~$s^{eh-1}m\ne0$. If~$s=0$, let~$\upsilon\in E_L^h$ and~$\nu=\prod_iN_{L/F}\upsilon_i\in E_F$. Then~$(\upsilon_i^{eh}\nu^{-1})_i$ lies in~$\mathscr G=U$ by~\eqref{eq:Pi}. Since~$\nu$ translates all coordinates at each place by the same amount, the translation of~$(\upsilon_i^{eh}\nu^{-1})_i$ modulo~$\R\one$ is~$eh$ times that of~$\upsilon$. The translations of~$E_L^h$ modulo~$\R\one$ span~$\R^f$, since their valuations span the integer lattice up to finite index. This proves the lattice condition. We only use nondegeneracy over~$\R$ here, so no division by~$m$ occurs in~$A$.

For~$P^\flat=\OO^s$ (existing by ray-norm surjectivity), the parameters~$r_U=d_{\mathrm{cen}}(r+|S|)$,~$f=k_0+d_{\mathrm{cen}}|S|$, and~$c=rd_{\mathrm{cen}}+d_{\mathrm{last}}$ ($r_U-f+k_0=rd_{\mathrm{cen}}$) in Lemma~\ref{lem:topproduct}~\eqref{eq:topproduct} factor the trace into a unit times~$\det(a_U)P_{s,S}$ (or~$\det(a_U)$ when~$s=0$).
\end{proof}

\subsection{Independence of the ideal classes}\label{sec:idealindependence}

To sum~\eqref{eq:onecomponent} across~\eqref{eq:mass}, we check that its value in~$A$ is independent of the base component.

\begin{lem}\label{lem:rotideals}
With fixed orderings of field factors and split embeddings, the scalar~\eqref{eq:onecomponent} takes the same value in~$A$ on every base component of~\eqref{eq:mass}.
\end{lem}
\begin{proof}
Following~\eqref{or:units}, we compare the traces in~\eqref{eq:onecomponent} directly (Lemma~\ref{lem:ortraces} ensuring commensurability invariance). When~$s=0$, identifying rational coordinates via~$L^h$ identifies~$\mathscr G$ in~\eqref{eq:Pi} across all base components. For a second base component, write~$\theta_0,\theta_2$ for the determinant trivializations of the reference and second components on the common rational determinant line. At~$x\in S$ compare the second component to the reference component by the identity on~$L^h$ in rational coordinates, so that its determinant in the two trivializations is~$b_x=\theta_0/\theta_2\in F_x^\times$. Since~$x$ splits completely in~$L$ and~$M_x$ is surjective on~$\OO_x^\times$, there is~$y_x\in(L\otimes_F F_x)^\times$ that is a unit in one~$L$-factor, equal to~$1$ in the others, and satisfies~$M_x(N_{L/F}y_x)=-M_x(b_x)$. By weak approximation, we choose~$y\in L^\times$ close to~$y_x$ at each~$x\in S$, a unit at the places above~$p$ and~$w$, and~$y\equiv1\pmod{\mathfrak u}$. We replace the first of the~$h$ ideals of the second component by its product with~$y$, via multiplication by~$y$ on the first~$L$-coordinate. This gives an isomorphic base datum, since~$y\equiv1\pmod{\mathfrak u}$, and it does not change the identification of~$\mathscr G$, since~$\mathscr G$ acts by diagonal~$L$-scalars. Transporting the determinant trivialization gives~$\theta'_2=\theta_2/N_{L/F}(y)$, so the new comparison determinant is~$b'_x=\theta_0/\theta'_2=b_xN_{L/F}(y)$, and~$M_x(b'_x)=0$. The replacement changes the data at the complex places and at~$p$ and~$w$ only by the diagonal changes treated in~(i)--(iii).
\begin{enumerate}[label=(\roman*)]
\item Diagonal complex basis changes act by nonzero complex ratios of positive real determinant on~\eqref{eq:offdiag}, preserving~\eqref{eq:fixedor} and~$\epsilon_p/\epsilon_\infty$.
\item Diagonal graded actions at~$v\mid p$ leave~\eqref{eq:rhov} and~$V_{\mathscr G}$ of~\eqref{eq:highW} unchanged.
\item Height translations at~$w$ preserve real apartment orientation and the roofs of Lemma~\ref{lem:sectors} (Lemma~\ref{lem:transportsector}).
\item At~$x\in S$, Lemma~\ref{lem:shiftchamber} applies to the comparison map, since~$M_x(b'_x)=0$. Thus label-origin shifts at~$x$ cancel by~\eqref{eq:framechange}, and chain rotations at~$x$ cancel by Lemma~\ref{lem:shiftchamber}.
\end{enumerate}
Together,~(i)--(iv) show that~$z_0$ and the trace in~$A$ are unchanged under these identifications.

When~$s>0$, we compare the reference component~$(\mathfrak A_i^0,\OO^s)$ with any other component, represented by Chebotarev selection of distinct completely split primes~$\mathfrak l_i=N_{L/F}\mathfrak L_i$ outside~$p,u,S,w$ as
\begin{equation}\label{eq:idealpair}
 \mathfrak A_i=\mathfrak L_i^{-1}\mathfrak A_i^0\,,\qquad
 P^\flat=\left(\prod_{i=1}^h\mathfrak l_i\right)\oplus \OO^{s-1}\,,\qquad
 N_{L/F}\mathfrak L_i=\mathfrak l_i\,,
\end{equation}
with unchanged total determinant lattice, determinant trivialization, and trivializations modulo~$u$. Let~$\mathscr G^0$ and~$\mathscr G'$ be the automorphism groups~$\mathscr G$ of~\eqref{eq:Pi} of the reference component and of the component~\eqref{eq:idealpair}, respectively. For $(\upsilon_i)\in E_L^h$ the matrix
$\diag((\prod_i N_{L/F}\upsilon_i)^{-1},1,\ldots,1)$ preserves both
$\OO^s$ and $P^\flat$ and reduces to the identity at $u$. Thus
$J=\mathscr G^0\cap\mathscr G'$ surjects onto $E_L^h$. Computing the two
indices $[\mathscr G^0:J]$ and $[\mathscr G':J]$ in the kernels gives~$[\SL_s(\OO)^u:\SL_s(\OO)^u\cap\SL(P^\flat)^u]$ and~$[\SL(P^\flat)^u:\SL_s(\OO)^u\cap\SL(P^\flat)^u]$, respectively.
Since~$P^\flat_{\mathfrak q}=\OO_{\mathfrak q}^s$ for~$\mathfrak q\notin\{\mathfrak l_1,\ldots,\mathfrak l_h\}$ and~$\OO_{\mathfrak l_i}^s/P^\flat_{\mathfrak l_i}\cong \OO_{\mathfrak l_i}/\mathfrak l_i \OO_{\mathfrak l_i}$, Lemma~\ref{lem:colengthindex} shows that both indices are equal to
\begin{equation}\label{eq:idealindex}
 \prod_{i=1}^h(1+N\mathfrak l_i+\cdots+(N\mathfrak l_i)^{s-1})
 \equiv s^h\bmod p\,,
\end{equation}
which lies in~$k^\times$ because~$1\le s<e\le p-1$ and complete splitting in~$F(\mu_p)$ gives~$N\mathfrak l_i\equiv1\pmod p$. On~$J$, all local data at~$\infty,p,w,S$ and hence all top-cycle evaluations defining~$z_0$ coincide. By the detection argument on top cycles and fixed top chambers in the proof of Lemma~\ref{lem:rotbefore}, applied after restriction to~$J$, the two restrictions of~$z_0$ to~$J$ agree (and remain equal after~$\mathrm{ins}$). Let~$c_{\mathrm{ref}}$ and~$c_{\mathrm{comp}}$ denote the values of~\eqref{eq:onecomponent} for~$\mathscr G^0$ and~$\mathscr G'$, respectively. Then~\eqref{eq:topmaps} gives~$[\mathscr G^0:J]c_{\mathrm{ref}}=[\mathscr G':J]c_{\mathrm{comp}}$, and canceling~$s^h\in k^\times$ proves~$c_{\mathrm{ref}}=c_{\mathrm{comp}}$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The determinant on the unit group}\label{sec:unitdet}

We set~$U_-=\ker(N_{L/F}:E_L\to E_F)$.

\begin{proof}[\proofanchor{pf:rotation}Proof of Theorem~\ref{thm:rotation}]
Lemma~\ref{lem:rotseparate} evaluates the single component value~\eqref{eq:onecomponent} at~$P^\flat=\OO^s$. Combining Lemmas~\ref{lem:rotact},~\ref{lem:rotvalue},~\ref{lem:rotideals}, and~\ref{lem:mass} with Theorem~\ref{thm:fixed} and~\eqref{eq:injectloc}, we multiply this value by the unit~\eqref{eq:mass} and obtain~$P_{m,S}\unit\det(a_U)$ when~$s=0$ and~$P_{m,S}\unit\det(a_U)P_{s,S}$ when~$s>0$.

In the procyclic case ($A=k$,~$e\mid p-1$),~$\Delta$-eigenvectors~$\upsilon$ satisfy~$a_L(\delta \upsilon)=\chi(\delta)a_L(\upsilon)$ with invertible character matrix~$(\chi(\delta))_{\delta,\chi}$, whose inverse is~$(e^{-1}\chi(\delta)^{-1})_{\chi,\delta}$, diagonalizing~$a_U$ into~$h$ copies of~$a_L|_{Y_\chi}$ of determinant~$B_\chi$ when~$s>0$. When~$s=0$, taking~$\ker(\prod_i N_{L/F})$ and omitting the last row block removes one trivial-character copy~$(B_1)$. This proves~\eqref{eq:regular}--\eqref{eq:residual}.

In the independent-sign case ($A=A_b$,~$e=2$,~$s=0$), surjectivity of~$N_{L/F}:E_L\onto E_F$ (Lemma~\ref{lem:mass}) yields the split free-abelian exact sequence
\begin{equation}\label{eq:normkernel}
 0\longrightarrow U_-^h\longrightarrow\mathscr G
           \xto{(N_{L/F}\upsilon_i)_{i<h}} E_F^{h-1}\longrightarrow0\,.
\end{equation}
Replacing the conjugate row block in each of the first~$h-1$ pairs by the row sum
\begin{equation}\label{eq:sumrows}
 a_L(\upsilon)+a_L(\sigma \upsilon)=a_F(N_{L/F}\upsilon)
\end{equation}
(an~$A$-invertible row operation) annihilates~$U_-^h$ on the~$h-1$ sum blocks and induces~$a_F^{\oplus(h-1)}$ on~$E_F^{h-1}$; the~$h$ retained blocks restrict on~$U_-^h$ to~$(a_L|_{U_-})^{\oplus h}$, and the resulting block-upper-triangular matrix has determinant~$B_-^h B_+^{h-1}$ up to a unit, proving~\eqref{eq:even}.
\end{proof}

%% file: lichtenbaum/sections/odd.tex
\section{Two successive fixed loci for \texorpdfstring{$p=2$}{p = 2}}\label{sec:odd}

In the independent-sign case ($p=2$,~$L=F(i)$) of odd rank~$m=2h+1$, the final line prevents Setup~\ref{hyp:rotations} from acting projectively on~$L^h\oplus F$ all at once. We therefore perform two nested fixed-point localizations: we first separate the final line by an involution and extend the resulting sum over graph lattices to an enlarged abelian quotient, and we then separate the~$h$ planes. Retaining~$\OO,E_F,E_L$ from Section~\ref{sec:rotations}, we denote by~$H_L,H_F$ the~$\mathfrak u$- and~$u$-ray class groups of~$\OO_{L,S\cup\{w\}}$ and~$\OO$, of orders~$h_L,h_F$ (Section~\ref{sec:rotations}).

\Needspace{13\baselineskip}
\begin{theorem}[Odd rank with an independent sign]\label{thm:odd}
Suppose~$p=2$ with cyclotomic image~\eqref{eq:sign}, let~$m=2h+1$ ($h\ge1$),~$l=2h$,~$b=2l+1$,~$A=A_b$, and~$n\ge b+1$. With the places and rows~$(\Pi^*,(M_x)_{x\in S})$ of Theorem~\ref{thm:rotation}, the trace~\eqref{eq:Pdagger} and unit determinants~\eqref{eq:Bfix} satisfy
\begin{equation}\label{eq:odd}
 P_{2h+1,S}\unit B_-^h B_+^h\quad\text{in }A\,.
\end{equation}
\end{theorem}

Because the two fixed-point steps invert different classes, we construct an extended trace~$\mathcal J$ (Lemma~\ref{lem:oddmiddle}) in an intermediate localized ring whose pullback to the first cyclic group recovers~$P_{2h+1,S}$ and whose image under further localization is evaluated by a second fixed-point calculation as a constant in~$A$. Injectivity of the rightward localization then determines~$\mathcal J$ in the intermediate ring, and the \hyperlink{pf:odd}{proof of the theorem} evaluates the resulting determinant on a single plane via the norm sequence.

\subsection{The two localizations}

\begin{notation}[Groups in odd rank]\label{not:odd}
Let~$C=C_{2^n}$ (written additively) act on~$L^h\oplus F$ via~$R_\gamma$ ($\gamma\in C$) multiplying~$L^h$ by~$\zeta^\gamma$ for the root~$\zeta\in L$ of order~$2^n$ fixed in Section~\ref{sec:rayunits} and fixing~$F$, fix a complex image~$\zeta_\infty$ of~$\zeta$, and set~$X=c_1(\gamma\mapsto\zeta_\infty^\gamma)$, so~$\blkB_1=C[2]$ acts by~$g_-=\diag(-1_l,1)$. We set~$D=(C_{2^{n-1}})^h$,~$\blkB_2=D[2]$,~$\Phi=C\times D$,~$\blkB_{12}=\blkB_1\times\blkB_2$,~$\iota_\Phi:C\to\Phi$,~$\iota_\Phi(\gamma)=(\gamma;0,\ldots,0,\bar\gamma)$ ($\bar\gamma=\gamma\bmod 2^{n-1}$),~$Y_i=c_1(\delta\mapsto\zeta_\infty^{2\delta_i})$, and let~$t_1,t_2\in H^{\mathrm{even}}(\Phi,A)$ be the products of~$c_1$ over all~$\Phi$-characters nontrivial on~$\blkB_1$ and~$\blkB_{12}$, respectively.
\end{notation}
We consider the diagram
\begin{equation}\label{eq:tworings}
\begin{tikzcd}[column sep=1.8em,row sep=1.5em]
 A \arrow[d,hook] & A\arrow[l,equal]\arrow[r,equal]\arrow[d,hook] & A\arrow[d,hook]\\
 H^*(C,A)[1/X]& H^*(\Phi,A)[1/t_1]\arrow[l,"\iota_\Phi^*"']\arrow[r,hook,"\loc"]&
 H^*(\Phi,A)[1/t_2]\,.
\end{tikzcd}
\end{equation}

\begin{lem}\label{lem:oddrings}
Diagram~\eqref{eq:tworings} is well defined and commutative with injective vertical maps and rightward localization, but~$\iota_\Phi^*$ does not extend to~$H^*(\Phi,A)[1/t_2]$.
\end{lem}
\begin{proof}
Because~$b<n$, we have~$b\le n-1$, and Lemma~\ref{lem:splitloc} applies to both~$C$ and~$\Phi$. Every linear factor~$d_X X+\sum_i d_i Y_i$ of~$t_1$ has~$d_X$ odd and pulls back along~$\iota_\Phi$ ($\iota_\Phi^*Y_h=2X$,~$\iota_\Phi^*Y_{i<h}=0$) to~$(d_X+2d_h)X$ with~$d_X+2d_h$ odd. Moreover,~$t_1\mid t_2$, and every factor of~$t_2$ has at least one odd coefficient. These facts give well-definedness, commutativity, and injectivity. On the other hand,~$\iota_\Phi^*$ does not extend to~$H^*(\Phi,A)[1/t_2]$, since~$Y_h\mid t_2$ pulls back to~$2X$ with~$(2X)^b=0$.
\end{proof}

\subsection{The first fixed locus}

On each plane, we use the~$\OO$-basis~$(1,\zeta)$ of the order~$\OO[\zeta]$. Multiplication by~$\zeta$ has matrix~$\left(\begin{smallmatrix}0&-1\\1&\Tr_{L/F}\zeta\end{smallmatrix}\right)$ since~$N_{L/F}\zeta=1$, so~$R_\gamma\in\SL_m(\OO)$. This order agrees with~$\OO_{L,S\cup\{w\}}$ at~$u$, where~$\zeta-\zeta^{-1}$ is a unit, but differs from~$\OO_{L,S\cup\{w\}}$ at every dyadic place, where the two split components of~$\zeta$ both reduce to~$1$. We set~$\Gamma=\SL_m(\OO)^u$, and let~$\mathfrak a_0\in H_F$ denote the~$\OO$-determinant class of~$\OO_{L,S\cup\{w\}}^h$ with its standard trivialization modulo~$\mathfrak u$.

\begin{lem}\label{lem:oddgraph}
Each~$\mathfrak a\in H_F$ determines a unique rank-$l$~$\OO$-module~$I$ with a trivialization modulo~$u$, of determinant class~$\mathfrak a$, with quotient line~$J_0=(\det I)^\vee$. Set~$\mathscr G_I=\Aut_{\OO}(I)^u$,~$I_{F_v}=I\otimes_{\OO} F_v$,~$I_v=I\otimes_{\OO}\OO_v$,~$J_{0,v}=J_0\otimes_{\OO}\OO_v$, and
\begin{equation}\label{eq:outZ}
 Z_{\mathrm{out},v}=\Hom_{\OO_v}(J_{0,v},I_{F_v}/I_v)[2]
\end{equation}
($v\mid2$). Then the~$\blkB_1$-lifts and conjugacies over~$\mathfrak a$ form~$(\mathscr G_I\rtimes C)\ltimes\prod_{v\mid2}Z_{\mathrm{out},v}$, where an element acting on~$I_{F_v}\oplus J_{0,v}$ by blocks~$(\psi_1,\psi_0)$ acts on~$Z_{\mathrm{out},v}$ by~$\eta\mapsto \psi_1 \eta \psi_0^{-1}$.
\end{lem}
\begin{proof}
The mod-$u$ multiplicities of~$g_-$ are~$(l,1)$. The class~$\mathfrak a=[\det I]\in H_F$ of the determinant with its trivialization modulo~$u$ determines the first block with its trivialization modulo~$u$ up to isomorphism. To see this, we use Steinitz decompositions and an isomorphism of determinants compatible with the trivializations to obtain an isomorphism with this determinant; its discrepancy on the trivializations modulo~$u$ lies in~$\SL_l(k_u)$. For rank-one summands~$P_i,P_j$, the reduction of~$\Hom_{\OO}(P_i,P_j)$ surjects onto the corresponding space over~$k_u$ by projectivity, so elementary matrices lift to determinant-one transvections. As~$l=2h\ge2$, these correct the discrepancy. We choose a representative~$I$ for each class, realized as the~$\OO$-restriction of~$h$ $\OO_{L,S\cup\{w\}}$-ideals with trivializations modulo~$\mathfrak u$ via Lemma~\ref{lem:mass}, and we equip~$I\oplus J_0$ with~$R_\gamma^I$. Here~$J_0=(\det I)^\vee$, and the full determinant-preserving group is
\begin{equation}\label{eq:PIodd}
 \mathscr G_I=\Aut_{\OO}(I)^u\,,\qquad \widehat g=(g,(\det g)^{-1})
\end{equation}
(retaining all determinants in~$E_F$, since~$[E_F:E_F^l]=l^{r+|S|}$ is even). Away from~$2$,~$\frac12(1\pm g_-)$ splits lattices. At~$v\mid2$, lattices~$\{(\xi,t)\in I_{F_v}\oplus J_{0,v}:\xi\bmod I_v=\eta(t)\}$ stabilized by~$g_-$ ($\eta=-\eta$) correspond bijectively to~$\eta\in Z_{\mathrm{out},v}$, with trivializations~$c_z$ intertwining~$\hat z=\widehat g R_\gamma^I z$ via~$c_{\hat z}\widehat g R_\gamma^I c_z^{-1}R_\gamma^{-1}\in\Gamma$ ($\gamma\in C$).
\end{proof}

For each~$\mathfrak a\in H_F$, we fix the module~$I$, the action~$R_\gamma^I$ on~$I\oplus J_0$, the elements~$\widehat g$ of~\eqref{eq:PIodd}, and the trivializations~$c_z$ chosen in the proof of Lemma~\ref{lem:oddgraph}.

\subsection{Extending the first trace}

Let~$M_1,\buildings_1$ be the~$g_-$-fixed parts of~$M$ and~$\buildings$ ($w,S$), set~$k_1=2rl$ ($\dim M_1=d-k_1$), and form~$\wt\Lambda_I=\mathscr G_I\rtimes\Phi$. In~$\wt\Lambda_I$, the group~$C$ commutes with~$\mathscr G_I$, and the group~$D$ acts on~$\mathscr G_I$ by conjugation through~$T_\delta^I=(\zeta^{2\delta_i+\delta_h})_{i<h}\oplus\zeta^{\delta_h}$ on the first block, for~$\delta=(\delta_i)\in D$. The matrices~$\diag(T_\delta^I,1)$ define an action on~$M_1,\buildings_1$ and~$g_-$-fixed flags because their ambiguity is a power of~$g_-$. Along~$\iota_\Phi$, they agree with~$R_\gamma^I$ modulo~$\langle g_-\rangle$. At every dyadic, split~$S$-, or complex place~$v$ with chosen~$L$-root~$\zeta_v$, we set
\begin{equation}\label{eq:oddlinear}
 (g,\gamma,\delta)\longmapsto
   \widehat g\,\diag(\zeta_v^{\,\gamma-\delta_h}T_{\delta}^I,1)\,.
\end{equation}

\begin{lem}\label{lem:oddextend}
Let~$\iota_I:\mathscr G_I\rtimes C\to\wt\Lambda_I$ send~$(g,\gamma)$ to~$(g,\iota_\Phi(\gamma))$. Formula~\eqref{eq:oddlinear} defines a representation of~$\wt\Lambda_I$ restricting along~$\iota_I$ to~$\widehat g R_\gamma^I$. It gives a class~$W_I\in H^d(\wt\Lambda_I,A)$ whose~$\iota_I$-pullback equals the sum over~$\prod_{v\mid2}Z_{\mathrm{out},v}$ of the original classes~$a$ of Theorem~\ref{thm:fixed}.
\end{lem}
\begin{proof}
Carrying~$\delta_h+\delta'_h$ past~$2^{n-1}$ flips the signs of~$T_\delta^I$ and~$\zeta_v^{\gamma-\delta_h}$ simultaneously. This proves multiplicativity in~\eqref{eq:oddlinear}, and at~$\delta=(0,\ldots,0,\bar\gamma)$ the first block is~$g R_\gamma^I|_I$. Since the determinant belongs to~$\mu_{2^n}$, its value under~$M_x$ is zero for every~$x\in S$.

For~$v\mid2$, a matrix with blocks~$(\psi_1,\psi_0)$ sends the graph lattice of~$\eta$ to that of~$\psi_1\eta\psi_0^{-1}$ in~\eqref{eq:outZ}. Each graph lattice is an extension of~$J_{0,v}$ by~$I_v$. Its determinant is therefore canonically~$\det I_v\otimes J_{0,v}$, which evaluation maps isomorphically onto~$\OO_v$ since~$J_0=(\det I)^\vee$. We choose bases of these lattices whose exterior products map to~$1$ under this isomorphism, compatibly with the trivializations~$c_z$. Changes between such bases then lie in~$\SL_m(\OO_v)$, and on each graph stabilizer the resulting integral representation takes values in~$G_\mu$. We pull back~$j_{*,v,m}$ there and use Shapiro's lemma over the orbits to obtain a class with coefficients~$A^{Z_{\mathrm{out},v}}$. Summing the coefficients and taking the ordered cup product over~$v\mid2$ defines~$W_I$. Lemma~\ref{lem:sumrestriction} gives the asserted pullback along~$\iota_I$.
\end{proof}

Let~$V_1,V_0$ be the first block and the final line of~\eqref{eq:oddlinear} at complex places, set
\begin{equation}\label{eq:oddEuler}
 E_1=\prod_{v\mid\infty}c_l(\Hom_\C(V_0,V_1))
                 \in H^{k_1}(\wt\Lambda_I,A)\,,
\end{equation}
set~$\buildings^\circ=\buildings_{1,w}\times\prod_{x\in S}\buildings_x$, and let~$j_1$ include~$C_*^{\lf}(\buildings_1,A)$ into~$C_*^{\lf}(\buildings^\circ,A)$.

\begin{lem}\label{lem:oddfirst}
Pulling~$E_1$ back along~$\iota_I$ recovers the~$g_-$-normal Euler class, and both~$E_1$ and~$j_1$ become invertible over~$\wt\Lambda_I$ after inverting~$t_1$.
\end{lem}
\begin{proof}
Schur-complement coordinates~$\bigl(\begin{smallmatrix}H&v\\v^*&z\end{smallmatrix}\bigr)\mapsto(H,z-v^*H^{-1}v,H^{-1}v)$ transform~$H^{-1}v$ under~$\diag(\psi_1,\psi_0)$ by~$H^{-1}v\mapsto \psi_1 H^{-1}v\,\psi_0^{-1}$, identifying~\eqref{eq:normal} with~\eqref{eq:oddEuler}. Because finite-index graph stabilizers in~$\mathscr G_I$ act cocompactly on~$M_1\times\buildings_1$ by~\eqref{eq:components},~$\wt\Lambda_I$ acts properly and cocompactly on~$M_1\times\buildings_1$. Let~$J\subset\wt\Lambda_I$ be finite. Since~$\mathscr G_I$ is torsion-free,~$J$ embeds into~$\Phi$. If~$\bar J\not\supset\blkB_1$, a character of~$\Phi/\bar J$ nontrivial on~$\blkB_1$ gives~$t_1|_J=0$. Otherwise the involution~$g_-$ generating~$\blkB_1$ lifts to~$(1,g_-)$, since it centralizes~$\mathscr G_I$, and it acts by~$-1$ on~$\Hom_\C(V_0,V_1)$. Each of the~$rl$ characters of~$J$ on the normal space extends to~$\Phi$, so~$E_1|_J$ divides~$t_1^{rl}|_J$. The involution moves every cell outside~$\buildings_1$, whence a factor of~$t_1$ vanishes on each such cell stabilizer in~$J$. Corollary~\ref{cor:cellnerve} for locally finite chains and Lemma~\ref{lem:nerve} on~$M_1\times\buildings_1$ now give both assertions.
\end{proof}

Restricting sectors to starting chains in~$\buildings_{1,w}$ and split chambers via~\eqref{eq:oddlinear} defines~$\rho_1 y$ on~$\buildings^\circ$, and Lemma~\ref{lem:oddfirst} supplies a unique~$y_{1,I}$ solving
\begin{equation}\label{eq:oddfirst}
 E_1 j_1 y_{1,I}=\rho_1 y\,,\qquad
     \deg y_{1,I}=-k_1\,.
\end{equation}

\begin{lem}\label{lem:oddmiddle}
Under the pairing against the~$\Phi$-equivariant relative fundamental class of~$\mathscr G_I$ on~$M_1\times\buildings_1$,
\begin{equation}\label{eq:middleodd}
 \mathcal J=\sum_{\mathfrak a\in H_F}
       \langle y_{1,I}, W_I\rangle
          \in\big(H^*(\Phi,A)[1/t_1]\big)^0
 \qquad\text{satisfies}\qquad \iota_\Phi^*\mathcal J=P_{m,S}\,.
\end{equation}
\end{lem}
\begin{proof}
The degrees of~$W_I$ and~$y_{1,I}$ are~$d$ and~$-k_1$, and taking the trace subtracts~$\dim M_1=d-k_1$, which gives degree zero. Since~$k_1=2rl$ is even, we may place~$W_I$ first. The map~$\iota_I$ is the identity on~$\mathscr G_I$ and covers~$\iota_\Phi$, and the two trace morphisms agree on restriction by the common oriented vertex class and~\eqref{eq:equivarianttop}. This also holds with~$t_1$ inverted, since every factor restricts to a unit times~$X$.

We set~$Z_{\mathrm{out}}=\prod_{v\mid2}Z_{\mathrm{out},v}$. By Lemma~\ref{lem:oddextend}, we have~$\iota_I^*W_I=\Sigma_{Z_{\mathrm{out}}}a_{Z_{\mathrm{out}}}$, where~$a_{Z_{\mathrm{out}}}$ is the class with coefficients~$A^{Z_{\mathrm{out}}}$ whose Shapiro components~$a_z$ are the original classes~$a$ of Theorem~\ref{thm:fixed}.
For a graph stabilizer~$G_z$, we set~$J_z=G_z\cap\mathscr G_I$ and~$C_z=\im(G_z\to C)$, restrict~\eqref{eq:oddfirst} to~$G_z$, include the starting building at~$w$, and transport by~$c_z$.
Since the sector augmentation and~\eqref{eq:oddlinear} on the graph of~$\iota_\Phi$ recover the restriction to~$G_z$ of the morphism~$y$ of Theorem~\ref{thm:fixed} and Lemma~\ref{lem:oddfirst} identifies the normal operator, uniqueness in~\eqref{eq:fixedinput} gives~$y_z$.
By the projection formula and Lemma~\ref{lem:twotransfers},
\[
 \iota_\Phi^*\langle y_{1,I},W_I\rangle
   =\sum_{[z]}\cor_{C_z}^C\Tr_{J_z}^{C_z}(a_z\smile y_z).
\]
Summing over $\mathfrak a\in H_F$ gives $P_{m,S}$.
\end{proof}

\subsection{The second fixed locus}

We map~$\mathcal J$ into~$H^*(\Phi,A)[1/t_2]$ and let~$E_2,k_2,j_2,\rho_2$ be the normal Euler class in~$M_1$, the codimension, the building-chain inclusion into~$\buildings_1$, and the group/flag restriction on a second fixed component.

\begin{lem}\label{lem:oddboth}
Theorem~\ref{thm:fixed} applies to~$\mathscr G_I\to\wt\Lambda_I\to\Phi$ on~$M_1\times\buildings_1$ with~$\blkB_{12}\subset\Phi$ (reducing to lifts of~$\blkB_2$). On each lift centralizer, after inverting~$t_2$, a relative class~$y_{2,I}$ of degree~$-k_1-k_2$ on the second fixed component satisfies~$E_2j_2y_{2,I}=\rho_2y_{1,I}$ if and only if it satisfies
\begin{equation}\label{eq:oddboth}
 (E_1|\,\smile E_2)(j_1j_2)y_{2,I}=\rho_2 \rho_1 y\,.
\end{equation}
\end{lem}
\begin{proof}
We apply the proof of Theorem~\ref{thm:fixed} to the first fixed space. For a finite subgroup of~$\wt\Lambda_I$, we take the matrices~$\widehat g\diag(T_\delta^I,1)$ and their products with~$g_-$. They form a finite group, since the multiplier is at most the sign on the first block, and their common fixed points in the original space are exactly the required fixed points in~$M_1\times\buildings_1$. Thus the convexity and corner arguments of Lemma~\ref{lem:fixedfaces} apply on the~$g_-$-stable faces. The first fixed space inherits the orientation of~\eqref{eq:fixedor}, and the moving blocks inside it have the complex orientations of~\eqref{eq:oddlinear}, so the normal-disk calculation of Proposition~\ref{prop:support} uses the positive vertex classes of this first space. By Lemma~\ref{lem:oddfirst}, properness and cocompactness hold, and the lift of~$\blkB_1$ is central and unique, so adjoining it identifies lifts of~$\blkB_2$ with lifts of~$\blkB_{12}$.

We choose~$N\ge0$ so that~$t_1^N y_{1,I}$ is represented before localization, in degree~$-k_1+N\deg t_1$, and apply Theorem~\ref{thm:fixed} to this representative. Since~$t_1\mid t_2$, the projection formula lets us divide the resulting identity by~$t_1^N$ after inverting~$t_2$. Two representatives of the same localized input agree after multiplication by a further power of~$t_1$, so the identity is independent of the choice. Restricting~\eqref{eq:oddfirst} gives~$\rho_2\rho_1y=(E_1|)j_1\rho_2 y_{1,I}$, and multiplying~$E_2 j_2 y_{2,I}=\rho_2 y_{1,I}$ by~$(E_1|)j_1$ gives~\eqref{eq:oddboth}. Conversely, restriction to this centralizer preserves the inverse of~$E_1 j_1$ from Lemma~\ref{lem:oddfirst}, since the image of~$t_1$ is invertible after inverting~$t_2$; hence~\eqref{eq:oddboth} implies~$E_2 j_2 y_{2,I}=\rho_2 y_{1,I}$.
\end{proof}

At each~$v\mid2$, let~$Z_{\mathrm{in},v}$ be the set of~$\blkB_2$-stable~$I_{F_v}$-lattices~$I'$ with the prescribed~$l$ graded lines, and set~$Z_{\mathrm{in}}=\prod_{v\mid2}Z_{\mathrm{in},v}$.

\begin{lem}\label{lem:oddtuples}
Over~$\mathfrak a\in H_F$, isomorphism classes of base data of~$\blkB_2$-lifts correspond bijectively to tuples
\begin{equation}\label{eq:oddclasses}
 (\mathfrak b_i)_{i=1}^h\in H_L^h\,,\qquad
 \mathfrak a_0\prod_{i=1}^h N_{L/F}\mathfrak b_i=\mathfrak a\,,
\end{equation}
each occurring once across~$\mathfrak a\in H_F$ with graded automorphism group~$U=E_L^h$, and at~$\zeta_\infty$ the ordered line characters of~$\Phi$ have first Chern classes
\begin{equation}\label{eq:oddchars}
 (c_{1,1},\ldots,c_{1,m})=
 \big((X+Y_i,X-Y_i-Y_h)_{i<h},\, X,X-Y_h,\,0\big)\,,
\end{equation}
separating all~$m$ lines on~$\blkB_{12}$.
\end{lem}
\begin{proof}
For any~$\blkB_2$-lift~$(g_\beta,\beta)$,~$(\det g_\beta)^2=1$ and~$u$-congruence force~$\det g_\beta=1$. The lift equation preserves the commutators and squares of the operators~$T_\beta^I$. The first~$h-1$ signs distinguish the planes, and the last operator, of square~$-1$, gives each plane an~$L$-line structure; for~$h=1$ it defines the~$L$-structure on the single plane. In the projector calculation of Lemma~\ref{lem:rotdata}, we use~$g_\beta T_\beta^I$ on the first block and divide the last operator over~$L$ by a primitive fourth root of unity. The projectors have denominators dividing~$|\blkB_2|$, so they split the rational space and the lattice away from~$2$, with ranks prescribed by reduction at~$u$. At a dyadic place, we intersect with the successive spans of the ordered eigenlines and take the graded lattices. Gluing these graded lines to the data away from~$2$ gives~$h$ $\OO_{L,S\cup\{w\}}$-ideals~$(\mathfrak b_i)$ with trivializations modulo~$\mathfrak u$. The ordered product of graded determinants equals~$\det I$, and changing an~$L$-generator scales the corresponding~$F$-determinant by its norm; these two facts give~\eqref{eq:oddclasses}, determining~$\mathfrak a$. Conversely, the class of the determinant with its trivialization modulo~$u$ determines the~$\OO$-module with its trivialization modulo~$u$, so each reconstructed internal lattice admits an isomorphism to~$I$ compatible with the trivializations. The graded automorphisms are~$U=E_L^h$, with inverse product norm on~$J_0$, and the modifications at dyadic places preserve the trivialization modulo~$u$. By the lifting argument in Lemma~\ref{lem:oddgraph}, we choose an isomorphism~$f_z$ compatible with the trivializations from each reconstructed lattice to~$I$, extending it by its inverse determinant on the final line. Over a fixed tuple~$(\mathfrak b_i)$, the ordered tensor product of the graded determinants identifies the determinants of all reconstructed lattices with one line. We fix one reconstructed lattice over the tuple and identify this line with~$\det I$ by the determinant of its isomorphism to~$I$. For any other reconstructed lattice~$z$, the determinant of~$f_z$ differs from this identification by some~$\theta_z\in\OO^\times$ with~$\theta_z\equiv1\pmod u$, because both are compatible with the trivializations modulo~$u$. We compose~$f_z$ with an automorphism of~$I$ that acts by~$\theta_z^{-1}$ on a rank-one direct summand of a Steinitz decomposition. Then every~$\det f_z$ is the fixed identification. Hence the final line is the same~$J_0$ for all reconstructed lattices over the tuple, and~$U$ acts on it only through~$(\prod_iN_{L/F}\upsilon_i)^{-1}$. Write~$T_\delta$ for the operator on the reconstructed sum of $L$-lines given by the same coordinatewise multipliers as~$T_\delta^I$ on~$I$. These choices identify the internal groupoid with~$(\Phi\times U)\ltimes Z_{\mathrm{in}}$ (with~$Z_{\mathrm{in}}=\prod_{v\mid2}Z_{\mathrm{in},v}$ as defined before the lemma) via~$f_{\hat z}\upsilon T_\delta f_z^{-1}(T_\delta^I)^{-1}\in\mathscr G_I$, turning~\eqref{eq:oddlinear} into~$\diag(\upsilon\zeta_v^{\gamma-\delta_h}T_\delta,(\prod_i N_{L/F}\upsilon_i)^{-1})$ whose~$\Phi$-exponents~$(\gamma+2\delta_i,\gamma-2\delta_i-2\delta_h)_{i<h}$ and~$(\gamma,\gamma-2\delta_h,0)$ produce~\eqref{eq:oddchars}, pairwise distinct modulo~$2$ on~$\blkB_{12}$.
\end{proof}

\subsection{The sum over the two sets of lattices}

For each reconstructed internal lattice~$z$, we keep the isomorphism~$f_z$ to~$I$ chosen in the proof of Lemma~\ref{lem:oddtuples}. At each~$v\mid2$, let~$Z_{\mathrm{pair},v}\to Z_{\mathrm{in},v}$ have fiber over~$I'\in Z_{\mathrm{in},v}$
\begin{equation}\label{eq:twosets}
 z_{\mathrm{out}}\in\Hom_{\OO_v}(J_{0,v},I_{F_v}/I')[2]\,.
\end{equation}
We impose no~$\blkB_2$-invariance on~$z_{\mathrm{out}}$. For~$h=1$, choose generators~$e_1,e_2,e_3$ of the three graded lattices along the ordered eigenlines. Write~$I'=\OO_v e_1+\OO_v e_2'$ with~$e_2'=e_2+g_{12}e_1/2$, and represent the outer graph by~$e_3+(g_{13}e_1+g_{23}e_2')/2$, where~$g_{12},g_{13},g_{23}\in\OO_v$. Already in this case, the internal involution shifts~$e_2'$ to~$-e_2'+g_{12}e_1$ and sends~$g_{13}\mapsto g_{13}+g_{12}g_{23}\pmod2$, so~$\blkD_v[2]$ fixes only pairs with~$g_{12}g_{23}\equiv0\pmod2$; the extra orbits vanish after transfer.

\begin{lem}\label{lem:oddpairs}
At each~$v\mid2$, the two successive sums on an internal component of Lemma~\ref{lem:oddtuples} compose to~$\Sigma_{Z_{\mathrm{pair},v}}$, yielding on~$\Phi\times U$ the pullback of the sum~$W_{\blkD_v[2]}(\varphi_v^*j_{*,v,m})$ of~\eqref{eq:Wlattice}.
\end{lem}
\begin{proof}
Pulling~\eqref{eq:outZ} back via~$f_z:I'\xto{\sim}I_v$ and its determinant dual identifies the outer fiber with~\eqref{eq:twosets} and composes the two equivariant coefficient sums
\begin{equation}\label{eq:pairsum}
 A^{Z_{\mathrm{pair},v}}\xto{\ \sum_{\mathrm{fiber}}\ } A^{Z_{\mathrm{in},v}}
               \xto{\ \Sigma_{Z_{\mathrm{in},v}}\ } A
\end{equation}
into~$\Sigma_{Z_{\mathrm{pair},v}}$ by transitivity of transfer. The group~$\blkP_v=\blkD_v\times \blkT_m$, with~$\blkD_v=\mu_{2^n}^m$, acts on the set of pairs: a block map~$(\psi_1,\psi_0)$ carries the internal lattice to~$\psi_1 I'$ and the graph to~$\psi_1 z_{\mathrm{out}} \psi_0^{-1}$ modulo~$\psi_1 I'$. The diagonal action commutes with the internal signs and preserves the condition~$2z_{\mathrm{out}}=0$. On the stabilizer~$\blkP_z$ of a pair, the integral action in the basis given by~$u_z^{-1}$ is~$\alpha_z=u_z\iota_v(-)u_z^{-1}$ as in~\eqref{eq:Wlattice}. The coefficient is~$a_z=\alpha_z^*j_{*,v,m}$, since successive changes of bases cancel at the intermediate lattice, using the determinant dual on the last line.

Every full-flag lattice in~$Z_{\blkD_v[2]}$ gives a pair. On the first block the internal involutions are signs up to a common unit, and~$\diag(-1_l,1)$ forces~$2z_{\mathrm{out}}=0$. For any extra orbit, we choose~$\beta\in\blkD_v[2]\sm\blkP_z$ and~$\delta\in\blkD_v$ with~$\delta^{2^{n-1}}=\beta$. The central subgroup~$\langle\delta\rangle$ has order~$2^n$, so Lemma~\ref{lem:centralcor} gives~$\cor_{\blkP_z}^{\blkP_v}a_z=0$ since~$b\le n$. The sum on~$\blkP_v$ is therefore~$W_{\blkD_v[2]}(\varphi_v^*j_{*,v,m})$. Pulling it back along~$\Phi\times U\to\blkP_v$ gives the composite sum by Lemma~\ref{lem:sumrestriction}, which also covers orbits that split on restriction.
\end{proof}

Factoring~$j_1 j_2$ through the final fixed building~$Y$ ($\buildings_{12,w}$ at~$w$) as
\begin{equation}\label{eq:oddtargets}
 Y \lhook\joinrel\xto{\ j'\ } \buildings'=\buildings_{12,w}\times\prod_{x\in S}\buildings_x
   \lhook\joinrel\xto{\ j''\ } \buildings^\circ=\buildings_{1,w}\times\prod_{x\in S}\buildings_x
\end{equation}
gives~$\dim Y=\dim\buildings'=h+l|S|$. We evaluate the top coefficients in~$\buildings'$ before the dimension at~$w$ increases from~$h$ to~$l$ under~$j''$. We take sector starting chains in~$\buildings_{12,w}$ by Lemma~\ref{lem:transportsector}. At~$S$, we retain the labels of the steps between blocks under~\eqref{eq:oddlinear}; this gives a class~$z'$ on~$\buildings'$ before empty-flag insertion, which is independent of the sheet by Lemma~\ref{lem:shiftchamber}. We set~$y'=\mathrm{ins} z'$ after insertion. Let~$M_{12}$ be the~$rl$-dimensional final fixed space at infinity.

\begin{lem}\label{lem:oddinput}
Both normal Euler classes extend to~$\Phi\times U$ with product~$E_{12}$ over all ordered pairs~$1\le i<j\le m$, and after inverting~$t_2$ there exists~$y_{\mathrm{base}}$ on~$\Phi\times U$ whose restriction to every sheet solves~\eqref{eq:oddboth}.
\end{lem}
\begin{proof}
Since insertion commutes with the building inclusion,~$\rho_2\rho_1y=j''y'$. Meanwhile,~$E_1$ supplies pairs~$(i,m)$ ($i\le l$,~$k_1=2rl$) and Cholesky factorization~$H=T^*D_0 T$ on the first block supplies~$E_2$ over pairs~$(i,j)$ ($1\le i<j\le l$,~$k_2=2r\binom{l}{2}$,~$k_1+k_2=d-rl$,~$\tau_{k_1}\tau_{k_2}=\tau_{k_1+k_2}$), multiplying to~$E_{12}$ on~$\Phi\times U$. Each factor of~$E_{12}|_\Phi$ divides~$t_2$ up to a unit, and the positive-$U$-degree ideal is nilpotent since~$U$ is free abelian of finite rank; thus~$E_{12}$ becomes invertible. For~$j'$, let~$J\subset\Phi\times U$ be finite, so that~$J\subset\Phi$ by torsion-freeness of~$U$. For each cell outside~$Y$, with stabilizer~$J'\subset J$, some element of~$\blkB_{12}$ moves the cell, since stabilizers fix cells pointwise. A character of~$\Phi/J'$ detecting this element supplies a factor of~$t_2$ restricting to zero on~$J'$.
By Corollary~\ref{cor:cellnerve},~$t_2^{1+\dim\buildings'}$ kills the relative locally finite chains on every such~$J$. On the contractible space~$M_{12}\times Y$, the stabilizer of an internal sheet acts properly and cocompactly by~\eqref{eq:components} applied to the second fixed locus. It has finite index in~$\Phi\times U$, so Lemma~\ref{lem:nerve} applies to this group.
A uniform power thus kills the relative chains over~$\Phi\times U$, so~$j'$ becomes invertible. We solve~$E_{12}j'y_{\mathrm{base}}=y'$ and apply~$j''$; since~$j''j'=j_1j_2$, this gives~\eqref{eq:oddboth} on each sheet.
\end{proof}

\subsection{Scalar contributions and pullback to the cyclic subgroup}

Evaluating each internal tuple~\eqref{eq:oddclasses} on~$\Phi\times U$ now produces a constant in~$A$. We take the sum of these constants in the right-hand ring of~\eqref{eq:tworings}.

\begin{lem}\label{lem:oddscalar}
With~$a_L$ from Section~\ref{sec:separateunits}, each tuple~\eqref{eq:oddclasses} contributes to~$\mathcal J$ in~$H^*(\Phi,A)[1/t_2]$ an~$A^\times$-multiple of~$\det\big(\upsilon\mapsto(a_L(\upsilon),a_L(\sigma \upsilon))\big)^h$.
\end{lem}
\begin{proof}
We set~$G'=\Phi\times U$ and let~$G'_z$ be a sheet stabilizer. By~\eqref{eq:oddboth} and uniqueness in Theorem~\ref{thm:fixed}, the relative class on this sheet is~$\res_{G'_z}y_{\mathrm{base}}$. For a class~$a_z$ in the place of~$a$ in~\eqref{eq:fixedformula}, we may therefore use
\[
 \cor_{G'_z}^{G'}(a_z\smile\res_{G'_z}y_{\mathrm{base}})
   =(\cor_{G'_z}^{G'}a_z)\smile y_{\mathrm{base}}
\]
after inverting~$t_2$, by clearing an even denominator. Lemma~\ref{lem:twotransfers} identifies the sum of the traces with the trace of this sum, and the two sums of function coefficients in~\eqref{eq:pairsum} count each pair once.

We apply Lemma~\ref{lem:oddpairs} at each~$v\mid2$ and take the ordered cup product by Lemma~\ref{lem:sumrestriction}, obtaining~$W\in H^d(\Phi\times U,A)$. In the pullback of the summed class, the scalar entries in~\eqref{eq:oddchars} depend only on~$\Phi$ and the conjugate unit entries only on~$U$. Thus~\eqref{eq:highest} bounds the~$\Phi$-degree by the sum~$\bar h=d-rl$ of the local bounds, and equality requires every local bound to be attained. Setting~$e_\Phi=\prod_{1\le i<j\le m}(c_{1,i}-c_{1,j})^r$, we obtain from~\eqref{eq:alllines}
\begin{equation}\label{eq:oddW}
 [W]_{\deg\Phi\ge\bar h}=\epsilon_2 e_\Phi\otimes
                   \bigwedge_{j=1}^l\Pi^*(\upsilon_j^{\mathrm{lin}})\,,
 \qquad (\upsilon_j^{\mathrm{lin}})_{j=1}^l=(\upsilon_1,\sigma \upsilon_1,\ldots,\upsilon_h,\sigma \upsilon_h)\,,
\end{equation}
with~$\epsilon_2\in A^\times$ and~$[E_{12}]_{\deg\Phi=\bar h}=\epsilon_\infty e_\Phi\otimes1$ ($\epsilon_\infty\in A^\times$). We denote the second tensor factor in~\eqref{eq:oddW}, which uses all~$r$ rows in each of the~$l$ coordinates, by~$V_U\in H^{rl}(U,A)$. Before insertion, the augmented rational flags contribute degree~$h$ from the~$h+1$ blocks at~$w$, and the labels of the~$l$ steps between blocks at each~$x\in S$ contribute~$l|S|$. The sum equals~$\dim\buildings'=\dim Y$, so Lemma~\ref{lem:rotbefore} applies with~$(D,\mathscr G,X',Y,\locclass)$ replaced by~$(\Phi,U,\buildings',Y,t_2)$ and input~$z'$. It gives~$\wt z$ of~$\Phi$-degree at most~$q=\deg t_2^N$ with
\[
 j'\wt z=t_2^N z',\qquad
 [\wt z]_{\deg\Phi=q}=t_2^N\otimes z_0.
\]
Inserting the empty flags gives~$j'\mathrm{ins}\wt z=t_2^N y'$, hence~$y_{\mathrm{base}}=\mathrm{ins}\wt z/(t_2^N E_{12})$. We apply Lemma~\ref{lem:top} to~$J=U$ on the~$rl$-dimensional final fixed Borel--Serre manifold~$M_{12}$, the final fixed building~$Y=\R^h\times\R^{l|S|}$, and the relative flag model~$\mathscr S(\mathrm{Par}_F^{\blkB_{12}})$ after insertion of the empty flags. Here the torsion-free group~$U$ acts freely and properly with compact cell-stabilizer quotients as in Lemma~\ref{lem:rotbase}, and~$\Phi$ acts trivially. The lemma gives~$H^{>rl}(U,\mathscr T)=0$. Therefore a product of parts of~$\Phi$-degrees~$i\le\bar h$ and~$j\le q$ can be nonzero only when~$rl+(\bar h-i)+(q-j)\le rl$, hence only at~$(i,j)=(\bar h,q)$. Lemma~\ref{lem:bidegreetop}(2) with~$e_D=\epsilon_2 e_\Phi$,~$s_D=t_2^N$,~$e_\infty=E_{12}$, and comparison unit~$\epsilon_\infty/\epsilon_2$ gives
\[
 W\smile\mathrm{ins}\wt z
 =(\epsilon_2/\epsilon_\infty) E_{12}\smile
      \big(t_2^N\otimes(V_U\smile\mathrm{ins} z_0)\big).
\]
Dividing by~$t_2^N E_{12}$ leaves the trace inflated from~$U$ times~$\epsilon_2/\epsilon_\infty$. At~$w$ we apply the integral sector calculation in the proof of Lemma~\ref{lem:rotseparate} to the~$h$ unramified quadratic lines and the final~$F_w$-line in~$\buildings_{12,w}$, before applying~$j''$ in~\eqref{eq:oddtargets}. Each quadratic line contributes one height, measured by the valuation of a uniformizer of~$F_w$, not by the valuation of its norm. The proper initial sets in each ordering give a basis of~$\Z^{h+1}/\Z\one$ by their indicator vectors. The cones tile the apartment once, with the orientation signs canceled by the alternating flag signs. Thus the contribution is~$\pm[\R^h]_{\lf}$ over~$\Z$, hence also over~$A_b$. The full-lattice argument in the proof of Lemma~\ref{lem:rotseparate} applies here with~$e=2$ and~$s=1$. Finally,~$h+1$ block heights at~$w$ give~$\pm[\R^h]_{\lf}$, and Lemma~\ref{lem:centremark} at~$x\in S$ supplies~$l|S|$ mark rows combining with the~$rl$ rows of~$V_U$ in~\eqref{eq:topproduct} to form~$\det(\upsilon\mapsto(a_L(\upsilon),a_L(\sigma \upsilon)))^h$ up to a unit.
\end{proof}

\begin{proof}[\proofanchor{pf:odd}Proof of Theorem~\ref{thm:odd}]
The~$h_L^h$ tuples~\eqref{eq:oddclasses} each occur once across~$\mathfrak a\in H_F$, and~$h_L^h$ is odd by Lemma~\ref{lem:mass}. Since all~$A^\times$-multipliers reduce to~$1\in\F_2$, their sum lies in~$A^\times$. Summing Lemma~\ref{lem:oddscalar} across these tuples in~$H^*(\Phi,A)[1/t_2]$ therefore shows that~$\mathcal J$ maps to a constant in~$A$. Lemma~\ref{lem:oddrings}~\eqref{eq:tworings} then identifies~$\mathcal J$ with that constant already in~$H^*(\Phi,A)[1/t_1]$. Hence~$P_{2h+1,S}=\iota_\Phi^*\mathcal J\in A$ by~\eqref{eq:middleodd}. On a single plane, we replace the second list~$a_L(\sigma \upsilon)$ by~$a_L(\upsilon)+a_L(\sigma \upsilon)=a_F(N_{L/F}\upsilon)$ as in~\eqref{eq:sumrows}. By Lemmas~\ref{lem:regular} and~\ref{lem:mass}, the norm gives an exact sequence
\[
 0\longrightarrow U_-\longrightarrow E_L
   \xto{N_{L/F}} E_F\longrightarrow0 .
\]
It splits over~$\Z$ since~$E_F$ is free, so reduction modulo~$2^b$ preserves exactness. In a basis of the kernel followed by lifts of a basis of~$E_F$, the lower left block vanishes and the diagonal blocks are~$a_L|_{U_-}$ and~$a_F$, whose determinant product is~$B_-B_+$ up to a unit. Taking one copy for each plane gives~\eqref{eq:odd}.
\end{proof}

%% file: lichtenbaum/sections/first.tex
\section{Nonvanishing below the first cyclotomic degree}\label{sec:first}

When~$\epsilon=0$ and~$e=[F(\mu_p):F]>1$ ($p$ odd,~$e\mid p-1$), Theorem~\ref{thm:rotation}~\eqref{eq:regular} and Proposition~\ref{prop:unitdet} show that~$P_{e,S}\ne0$ in~$k=\F_p$. To descend to ranks~$0<s<e$, we isolate one subspace dimension at a time at the place~$w$; throughout this section,~$s$ denotes such a dimension ($0<s<e$) rather than a place.
\begin{notation}[Ranks and boundary coefficients]\label{not:ranks}
Set~$T=S\cup\{w\}$,~$\OO=\OO_{F,T}$, and~$n_0=p^a=|\mu(L)\{p\}|$ with~$a=v_p((Nw)^e-1)=v_p((Nu)^e-1)$. For~$1\le i\le e$, set~$\Gamma_i=\SL_i(\OO)^u$ and~$d_{F,i}=r(i^2-1)$. Let~$\xi_i$ be the product over~$v\mid p$ of the pulled-back local classes~$\mathfrak j_{v,i}$, and let~$Y_i$ be the~$S$-chamber product,~$y^{(i)}_w$ the~$w$-sector class,~$\mathscr S_i$ the augmented rational flag chains, and~$C_i$ the locally finite~$T$-building chains.
\end{notation}
Then Lemma~\ref{lem:top} gives an isomorphism
\begin{equation}\label{eq:itop}
 H^{d_{F,i}}\big(\Gamma_i,\Hom_k(\mathscr S_i,C_i)\big)\xto{\ \Tr\ } k\,,
\end{equation}
so~$P_{i,S}=0$ if and only if the relative class~$\xi_i Y_i y^{(i)}_w$ vanishes.

\Needspace{13\baselineskip}
\begin{theorem}[Descent in rank]\label{thm:first}
Suppose~$\epsilon=0$ and~$e=[F(\mu_p):F]>1$, and evaluate~$P_{i,S}\in k$ ($1\le i\le e$) of~\eqref{eq:Pdagger} using common auxiliary data, local rows, and marks with~$\min(Q_1,Q')\ge a+1$ ($a=v_p((Nw)^e-1)$). For~$0<s<e$ and~$t=e-s$, if~$P_{e,S}\ne0$ then~$P_{s,S}\ne0$ and~$P_{t,S}\ne0$.
\end{theorem}

To detect~$P_{e,S}$ along rational~$s$-plane boundary faces, we enlarge the level at~$u$ by~$\mu_{n_0}$ to lift the positive relative fundamental class~$\mathbf b_{\Gamma_e}$ modulo~$p$ to an absolute~$d_{F,e}$-cycle~$\beta$ (Lemma~\ref{lem:badlevel}) on which the~$s$-th vertex Fourier chain~$\vartheta_s$ of~\eqref{eq:fs} at~$w$ evaluates~$P_{e,S}$. Expressing~$n_0\vartheta_s=\partial b_s$ by an invariant edge chain~$b_s$ (Lemma~\ref{lem:fourier}) factoring modulo~$p$ through flags containing an~$s$-plane and keeping~$A_{a+1}$-coefficients for~$\Omega'=\xi_e Y_e$ shifts the nonzero pairing to~$\partial M$. On~$\partial M$, integrating along the unipotent radical, the upper right~$s\times t$ block, in the \hyperlink{pf:first}{proof of the theorem} forces both internal classes of ranks~$s$ and~$t$ to be nonzero.

\subsection{An absolute cycle at a level with torsion}

Set~$d=d_{F,e}$ and~$\Gamma=\Gamma_e$. In the~$F$-power basis of a generator~$\zeta\in\mu_{n_0}(L)$ ($F(\zeta)\supset F(\mu_p)=L$), multiplication by~$\zeta$ lies in~$\SL_e(\OO)$ ($\sum_{h\in\im\Gal(L/F)}h\equiv0\pmod{n_0}$) and acts irreducibly of degree~$e$ on~$k_u^e$ for every nontrivial power of~$\bar\zeta$. Let~$\Lambda\subset\SL_e(\OO)$ be the preimage of~$\langle\bar\zeta\rangle\subset\SL_e(k_u)$. Then~$\Lambda/\Gamma\cong\mu_{n_0}$, and every stabilizer in~$\Lambda$ of a proper nonzero~$F$-subspace (which saturates at~$u$ to a proper invariant~$k_u$-subspace) lies inside~$\Gamma$.
\begin{notation}[Boundary and relative chains]\label{not:boundarychains}
Let~$M$ be the Borel--Serre space,~$B_T=C_c^\bullet(\buildings_T,\Z_p)$, and~$i_\partial:\partial M\into M$ the inclusion. For~$J=\Gamma,\Lambda$, we use the same bar resolution and set
\[
\begin{aligned}
 \mathscr E_J&=C_*(J;C_*(\partial M,\Z_p)\otimes B_T),\\
 \mathscr H_J&=C_*(J;C_*(M,\Z_p)\otimes B_T),\\
 \mathscr R_J&=C_*(J;C_*(M,\partial M;\Z_p)\otimes B_T).
\end{aligned}
\]
\end{notation}
They form a short exact sequence in this order, since the relative chain sequence is degreewise split over~$\Z_p$ and the bar terms are free over~$\Z_p[J]$. Let~$\pi_*$ denote the maps induced by~$\Gamma\into\Lambda$. Contractibility of~$M$ gives quasi-isomorphisms~$a_J:\mathscr H_J\to C_*(J;B_T)$ and~$a_J\bmod p$ by augmentation. We lift relative chains in~$\mathscr H_J$.

\begin{lem}\label{lem:badlevel}
For the positive relative fundamental class~$\mathbf b_\Gamma\in H_d(\mathscr R_\Gamma)$, there exist an absolute chain~$\alpha\in(\mathscr H_\Lambda)_d$ lifting a representative of~$\pi_* \mathbf b_\Gamma$ and a boundary cycle~$z\in(\mathscr E_\Lambda)_{d-1}$ satisfying
\begin{equation}\label{eq:badalpha}
 \partial\alpha=n_0 i_\partial z\,,\qquad
 \beta=[a_\Lambda(\alpha\bmod p)]\in H_d(\Lambda; B_T\otimes k)\,.
\end{equation}
\end{lem}
\begin{proof}
Because open boundary strata fix proper rational flags,~$\Lambda$ acts freely on~$\partial M\times\buildings_T$. Filtering~$\mathscr E_\Lambda$ by cellular degree~$i$ in~$B_T$ gives~$E^1_{i,j}=\bigoplus H_{j+i}(\Lambda_\sigma\backslash\partial M,\Z_p)\otimes\mathrm{or}(\sigma)$ on compact oriented~$(d-1)$-manifolds~$\Lambda_\sigma\backslash\partial M$, where only vertices ($i=0$) contribute in total degree~$d-1$ and transfer compatibility across edges constructs the positive boundary fundamental class~$[z]\in H_{d-1}(\mathscr E_\Lambda)$. Above each~$\Lambda$-vertex orbit~$\sigma$ with~$D_\sigma=\im(\Lambda_\sigma\to\Lambda/\Gamma)$, the~$[\Lambda/\Gamma:D_\sigma]$ orbits of~$\Gamma$ map onto~$\Lambda_\sigma\backslash\partial M$ with covering degree~$|D_\sigma|$, so~$\partial(\pi_* \mathbf b_\Gamma)=[\Lambda/\Gamma:D_\sigma]|D_\sigma|[z]=n_0[z]$. Adjusting an initial lift~$\alpha_0$ ($\partial\alpha_0=i_\partial z_0$,~$z_0-n_0 z=\partial\alpha_1$) to~$\alpha=\alpha_0-i_\partial\alpha_1$ yields~\eqref{eq:badalpha} ($p\mid n_0$).
\end{proof}

\subsection{The type of a fixed vertex}

We set~$q=Nw$, let~$\mathbf v_\tau$ ($\tau\in\Z/e$) be the sum of type-$\tau$ vertices of~$\buildings_w$, and lift~$\Omega'=\xi_e Y_e$ to~$\Lambda$ over~$A_{a+1}$ by reducing~\eqref{eq:jstar} from~$Q'$ and~$S$-chambers from~$Q_1$ ($\min(Q_1,Q')\ge a+1$), using the same symbol~$\Omega'$ for its mod-$p$ reduction.

\begin{lem}\label{lem:onetype}
All vertices of~$\buildings_w$ fixed by any order-$p$ element of~$\Lambda$ share a single type~$\tau_0\in\Z/e$, and for every~$\tau\ne\tau_0$ the product~$\mathbf v_\tau\Omega'$ vanishes modulo~$p$ in~$H^d(\Lambda,C_e)$.
\end{lem}
\begin{proof}
Every order-$p$ subgroup of~$\Lambda$ injects into~$\Lambda/\Gamma$. We choose a generator of such a subgroup reducing at~$u$ to multiplication by the reduction~$\bar\zeta_p$ of~$\zeta_p=\zeta^{n_0/p}$. Its residue minimal polynomial is
\[
 \prod_{i=0}^{e-1}(X-\bar\zeta_p^{(Nu)^i}),
\]
an irreducible factor of the cyclotomic polynomial~$\Phi_p$ of degree~$e$. The factors of~$X^p-1$ over~$F$ remain pairwise coprime on reduction at~$u$, since~$u\nmid p$. Hence the generator has minimal polynomial~$\prod_{\delta\in\Delta}(X-\delta\zeta_p)$ over~$F$ and makes~$F^e$ a line over~$L$. At~$w$ the order~$\OO_w[\zeta_p]$ is maximal unramified. A fixed homothety class has a stable representative by determinant one, and the fractional ideals of this order are all~$F_w$-homothetic.

Let~$g$ intertwine two such actions over~$F$. At a finite~$x$ outside~$p,T$, the two lattices are free of rank one over the finite \'etale algebra~$\OO_x[\zeta_p]$. An integral isomorphism of these lattices has unit determinant, a local norm, and its ratio with~$g$ acts by multiplication in the finite \'etale algebra over~$F_x$, also with norm determinant. At~$p,S,\infty$ the extension splits. Global reciprocity for~$\det g$ now gives~$e\mid v_w(\det g)$, so the two fixed vertices have the same type~$\tau_0$. For~$\tau\ne\tau_0$, every~$\buildings_w$-vertex of type~$\tau$ has torsion-free~$\Lambda$-stabilizer whose intersection with any~$S$-cell stabilizer acts freely on~$M$ with connected compact manifold quotient of nonempty boundary (having~$H^{\ge d}=0$), so filtering~$C_*^{\lf}(\buildings_S,k)$ by cell dimension shows~$\mathbf v_\tau\Omega'=0$ in~$H^d(\Lambda,C_e)$.
\end{proof}

\begin{notation}[Fourier chains]\label{not:fourier}
Let~$\omega\in\Z_p^\times$ be the~$e$-th root of unity satisfying~$\omega\equiv q\pmod p$ (hence~$\omega\equiv q\pmod{n_0}$ by Hensel's lemma). We define the~$s$-th vertex Fourier chain
\begin{equation}\label{eq:fs}
 \vartheta_s=\frac1e\sum_{\tau=0}^{e-1}\omega^{s\tau}\mathbf v_\tau\,.
\end{equation}
\end{notation}

\begin{lem}\label{lem:firstdetect}
With~$\beta$ from Lemma~\ref{lem:badlevel} and~$\tau_0$ from Lemma~\ref{lem:onetype}, one has
\begin{equation}\label{eq:fone}
 \langle \vartheta_s\Omega',\beta\rangle
  =e^{-1}\omega^{s\tau_0} P_{e,S}\quad\text{in }k\,.
\end{equation}
\end{lem}
\begin{proof}
Over~$k$, Lemma~\ref{lem:edges} evaluates~$y^{(e)}_w$ at~$\varnothing$ to~$\prod_{i=1}^{e-1}(Y-q^i)=1+\cdots+Y^{e-1}\leftrightarrow\sum_\tau \mathbf v_\tau$, so we may evaluate the relative class on the image of~$\alpha\bmod p$ in~$\mathscr R_\Lambda/p$. In the cone model of Section~\ref{sec:cycles}, projection from absolute to relative chains corresponds, after augmenting the face chains, to inserting the empty flag. Hence the image of~$\beta$ is the reduction of~$\pi_* \mathbf b_\Gamma$. Evaluating first on the empty flag and then using the adjunction of~$\res_\Gamma$ and~$\pi_*$ gives~$\langle\sum_\tau \mathbf v_\tau\Omega',\beta\rangle=\langle\Omega'y^{(e)}_w,\pi_* \mathbf b_\Gamma\rangle=\langle\res_\Gamma(\Omega'y^{(e)}_w),\mathbf b_\Gamma\rangle=P_{e,S}$; Lemma~\ref{lem:onetype} kills every~$\tau\ne\tau_0$, leaving~$e^{-1}\omega^{s\tau_0}P_{e,S}$.
\end{proof}

\subsection{Separating one dimension of subspaces at \texorpdfstring{$w$}{w}}

\begin{notation}[Flags omitting one dimension]\label{not:omitted}
Set~$G=\SL_e(F_w)$ and~$C_w=C_*^{\lf}(\buildings_w,\Z_p)$ ($C_w^{-i}=C_i^{\lf}(\buildings_w,\Z_p)$), let~$D_\partial$ be the complex of unaugmented simplicial chains on proper nonempty~$F_w$-subspace flags ($i$-simplices in degree~$-i$, single subspaces in degree~$0$), and let~$D_{\widehat s}\subset D_\partial$ be the subcomplex of flags omitting dimension~$s$.
For block sizes~$\mathbf n=(n_1,\ldots,n_\nu)$ with~$\sum_i n_i=e$ ($\nu\ge2$), we let~$P_{\mathbf n}\subset G$ be the stabilizer of a proper flag of block sizes~$\mathbf n$, set~$D_0=\ker(\sum:\Z^e\to\Z)$ and~$\mathfrak S_{\mathbf n}=\prod_i\mathfrak S_{n_i}$, and for~$\mathbf z\in D_0$ with block sums~$z'_i=\sum_{\text{block }i}z_j$ we set
\begin{equation}\label{eq:modulus}
 \chi_{\mathbf n}(\mathbf z)=q^{\sum_i(2\sum_{j<i}n_j+n_i-e)z'_i}\,.
\end{equation}
\end{notation}

\begin{lem}\label{lem:fourier}
There exists a~$G$-invariant locally finite~$1$-chain~$b_s$ satisfying
\begin{equation}\label{eq:bs}
 \partial b_s=n_0 \vartheta_s\,,
\end{equation}
such that modulo~$p$ the degree-$(-1)$ morphism~$D_\partial\to C_w$ sending each vertex flag to~$b_s$ is~$G$-equivariantly chain homotopic to a morphism factoring through~$D_\partial/D_{\widehat s}$.
\end{lem}
\begin{proof}
In~$C_w^G$, nonempty type subsets~$J\subset\Z/e$ with cyclic gap lengths~$(n_{J,1},\ldots,n_{J,|J|})$ ($\sum_{i=1}^{|J|}n_{J,i}=e$) index oriented simplex-orbit sums~$c_J$ whose face incidence ratios are~$\mathrm{wt}(J')/\mathrm{wt}(J)$ for~$\mathrm{wt}(J)=\prod_{i=1}^{|J|}[n_{J,i}]_q!$, where~$[j]_q!=\prod_{i=1}^j\frac{q^i-1}{q-1}$. The factor~$\mathrm{wt}(J)$ is a~$\Z_p$-unit except at~$[e]_q!$, which has valuation~$a$. Rescaling positive-dimensional~$c_J$ by~$\mathrm{wt}(J)$ contracts higher simplices onto
\begin{equation}\label{eq:typecomplex}
 \left[V^0\xto{[e]_q!\,\mathrm{inc}} V\right]\,,
 \qquad V=\bigoplus_{\tau\in\Z/e} \Z_p \mathbf v_\tau\,,\qquad
 V^0=\ker\left(\sum:V\to \Z_p\right)\,,
\end{equation}
so~$b_s=\frac{n_0}{e[e]_q!}\sum_{\tau=1}^{e-1}\omega^{s\tau}\mathrm{wt}(\{0,\tau\})c_{\{0,\tau\}}$ (edges~$0\to\tau$) has integral coefficients and~$\partial b_s=\frac{n_0}{e}\sum_{\tau\ne0}\omega^{s\tau}(\mathbf v_\tau-\mathbf v_0)=n_0\vartheta_s$.

Next, let~$P_{\mathbf n}\subset G$ be as before the lemma, with its flag conjugated by~$G$ to the standard flag. We apply Lemma~\ref{lem:flagchain} to the standard flag and any periodic lattice chain (reordering basis vectors within each block according to the jumps of the chain). Then the columns of the resulting adapted basis form a flag-preserving matrix~$g\in\GL_e(F_w)$ carrying a coordinate chain to the given chain, and right multiplication by~$\diag((\det g)^{-1},1,\ldots,1)$ produces an element of~$P_{\mathbf n}\subset G$ while merely shifting the starting coordinate chain inside the standard apartment~$\mathcal A$ (as in Section~\ref{sec:moving}). Matching jump dimensions block by block (correcting block-permutation signs by a unit on one vector) identifies~$P_{\mathbf n}$-orbits of cells with~$(D_0\rtimes \mathfrak S_{\mathbf n})$-orbits on~$\mathcal A$. We take the left Haar measure on~$P_{\mathbf n}$ giving a reference vertex stabilizer volume~$1$. Every cell stabilizer~$P_\sigma$ has pro-(residue-characteristic)-by-Levi reduction with~$n_i<e$, and~$q^{i'}-1\in\Z_p^\times$ for~$1\le i'\le n_i$; hence~$\vol(P_\sigma)/\vol(P_{\sigma'})\in\Z_p^\times$. Dividing orbit coefficients by~$\vol(P_\sigma)$ absorbs~$[P_{\sigma'}:P_\sigma]$, and the normalized coefficients rescale under~$\mathbf z\in D_0$ by~$\chi_{\mathbf n}(\mathbf z)^{-1}$, where~$\chi_{\mathbf n}$ in~\eqref{eq:modulus} is the modular character. This identifies~$C_w^{P_{\mathbf n}}\cong\Z_{p,\chi_{\mathbf n}}\otimes_{\Z_p[D_0\rtimes \mathfrak S_{\mathbf n}]}C_*(\mathcal A,\Z_p)$ ($e<p$ making~$\mathfrak S_{\mathbf n}$-coinvariants exact).

When~$\nu\ge3$, we choose a~$\Z$-basis of~$D_0$ containing the element~$\mathbf z$ that moves~$1$ between adjacent blocks~$i,i+1$. Since~$\chi_{\mathbf n}(\mathbf z)-1=q^{\pm(n_i+n_{i+1})}-1$ lies in~$\Z_p^\times$ ($0<n_i+n_{i+1}<e$), the two-term complex for~$\langle\mathbf z\rangle$ is contractible, and hence so is~$C_w^{P_{\mathbf n}}$ (both over~$\Z_p$ and over~$k$). When~$\nu=2$, the group~$P_{\mathbf n}$ stabilizes a~$j$-plane. Projecting~$D_0\onto\Z$ by~$z'_1$ then leaves zero-sum block kernels~$K_j\oplus K_{e-j}$ whose positive exterior~$\mathfrak S_{\mathbf n}$-coinvariants vanish, since~$2,j,e-j\in\Z_p^\times$. This collapses~$C_w^{P_{\mathbf n}}$ to~$[\Z_p\xto{q^e-1}\Z_p]$ in degrees~$-1,0$. Since scaling a second-block coordinate by~$\varpi_w^\tau$, for a uniformizer~$\varpi_w$ at~$w$, multiplies the stabilizer volume in the upper right block by~$q^{j\tau}$, restriction to~$H^0(C_w^{P_{\mathbf n}})=\Z_p/n_0$ on~\eqref{eq:typecomplex} sends
\begin{equation}\label{eq:fourier}
 \mathbf v_\tau\longmapsto q^{-j\tau}\,,\qquad \vartheta_s\longmapsto \delta_{j,s}
\end{equation}
since $\omega\equiv q\pmod{n_0}$ and
$e^{-1}\sum_{\tau=0}^{e-1}\omega^{(s-j)\tau}=\delta_{j,s}$, where~$\delta_{j,s}$ is the Kronecker delta. We set~$C=C_w^{P_{\mathbf n}}$. Since~$H^{-1}(C)=0$, the connecting map
\[
 H^{-1}(C/n_0)\xto{\sim}H^0(C)[n_0],\qquad
 [b_s\bmod n_0]\longmapsto[\partial b_s/n_0]=[\vartheta_s]
\]
is an isomorphism. For~$j\ne s$, this makes~$b_s$ a boundary in~$C/n_0$ and hence modulo~$p$.

We restrict~$\Hom_k^G(D_{\widehat s},C_w/p)$ to single subspaces. The kernel of this restriction is filtered by flag length, and its successive quotients are products of shifts of~$(C_w/p)^{P_{\mathbf n}}$ for~$\nu\ge3$, which are acyclic by the contraction above. Thus the map defined by~$b_s$ on~$D_{\widehat s}$ is the differential of an equivariant homotopy. We extend this homotopy by zero on flags containing an~$s$-plane and subtract its differential on~$D_\partial$; the result vanishes on~$D_{\widehat s}$ and descends to the quotient.
\end{proof}

\begin{lem}\label{lem:terminal}
For the stabilizer~$P_{\mathbf n}$ of a~$j$-plane ($\mathbf n=(j,e-j)$), uniformizer~$\varpi_w$, and oriented edge~$L_0\to L_1$ from type~$\tau$ to~$\tau+u_0$ ($\varpi_w L_0\subsetneq L_1\subsetneq L_0$,~$0<u_0<e$) whose residue subspace~$L_1/\varpi_w L_0$ meets the reduced~$j$-plane in dimension~$i$, the numbers of~$P_{\mathbf n}$-orbit edges incident to fixed~$L_0$ and fixed~$L_1$ are
\begin{align*}
 N_-&=\qbin ji_q\qbin{e-j}{e-u_0-i}_q q^{(j-i)(e-u_0-i)}\,,\\
 N_+&=\qbin j{j-i}_q\qbin{e-j}{u_0-j+i}_q q^{i(u_0-j+i)}\,,
\end{align*}
satisfying~$N_+ q^{-j(\tau+u_0)}-N_- q^{-j\tau}\equiv0\pmod{n_0}$ and confirming the exponent sign in~\eqref{eq:fourier}.
\end{lem}
\begin{proof}
Let~$W$ be the given plane. The successive quotients of~$W\cap L_0\supset W\cap L_1\supset\varpi_w(W\cap L_0)$ have dimensions~$j-i$ and~$i$, so the reverse subspace at~$L_1$ meets the reduced plane in dimension~$j-i$.

At~$L_0$, we choose the intersection of dimension~$i$ and the image of dimension~$e-u_0-i$ in the quotient by the reduced plane; the remaining choice is a linear map from this image to the plane modulo the intersection. These choices give the two Gaussian factors and~$q^{(j-i)(e-u_0-i)}$ choices for the graph. At~$L_1$, replacing~$(i,e-u_0)$ by~$(j-i,u_0)$ gives~$N_+$.

The diagonal blocks of the residue parabolic act transitively on the intersection and image, and its upper right block translates the graph by every such map. Scaling one vector in a basis adapted to the target pair of subspaces corrects the determinant and preserves both subspaces. In a lattice basis adapted to~$W$, we lift the diagonal blocks and the upper right block and correct the lifted determinant by a diagonal principal unit, preserving the reduction. The numbers~$N_-$ and~$N_+$ are therefore counts in one~$P_{\mathbf n}$-orbit at each endpoint.

The two Gaussian factors agree by complementary dimensions, and the difference of the exponents is
\[
 i(u_0-j+i)-(j-i)(e-u_0-i)=ju_0-e(j-i).
\]
Since $q^e\equiv1\pmod{n_0}$, this gives the stated congruence.
\end{proof}

\subsection{The boundary evaluation}

We use the dual differential of Section~\ref{sec:euler}. We braid the factor~$B_w=C_c^\bullet(\buildings_w,\Z_p)$ of~$B_T$ to the front, past the group and~$M$-chains. In homological grading,~$B_{w,-i}=C_c^i(\buildings_w,\Z_p)$. For~$\gamma_w\in B_w$ and~$f$ in the tensor product of the remaining factors, we set~$J_s(\gamma_w\otimes f)=-\gamma_w(b_s)f$ on~$B_{w,-1}$ and~$\mathcal F_s(\gamma_w\otimes f)=\gamma_w(\vartheta_s)f$ on~$B_{w,0}$, extending both by zero in the other~$B_w$-degrees. These operators have degrees~$1$ and~$0$, respectively, act by the identity on the remaining factors, and commute with augmentation of the~$M$-chains.

\begin{lem}\label{lem:firstboundary}
With~$z$ from~\eqref{eq:badalpha} and~$b_s$ from Lemma~\ref{lem:fourier} ($0<s<e$,~$\min(Q_1,Q')\ge a+1$), if~$P_{e,S}\ne0$ then~$\langle b_s\Omega',i_\partial z\rangle\ne0$ in~$k$.
\end{lem}
\begin{proof}
Oddness of~$J_s$ and~\eqref{eq:bs} give~$\partial J_s+J_s\partial=n_0\mathcal F_s$, which on~$\alpha$ of~\eqref{eq:badalpha} yields
\begin{equation}\label{eq:boundaryorder}
 \partial J_s\alpha=n_0(\mathcal F_s\alpha-J_s i_\partial z)
\end{equation}
in a~$\Z_p$-torsion-free chain complex, making~$\delta=\mathcal F_s\alpha-J_s i_\partial z$ an integral cycle whose homology class is killed by~$n_0=p^a$. We augment the remaining~$M$-chains. This augmentation commutes with both operators, so the image of~$\mathcal F_s\alpha$ modulo~$p$ pairs with~$\Omega'$ as~$\beta$ pairs with~$\vartheta_s\Omega'$. The image of~$\delta$ under augmentation is also denoted by~$\delta$. Pairing this cycle against the $A_{a+1}$-lift of~$\Omega'$ lands in~$A_{a+1}[p^a]=pA_{a+1}$ and hence reduces modulo~$p$ to~$0=\langle\Omega'\bmod p,[\delta\bmod p]\rangle$. Because both~$\mathcal F_s\alpha$ and~$J_s i_\partial z$ are mod-$p$ cycles by~\eqref{eq:badalpha} and~\eqref{eq:bs}, Lemma~\ref{lem:firstdetect} gives
\begin{equation}\label{eq:bsnonzero}
 P_{e,S}\ne0\quad\Longrightarrow\quad
 0\ne\langle \vartheta_s\Omega',\beta\rangle
 =\pm\langle b_s\Omega',i_\partial z\rangle\quad\text{in }k\,.
\end{equation}
\end{proof}

For each rational~$s$-plane~$W\subset F^e$ with stabilizer~$\Lambda_W\subset\Lambda$ and augmented flag complexes~$\mathscr S_s,\mathscr S_t$ on~$W,F^e/W$, we use the~$D_\partial/D_{\widehat s}$-factorization of Lemma~\ref{lem:fourier} at~$w$.

\begin{lem}\label{lem:firstface}
The boundary pairing~$\langle b_s\Omega',i_\partial z\rangle$ in~\eqref{eq:bsnonzero} vanishes whenever, for every~$\Lambda$-orbit representative~$W$, the cup product of~$\xi_e$ with the induced~$w,S$ input vanishes in~$H^{d-1}(\Lambda_W,\allowbreak \Hom_k(\mathscr S_s\otimes \mathscr S_t,C_e))$.
\end{lem}
\begin{proof}
In rank~$i$, we write~$W_*=\ell_i m_i$ (Section~\ref{sec:euler}), where~$m_i$ sends each parabolic subgroup in the chain to the smallest nonzero subspace of its flag over~$F$, with repetitions giving zero, and~$\ell_i$ extends scalars to~$F_w$. The barycentric subdivision~$\mathrm{Sd}$ satisfies~$m_i\mathrm{Sd}=1$ by the computation in the proof of Lemma~\ref{lem:aptvalue}, and~$\mathrm{Sd}$ is a quasi-isomorphism. Hence~$m_i$ is an equivariant quasi-isomorphism. We pull back the~$G$-equivariant homotopy of Lemma~\ref{lem:fourier} (whose internal differential is a total~$\Lambda$-coboundary) along~$\ell_e$ on nonempty flags. The decomposition below takes place on these intermediate rational flags, since~$D_\partial$ consists of local flags. Every rational flag whose image is nonzero in~$D_\partial/D_{\widehat s}$ contains a unique~$s$-plane~$W$, and these flags decompose via~$[A_-<W<A_+]\mapsto(-1)^{a_+}[A_-]\otimes[A_+]$ into~$\bigoplus_W(\mathscr S_s\otimes \mathscr S_t)$. Here~$a_\pm$ are the step counts in~$W$ and~$F^e/W$, and the sign~$(-1)^{a_+}$ absorbs post-$W$ deletions. Shapiro's lemma on~$\Hom_k(-,C_e)$ decomposes degree~$d-1$ across~$\Lambda$-orbits~$[W]$ into~$H^{d-1}(\Lambda_W,\Hom_k(\mathscr S_s\otimes \mathscr S_t,C_e))$.
\end{proof}

%% file: lichtenbaum/sections/face.tex
\subsection{Coordinates on one face}

\begin{notation}[Lattices on a boundary face]\label{not:face}
We fix a rational~$s$-plane~$W\subset F^e$, set~$P^\flat=\OO^e\cap W$ and~$P^{\prime\flat}=\OO^e/P^\flat$, let~$\mathfrak p_u$ be the prime ideal of~$u$ in~$\OO$, and set~$\mathcal U=\OO^{\times,u}$,~$G(P^\flat)=\SL(P^\flat)^u$, and~$G(P^{\prime\flat})=\SL(P^{\prime\flat})^u$.
\end{notation}

\begin{lem}\label{lem:firstlevi}
There exist determinant-one~$\OO$-coordinates~$\OO^e=P^\flat\oplus P^{\prime\flat}$ in which
\begin{equation}\label{eq:pairlattice}
 P^\flat=\mathfrak l\oplus \OO^{s-1}\,,\qquad
 P^{\prime\flat}=\mathfrak l^{-1}\oplus \OO^{t-1}\,,
\end{equation}
for a prime~$\mathfrak l$ outside~$p,u,T$ split completely in~$L$, presenting~$\Lambda_W=I\rtimes \blkM_W$ with~$I=\mathfrak p_u\Hom_{\OO}(P^{\prime\flat},P^\flat)$ and~$\blkM_W=\{(g,h)\in\Aut_{\OO}(P^\flat)^u\times\Aut_{\OO}(P^{\prime\flat})^u:\det g\det h=1\}$; moreover,
\begin{equation}\label{eq:Mprime}
 \blkM'_W=\mathcal U\times G(P^\flat)\times G(P^{\prime\flat})\into \blkM_W\,,\qquad
  (\upsilon,g,h)\longmapsto(\upsilon^t g,\upsilon^{-s}h)\,,
\end{equation}
is an injection of prime-to-$p$ index. Restriction from~$\Lambda_W$ to~$I\rtimes \blkM'_W$ is therefore injective in hypercohomology with coefficients in every bounded complex of~$k[\Lambda_W]$-modules.
\end{lem}
\begin{proof}
Because~$P^\flat$ is saturated,~$P^{\prime\flat}$ is projective with~$[\det P^{\prime\flat}]=[\det P^\flat]^{-1}$. Since the Hilbert class field of~$\OO$ splits at~$w$ and~$\Frob_w$ generates~$\Gal(L/F)$, Chebotarev's theorem selects~$\mathfrak l\notin\{p,u\}\cup T$ split in~$L$ in class~$[\det P^\flat]$, giving~\eqref{eq:pairlattice} with unit determinant adjusted on an ideal summand to~$1$. Irreducibility of~$\Lambda/\Gamma$ modulo~$u$ shows that~$\Lambda_W\subset\Gamma$, where upper block triangularity splits~$\Lambda_W=I\rtimes \blkM_W$. Finally, freeness of~$\mathcal U$ makes~\eqref{eq:Mprime} injective of index~$[\mathcal U:\mathcal U^{st}]=(st)^{\rank\mathcal U}\in k^\times$, so~$\cor\circ\res$ is invertible over~$k$. This composite is multiplication by the same index for every bounded complex of~$k[\Lambda_W]$-modules. Indeed, under Shapiro's lemma, restriction and corestriction are induced by the equivariant maps from the complex to its tensor product with the permutation module~$k[\Lambda_W/(I\rtimes\blkM'_W)]$ (diagonal action) and back, given by the sum of all cosets and by augmentation.
\end{proof}

\subsection{The unipotent orbits at the open finite places}

Set~$V=\prod_{x\in T}V_x$ with~$V_x=\Hom_{F_x}(F_x^t,F_x^s)$ acting upper-unipotently, and let~$C_e^V\subset C_e$ be the subcomplex of degreewise~$V$-invariant chains.

\begin{lem}\label{lem:firstorbits}
After normalization by stabilizer volumes,~$C_e^V$ is identified~$\blkM'_W$-equivariantly with locally finite chains on the lattice-chain subdivision of the product over~$x\in T$ of
\begin{equation}\label{eq:Vsplit}
 \R\times\buildings_{s,x}\times\buildings_{t,x}\,,
\end{equation}
on whose~$\R$-factor at~$x$ each~$\upsilon\in\mathcal U$ translates by~$st\,v_x(\upsilon)$.
\end{lem}
\begin{proof}
Applying Lemma~\ref{lem:flagchain} to~$F_x^s\subset F_x^e$ and any periodic chain at~$x\in T$ splits every chain into a single~$V_x$-orbit of block chains~$L_{1,i}\oplus L_{2,i}$ with stabilizer~$V_{x,\sigma}=\bigcap_i\Hom_{\OO_x}(L_{2,i},L_{1,i})$ of Haar volume a power of~$Nx\in k^\times$. Dividing orbit coefficients by~$\vol(V_{x,\sigma})$ cancels face indices~$[V_{x,\sigma'}:V_{x,\sigma}]$. Levi elements~$(g,h)\in \blkM_W$ scale Haar measure by~$|\det g|_x^t|\det h|_x^{-s}=|\det g|_x^e\equiv1\pmod p$ ($(Nx)^e\equiv1\pmod p$ at~$S$ and~$w$), and~$\upsilon\in\mathcal U$ shifts the homothety-invariant coordinate~$v_x(\det L_{1,i})-(s/e)v_x(\det(L_{1,i}\oplus L_{2,i}))$ via~\eqref{eq:Mprime} by~$s\,v_x(\upsilon^t)=st\,v_x(\upsilon)$, since~$L_{1,i}$ has rank~$s$, the scalar on it is~$\upsilon^t$, and the determinant of the full action is one.
\end{proof}

Setting~$\mathscr T_W^V=\Hom_k(\mathscr S_s\otimes \mathscr S_t,C_e^V)$ (on which~$I$ acts trivially), we factor the face~$w,S$ input through~$\blkM'_W$.

\begin{lem}\label{lem:faceinput}
On the face of~$W$ in the coordinates of Lemma~\ref{lem:firstlevi}, the~$w,S$ input is the image under inflation~$I\rtimes \blkM'_W\to \blkM'_W$ and~$C_e^V\into C_e$ of a class~$\eta\in H^{-1}(\blkM'_W,\mathscr T_W^V)$ equal in~\eqref{eq:Vsplit} to a~$k$-scalar multiple of the product of the following factors:
\begin{enumerate}[label=(\arabic*)]
\item at~$w$, the factor~$[\R]_{\lf}\boxtimes y^{(s)}_w\boxtimes y^{(t)}_w$,
\item at each~$x\in S$, the factor~$[\R]_{\lf}(stM_x|_{\mathcal U})\boxtimes Y^{(s)}_{M_x,x}\boxtimes Y^{(t)}_{M_x,x}$.
\end{enumerate}
\end{lem}
\begin{proof}
At~$w$, we take the equivariant chain map modulo~$p$ from~$D_\partial/D_{\widehat s}$ in Lemma~\ref{lem:fourier}, fix the local plane~$W_w$, and separate the two internal flags as in Lemma~\ref{lem:firstface}. Since~$V_w$ acts trivially on both flags, the values lie in the termwise invariant chains. We pull the action back along~$F_w^\times\times\SL_s(F_w)\times\SL_t(F_w)$ by~\eqref{eq:Mprime}; after the normalization of Lemma~\ref{lem:firstorbits}, the first factor acts by translations of period~$st$ on the line.

We now compute the ordinary equivariant Hom complex for these local flags. For each pair of flag types, the stabilizer has finitely many cell orbits, by the diagonal translation lattices on the two apartments and the period on the line. In product cells the orbits are products, so their oriented coefficients give the tensor product of the three invariant complexes. To compare with the lattice-chain subdivision, we use a common refinement by the product walls and the ordering of the lattice jumps, and we filter by the dimension of the old cells. On each cell relative to its boundary, the stabilizer acts through a finite group of order prime to~$p$. The central translation is zero, the compact internal projections fix vertices after taking carriers, and the reduction groups have ranks at most~$s,t<e$, with higher congruence quotients of residue-characteristic power order. Averaging therefore leaves the invariant orientation line in the old cell degree, with incidence maps induced by oriented subdivision. The finite flag-length filtration gives the comparison on Hom.

For each internal rank~$j=s,t$, we apply~\eqref{eq:modulus} with ambient rank~$j$ and translation lattice~$\ker(\Z^j\to\Z)$, keeping~$q$ of order~$e$ in~$k^\times$. At any nonempty flag, an adjacent transfer has~$\chi_{\mathbf n}(\mathbf z)-1=q^{\pm(n_i+n_{i+1})}-1\in k^\times$ since~$0<n_i+n_{i+1}\le j<e$, so the corresponding cyclic factor contracts; averaging over the block permutations is exact. At the empty flag all the weights in~\eqref{eq:typecomplex} are units, so the invariant complex has cohomology~$k$ concentrated in degree zero. Its generator is the map~$\wt y^{(j)}_w$ on local flags, namely~$\wt y_w$ of~\eqref{eq:pairsector} in rank~$j$, and it has coefficient sum~$\prod_{i=1}^{j-1}(1-q^i)\ne0$ by Lemma~\ref{lem:edges}, with the empty product for~$j=1$. One period of the line~$\R$ with endpoints identified contributes in degrees~$0,-1$. Thus in total degree~$-1$ only~$[\R]_{\lf}\boxtimes \wt y^{(s)}_w\boxtimes \wt y^{(t)}_w$ remains up to scalar. We then restrict the map and homotopy to rational flags and the arithmetic group. On rational flags, precomposition with~$m_s\otimes m_t$, as defined in the proof of Lemma~\ref{lem:firstface}, then recovers the two factors~$y^{(s)}_w$ and~$y^{(t)}_w$ by~\eqref{eq:pairsector}.

At~$x\in S$, we compute at this place alone and take the exterior product over~$T$ only at the end. For~$v\in T$, let~$\buildings_{e,v}$ be the building of~$\SL_e(F_v)$, so that~$\buildings_{e,w}=\buildings_w$, and set~$C_{e,v}=C_*^{\lf}(\buildings_{e,v},k)$. We retain the framed flags at~$x$, and we let~$L_x^\circ$ be the complex~$L_s^\circ$ of Lemma~\ref{lem:centremark} at~$x$ for the two blocks~$(s,t)$, whose only inter-block step is~$W_x$. Thus~$L_x^\circ$ is the augmented join of the labels of~$W_x$ with the internal framed flags of~$W_x$ and~$F_x^e/W_x$, and it contains the faces without the step~$W_x$. The complex~$L_x^\circ$ vanishes above degree~$(s-1)+1+(t-1)=e-1$ and has free homology only in this degree. Hence the inclusion~$H_{e-1}(L_x^\circ)[e-1]\into L_x^\circ$ of the top cycles is an equivariant quasi-isomorphism. Let~$D$ be~$C_{e,x}$ or its subcomplex~$C_{e,x}^{V_x}$ of~$V_x$-invariant chains. Since~$\buildings_{e,x}$ has dimension~$e-1$, the complex~$D$ has no chains of dimension above~$e-1$. Therefore~$\Hom_k(L_x^\circ,D)\in\mathrm D^{\ge0}$, and for any discrete group~$\mathcal G$ acting on~$L_x^\circ$ and on~$D$, only group degree zero contributes in total degree zero. As in Lemma~\ref{lem:fixedtop}, evaluation on top cycles gives an isomorphism
\begin{equation*}
 H^0(\mathcal G,\Hom_k(L_x^\circ,D))\xto{\ \sim\ }
 \Hom_{k[\mathcal G]}\big(H_{e-1}(L_x^\circ),Z_{e-1}(D)\big)\,,
\end{equation*}
where~$Z_{e-1}(D)\subset D_{e-1}$ is the group of top cycles. Every equivariant assignment of top chains with zero boundary therefore defines a class in degree zero.

We pull back the action of the local upper block-triangular group along~$F\subset F_x$ and~\eqref{eq:Mprime} to~$V_x\rtimes\blkM'_W$. The input at~$x$ is a class in degree zero for this group with values in~$C_{e,x}$. The group~$V_x$ fixes every subspace of~$W_x$ and every subspace containing~$W_x$, and it acts with determinant one on each step, so it fixes the frames as well. Hence~$V_x$ acts trivially on~$L_x^\circ$, and the values of the input on top cycles are~$V_x$-invariant top cycles. By the isomorphism for~$\mathcal G=\blkM'_W$ and~$D=C_{e,x}^{V_x}$, these values define a class with values in~$C_{e,x}^{V_x}$. Its inflation to~$V_x\rtimes\blkM'_W$ and its image under~$C_{e,x}^{V_x}\into C_{e,x}$ have the same values on top cycles as the input. By the isomorphism for~$\mathcal G=V_x\rtimes\blkM'_W$ and~$D=C_{e,x}$, this image is the input at~$x$. Inflation and the inclusion of termwise invariant chains commute with insertion of the empty flag.

Since~$Nx\equiv1\pmod p$, all stabilizer volumes of Lemma~\ref{lem:firstorbits} at~$x$ are one in~$k$, so the resulting invariant top cycle comes from the factor of~\eqref{eq:Vsplit} at~$x$. We apply Lemma~\ref{lem:centremark} at~$x$ with the blocks~$(s,t)$, the mark~$M_x$, labels in~$A_{Q_2}$ in place of~$A_{Q''}$, and~$k$ in place of~$A_b$. The hypotheses of this lemma, and the kernel condition from~\eqref{eq:auxdepth} used in its proof, hold here for the following reasons. First,~$p\nmid st$ since~$s,t<e<p$. Second, the elements of order~$p$ in~$k_x^\times$ lie in~$\ker M_x$, since~$v_p(Nx-1)\ge Q_1+Q_2$ by~\eqref{eq:height}. Third, the label of~$W_x$ translates by~$sM_x(\upsilon^t)=stM_x(\upsilon)$ for~$\upsilon\in\mathcal U$, and~$stM_x|_{\mathcal U}$ lifts to a~$\Z$-valued homomorphism because~$\mathcal U$ is free (Lemma~\ref{lem:firstlevi}). Moreover,~\eqref{eq:etaint} applies since~$s,t\in k^\times$. The line and the character of this label have degrees~$-1$ and~$1$, leaving the two internal chambers in degree zero.

Finally, the class at~$w$ has degree~$-1$, and the class at each~$x\in S$ has degree zero. We take their exterior product along the cellwise map
\begin{equation*}
 \bigotimes_{v\in T}C_{e,v}^{V_v}\longrightarrow C_e^V\,,
\end{equation*}
which gives~$\eta$ in degree~$-1$ as asserted. This map and the corresponding map~$\bigotimes_{v\in T}C_{e,v}\to C_e$ commute with the inclusions of invariant chains. Hence the image of~$\eta$ under~$C_e^V\into C_e$ is the exterior product of the inputs at the places of~$T$. This is the map~$\mathscr T_W^V\to\mathscr T_W$ used in Lemma~\ref{lem:firstzero}.
\end{proof}

\subsection{Vanishing after integration on the radical}

\begin{notation}[Dimensions on a boundary face]\label{not:radical}
In the determinant-one~$\OO_v$-bases of~\eqref{eq:pairlattice} ($v\mid p$), set
\begin{equation}\label{eq:faceU}
 \blkN_p=\prod_{v\mid p}\blkN_v\,,\quad \blkN_v=\Hom_{\OO_v}(\OO_v^t,\OO_v^s)\,,\quad
 d_{\mathrm{rad}}=2rst\,,\qquad c=d-1-d_{\mathrm{rad}}=(r-1)+d_{F,s}+d_{F,t}\,,
\end{equation}
let~$\blkN_p^\delta$ denote~$\blkN_p$ with the discrete topology, let~$\xi_s^{P^\flat},\xi_t^{P^{\prime\flat}}$ be the products over~$v\mid p$ of the local classes~$\mathfrak j_{v,s}$ and~$\mathfrak j_{v,t}$ pulled back to~$G(P^\flat)$ and~$G(P^{\prime\flat})$, and set~$\theta_{\mathcal U}=\smile_{v\mid p}\res_{\mathcal U}\theta_v\in H^r(\mathcal U,k)$ for the classes~$\theta_v$ of Section~\ref{sec:separateunits}, built from~\eqref{eq:theta}.
\end{notation}

\begin{lem}\label{lem:firstintegral}
The restriction~$\xi_e|_{I\rtimes \blkM'_W}$ pulls back by localization from a class~$\wt\xi_e\in H^d(\blkN_p^\delta\rtimes \blkM'_W,k)$ whose integral along~$\blkN_p^\delta$, taken in top radical degree~$d_{\mathrm{rad}}$, lies in $H^{d-d_{\mathrm{rad}}}(\blkM'_W,k)=H^{c+1}(\blkM'_W,k)$ and is a $k$-scalar multiple of~$\theta_{\mathcal U}\boxtimes\xi_s^{P^\flat}\boxtimes\xi_t^{P^{\prime\flat}}$.
\end{lem}
\begin{proof}
Localization $I\rtimes \blkM'_W\to \blkN_p^\delta\rtimes \blkM'_W$ embeds~$(X,\upsilon,g,h)$ at each~$v\mid p$ as $\bigl(\begin{smallmatrix}1&X_v\\0&1\end{smallmatrix}\bigr)\allowbreak\diag(\upsilon_v^t g_v,\allowbreak \upsilon_v^{-s}h_v)\in\SL_e(\OO_v)$ (conjugating~$X_v\mapsto \upsilon_v^e g_v X_v h_v^{-1}$), pulling~$\prod_{v\mid p}\mathfrak j_{v,e}$ back to~$\wt\xi_e$. Writing the torsion-free group~$\blkN_p^\delta$ as the filtered union of its finitely generated free abelian subgroups gives
\begin{equation}\label{eq:discreteU}
 H_j(\blkN_p^\delta,k)=\bigwedge\nolimits_k^j(\blkN_p/p\blkN_p)
\end{equation}
since bar homology, reduction modulo~$p$, and exterior powers commute with filtered colimits; here~$\dim_k(\blkN_p/p\blkN_p)=d_{\mathrm{rad}}$. The Koszul resolution over the power series ring~$k[[\blkN_p]]$ in~$d_{\mathrm{rad}}$ variables gives~$H^*_{\mathrm{cts}}(\blkN_p,k)=\bigwedge_k^\bullet(\blkN_p/p\blkN_p)^\vee$. Every homomorphism~$\blkN_p^\delta\to k$ kills the open subgroup~$p\blkN_p$, so comparison is an isomorphism in degree one. The cup products of these linear forms pair by determinants with~\eqref{eq:discreteU}, giving an~$\blkM'_W$-equivariant isomorphism in all degrees.

At~$v\mid p$, conjugation on~$\Hom_{\OO_v}(\OO_v^t,\OO_v^s)$ has determinant~$\det(\upsilon_v^tg_v)^t\det(\upsilon_v^{-s}h_v)^{-s}=\det(\upsilon_v^tg_v)^e$, and on the~$\Z_p$-lattice the determinant is its field norm. Since~$\mu_p\subset F_v$, we take the norm first to~$\Q_p(\mu_p)$. The resulting unit has conjugates with identical residue in~$\F_p^\times$ by total ramification, so its norm to~$\Q_p$ reduces to the~$(p-1)$-st power of that residue, namely~$1$. Thus the top exterior line and its dual have trivial~$\blkM'_W$-action over~$k$. Naturality of top truncation gives the following square in~$\mathrm D(k[\blkM'_W])$.
\begin{equation}\label{eq:facecomparison}
\begin{tikzcd}[row sep=large,column sep=large]
 C^\bullet_{\mathrm{cts}}(\blkN_p,k)\arrow[r]\arrow[d,"\sim"']&
 H^{d_{\mathrm{rad}}}_{\mathrm{cts}}(\blkN_p,k)[-d_{\mathrm{rad}}]\arrow[d,"\sim"]\\
 C^\bullet(\blkN_p^\delta,k)\arrow[r]&H^{d_{\mathrm{rad}}}(\blkN_p^\delta,k)[-d_{\mathrm{rad}}]\,.
\end{tikzcd}
\end{equation}
Applying derived~$\blkM'_W$-invariants to~\eqref{eq:facecomparison} equates~$\int_{\blkN_p^\delta}$ after forgetting~$\blkN_p$-continuity with continuous local integration~$\int_{\blkN_v}$ prior to~$\blkM'_W$-restriction. We apply Theorem~\ref{thm:sum}~\eqref{eq:integral} with~$m=e$,~$\mathbf n=(s,t)$, and~$b=1\le\min(a',Q')$, restricted along~$\blkM_v\to\blkP_v$,~$g\mapsto(1,g)$, together with Proposition~\ref{prop:beta} for~$e_0=e\mid p-1$. They give~$\psi^*\int_{\blkN_v}\mathfrak j_{v,e}=\psi^*v_{(s,t)}\unit\theta_v\boxtimes\mathfrak j_{v,s}\boxtimes\mathfrak j_{v,t}$. Here~$\psi$ is the map~\eqref{eq:splitphi} of Proposition~\ref{prop:beta} for~$\mathbf n=(s,t)$, namely~$(\upsilon,g_s,g_t)\mapsto(\upsilon^tg_s,\upsilon^{-s}g_t)$. After pulling back along~\eqref{eq:Mprime} and multiplying across~$v\mid p$, where~$\sum_{v\mid p}2r_v st=d_{\mathrm{rad}}$, we obtain
\begin{equation}\label{eq:intface}
 \int_{\blkN_p^\delta}\wt\xi_e\in k\cdot
      \left(\theta_{\mathcal U}\boxtimes\xi_s^{P^\flat}\boxtimes\xi_t^{P^{\prime\flat}}\right)
                            \subset H^{c+1}(\blkM'_W,k)\,.
\end{equation}
\end{proof}

We equip~$\mathscr T_W^V$ with trivial~$\blkN_p^\delta$-action, set~$\mathscr T_W=\Hom_k(\mathscr S_s\otimes \mathscr S_t,C_e)$, and denote the full face class by~$\alpha_W\in H^{d-1}(I\rtimes \blkM_W,\mathscr T_W)$.

\begin{lem}\label{lem:firstzero}
If either internal relative product on~$G(P^\flat)$ or~$G(P^{\prime\flat})$ in~\eqref{eq:pairlattice} vanishes over~$k$, then~$\alpha_W=0$.
\end{lem}
\begin{proof}
We apply Lemma~\ref{lem:topproduct} to~$(\blkM'_W,\mathscr T_W^V)$ with~$\mathcal U=\OO^{\times,u}$ in place of~$U$ (so that~$r_U=r-1+|T|$),~$f=|T|$, and~$k_0=0$. Here~$f$ counts one~$\R$-line per~$x\in T$ in~\eqref{eq:Vsplit}, on which~$st$-scaled~$T$-unit valuations form a full lattice. These values give top degree~$c=(r-1)+d_{F,s}+d_{F,t}$ of~\eqref{eq:faceU}, so~\eqref{eq:discreteU} and Lemma~\ref{lem:toprad} yield an isomorphism
\begin{equation}\label{eq:integrateface}
 H^{d-1}(\blkN_p^\delta\rtimes \blkM'_W,\mathscr T_W^V)
      \xto{\ \int_{\blkN_p^\delta}\ }H^c(\blkM'_W,\mathscr T_W^V\otimes H^{d_{\mathrm{rad}}}(\blkN_p^\delta,k))\,.
\end{equation}
By~\eqref{eq:radcup} ($d_{\mathrm{rad}}$ even), Lemma~\ref{lem:faceinput}, and~\eqref{eq:intface},~$\int_{\blkN_p^\delta}(\wt\xi_e\smile\infla\eta)=(\int_{\blkN_p^\delta}\wt\xi_e)\smile\eta$ factors up to scalar as an exterior product containing both internal relative classes on~$G(P^\flat)$ and~$G(P^{\prime\flat})$. Hence the vanishing of either internal class forces~$\wt\xi_e\smile\infla\eta=0$ by~\eqref{eq:integrateface}, so~$\res^{I\rtimes \blkM_W}_{I\rtimes \blkM'_W}\alpha_W=(\mathscr T_W^V\to \mathscr T_W)_*\loc^*(\wt\xi_e\smile\infla\eta)=0$ and Lemma~\ref{lem:firstlevi} gives~$\alpha_W=0$.
\end{proof}

\begin{lem}\label{lem:firstchange}
For~$(i,\mathcal P)\in\{(s,P^\flat),(t,P^{\prime\flat})\}$ in~\eqref{eq:pairlattice}, the vanishing of~$\xi_i Y_i y^{(i)}_w$ on~$\SL_i(\OO)^u$ implies the vanishing of the corresponding relative product on~$\SL(\mathcal P)^u$ over~$k$.
\end{lem}
\begin{proof}
In~\eqref{eq:pairlattice},~$P^\flat\subset \OO^s$ and~$\OO^t\subset P^{\prime\flat}$ coincide outside~$\Sigma=\{\mathfrak l\}$ and satisfy~$\OO_{\mathfrak l}^s/P^\flat_{\mathfrak l}\cong \OO_{\mathfrak l}/\mathfrak l \OO_{\mathfrak l}$ and~$P^{\prime\flat}_{\mathfrak l}/\OO_{\mathfrak l}^t\cong \OO_{\mathfrak l}/\mathfrak l \OO_{\mathfrak l}$. Lemma~\ref{lem:colengthindex} gives~$[\SL_i(\OO)^u:\Gamma_i^{\mathcal P}]=[\SL(\mathcal P)^u:\Gamma_i^{\mathcal P}]=1+N\mathfrak l+\cdots+(N\mathfrak l)^{i-1}\equiv i\not\equiv0\pmod p$ ($\Gamma_i^{\mathcal P}=\SL_i(\OO)^u\cap\SL(\mathcal P)^u$,~$N\mathfrak l\equiv1\pmod p$,~$1\le i<e<p$). Above~$p$, the lattices~$P^\flat$ and~$\OO^s$ (and~$P^{\prime\flat}$ and~$\OO^t$) coincide. The places of~$S$ and~$w$ are inverted in~$\OO$, and there both relative products use the flags, buildings, and standard volumes coming from the same rational coordinates, since~$P^\flat\otimes_{\OO}F_x=F_x^s$ and~$P^{\prime\flat}\otimes_{\OO}F_x=F_x^t$ for~$x\in T$. Hence both relative products agree on~$\Gamma_i^{\mathcal P}$. If the first vanishes, corestriction to~$\SL(\mathcal P)^u$ gives zero for the common index times the second. The index reduces to~$i\in k^\times$, so the second vanishes.
\end{proof}

\begin{proof}[\proofanchor{pf:first}Proof of Theorem~\ref{thm:first}]
Assume~$P_{e,S}\ne0$ with~$0<s<e$ and~$t=e-s$. Then Lemmas~\ref{lem:badlevel},~\ref{lem:fourier}, and~\ref{lem:firstboundary} give~$\langle b_s\Omega',i_\partial z\rangle\ne0$ in~$k$, so Lemma~\ref{lem:firstface} selects a rational~$s$-plane~$W$ with~$\alpha_W\ne0$. In the coordinates~\eqref{eq:pairlattice}, Lemma~\ref{lem:firstzero} forces both internal relative classes on~$G(P^\flat)$ and~$G(P^{\prime\flat})$ to be nonzero, Lemma~\ref{lem:firstchange} transfers nonvanishing to~$\Gamma_s$ and~$\Gamma_t$, and~\eqref{eq:itop} yields~$P_{s,S}\ne0$ and~$P_{t,S}\ne0$.
\end{proof}

%% file: lichtenbaum/sections/assembly.tex
\section{The leading coefficient in a single weight}\label{sec:assembly}

Returning to~$F\in\mathcal F_{p,j_0}$, we now combine the polynomial comparison~\eqref{eq:twopoly} at the marks~$\star$ of Proposition~\ref{prop:mark} with our unit-group evaluations of~$P_{m,S}$ to verify the hypothesis~\eqref{eq:valuationtest} of Proposition~\ref{prop:scalar}(2) and divide consecutive ranks~$j_0$ and~$j_0-1$ to deduce Theorem~\ref{conj:main}.

\subsection{Choice of precisions}\label{sec:precisions}

We fix~$m\in\{j_0-1,j_0\}$ with~$m\ge2$, and set~$m_{\max}=\max(m,e)$ ($e=[F(\mu_p):F]$) when~$\epsilon=0$ and~$m_{\max}=m$ when~$\epsilon=1$. We take the maximum of every rank-dependent lower bound across~$2\le m'\le m_{\max}$. Here we use~$l_{\max}=m_{\max}-1$ in place of~$l$ in logarithm bounds, and we retain the extra Setup~\ref{hyp:global} weight representatives so that a full period is available when~$m<e$. We then choose data in the following dependency order:

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.215\linewidth}p{.735\linewidth}@{}}
\toprule
Data & Information available when chosen\\
\midrule
$F,p,\mathcal K,n$ & Fix~\eqref{eq:working}--\eqref{eq:inertia}; then~$a'=a_v=n$, and~$L,e,a$ of~\eqref{eq:L} satisfy~$a\le n$ since~$L/F$ splits above~$p$.\\
$H_m,\expo,b,c_0$ & Fix~\eqref{eq:A},~\eqref{eq:b}, and the~$S$-independent part of~\eqref{eq:indices}, and choose~$p^{c_0}$ killing~$H^2$ over~$U$ and~$F_v$ ($v\mid p$) in Section~\ref{sec:criterion}.\\
$w,\phi$ & Choose~$w$ via~\eqref{eq:rootlength} and set~$\phi=v_p(\Phi_m(Nw))$.\\
$F',w',u',\phi',c_u$ & Choose~$F',w',u'$ via~\eqref{eq:auxwu} with unique~$p$-adic completion~$\mathcal K$, setting~$\phi'=v_p(\Phi_m(Nw'))$ and~$c_u=la'+v_p(m!)$ at~$u'$.\\
$\varsigma_0,\varsigma_1,V,c_V$ & Bound~$H^{d'}_{\mathrm{cts}}(\SL_m(\OO_{\mathcal K}),\Z_p)_{\tor}$ and~$H^{d'+1}_{\mathrm{cts}}(\SL_m(\OO_{\mathcal K}),\Z_p)_{\tor}$ by~$p^{\varsigma_0},p^{\varsigma_1}$ (transported to~$\varsigma_{0,v},\varsigma_{1,v}$), and fix uniform~$V$ with~$c_V=v_p[G^1:V]\ge c_u$ in~\eqref{eq:coverdegrees}.\\
$Q',Q''$ & Choose~$Q'\ge\max(n,a+1)$ satisfying~\eqref{eq:Nprime} ($b=1$ when~$\epsilon=0$) and~$Q''\ge Q'+\lfloor\log_p l_{\max}\rfloor$.\\
$S',B_*,w_*,S_*$ & Apply Lemma~\ref{lem:auxprimes} with the maximum in~\eqref{eq:auxdepth} taken over $J^+$ to fix~$S_*=S'\sqcup B_*\sqcup\{w_*\}$ and frames across all block ranks in~\eqref{eq:jstar}.\\
$Q,Q_1,Q_2$ & Choose~$Q,Q_1$ via~\eqref{eq:globalheight} with~$Q_1\ge\max(n,a+1)$, and~$Q_2\ge Q_1+\lfloor\log_p l_{\max}\rfloor$; we use~$Q$ for the determinant and the descended Chern pairing,~$Q_1$ for~$P_{T,Q_1}$ before descent, and~$Q_2$ for the frame labels.\\
$S$ & Apply Proposition~\ref{prop:selection} at~$Q_1$ imposing~\eqref{eq:deep},~\eqref{eq:height}, and~$v_p(Ns-1)\ge2a$ ($Q_1\ge n$ ensuring marks kill split roots).\\
$u,\star$ & Choose $u$ satisfying~\eqref{eq:ray} at $p,S$ with
$l_u>m_{\max}[F:\Q]+1\ge[L:\Q]+1$, and lift the coefficients~$\star$ of Proposition~\ref{prop:mark} to height~$Q_2$.\\
\bottomrule
\end{tabular}
\end{center}

As in the proof of Lemma~\ref{lem:levelorder}, the congruence units~$E_L$ are torsion-free, since~$l_u-1>[L:\Q]$.
Here~$V$ and~$c_V$ depend only on~$\SL_m(\OO_{\mathcal K})$ and~$u'$, the precision~$a+1$ supplies the extra power of~$p$ in Lemma~\ref{lem:firstboundary}, and Lemma~\ref{lem:simultaneous} compares~$Q'$ and~$Q_1$ through free quotients modulo~$p^b$. We have
\[
 Q'\le Q''\,,\qquad H_m+\expo+b<Q\le Q_1\le Q_2
\]
(with~$b+1=2m\le 2j_0\le n$ when~$\epsilon=1$). None of these bounds depends on~$I_m$. For fixed~$u$,~$I_m$ is defined from~$c_G(K)$ and~\eqref{eq:slant} prior to~$S,\star,F'$. Writing~$K(u)$ and~$I_m(u)$ for the level and the index defined with~$u$, changing~$u_1$ to~$u_2$ preserves~$|I_m(u_1)|/[K_f:K(u_1)]=|I_m(u_2)|/[K_f:K(u_2)]=\prod_{j=2}^m q_j(F)$ by Theorem~\ref{thm:closed}, and it preserves~$v_p[K_f:K(u_1)]=v_p[K_f:K(u_2)]$ by~\eqref{eq:rootlength}.

\subsection{Recovering~\texorpdfstring{$v_p(I_m)$}{vp(Im)}}

Assembling Theorems~\ref{thm:rotation},~\ref{thm:odd}, and~\ref{thm:first} now verifies~\eqref{eq:valuationtest} at~$\star$ and determines~$v_p(I_m)$.

\begin{prop}\label{prop:rightvalue}
With~$S,u,\star$ and the precisions of Section~\ref{sec:precisions},~$P_{m,S}$ of Definition~\ref{def:dagger} satisfies
\begin{equation}\label{eq:rightvalue}
 v_p(P_{m,S})=v_p(p^{\beta_S}D_S(\star))=\nu_S<b\,.
\end{equation}
\end{prop}
\begin{proof}
Proposition~\ref{prop:unitdet} gives~$v_p B_{\chi_j,S}^{\fix}(\star)=\beta_{j,S}+\gamma_j$ across the weight list of Section~\ref{sec:units}, enlarged so that every character~$\chi_j$ occurs. Suppose first that~$\epsilon=0$. Then every~$B_\chi\in k^\times$ and~$\nu_S=0$. For~$e=1$,~\eqref{eq:regular} gives~$P_{m,S}\unit B_1^{m-1}\ne0$.
If~$e>1$, rank~$e$ is among the chosen ranks, and~\eqref{eq:regular} gives~$P_{e,S}\unit\prod_{\chi\ne1}B_\chi\ne0$; by Theorem~\ref{thm:first}, this gives~$P_{s,S}\ne0$ for~$0<s<e$ with the same data. For~$m\ge e$, we write~$m=eh+s$ with~$0\le s<e$ and use~\eqref{eq:regular} if~$s=0$ and~\eqref{eq:residual} otherwise.

When~$\epsilon=1$, even weights select~$\chi_-$ and odd weights select~$\chi_+$, occurring with multiplicities~$(h,h-1)$ in~$2,\ldots,2h$ and~$(h,h)$ in~$2,\ldots,2h+1$, matching~\eqref{eq:even} and~\eqref{eq:odd} against~\eqref{eq:unitdet}. Since each factor has valuation~$\le2$, the sum of these valuations satisfies~$\nu_S\le 2(m-1)=b-1<b$ (attaining~$b-1$ by Corollary~\ref{cor:sharp}), so valuations add in~$A_b$ to yield~\eqref{eq:rightvalue}.
\end{proof}

\begin{theorem}[The~$p$-adic valuation of~$I_m$]\label{thm:index}
Let~$j_0\ge2$, let~$p$ be a prime, and let~$F\in\mathcal F_{p,j_0}$ be as in~\eqref{eq:working}--\eqref{eq:inertia}. Let~$m\in\{j_0-1,j_0\}$ with~$m\ge2$, and take the level, precisions, and marks of Section~\ref{sec:precisions} for~$m$. Then the integer~$I_m$ of Definition~\ref{def:indices} satisfies
\begin{equation}\label{eq:indexanswer}
 v_p(I_m)=H_m=\sum_{j=2}^m\len H^2(\Spec\OO_F[1/p],\Z_p(j))\,,
\end{equation}
and in~$A_b[x_s,y_s:s\in S]$ one has
\begin{equation}\label{eq:finalpolynomial}
 P^\dagger_S(x,y)\unit\prod_{j=2}^m B^{\fix}_{\chi_j,S}(x,y)\,.
\end{equation}
\end{theorem}
\begin{proof}
The congruence~\eqref{eq:twopoly} of Proposition~\ref{prop:globalcomp} has the form~\eqref{eq:key}, and Proposition~\ref{prop:rightvalue} verifies~\eqref{eq:valuationtest} at~$\star$ with~$v_p(P_{m,S})=\nu_S<b$. Proposition~\ref{prop:scalar}(2) therefore yields both~\eqref{eq:indexanswer} and~$P^\dagger_S\unit p^{\beta_S}D_S$ over~$A_b$, and~\eqref{eq:unitdet} then gives~\eqref{eq:finalpolynomial}.
\end{proof}

\Needspace{21\baselineskip}
\subsection{Two consecutive ranks and descent}

Because~$|I_m|/[K_f:K]$ and~$v_p[K_f:K]$ are independent of the auxiliary choices in Section~\ref{sec:precisions}, we may apply Theorem~\ref{thm:index} independently in ranks~$j_0$ and~$j_0-1$.

\begin{proof}[\proofanchor{pf:main}Proof of Theorem~\ref{conj:main}]
We apply Theorem~\ref{thm:index} with auxiliary data and level prime~$u$ chosen independently in ranks~$j_0$ and~$j_0-1$, taking the empty product~$1$ in rank~$1$. Combining it with Theorem~\ref{thm:closed} and~\eqref{eq:rootlength} shows that~$\prod_{j=2}^m q_j(F)\in\Q_{>0}$ satisfies
\begin{equation*}
 v_p\left(\prod_{j=2}^m q_j(F)\right)
      =v_p(I_m)-\sum_{j=2}^m w_j
      =\sum_{j=2}^m (b_j-w_j)\,.
\end{equation*}
Dividing rank~$j_0$ by rank~$j_0-1$ gives~$q_{j_0}(F)\in\Q_{>0}$ with~$v_p(q_{j_0}(F))=b_{j_0}-w_{j_0}$. Since Lemma~\ref{lem:completion} gives~$v_p|M^1_{j_0}(F)_{\tor}|=w_{j_0}$ and~$v_p|M^2_{j_0}(F)|=b_{j_0}$ in~\eqref{eq:etaF},~\eqref{eq:Delta} yields
\[
 v_p(x_{j_0}(F))=v_p(q_{j_0}(F))+w_{j_0}-b_{j_0}
               =\Delta_{j_0}(F)-\Delta_{j_0-1}(F)=0\,,
\]
so~$x_{j_0}(F)\in\Q_{>0}$ is a~$p$-adic unit for every~$F\in\mathcal F_{p,j_0}$. Because this holds for every prime~$p$ (allowing~$\mathcal F_{p,j_0}$ and the induction exponents to vary with~$p$), Theorem~\ref{thm:descent} yields~\eqref{eq:target} for every number field and every~$j_0\ge2$.
\end{proof}

%% file: lichtenbaum/sections/orientations.tex
\clearpage
\appendix
\phantomsection
\addcontentsline{toc}{part}{Appendix}
\section{Orientations in the fixed-point sums}\label{sec:orders}

\noindent We fix the following orientation and ordering conventions globally, both over~$F'$ and over~$F$, before passing to orbits.
\newcounter{orientation}
\renewcommand{\theorientation}{O\arabic{orientation}}
\providecommand{\theHorientation}{\arabic{orientation}}
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}l@{\quad}>{\raggedright\arraybackslash}p{.175\linewidth}>{\raggedright\arraybackslash}p{.71\linewidth}@{}}
\toprule
& Object & Order and evaluation\\
\midrule
\refstepcounter{orientation}\label{or:ambient}\textbf{(\theorientation)} & Ambient spaces &
Fix one embedding per conjugate complex pair together with an ordering and factor orientations as in Section~\ref{sec:cycles}; place the distinguished building first followed by the remaining finite places in a fixed order, using cyclic type order on simplices, product order on cells, and alternating deletion boundaries on flags.\\[3pt]
\refstepcounter{orientation}\label{or:chains}\textbf{(\theorientation)} & Chains and duals &
Place~$a$-chains in degree~$-a$; passing from ordinary cochains to internal~$\Hom$ multiplies by~$\tau_a=(-1)^{a(a+1)/2}$ in~\eqref{eq:homsgn}, pairing with the chain written first carries~$s_a=(-1)^{a(a-1)/2}=(-1)^a\tau_a$ in~\eqref{eq:evalsign}, and braiding degrees~$a,b$ introduces~$(-1)^{ab}$.\\[3pt]
\refstepcounter{orientation}\label{or:sector}\textbf{(\theorientation)} & Sector and flag &
Order ray parameters ahead of the starting simplex with factor~$(-1)^t$ for~$t$ parameters in Lemma~\ref{lem:sectors}; orient heights modulo the diagonal by the first coordinate vectors (omitting the last), orient spheres with the outward radial vector first, and place central Euclidean factors ahead of internal blocks~$1,\ldots,\nu$.\\[3pt]
\refstepcounter{orientation}\label{or:fixed}\textbf{(\theorientation)} & Fixed manifolds &
Fix the character ordering across transported labels, orient~$\Hom_\C(V_\psi,V_\chi)$ ($\chi<\psi$; Section~\ref{sec:localization}) by its complex structure, place the real normal disk first, and multiply the complementary orientation in even codimension~$k$ by~$\tau_k$ as in~\eqref{eq:fixedor} ($\tau_{k_1}\tau_{k_2}=\tau_{k_1+k_2}$ in Section~\ref{sec:odd}).\\[3pt]
\refstepcounter{orientation}\label{or:local}\textbf{(\theorientation)} & Local traces &
Order tangent blocks as upper radical~\eqref{eq:eulerd}, trace-zero block diagonal, and trace-dual lower radical (fixing the middle orientation to match the ambient one), assigning trace~$1$ to ordered dual logarithm coordinates of positive integral bases and comparing deeper levels via corestriction (Section~\ref{sec:orientations}).\\[3pt]
\refstepcounter{orientation}\label{or:test}\textbf{(\theorientation)} & Cochain arguments and transpose &
Evaluate the cochain argument placed first on the front face (and on the left in~\eqref{eq:abelian}); for local dimension~$D$, arithmetic dimension~$d_0$, and input degree~$i$, unshifting introduces~$(-1)^{(D-d_0)(d_0-i)}$ in~\eqref{eq:adjointsign}, equal to~$(-1)^{d'}$ in~\eqref{eq:coverdegrees}.\\[3pt]
\refstepcounter{orientation}\label{or:units}\textbf{(\theorientation)} & Units and rows &
Order~$L$-factors and split embeddings compatibly with the residual block last, omit the final coordinate on product-one lines, share one ordered free unit basis across copies (transferred to finite-index subgroups), and order marks first by place and then by coordinate (converting partial sums to single coordinates with determinant~$1$).\\[3pt]
\refstepcounter{orientation}\label{or:tests}\textbf{(\theorientation)} & Unit determinants &
Across~$l$ line coordinates carrying~$r'$ initial rows and~$t_0$ mark rows each, regrouping place-ordered rows by coordinate in~\eqref{eq:testunit} introduces the sign exponent~$\binom{l}{2}\binom{r'+t_0}{2}$, and regrouping behind coordinate-ordered initial rows in~\eqref{eq:Runit} introduces~$\binom{l}{2}(r't_0+\binom{t_0}{2})$ for the respective~$t_0$.\\
\bottomrule
\end{tabular}
\end{center}

\noindent As verified prior to~\eqref{eq:unitsum} and in Sections~\ref{sec:tests} and~\ref{sec:idealindependence}, these conventions remain invariant across changes of ideal classes and of trivializations modulo~$u$, and when~$s>0$ in Setup~\ref{hyp:rotations} the matching unit indices~\eqref{eq:idealindex} ensure exact equality of the component scalars~\eqref{eq:onecomponent} prior to summation.